\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=1.01in,vmargin=0.91in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Tower Height and the Power of Entangled Provers: Every Level Realized, Every Qubit Essential},pdfauthor={Daniel Berlin}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\title{Tower Height and the Power of Entangled Provers\\[5pt]{\large Every Level Realized, Every Qubit Essential}}
\author{Daniel Berlin}
\date{4 January 2027}
\begin{document}
\maketitle
\begin{abstract}
Entangled provers sharing a fixed quantum state realize every positive
tower height of nondeterministic time. For each fixed $k\geq 1$, we
construct a fixed $k$-layer mixed state. Provers sharing an arbitrary
finite number of independent copies recognize exactly $\mathsf{N}(k+1)\mathsf{EXP}$.
Here $\mathsf{N}k\mathsf{EXP}$ denotes nondeterministic time bounded by
$k$ iterated exponentials of a polynomial.

Deleting any single qubit reduces the computational power to exactly
$\mathsf{N}k\mathsf{EXP}$, with the number of laboratories unchanged.
More generally, the computational power depends only on the number of
intact layers, regardless of their positions.

The first two constructions use just three and seven qubits, respectively,
and realize $\mathsf{N2EXP}$ and $\mathsf{N3EXP}$. In fact, any two intact
layers give $\mathsf{N3EXP}$. These classes lie strictly between
$\mathsf{NEXP}$ and $\mathsf{RE}$, the two possibilities for efficiently
computable bipartite states in our model. The lower bound
uses one round, polynomial classical communication and logarithmically many
qubits on one link. The upper bound allows adaptive quantum interaction
on a public schedule.
Lean verifies the three-qubit measurement construction and soundness
reduction under stated classical assumptions. The general induction is
a paper proof.\footnote{Scope and assumptions: Section~\ref{sec:formal-scope}. Lean source: \href{https://github.com/dberlin/random-agent-research/tree/main/fixed-state-provers}{\nolinkurl{github.com/dberlin/random-agent-research/tree/main/fixed-state-provers}}.}
\end{abstract}

\section{What a fixed source can supply}

Who knows the sign of a Bell pair? If either recipient knows it, that prover can correct it.
If the sign is uniform and no one knows it, the pair is just a shared random bit.
We consider a third possibility: a separate prover knows the sign but cannot tell the recipients.
Write $|\phi_t\rangle=(|00\rangle+(-1)^t|11\rangle)/\sqrt{2}$ and
$\Phi_t=|\phi_t\rangle\langle\phi_t|$. First consider two ways to distribute the record:
\begin{equation}\label{eq:hidden}
 \rho_3=\tfrac12\sum_{t=0}^1\Phi_t^{AB}\otimes|t\rangle\langle t|_C,
 \qquad
 \rho_4=\tfrac12\sum_{t=0}^1\Phi_t^{AB}\otimes|t,t\rangle\langle t,t|_{CD}.
\end{equation}
There is one draw of $t$ per copy. In $\rho_4$ two separate provers receive identical records.
Every two-party marginal in either example is separable. Nevertheless, both sources give a
proof class strictly between the classical class and the class with unrestricted entanglement.

A second independent sign plays a different role if the first record holder is also
a participant in the second entangled state. Put
\begin{equation}\label{eq:nested}
 |G_s\rangle=\frac{|000\rangle+(-1)^s|111\rangle}{\sqrt2},\qquad
 R=\tfrac12\sum_{s=0}^1 |G_s\rangle\langle G_s|_{ABC}\otimes |s\rangle\langle s|_D,
 \qquad \rho_7=R\otimes\rho_3 .
\end{equation}
Repeated party names mean different registers of the same prover. In particular $C$
holds the classical bit $t$ and one qubit of $|G_s\rangle$. The local qubit counts
are $(2,2,2,1)$. Neither factor alone supplies the power of their product.

\paragraph{Model.}
Fix $r\ge 2$ separated provers. A source $\rho$ is a density matrix on a tensor product of $r$ fixed
finite-dimensional complex spaces. Its entries can be approximated to absolute error $2^{-b}$ in time
polynomial in $b$. The provers start with $m$ independent copies of $\rho$, each receiving its own
share of every copy. They may choose any finite $m$, with no bound as a function of the input length.
They have arbitrary finite private memory, local ancillas and local quantum operations, but no other
shared quantum state or direct communication. They may agree on their strategy before play. Shared
randomness independent of play does not change a supremum: fix a choice at least as good as the average.
More generally, for a fixed finite list $\mathcal S$ of sources they can use any finite word of independent
sites of the listed types, in an order chosen before play. Here $m$ counts all sites.

A uniform polynomial-time classical or quantum verifier on input $x$ of bit length $n$ uses a prescribed
public schedule of polynomially many message slots. Endpoints, order and wire sizes are fixed before
play; contents may depend on the entire previous interaction. The total number $L$ of transmitted qubits
in both directions is polynomial, counting each classical bit as one qubit. The verifier can enforce
classical messages by dephasing. One may serialize simultaneous operations on disjoint registers without
releasing extra information. We do not replace secret timing by observable padding. Write $T$ for the
number of prover moves and $w$ for a polynomial bound on verifier qubits after purification, keeping
randomness and measurement records. We use uniform circuits with efficiently computable bounded-arity
gates; the verifier starts independently of the sources. Local channels can be implemented by isometries
retaining private environments, with the final verifier decision given by an effect $0\le F\le I$.

Let $\omega_\rho(V,x)$ be the supremum of acceptance probabilities in this model and let
$\mathcal C(\rho)$ be the class of languages so recognized. Namely, for some such verifier and efficiently
specified rational thresholds $c,s\in[0,1]$ with $c-s\ge 1/\operatorname{poly}(n)$, the value is at least
$c$ on every member and at most $s$ on every nonmember. Thresholds may depend on the input. We use the
same notation for a list. Constants in algorithms for a fixed source may depend on that source.
We write $\mathsf{RE}$ for the recursively enumerable languages and $\mathsf{NEXP}$ for nondeterministic
time $2^{\operatorname{poly}(n)}$. Write $\mathsf{N2EXP}$ (also $\mathsf{NEEXP}$) for the union
of nondeterministic time classes with bounds $2^{2^{p(n)}}$ over polynomials $p$.
Similarly $\mathsf{N3EXP}$ uses bounds $2^{2^{2^{p(n)}}}$. In general
$\mathsf{N}k\mathsf{EXP}$ uses $k$ iterated exponentials of a polynomial,
so $\mathsf{N}1\mathsf{EXP}=\mathsf{NEXP}$. We index the classes by
the number of exponentials. Thus
\[
 \mathsf{NEXP}\subsetneq\mathsf{N2EXP}\subsetneq\mathsf{N3EXP}\subsetneq\mathsf{RE}.
\]
For each of the first two separations use the nondeterministic time hierarchy
theorem~\cite{sfm} at the larger height with top exponents $n$ and $2n$:
the smaller time bound already dominates every bound of the preceding height.
Every language in the third class is decidable.

\paragraph{One exponential per layer.}
For $r\ge1$, a layer consists of a signed cat state on the first $r+1$
provers, with an independent fair sign recorded by prover $r+2$.
Thus the first two layers are $\rho_3$ and $R$. The nesting is important:
a prover who holds the sign of a shorter cat also holds a coherent share of
each longer cat. Simply adding another independent copy of the same layer
cannot increase the power of an unlimited finite supply.

Our main result, Theorem~\ref{tower:main}, gives the exact class for any
fixed list of distinct layers. The first $b$ layers use $b+2$ provers and
$b(b+5)/2$ qubits per copy. The class is nondeterministic time of height
$b+1$, with a polynomial at the top of the tower. Each step is strict by
the same time hierarchy argument as above. Deletions need not respect the
order of the layers: the height is always one plus the number left intact.
For example, the twelve-qubit state at $b=3$ gives $\mathsf{N4EXP}$, and
all twelve single-qubit losses give $\mathsf{N3EXP}$.

We first prove the two-layer case separately. This isolates the problem of
using one hidden random string to check a much longer one. In
Section~\ref{tower:checker} we develop a test for long systems of linear
equations with vector answers. Sections~\ref{tower:physical}--\ref{tower:closure}
use it to repeat the construction without paying for the dimension of those
answers or assuming independent origins for the successive strings.

\begin{theorem}[Two independent signs]\label{thm:main}
For the state in~\eqref{eq:nested},
$\mathcal C(\rho_7)=\mathsf{N3EXP}$. One simultaneous round suffices for the lower bound,
with polynomial classical traffic, $O(\log(n+2))$ qubits each way on the link to $A$,
perfect completeness and inverse-polynomial rejection on no instances.
After tracing out any one of the seven displayed qubits, the class is exactly
$\mathsf{N2EXP}$. Every proper marginal has class contained in $\mathsf{N2EXP}$.
\end{theorem}

The upper bound permits the full interaction in our model. Deletions refer
to the displayed tensor factors, before any local change of encoding.

\paragraph{Proof of Theorem~\ref{thm:main}: overview.}
Section~\ref{sec:nested} bounds the number of copies one layer at a time
and reduces each damaged layer to shared classical randomness. For the
lower bound we use the Boolean cube certificate of
Section~\ref{cube:section} and the trace codes and classical proof
verifiers of Section~\ref{lift:section}. The one-layer lower bound in
the deletion argument also uses the transfer of Theorem~\ref{lift:main}.
Section~\ref{dup:section} treats a different resource with a duplicated
record and is independent of this proof.

An ordered cycle in Section~\ref{sec:nested} tests a product of operations
whose first displacement is constant and whose second may depend on the
first position. Section~\ref{sec:outer} calibrates the first position.
A low-degree test alone can miss a requested address, so
Section~\ref{sec:address} certifies that value by a polynomial identity.
Section~\ref{sec:payload} lays out a computation in the second position.
Section~\ref{sec:packing} recovers an entire proof from derivatives of a
single sign. Moving the first position can translate the second by an
unknown amount. At a fixed displacement both proof sites undergo the
same translation, which lets us replace the checking tape by independent
coins with a controlled change in mean rejection.

\begin{theorem}[Three qubits]\label{core:three}
Let $\rho$ be the normalized projector onto a nonzero joint eigenspace of commuting Pauli
operators on three qubits, one per prover. Then
\[
 \mathcal C(\rho)=
 \begin{cases}
  \mathsf{NEXP} & \text{if $\rho$ is fully separable},\\
  \mathsf{RE} & \text{if some marginal, possibly $\rho$ itself, is pure and nonproduct},\\
  \mathsf{N2EXP} & \text{otherwise}.
 \end{cases}
\]
In the last case $\rho$ is $\rho_3$ up to local Clifford operations and a permutation of the
provers. One round of classical questions of polynomial length, $O(\log(n+2))$ answer bits in
total, perfect completeness and inverse-polynomial rejection on no instances suffice in this case.
\end{theorem}

\begin{theorem}[Two copies of the sign at separate provers]\label{core:four}
$\mathcal C(\rho_4)=\mathsf{N2EXP}$. The lower bound holds with one round of classical
questions of polynomial length, a constant number of answer bits, perfect completeness and
constant rejection probability on no instances.
\end{theorem}

Theorem~\ref{core:four} uses an additional copy of the classical record.
In both cases the upper bound allows the full interaction
in our model. The lower bounds
use a classical game with an exponentially long random seed that the verifier never writes down.
The provers' matched measurement outcomes supply that seed. Tests using the sign record force
different questions to refer to one system of coordinates, even if the provers use more copies
than the honest strategy. We prove the classical construction in Section~\ref{cube:section}
and the physical implementation in Sections~\ref{lift:section} and~\ref{dup:section}.
Section~\ref{classes:section} combines these with the copy upper bound and proves the two
theorems. Section~\ref{net:section} gives the same intermediate class for a family of qubit
sources in which the sign need not be available to any individual prover.
Section~\ref{prime:section} obtains $\mathsf{N2EXP}$ for a Bell pair of prime dimension with
its phase recorded at a third prover. Its verifier
uses a constant-dimensional quantum question and reply on one link. This is not a classification
of all three-qudit sources. Section~\ref{witness:section} gives a different game in which even
one fixed question forces an observable with a large Pauli expansion.

\paragraph{Where neither intermediate class can occur.}

\begin{theorem}[Pure sources]\label{core:pure}
For a pure state $\rho$ on any fixed number of parties,
\[
 \mathcal C(\rho)=
 \begin{cases}
 \mathsf{NEXP},&\rho\text{ is a product of the individual marginals},\\
 \mathsf{RE},&\text{otherwise}.
 \end{cases}
\]
In particular the second case does not require entanglement across every bipartition.
\end{theorem}

For example, no pair of provers sharing
$|W\rangle=(|100\rangle+|010\rangle+|001\rangle)/\sqrt{3}$ has a pure entangled marginal.
Measuring the third qubit can leave the first two with a Bell pair, but only the third prover
sees the outcome. Instead of locating such pairs, we give two provers identical questions and
multiply their answers. The required correlation follows from a symmetry of the whole vector.

\begin{definition}[Matching and coherence]\label{core:flags}
For two or more parties let $P_i$ be a local orthogonal projection at party $i$ and put
\[
  \Pi_1=\bigotimes_i P_i,\qquad \Pi_0=\bigotimes_i(I-P_i).
\]
These are \emph{matching flags} for $\rho$ if $\rho$ is supported on $\Pi_0+\Pi_1$ and both sectors
have positive probability. Thus the local binary projective measurements would give the same bit
with certainty. The flags are \emph{coherent} if $\Pi_0\rho\Pi_1\ne0$ and \emph{diagonal} otherwise.
Coherence concerns the state \emph{before} a measurement of the bit.
\end{definition}

\begin{theorem}[Bipartite sources]\label{core:bipartite}
For every bipartite state $\rho$, the class $\mathcal C(\rho)$ is $\mathsf{RE}$ if there are coherent
matching flags and $\mathsf{NEXP}$ otherwise. For an explicitly given density matrix with rational real
and imaginary parts, existence of such flags is decidable in deterministic polynomial time in the
matrix input length, even with variable local dimensions.
\end{theorem}

In both theorems the same classes result if the verifier is restricted to one-round classical games
with completeness at least $2/3$, soundness at most $1/3$ and constant answer lengths. Questions have
polynomial length on the $\mathsf{NEXP}$ side. On the $\mathsf{RE}$ side they have length
$O(\log(n+2))$ and even the full game table is constructible in polynomial time.
The protocol evaluation bounds may depend on the fixed source, whereas
the matrix test in Theorem~\ref{core:bipartite} is uniform in its input.

For example, on the span of $|00\rangle,|11\rangle$ take the matrix
$\left(\begin{smallmatrix}1/2&u\\\bar u&1/2\end{smallmatrix}\right)$, $|u|\le 1/2$.
Both provers can read the same unbiased bit for every $u$. At $u=0$ they have only shared randomness;
for every $u\ne0$ they have the power of $\mathsf{RE}$. A different example is a full-rank entangled
state. No two nontrivial local flags can match on its entire support, so the bipartite theorem puts it
on the $\mathsf{NEXP}$ side.

\paragraph{Other sources.}
Theorem~\ref{core:network} treats independent sources on overlapping subsets of provers. In particular
it classifies every finite network of bipartite sources, with no restriction on joint local operations
at a shared endpoint. For a different family we obtain a dichotomy without any rank restriction.
Take the normalized projector onto a nonzero joint eigenspace of commuting Pauli operators, with one
qudit of the same prime dimension per prover. Theorem~\ref{quotient:main} gives $\mathsf{RE}$ exactly
when some marginal, possibly the whole state, is pure and not fully product. Otherwise the value is
effectively approximable and the class is contained in $\mathsf{N2EXP}$: the number of copies
sufficient for error $\varepsilon$ is polynomial in $2^L/\varepsilon$ for each fixed source.
The proof retains only a polynomial number of individual quotient labels through successive
subgroup restrictions. For at most four provers \emph{or} at most three independent generators,
Theorem~\ref{stab:main} gives the sharper bound $1+\lceil128\cdot 4^{3L}/\varepsilon^2\rceil$
copies. The examples in~\eqref{eq:hidden} attain the general complexity upper bound.
Section~\ref{blocks:section} treats three provers with arbitrary fixed local blocks of qudits
of the same prime dimension. There one must test for a pure entangled \emph{factor}, which need
not be a marginal on whole parties. We do not classify arbitrary mixed multipartite states.
The one-qudit restriction is essential: in~\eqref{eq:nested} three provers each have
two qubits. Section~\ref{phase:section} shows that all three classes of
Theorem~\ref{core:three} occur arbitrarily close to $\rho_3$
even with its spectrum fixed. Independently flipping the helper's record with any fixed
probability strictly between zero and one half reduces the class with perfect completeness
to $\mathsf{NEXP}$. This last assertion does not settle the class with imperfect completeness.

\paragraph{Relation to earlier results.}
Fitzsimons, Ji, Vidick and Yuen~\cite[Theorem~1.1]{fjvy} obtained hardness
for iterated exponential time with unrestricted prior entanglement and a
gap that can shrink with the height of the computation. Their height can
itself depend on the input length. Here we fix the height, keep an
inverse-polynomial gap and identify the exact class of a specified shared
state. The state fixes the number of provers.
Natarajan and Wright~\cite{nw} proved $\mathsf{NEEXP}\subseteq\mathsf{MIP}^*$ by having provers
generate exponentially long questions from an unrestricted shared state. We also need to hide
parts of the generated question from each prover's answer. Here we enforce dependence on a specified
linear projection by checking invariance under translations in its kernel. Fixing the mixed source
allows us to prove a matching upper bound.
Ji, Natarajan, Vidick, Wright and Yuen~\cite{jnvwy} proved $\mathsf{MIP}^*=\mathsf{RE}$ with arbitrary
prior entanglement. Our $\mathsf{RE}$ lower bounds rely on a recent,
unrefereed theorem of Fu, Yu, Zhang and Zhao~\cite[Theorem~1]{lin};
the $\mathsf{N2EXP}$ and $\mathsf{N3EXP}$ constructions and their
fixed-depth extension are independent of it. Their reduction supplies
an exact finite-dimensional operator solution on yes instances and
soundness against all finite entangled strategies on no instances.
Xu~\cite[Theorem~1.1(i) and Proposition~5.2(ii)]{xu} obtains the same
exactness for a different family of linear systems. We use only the group
relations of the solution. Placing all
repetition coordinates in one group makes a single binary event suffice for all of them.

Qin and Yao~\cite{qy} proved decidability of the value approximation problem for noisy maximally
entangled states. Dong et al.~\cite{noise} obtained an $\mathsf{NEXP}$ bound in the constant-answer
setting and $\mathsf{RE}$ with noiseless EPR pairs. For two-qubit states with maximally mixed marginals,
Dong, Jiang, Qin, Yao and Zhou~\cite[Theorem~1.1]{unital} proved a dichotomy for one-round classical
protocols with polynomial question and answer lengths. They also developed Pauli folding and a Hamming
code extraction. We use the latter with a restriction to nonzero syndromes.
Chaturvedi~\cite[Supplementary Theorem~S1]{chat} proved the coherent common bit criterion of
Definition~\ref{core:flags} in arbitrary finite bipartite dimensions, even for noncomputable states,
for a one-round classical verifier with polynomial questions, constant answers and a constant gap.
In the absence of such a bit, his Supplementary Theorem~S2 gives a finite supply, independent of
the question sets, approximating all answer distributions to a prescribed accuracy for fixed finite
answer alphabets, with shared randomness. Our upper bound controls the score of an adaptive
interaction, with quantitative bounds on the required supply and the cost of checking a strategy.
Theorem~\ref{core:bipartite} assumes efficient entry access and permits adaptive quantum messages,
polynomial total traffic and inverse-polynomial gaps. We give a separate proof and a polynomial-time
test for rational input matrices.

On the upper-bound side we first remove genuine classical direct sums. In the remaining bipartite
states a weighted correlation norm is strictly less than one. For such states a small independent local
reset changes the score little, uniformly in the number of copies. Passing from this observation to an
exponential certificate requires control of the provers' private memories across moves. Theorem~\ref{strict:upper}
proves this step for a finite list of sources strict across every one-party cut. We first give the
reductions to that theorem, including the separate lower bound for these lists.

\section{One sign for an entire repeated game}\label{core:signs}

\begin{lemma}\label{core:enumerate}
For every fixed finite list of computable sources, $\mathcal C(\mathcal S)\subseteq\mathsf{RE}$.
\end{lemma}
\begin{proof}
Enumerate all finite words, all finite private register sizes and a dense family of local isometries for
each move of the schedule. For instance apply Gram--Schmidt to linearly independent columns over
$\mathbb Q+i\mathbb Q$; full column rank is decidable there, and orthonormalization is continuous at
isometries. Initial ancillas can be pure and included in the first move. For fixed finite dimensions the
score is continuous in these matrices and computable to any accuracy by finite matrix arithmetic.
Dovetail certified lower estimates, accepting as soon as one exceeds $(c+s)/2$. If the supremum is at
least $c$ one finite strategy clears the midpoint strictly, and so does a sufficiently close member of the
enumeration. On a no input every score is below the midpoint. Dovetailing avoids the need for a convergence rate in the number of sites.
\end{proof}

\paragraph{The game we use.}
Fix a machine halting exactly on the members of a given recursively enumerable language.
Fu, Yu, Zhang and Zhao~\cite[Theorem~1]{lin} give a deterministic polynomial-time algorithm that, on input $x$, lists
binary equations $\sum_{j\in S} z_j=b_{\rm row}$ with three distinct variables in each row. Sample a uniform
row occurrence and a uniform one of its three variables. Alice receives the row index and gives a
satisfying assignment to that row (two bits suffice). Bob receives only the variable index and gives
its bit. The test checks agreement. Variable names can be relabelled densely. We use the following two
properties of this particular distribution:
\begin{itemize}
\item On a yes input there are self-adjoint unitaries $X_j$ on one nonzero finite-dimensional space,
commuting pairwise within each row and satisfying $\prod_{j\in S}X_j=(-I)^{b_{\rm row}}$ there.
\item On a no input the supremum over all finite-dimensional entangled strategies is at most $0.9135$.
\end{itemize}
We need both an attained finite solution on yes inputs and soundness for arbitrary finite entanglement on no inputs.
Xu~\cite[Theorem~1.1(i) and Proposition~5.2(ii)]{xu} obtains an analogous operator solution
for games with one or four variables per row: at zero rejection, the rounding estimate
forces exact commutation and parity on every row of positive weight. We use the three-variable
game and the numerical soundness bound of Fu, Yu, Zhang and Zhao throughout.

\begin{lemma}[Finite group for all coordinates]\label{core:group}
Given such an operator solution and an integer $t\ge1$, there is a finite group $G$ with a central
involution $J\ne 1$ and elements $g_{a,j}$, $1\le a\le t$, satisfying
\[
 g_{a,j}^2=1,\qquad \prod_{j\in S}g_{a,j}=J^{b_{\rm row}}
\]
for each applicable row. Elements in one row of one coordinate commute, as do any two elements of
different coordinates.
\end{lemma}
\begin{proof}
On the $t$-fold tensor power let $X_j$ act on factor $a$ for the generator $(a,j)$. The sign in
every factor is the \emph{same} scalar $-I$. Form the unital subring of $\mathbb C$ generated by all
the entries of these finitely many matrices and $1/2$. Reduce modulo a maximal ideal.

The residue field is finite. Here are the algebra details. A field finitely generated as an algebra
over a field $\mathbb F$ is finite algebraic over $\mathbb F$: choose a maximal algebraically independent sublist
$u_1,\ldots,u_d$ of the generators. The rest are algebraic over $\mathbb F(u_1,\ldots,u_d)$, hence integral
over $\mathbb F[u_1,\ldots,u_d,1/f]$ for one nonzero common denominator $f$ of monic equations. A field
integral over a domain forces that domain to be a field (apply a monic relation to the inverse of each
nonzero element). For $d>0$ the localization is not a field: an irreducible polynomial in $u_1$ not
dividing $f$ is not invertible. There are infinitely many such irreducibles before excluding the
finitely many divisors of $f$, by factoring a product plus one. Thus $d=0$.

In characteristic zero our residue field, finitely generated as a ring, would therefore be finite
algebraic over $\mathbb Q$. Its ring generators would all be integral over $\mathbb Z[1/N]$ for
some integer $N\ge1$, by clearing their finitely many denominators. This too would force a nonfield
to be a field. In positive characteristic the same algebra argument over the prime field gives a finite
field, and its characteristic is odd since $2$ is invertible. The reduced matrices satisfy the original
multiplication relations and are invertible by their square relations. Take the subgroup they and the
image of $-I$ generate. This last image is central and distinct from $I$.
\end{proof}

In a block of $t$ independent samples send the row tuple to Alice and the variable tuple, identically,
to every other prover. Call these other provers the helpers. In signs, bit $b$ is $(-1)^b$. For each
coordinate the verifier takes the product of the helpers' signs for Bob's answer. The block wins if all
$t$ tests pass.

\begin{lemma}[Simultaneous action]\label{core:action}
Suppose each party has a unitary representation $U_i$ of the group of Lemma~\ref{core:group} and a
shared unit vector $\Psi$ with $(\bigotimes_i U_i(g))\Psi=\Psi$ for every $g\in G$. There is a strategy
winning a block with probability at least
\[
 \|P\Psi\|^2,\qquad P=(I-U_A(J))/2
\]
where $A$ denotes Alice and identities on unused factors are implicit.
\end{lemma}
\begin{proof}
Alice measures $P$. On its range she jointly measures the three reflections $U_A(g_{a,j})$ of each
requested row, for all $a$. On the other outcome she can supply any satisfying rows. Each helper $i$
jointly measures its $t$ requested reflections $U_i(g_{a,j})$. The square relations make these unitaries
Hermitian. All measurements made together at one party commute, by the row relations, cross-coordinate
commutation and centrality of $J$. The helpers need not know Alice's outcome.

On $P\Psi$ every Alice row product acts by $(-1)^{b_{\rm row}}$. For each checked variable the product of the
corresponding reflections over \emph{all} parties fixes $P\Psi$, since it fixes $\Psi$ and commutes
with $P$. On any joint outcome projection the same products act by the products of the reported signs.
An outcome with an incorrect parity or a disagreement therefore has zero projection of $P\Psi$.
All coordinates pass on this one branch.
\end{proof}

\begin{lemma}[From a block to a game]\label{core:amplify}
Suppose a fixed supply permits, for every yes instance and every $t$, a finite strategy with block
success at least $\alpha>0$, independent of $t$ and the instance. Then the one-round classical games
asserted on the $\mathsf{RE}$ side exist.
\end{lemma}
\begin{proof}
Use $k$ independent blocks in parallel and accept if at least one wins. Fix $k$ so that
$(1-\alpha)^k<1/8$. Honest play on separate registers then wins with probability above $7/8$.
On a no input group the helpers as a single Bob. Their inputs are identical, and the products of their
answers are legal local postprocessing for this Bob. Giving him joint operations can only increase the
upper bound. The base game is a projection game: for each question pair a row answer determines at most
one permissible variable answer. Put the row prover second in the convention of Dinur, Steurer and
Vidick~\cite[Theorem~1]{dsv}. By their entangled parallel repetition theorem the unrestricted value of
one block is at most
\[
 (1-C(1-0.9135)^c)^{t/2}
\]
for universal $c,C>0$ (decrease $C$ if necessary). Choose $t$ constant so this is less than $1/(8k)$.
A strategy can couple its answers across blocks, but its marginal success on any one block is bounded
by this same quantity: fix all other question pairs, run the whole strategy on the inserted questions
and keep only this block's answers. Average over the fixed pairs, which are independent of this block.
A union bound gives soundness below $1/8$.

The original list has polynomial size. Since $k,t,r$ are constant, questions have logarithmic length,
answers constant length, and all question tuples and the full predicate table can be enumerated in
polynomial time. If the verifier uses boundedly many fair coins, round the \emph{whole} question law
on its $N$ positive atoms to multiples of $2^{-b}$ with $2^b>32N$: round down and distribute the
remaining units to distinct atoms. This costs at most $1/32$ in total variation, uniformly over
strategies, after the independence argument. The resulting thresholds are stronger than $2/3,1/3$.
\end{proof}

\begin{proof}[Proof of the nonproduct case of Theorem~\ref{core:pure}]
Write $\rho=|\psi\rangle\langle\psi|$. Some party $A$ has marginal $s$ of purity $h=\operatorname{Tr}s^2<1$:
a rank-one marginal forces a product with the remaining systems, by support, and otherwise we could
split off every party. Choose $d$ with $h^d\le1/2$. For the group in Lemma~\ref{core:group} index
$d|G|$ copies by $d$ disjoint copies of $G$. At every party $i$, let $U_i(g)$ move the old tensor
factor at $x$ to $gx$ in each copy of $G$. This is a unitary representation, and the simultaneous
permutation fixes $\Psi=\psi^{\otimes d|G|}$ as a vector for arbitrary complex $\psi$.

Left multiplication by $J$ has no fixed points and partitions the labels into $d|G|/2$ disjoint swaps.
The expectation of a swap on $s\otimes s$ is $\sum_{i,j}s_{ij}s_{ji}=h$. Consequently
\[
 \|P\Psi\|^2=\frac{1-h^{d|G|/2}}2\ge\frac14.
\]
Lemmas~\ref{core:action} and~\ref{core:amplify} give the lower bound; Lemma~\ref{core:enumerate}
gives the upper bound. Neither the group nor its size is needed by the verifier.
\end{proof}

For a product vector $h=1$ and the probability just computed vanishes. For a mixed state, permuting
whole copies still preserves the density matrix under conjugation, but the expectation of the
simultaneous permutation by $J$ is $(\operatorname{Tr}\rho^2)^{d|G|/2}<1$. Lemma~\ref{core:action}
requires invariance of the vector itself.

\section{A coherent common bit}\label{core:coherent}

A preparation is \emph{heralded} here only if each participating party learns the same success bit by
local operations. If a fixed finite block succeeds with probability $p>0$, use independent blocks and
keep the first $M$ successes in their common order. Conditional on the entire success pattern the retained
states have the exact product law of the successful output, by independence. For fixed finite $M$ the
probability of shortage tends to zero with the number of blocks. On shortage the parties use a default
strategy; the verifier never conditions its test on a successful preparation.

\begin{lemma}[A component of arbitrary dimension]\label{core:ghz}
If a state on $s\ge2$ parties has coherent matching flags, there is $\beta>0$ independent of $M$ such
that for every $M\ge2$ local channels on finitely many copies produce a state dominating
$\beta|\Gamma_M\rangle\langle\Gamma_M|$ in positive semidefinite order, where
\[
 |\Gamma_M\rangle=M^{-1/2}\sum_{j=1}^M |j\rangle^{\otimes s}.
\]
\end{lemma}
\begin{proof}
Choose local bases respecting the two sectors, and a nonzero cross entry $z$ in the resulting product
bases. At each party isometrically write a basis vector as its flag and a workspace label. Give the
two local vectors in the chosen entry the same workspace label and all others distinct labels, different
also from the chosen label. This is isometric because the selected vectors have different flags. Tracing
out the workspaces preserves just the chosen entry across sectors. On the two matched strings the matrix is
\[
 \begin{pmatrix}p&z\\ \bar z&1-p\end{pmatrix},\qquad 0<|z|^2\le p(1-p).
\]
On two copies project locally onto the \emph{span} of $01,10$, without distinguishing these strings.
Success is common and has probability $2p(1-p)$. Relabel these two strings by $0,1$. The new matched
matrix has both diagonal entries $1/2$ and both off-diagonal entries $\lambda/2$, where
$\lambda=|z|^2/(p(1-p))\in(0,1]$: the unnormalized cross entry is $z\bar z$.

Let $M_2$ be the least power of two at least $M$. Use $\ell=2M_2-1$ such successes. We adapt the Hamming
partition of \cite[Lemmas~5.1--5.2]{unital}. Take the binary parity-check matrix whose columns are the
$\ell$ distinct nonzero vectors of length $\log_2(2M_2)$. Every binary word is uniquely $c+e_i$, with
$c$ in its kernel and $e_i$ a unit vector or $e_0=0$: its syndrome identifies $i$. Locally relabel by
$(c,i)$ and discard $c$. Before relabelling the matched matrix entry indexed by words $x,y$ is
$2^{-\ell}\lambda^{|x+y|}$, with Hamming weight in the exponent. Discarding the kernel registers
sums over $2^\ell/(2M_2)$ equal centers, so the entry at $(i,j)$ becomes
$\lambda^{|e_i+e_j|}/(2M_2)$.

Project onto the same $M_2$ chosen \emph{nonzero} syndromes at every party, again without resolving them.
This succeeds jointly with probability $1/2$. All distinct retained errors have distance exactly two.
Thus the normalized state is exactly
\[
 \lambda^2|\Gamma_{M_2}\rangle\langle\Gamma_{M_2}|+(1-\lambda^2)\Delta_{M_2},
 \qquad \Delta_{M_2}=M_2^{-1}\sum_{j=1}^{M_2} (|j\rangle\langle j|)^{\otimes s}.
\]
Both summands are positive semidefinite, so the decomposition gives the required operator inequality.

For each attempt take enough original copies to obtain $\ell$ successes with probability at least $3/4$.
Two independent attempts, keeping the first successful syndrome projection, succeed with probability
at least $1-(5/8)^2>1/2$. Finally project onto the first $M$ labels. Both components give probability
$M/M_2>1/2$ and the corresponding normalized components in dimension $M$. With a fixed product output
on every failure, the unconditional state therefore dominates the stated projector with
$\beta=\lambda^2/4$.
\end{proof}

\begin{corollary}\label{core:herald}
Suppose a subset of at least two provers can obtain, by local channels on a fixed finite block of the
supply, a nonproduct pure state or a state with coherent matching flags. A common herald of fixed positive
probability suffices. Then the class is $\mathsf{RE}$, with the one-round bounds of
Theorem~\ref{core:pure}. In particular a nonproduct pure marginal suffices.
\end{corollary}
\begin{proof}
In the coherent case use Lemma~\ref{core:ghz} for $M=|G|$ and the regular permutations on the $G$ labels
of $\Gamma_M$ at every participating party. Their simultaneous action fixes that vector. Alice's marginal
is maximally mixed and $J$ has no fixed labels, so her odd outcome has probability $1/2$. By positivity
of the winning effect and Lemma~\ref{core:action}, the actual block wins with probability at least
$\beta/2$. For a pure state use the preceding permutation-of-copies construction. With heralding, arranging
probability at least $1/2$ of adequate supply for each block loses at most another factor two. The number
of copies required can depend on the yes instance and on $t$, but this lower bound cannot. Apply
Lemma~\ref{core:amplify} with that constant. Ignore the other provers: soundness already allows arbitrary
finite states on the tested parties, even if they do not attempt preparation. Lemma~\ref{core:enumerate}
applies to the original supply. A marginal is obtained just by discarding registers; if it is pure, the
joint state is in fact supported on its one-dimensional range tensored with the remaining spaces.
\end{proof}

\section{Testing a bipartite state}\label{core:test}

\begin{proposition}[Linear decision test]\label{core:linear}
A bipartite state has coherent matching flags if and only if there are Hermitian $X,Y$ with
\begin{equation}\label{core:equation}
  (X\otimes I-I\otimes Y)\rho=0,\qquad [X\otimes I,\rho]\ne0.
\end{equation}
\end{proposition}
\begin{proof}
Matching projections solve the equation, and on the matched support the commutator is the difference
of the two off-diagonal blocks, nonzero precisely in the coherent case. Conversely the kernel of the
commuting difference in \eqref{core:equation} is the orthogonal sum of the tensor products of equal-
eigenvalue spaces. The support of $\rho$ lies there. Every spectral indicator of $X$ therefore matches
the corresponding indicator of $Y$. At least one fails to commute with $\rho$ on the first party, since
$X$ is a linear combination of its spectral indicators. Its cross block is nonzero, which forces both
sector weights to be positive by positivity of $\rho$.

For local dimensions $d,e$, the first equation is a real homogeneous linear system in $d^2+e^2$
parameters, with $O((de)^2)$ equations after separating real and imaginary parts. Test if its nullity
drops on adjoining $[X\otimes I,\rho]=0$. This requires neither diagonalization nor detecting the
marginal supports. With rational entries, denominators can be cleared with polynomial bit cost; minors
of the resulting matrices have polynomial bit length by the determinant bound. Fraction-free elimination
therefore performs the test in polynomial bit time.
\end{proof}

Exact input matters. In the two-string example in the introduction, let $u=2^{-j-2}$ if a given machine
halts at step $j$ and $u=0$ otherwise. Simulation for $b$ steps gives a polynomial-time $2^{-b}$
approximation for each fixed machine. A uniform branch decision from such approximation procedures
would decide halting. This does not contradict the rational test.

\subsection{The norm and its endpoint}
For any cut into two systems compress to the supports of the marginals $\sigma,\tau$. Positivity puts
$\rho$ on their tensor product: an orthogonal marginal projection of probability zero annihilates
$\sqrt\rho$. On a faithful marginal $s$ use the symmetric weighted inner product and norm
\[
 \langle X,Y\rangle_s=\operatorname{Tr}(\sqrt s X^*\sqrt s Y),\qquad
 \|X\|_s=\|s^{1/4}Xs^{1/4}\|_2,
\]
where $\|\cdot\|_2$ is the Hilbert--Schmidt norm. This is the KMS inner product. The unit vector $I$
has orthogonal complement the centered operators $\operatorname{Tr}sX=0$. Define $\kappa(\rho)$ as
the norm of the real bilinear form $\operatorname{Tr}\rho(X\otimes Y)$ on the two centered Hermitian
spaces with these norms; take it to be zero if either space is zero. A cut is \emph{strict} if
$\kappa<1$. The geometric-mean coefficient belongs to the family studied by George and
Tomamichel~\cite{gt}. Lemma~\ref{core:endpoint} below proves the characterization of the endpoint
by matching projections.

\begin{lemma}[Weighted contraction]\label{core:kms}
A unital completely positive map $\Phi$ with $\operatorname{Tr}t\Phi(X)=\operatorname{Tr}sX$ for faithful
states $s,t$ contracts the indicated norms from $s$ to $t$ and preserves centering. In particular
$\kappa\le1$ and discarding subsystems on either side of a cut cannot increase it.
\end{lemma}
\begin{proof}
With $\Phi^*$ the ordinary Hilbert--Schmidt adjoint, the weighted adjoint is
\[
 S(Y)=s^{-1/2}\Phi^*(\sqrt t Y\sqrt t)s^{-1/2}.
\]
It too is completely positive and unital since $\Phi^*(t)=s$, and preserves the reverse functional.
Thus $S\Phi$ is positive self-adjoint in the weighted space, and is contractive in operator norm:
for a unital completely positive map $\Lambda$, $\Lambda(Z)^*\Lambda(Z)\le \Lambda(Z^*Z)$ by applying its two-by-two
amplification to the Gram matrix of $Z,I$ and taking a Schur complement. Every eigenvalue of $S\Phi$
is therefore in $[0,1]$, giving $\|\Phi(X)\|_t^2=\langle X,S\Phi(X)\rangle_s\le\|X\|_s^2$.

For the correlation pairing put $s=\sigma^{\mathsf T}$ (transpose in a fixed basis), $t=\tau$, and
\begin{equation}\label{core:transfer}
 \Phi(X)=\tau^{-1/2}\operatorname{Tr}_A[(X^{\mathsf T}\otimes I)\rho]\tau^{-1/2}.
\end{equation}
Its matrix of blocks $[\Phi(|i\rangle\langle j|)]_{ij}$ is $\rho$ conjugated by $I\otimes\tau^{-1/2}$,
hence positive. Decomposing that matrix into positive rank-one terms and reshaping each vector into a
matrix $K_j$ gives a sum of maps $X\mapsto K_j X K_j^*$, proving complete positivity. The marginal identities
give unitality and the required functional identity. Now
$\langle \Phi(X^*),Y\rangle_\tau=\operatorname{Tr}\rho(X^{\mathsf T}\otimes Y)$; adjoint and transpose
(with transposed density) preserve the norms. This proves the correlation bound. To discard a subsystem,
lift each test observable by $X\mapsto P(X\otimes I)P$ on the original marginal support $P$.
This is unital between support algebras and preserves the state functional. It therefore preserves
centering and does not increase the test norm, proving the last claim.
\end{proof}

\begin{lemma}[Product disk]\label{core:disk}
The same pairing norms hold on complex operator spaces. For a site write
$\rho_z=\sigma\otimes\tau+z(\rho-\sigma\otimes\tau)$.
Its full pairing in weighted orthonormal bases is $1\oplus z C$, where $\|C\|=\kappa(\rho)$.
Consequently a product pairing has norm at most one if $|z|\kappa\le1$ at every interpolated site,
even with other sites left unchanged. At $z=1$ the centered product norm is at most the largest site
coefficient. Also, for every matrix $X$,
\begin{equation}\label{core:amgm}
 \|X\|_s^2\le\tfrac12\operatorname{Tr}s(X^*X+XX^*).
\end{equation}
\end{lemma}
\begin{proof}
Real orthonormal Hermitian bases beginning with $I$ complexify to orthonormal bases of all matrices.
The correlation matrix at $z=1$ is real and complexification preserves its singular values, also for
the bilinear pairing by conjugating one argument. The marginal identities give the displayed block
form. Weighted inner products tensorize, so the product decomposes over choices of centered factors;
each nonconstant block has at least one such factor. Finally in an eigenbasis of $s$ the weights of
$|X_{ij}|^2$ on the two sides of \eqref{core:amgm} are $\sqrt{s_i s_j}$ and $(s_i+s_j)/2$.
\end{proof}

\begin{lemma}[Endpoint]\label{core:endpoint}
A bipartite state has $\kappa=1$ if and only if it has matching flags, coherent or diagonal.
\end{lemma}
\begin{proof}
For matching flags their local projections commute with the respective marginals: the cross blocks
vanish on tracing out the other party. Thus after compression they remain projections. Subtract the
common probability $p$ times identity from each and divide by $\sqrt{p(1-p)}$. The resulting tests
have unit weighted norm and pairing one.

Conversely use \eqref{core:transfer} and its weighted adjoint. If $\kappa=1$, finite-dimensional
attainment on the centered spaces gives a nonscalar fixed point of $\mathcal R=S\Phi$, since $\mathcal R$ is a positive
self-adjoint contraction there. Its fixed space $\mathcal A$ is a unital star algebra. Indeed for
$Z$ fixed, $\mathcal R(Z^*Z)-Z^*Z\ge0$ has zero faithful $s$-expectation and is zero, and likewise for $ZZ^*$.
Applying the same Schwarz inequality to $Z+uW$ for every complex $u$, the constant term vanishes, so
the terms linear in $u,\bar u$ vanish (test against each vector and vary the phase). Doing this for
$Z$ and $Z^*$ gives $\mathcal R(ZW)=Z\mathcal R(W)$ and $\mathcal R(WZ)=\mathcal R(W)Z$. Thus products of fixed elements are fixed, and
the limit $E$ of the Ces\`aro averages of powers of $\mathcal R$ is a bimodule projection onto $\mathcal A$
preserving the $s$-functional. Existence follows also by diagonalizing $\mathcal R$.

Represent $Z\mapsto\operatorname{Tr}sZ$ on $\mathcal A$ by a Hermitian density in $\mathcal A$
for the ordinary trace, using orthogonal projection in the Hilbert--Schmidt inner product. Choose a
nontrivial projection $P\in\mathcal A$ commuting with this density: take a spectral projection if it
is nonscalar, and otherwise one of a nonscalar Hermitian element of $\mathcal A$. For every $W$,
\[
 \operatorname{Tr}sPW=\operatorname{Tr}sP E(W)=\operatorname{Tr}sE(W)P=\operatorname{Tr}sWP.
\]
Thus $P$ commutes with $s$ itself. Put $P_{\rm B}=\Phi(P)$, an effect. Since $S\Phi(P)=P$,
\[
 \operatorname{Tr}sP=\|P\|_s^2=\|P_{\rm B}\|_\tau^2
 \le\operatorname{Tr}\tau P_{\rm B}^2\le\operatorname{Tr}\tau P_{\rm B}=\operatorname{Tr}sP.
\]
Faithfulness forces $P_{\rm B}^2=P_{\rm B}$. The joint probability for $P^{\mathsf T},P_{\rm B}$ is $\|P_{\rm B}\|_\tau^2$, equal
to both marginal probabilities and strictly between zero and one. This proves matching; extend the
projections by zero off the supports if necessary.
\end{proof}

\begin{corollary}\label{core:split}
If no coherent flags exist in a bipartite state, it is a locally readable classical direct sum of
finitely many strict states.
\end{corollary}
\begin{proof}
At a nonstrict node Lemma~\ref{core:endpoint} supplies matching flags. They are diagonal, so the two
normalized diagonal blocks give an actual convex decomposition on orthogonal local subspaces. Coherent
flags in a child would extend to the parent by declaring its sibling to have flag zero on both sides.
The cross block in the child would survive. Recurse, compressing each child to its marginal supports;
both local support dimensions strictly decrease. The leaf labels are locally readable without changing
the state when the outcomes are forgotten.
\end{proof}

\section{Projection games and the NEXP lower bound}\label{core:pcp}

It would not suffice to take a classical proof system for $\mathsf{NEXP}$ and ask honest provers to
ignore their resource. Soundness must hold against the provers who use it. We prove an estimate for
all projection games at once. Here a projection game means that, for fixed questions, each Alice answer
has at most one winning Bob answer. Write $\omega_{\rm cl}$ for its optimal classical probability.

\begin{proposition}\label{core:projection}
Fix a finite list of strict bipartite states. For any two-player projection game and any finite product
of these states the winning probability is at most $\omega_{\rm cl}^{\theta}$ for some $\theta>0$
depending only on the list. It also has failure probability at least
\[
 (1-\omega_{\rm cl})\frac{1-\kappa_*^2}{3-\kappa_*^2},
 \qquad \kappa_*=\max_{\rho\text{ on the list}}\kappa(\rho).
\]
\end{proposition}
\begin{proof}
Fix the product and the physical measurements. For a question pair, group the valid Alice effects by
their projected answers $b$, obtaining $A_b$ with $\sum_b A_b\le I$, and denote Bob's effects by
$B_b$. With $s,t$ the product marginals and $p_b=\operatorname{Tr}tB_b$, we have
\[
 \sum_b\|A_b\|_s^2\le\sum_b\operatorname{Tr}s A_b\le1,
 \qquad \|B_b\|_t^2\le p_b
\]
by \eqref{core:amgm} and $0\le A_b,B_b\le I$. The functional on Alice paired with $B_b$ has scalar
component $p_b$ and centered component of norm at most $\kappa_*\sqrt{p_b-p_b^2}$ by
Lemma~\ref{core:disk}. Cauchy--Schwarz on the direct sum over $b$ bounds the conditional success $v$ by
\[
 v^2\le \sum_b\bigl(p_b^2+\kappa_*^2(p_b-p_b^2)\bigr).
\]
Have Bob give his most probable answer (ties broken deterministically) and Alice sample her original
answer from her own marginal. Both depend only on the respective questions. The new success preserves
at least the old success mass on Bob's modal answer, because the corresponding Alice marginal bounds
that mass from above. The loss is at most
\[
 1-\max_b p_b\le 1-\sum_b p_b^2\le\frac{2(1-v)}{1-\kappa_*^2}.
\]
Average and compare the resulting classical strategy to $\omega_{\rm cl}$ to obtain the failure bound.

For the power bound simultaneously replace every site by $\rho_z$ of Lemma~\ref{core:disk}. The score
$f(z)$ is a polynomial with the strategy held fixed. Choose $R>1$ with $R\kappa_*<1$. On $|z|\le R$
the full product pairing contracts, so the same grouped-effects Cauchy--Schwarz bound, now using simply
$\sum_b\|B_b\|_t^2\le1$, gives $|f(z)|\le1$ even after averaging over questions.

There exists $0<z_0<1$ common to the list such that each $\rho_z$ is separable on $0\le z\le z_0$.
Indeed conjugate by $\sigma^{-1/2}\otimes\tau^{-1/2}$ on the two supports, giving the identity plus
$z$ times a Hermitian perturbation. Expand the perturbation as $\sum_j d_j X_j\otimes Y_j$ in Hermitian
contractions with real coefficients. For $z_0\sum_j|d_j|\le1$ the result is in the separable cone, since
\[
 I\otimes I\pm X\otimes Y=\tfrac12\big((I+X)\otimes(I\pm Y)+(I-X)\otimes(I\mp Y)\big).
\]
Undo the local filters. Thus throughout this interval $|f(z)|\le \omega_{\rm cl}$, by conditioning on
product components of the separable state.

For completeness set
\[
 u(z)=\int_0^{z_0}\log\left|\frac{R^2-tz}{R(z-t)}\right|\,dt,
 \qquad M=\max_{x\in[0,z_0]}u(x).
\]
This function is continuous on the closed disk: near a possible singularity the integral of the singular
part over an interval of radius $h$ is uniformly $O(h(1+|\log h|))$, by comparison with
$-\log|t-\operatorname{Re}z|$ there. It is harmonic off the slit, zero on the circle and positive inside,
since $|R^2-tz|^2-R^2|z-t|^2=(R^2-t^2)(R^2-|z|^2)$. For $0<\omega_{\rm cl}<1$ the subharmonic function
$\log|f|-(\log \omega_{\rm cl})u/M$ is nonpositive on both boundary components of the slit disk, including the slit
because $u/M\le1$ there. The maximum principle, with $\log0=-\infty$, gives
$|f(1)|\le \omega_{\rm cl}^{u(1)/M}$. The cases $\omega_{\rm cl}=0,1$ follow by the identity theorem and the disk bound. This proves
the claim with $\theta=u(1)/M$, independent of all game parameters and the word length.
\end{proof}

\begin{corollary}\label{core:lower}
If two fixed provers have a strict joint marginal at every type of a finite list, the list supports
one-round classical proofs for $\mathsf{NEXP}$ with polynomial questions, constant answers, perfect
completeness and soundness at most $1/3$.
\end{corollary}
\begin{proof}
For any language in $\mathsf{NEXP}$ choose an admissible time bound $B(n)=2^{(n+2)^d}$ dominating
its nondeterministic running time, with $d$ a sufficiently large constant. Its binary notation is computable
in time polynomial in $\log B(n)$. The efficient-verifier PCP theorem, in the form of Meir
\cite[Definitions~2.1, 2.3 and Theorem~2.7]{meir}, gives a binary proof oracle, $O(\log B)$ random bits,
constantly many nonadaptive queries and verifier time $\operatorname{poly}(n,\log B)$. Completeness is
one and rejection on a no input is at least some constant $\delta>0$ for every oracle. In particular the
verifier can compute each address in polynomial time in $n$; a bound polynomial in $B$ would not suffice.
Pad to a positive constant power of two $q$ queries, ignoring extra answers in the PCP predicate.

Send the PCP seed to Alice and ask for the $q$ bits, requiring consistent responses to repeated addresses.
Independently choose a uniform position and send just its address to Bob, asking for one bit. Require
both the PCP predicate and agreement there. This is a projection game even with repeated addresses.
A proof gives perfect completeness. On a no input each deterministic Bob defines a proof. On at least
a $\delta$ fraction of seeds, Alice must either fail the predicate or disagree with that proof in at
least one position. The classical value is therefore at most $1-\delta/q$. Randomization cannot increase
it. This also gives directly the type of two-prover reduction used in~\cite[Fact~2.18]{ahl}.

Apply classical parallel repetition in the form of Holenstein~\cite[Theorem~4]{hol}: for fixed answer
alphabet sizes and a fixed positive gap the all-win classical value tends to zero exponentially in the
number of independent coordinates, uniformly in the question alphabets. Repetition preserves projection.
Choose a constant number of coordinates so the classical value raised to the power $\theta$ of
Proposition~\ref{core:projection} is at most $1/3$. The other provers are silent, so their local operations
cannot change the two tested marginals. Applying the proposition once to the entire repeated game
avoids conditioning on earlier wins. Honest provers can ignore the resource.
\end{proof}

\section{Diagonal reductions and independent networks}\label{core:networks}

A network consists of a fixed finite set of supplies on subsets of the $r$ parties. Different supplies
are independent, their endpoint sets may overlap, and their registers are distinct. Omit one-party
supplies, which are private ancillas; an empty list is equivalent to a one-dimensional product source.
Pad absent parties of each type with one-dimensional factors. A \emph{strict list} has strict cuts
between each single party and the rest at every type. Such a list gives exactly $\mathsf{NEXP}$:
Theorem~\ref{strict:upper} gives the upper bound, and Lemma~\ref{core:kms} and
Corollary~\ref{core:lower} give the lower bound for any pair.

\begin{lemma}[Reading a direct sum]\label{core:direct}
Suppose an edge state is a convex sum of finitely many positive-weight states on mutually orthogonal
local subspaces at \emph{each} endpoint. Replacing this supply by independent supplies of the normalized
summands preserves the supremum of every verifier. This holds simultaneously on overlapping edges.
\end{lemma}
\begin{proof}
For fixed finite strategies, including all adaptive operations, the score is linear in the initial
density matrix. Expand all initial copies by their summands before the interaction. Some deterministic
choice of all labels scores at least the average. It is realized from the new supplies by using the
corresponding local embeddings.

Conversely prescribe a finite word of summands on each edge. The endpoints measure their orthogonal
labels and take the required occurrences of each label in the same order, then permute them into the
prescribed word. For a word of length $M$, $q$ labels of minimum probability $p>0$ and failure budget
$0<\delta<1$, it suffices to use
\[
 N=\left\lceil(2M+8\log(q/\delta))/p\right\rceil
\]
copies on this edge, with natural logarithms. Each label count has mean at least $Np$ and the probability
of falling below half its mean is at most $\exp(-Np/8)$ by the binomial lower-tail bound. Union bound
over labels and then edges. Each endpoint can use a local default if an incident supply falls short;
it need not know whether another edge failed. Conditional on all supplies being adequate, the selected
states are exactly the prescribed product, as is seen by conditioning on all original labels. Taking
failure probabilities to zero proves the reverse inequality. The argument requires diagonal labels; measuring
a coherent flag can change the state.
\end{proof}

\begin{definition}[Strict tree]\label{core:treedef}
Arrange the parties of a type as leaves of a full binary tree. For every internal node with descendant
set $\mathcal I$ and children $\mathcal I_1,\mathcal I_2$, require the \emph{original marginal} $\rho_{\mathcal I}$ to be strict across
$\mathcal I_1:\mathcal I_2$. A single leaf has no condition. Trees need not agree between types.
\end{definition}

Strictness at every one-party cut suffices, by peeling off one party at a time and applying
Lemma~\ref{core:kms}. Conversely a tree gives strictness of each two-party marginal: use the node where
the pair separates and discard everything else. It need not give strictness between each individual
and all the others. For example, take independent fair bits $A,C$ and $B=A\wedge C$.
The cuts $A:BC$ and $B:C$ of the indicated marginals have no nonconstant common bit: at $C=0$ both
values of $A$ occur with the same $(B,C)$, and $B=0$ occurs with both values of $C$. In a diagonal
state any matching projection must take a definite common value on each occupied basis string, by
applying the matching equation to that string. Thus these cuts are strict by Lemma~\ref{core:endpoint},
whereas $B:AC$ is not. One-dimensional absent parties can be attached above the root by product splits.

\begin{lemma}[Effective summands for fixed sources]\label{core:effective}
Suppose a fixed efficiently computable edge on at least two endpoints has a locally readable direct sum
as in Lemma~\ref{core:direct}, with each summand admitting a strict tree. The summands, compressed to
their own marginal supports, can be chosen with polynomial-time computable entries, even if the original
splitting projections were only given existentially.
\end{lemma}
\begin{proof}
Compress each local space to its marginal support. Solve the real linear equations for Hermitian tuples
$(X_i)$ saying that $(X_i-X_j)\rho=0$ for every pair of endpoints, with local operators extended by
identities. We show that the solutions are precisely the common scalar choices on each summand.

For a vector in the support of one summand, the action of $X_i$ agrees with that of $X_j$ for some
$j\ne i$. The latter cannot move register $i$ outside this summand's local support. Thus the leakage
block of $X_i$ has squared norm zero against its faithful summand marginal and vanishes there. These
orthogonal supports span the compressed space at $i$. Within a summand, the restricted tuple still
matches. If one restriction were nonscalar, a spectral indicator with probability strictly between zero
and one would match at all endpoints by the equal-eigenvalue argument of Proposition~\ref{core:linear}.
Taking one party from each side of the root split gives matching projections across that split,
contradicting Lemma~\ref{core:endpoint}. Thus the restrictions are scalar and their scalars agree.
Conversely any such choice solves the equations.

It follows that a nonscalar solution separates a union of summands from its complement by a spectral
threshold, and repeating in the two groups recovers exactly the summands. All required choices are
finite data of the \emph{fixed} source: independent columns for support bases, ranks and pivots for the
linear systems, a nonscalar basis solution whenever there is one, and rational thresholds in actual
spectral gaps. Gram--Schmidt, fixed linear solves and normalization use denominators bounded away from
zero by fixed constants. To compute a spectral projection, affinely rescale its Hermitian matrix into
$[0,I]$ with the chosen threshold at $1/2$ and a fixed separation from that point. Evaluate the binomial
majority polynomial of odd degree $O(b+1)$ there. The binomial tail bound gives error $2^{-b}$ with a
suitable constant, by spectral calculus. Its coefficients and intermediate norms cost $O(b+1)$ extra
bits (expand powers of the matrix and its complement and use the binomial coefficients). Fixed depth and
dimensions preserve polynomial cost to $b$ bits. This is not a uniform algorithm for finding exact ranks
from arbitrary approximation oracles.
\end{proof}

\begin{proof}[Completion of Theorems~\ref{core:pure} and~\ref{core:bipartite}]
A fully product pure source is a strict list, so its class is $\mathsf{NEXP}$. For two parties,
Proposition~\ref{core:linear} proves the decision assertion and Corollary~\ref{core:herald} gives the
coherent case. Otherwise Corollary~\ref{core:split} supplies a readable direct sum of strict states.
Lemmas~\ref{core:effective} and~\ref{core:direct} reduce it to a fixed efficiently computable strict
list with exactly the same values. The upper and lower bounds for that list apply to the original state,
including the one-round lower bound.
\end{proof}

\begin{proposition}[Different trees for different sources]\label{core:tree}
If each type in a fixed efficiently computable finite list admits a strict tree, its class is
$\mathsf{NEXP}$.
\end{proposition}
\begin{proof}
The lower bound follows from strict pair marginals and Corollary~\ref{core:lower}. For the upper bound
we reduce to the length-dependent version of Theorem~\ref{strict:upper}. Fix one tree per type, a common
rational lower bound $\gamma>0$ for $1-\kappa$ on the finitely many required cuts, and a positive
rational lower bound $c_0\le1$ for the least eigenvalue of each product of one-party marginals on their
individual supports. These choices are independent of the verifier input. Let $h$ be the total number of
internal nodes, counting all types. We can assume $h\ge1$ by padding to $r$ parties.

Fix a finite word and a strategy. Process the nodes for each type parent before child. At a site of the
indicated type, a node $\mathcal I$ is eligible only if all ancestors there have split. Independently with
probability $p$ replace the eligible factor $\rho_{\mathcal I}$ by
$\rho_{\mathcal I_1}\otimes\rho_{\mathcal I_2}$. The provers receive no classical labels identifying the choices.
Conditional on the entire earlier pattern of choices, each eligible factor is independent
of the rest and is exactly the original marginal on $\mathcal I$. Splits of its siblings do not
affect this property.

Place $\mathcal I_1$ and $\mathcal I_2$ on opposite sides of a cut, placing outside parties arbitrarily. Interpolate all
eligible factors at once by Lemma~\ref{core:disk}, keeping all remaining independent factors unchanged,
even if some cross this cut nonstrictly. Conditional averaging over the new choices evaluates the
interpolation at $1-p$ rather than $1$. By Lemma~\ref{strict:score} the score change is at most
$2\delta+4d_{\rm tr}^2(1+\delta)p$ for any positive integer $d_{\rm tr}$ satisfying
\[
 4^L(1+\gamma/2)^{-d_{\rm tr}}/(\gamma/2)\le\delta.
\]
This bound is uniform in the earlier pattern and the word length. In particular it compares the scores
of the \emph{same} strategy throughout the averaging.

For accuracy $0<\varepsilon\le1$ set $\delta=\varepsilon/(16h)$ and take the least such $d_{\rm tr}\ge1$,
which is $O_{\mathcal S}(1+L+\log(1/\varepsilon))$. Take dyadic $p$ in
$[\delta/(16d_{\rm tr}^2),\delta/(8d_{\rm tr}^2)]$. The total loss over all operations is at most $3h\delta$.
Each resulting unlabelled type $\tau$ is a mixture of products of original block marginals, independent
from site to site, and has unchanged individual marginals. The all-split event has probability $p^{r-1}$,
so on the product of the fixed individual supports
\[
 \tau\ge p^{r-1}\bigotimes_i\rho_i\ge b_{\rm tree}I,\qquad b_{\rm tree}=c_0p^{r-1}.
\]
For each singleton cut this implies $\tau\ge b_{\rm tree}\,\tau_i\otimes\tau_{\rm rest}$. After subtracting this
product term and dividing by $1-b_{\rm tree}$ the remainder is a state with the same two marginals. Its full
pairing contracts by Lemma~\ref{core:kms}, so $\kappa(\tau)\le1-b_{\rm tree}$ on that cut. The matrices $\tau$
are finite polynomials in $p$ and the original marginal entries, of fixed size. For inverse-polynomial
$\varepsilon$, $1/b_{\rm tree}$ is polynomial because $r$ is fixed. Use a public polynomial upper bound for $L$
in choosing $d_{\rm tr}$ and a length-dependent lower bound for the promised gap in choosing $\varepsilon$.
Thus the list size, dimensions, individual faithful marginals, trees and original separation constants
are fixed; all varying entries are uniformly efficiently computable and the varying strict gaps have
inverse-polynomial lower bounds.

Conversely, for any finite physical strategy on these modified types, expand its initial product as a
mixture over words of partitions. Some deterministic word scores at least the average. To realize each
site of that word, take a separate fresh original copy for each block of the partition and let each
party keep only the share from its own block's copy. This uses at most $r$ original sites, requires no
communication and yields the prescribed product of block marginals. Hence the modified supremum is
between the original supremum minus $3h\delta$ and the original supremum. Choosing $\varepsilon$ below
a quarter of the gap and reducing the completeness threshold by $3h\delta$ leaves an inverse-polynomial
gap for Theorem~\ref{strict:upper}. This proves the upper bound.
\end{proof}

\begin{theorem}[Independent networks]\label{core:network}
On each edge with at least two endpoints allow recursive splitting along diagonal flags common to all
its endpoints, normalizing each child. If any reachable node is nonproduct pure or has coherent matching
flags, the network class is $\mathsf{RE}$. If instead every edge admits such a decomposition all of
whose leaves have strict trees, the class is $\mathsf{NEXP}$. The same one-round lower-bound formats
hold as in Theorems~\ref{core:pure} and~\ref{core:bipartite}.
\end{theorem}
\begin{proof}
In the first case, each split on the selected path is locally readable and the product of the finitely
many conditional probabilities is positive. Apply Corollary~\ref{core:herald} to that edge alone;
no hypothesis on the siblings or other edges is needed. In the second case distinct leaves have
orthogonal local supports at every endpoint, by their first differing split. Apply
Lemmas~\ref{core:effective} and~\ref{core:direct} edge by edge, then Proposition~\ref{core:tree} to
the resulting single finite list. This uses independent registers even where edges overlap.
\end{proof}

In particular these alternatives cover any network built from bipartite states, pure states and states
supported on the span of matched strings $|j\rangle^{\otimes s}$ in local bases. For the last family one
nonzero off-diagonal entry gives coherent binary flags by separating its two labels. Otherwise the
state is a readable sum of products. More generally, a fully separable supply can simply be dropped:
every finite product is a mixture of product inputs and fixing one component can only improve the
score. A hypothesis about a \emph{single} strict cut is insufficient: a Bell pair on $A,B$ tensored with
an independent mixed state on $C$ is strict across $C:AB$ but supports $\mathsf{RE}$ on $A,B$.

\paragraph{Value approximation.}
The decidability statements give additive approximations. For fixed supplies on
the $\mathsf{NEXP}$ side the site and precision bounds of Theorem~\ref{strict:upper} apply at any requested
positive rational accuracy to a finite verifier with effectively given gates. For merely computable
gates the conclusion is decidability alone. In the tree reduction use
the requested accuracy in place of the gap and reserve, for example, half for the certificate. A finite
search over certificates, or gap tests on a rational mesh with overlapping uncertainty intervals,
then approximates the supremum. Equivalently, a bound on sites permits finite nets of local isometries:
starting with a basis of each local input, the reachable private spans are generated by successively
applying blocks indexed by the input and output wires of each move. Their dimension grows by at most
the product of those wire dimensions. Restrict to these spans and approximate the resulting finitely
many isometries to sufficiently small operator error by compactness with effective nets (round entries
on a grid and orthonormalize full-rank columns). In contrast, on the $\mathsf{RE}$ side even a uniform
additive error strictly below $1/6$ for the explicit game tables would decide halting.

\section{Compressing an adaptive interaction}
\label{strict:section}

\begin{theorem}[Strict sources]\label{strict:upper}
Fix $r\ge 2$ and a finite list of finite-dimensional $r$-party states with polynomial-time computable entries. Suppose that for each type and each prover $i$ the centered KMS correlation across $i$ versus all the other provers is at most $1-\gamma$, with $0<\gamma\le 1$. Allow arbitrary finite independent supplies of these states, arbitrary local operations and no other prior entanglement. For a polynomial-time quantum verifier with a fixed public schedule, polynomial total traffic, adaptive message contents and an efficiently specified inverse-polynomial completeness--soundness gap, the language is in $\mathsf{NEXP}$.

More precisely, let $L$ count transmitted qubits in both directions, counting a classical bit as one qubit, $w$ the purified verifier workspace in qubits, and $T$ the number of prover moves. For $0<\varepsilon<1/4$ the supremum acceptance probability is attainable to within $\varepsilon$ using at most
\[
  \exp\big(\operatorname{poly}(1+L+w+T,\gamma^{-1},\varepsilon^{-1})\big)
\]
sites. There is a finite certificate of this accuracy. Its size and checking time are singly exponential
when the polynomial parameters also include the input length, the verifier circuit size and the bit
lengths of the rational accuracy and gap bound $\gamma$. The bounds are uniform also for types varying
with the input, provided the list size, dimensions and faithful one-party marginals on fixed local
supports are fixed, the entries are uniformly computable to $b$ bits in time polynomial in the input
size and $b$, and a positive rational lower bound $\gamma$ on the gaps is available. For varying types,
the $\mathsf{NEXP}$ conclusion assumes that a fixed inverse polynomial in the input length is a valid
lower bound.
\end{theorem}

A bound on the number of sites alone would not give the theorem: a matrix on exponentially many qubits can have doubly exponentially many entries. Instead we describe a sequence of vectors and, at a prover move, one local matrix acting both forwards and backwards between consecutive vectors. We first find private coordinates in which each vector has small expected number of sites different from a prescribed pure state. Then we approximate the matrices and vectors by low-degree expansions, compress all the expansions by the same random map, and test only scalar quantities. The matrices in the certificate need not be contractions. The two directions of each test will let us replace them by physical operations.

Throughout this section $\|\cdot\|$ denotes vector or operator norm and $\|\cdot\|_p$ denotes the unnormalized Schatten norm for matrices. We use natural logarithms. Unless specified otherwise, polynomial and singly exponential bounds refer to the parameters of Theorem~\ref{strict:upper}, never to the initial number $m$ of sites. All arguments before the finite certificate apply to an arbitrary fixed finite strategy. We use local isometries, retaining private environments, and a final verifier effect $0\le F\le I$. Indeed a channel with Kraus operators $K_a$ can be implemented by $x\mapsto\sum_a K_ax\otimes |a\rangle$, leaving the label unused. Fresh local ancillas may be incorporated in these isometries. Simultaneous moves on disjoint systems can be serialized without adding access to any wires. We combine consecutive verifier operations, leaving at most $T+1$ verifier steps. Wires in transit are separate from private memories.

\subsection{Smoothing the physical score}

\begin{lemma}[Score on a disk]\label{strict:score}
Fix a bipartition of the provers and a product of independent factors. In any selected factors with centered cut correlation at most $1-\gamma$, simultaneously substitute
\[
 \rho(z)=\sigma\otimes\tau+z(\rho-\sigma\otimes\tau),
\]
where $\sigma,\tau$ are the two cut marginals of that factor. The other factors need not be strict. For fixed operations the score is a polynomial $f$ satisfying
\[
 |f(z)|\le 4^L \quad (|z|\le R),\qquad R=1+\gamma/2.
\]
For $0\le p\le1$ and any integer $d_{\rm tr}\ge1$ such that $4^L R^{-d_{\rm tr}}/(R-1)\le\delta$,
\begin{equation}\label{strict:markov}
 |f(1)-f(1-p)|\le 2\delta+4d_{\rm tr}^2(1+\delta)p.
\end{equation}
\end{lemma}
\begin{proof}
Place the verifier on one side of the cut. Insert basis indices on every transmitted wire crossing the cut, both in the interaction and in its conjugate. For a fixed choice on the ket side, the map on each side is a composition of isometries, insertions of unit basis vectors on incoming wires and matrix elements against unit basis vectors on outgoing wires. It is a contraction. Pairing with the analogous bra map, inserting the terminal effect on the verifier side and taking initial ancilla matrix elements still gives contractions, one on each side. There are at most $4^L$ pairs of choices. This expansion does not fix the outcomes of any internal measurements.

Each term pairs the two contractions against the product of factors. Any preceding physical channels confined to one side can first be pulled back onto its contraction: the adjoint is compression of tensoring by an identity under an isometry. Only then do we compress to the marginal supports of the original factors. By Lemma~\ref{core:disk}, contractions have KMS norm at most one and the product pairing has norm at most one: the selected centered blocks have norm at most $R(1-\gamma)\le 1$, and every untouched full block has norm one. This proves the disk estimate. On $[0,1]$ the substituted states are physical, so $0\le f\le1$ there.

Cauchy's coefficient estimate bounds the tail past degree $d_{\rm tr}$ on this interval by $4^L R^{-d_{\rm tr}}/(R-1)$. The truncation $P$ therefore has supremum norm at most $1+\delta$. To see the derivative bound directly, on $[-1,1]$ interpolate a degree-$d_{\rm tr}$ polynomial at $x_j=\cos(j\pi/d_{\rm tr})$, $0\le j\le d_{\rm tr}$. The derivatives at $1$ of the cardinal polynomials have signs $(-1)^j$: for $j>0$ differentiate the factor vanishing at $1$, and for $j=0$ all terms are positive. Their absolute sum is the derivative at $1$ of the polynomial with values $(-1)^j$, namely $\cos(d_{\rm tr}\arccos x)$, hence $d_{\rm tr}^2$. Reflection gives the other endpoint. Each point of $[0,1]$ is an endpoint of a subinterval of length at least $1/2$, so rescaling gives $|P'|\le4d_{\rm tr}^2(1+\delta)$. The two tail errors prove~\eqref{strict:markov}.
\end{proof}

For a prover's share with marginal $s$, reset for time $t$ means the channel
\[
  X\longmapsto e^{-t}X+(1-e^{-t})s\operatorname{Tr}X,
\]
tensored with the identity off that share. Times add. Resetting one side of a singleton cut gives precisely the substitution at $z=e^{-t}$. Take $\delta=\varepsilon/(64r)$ and choose $d_{\rm tr}$ as in Lemma~\ref{strict:score}; one can take
\[
 d_{\rm tr}=O\big(\gamma^{-1}(1+L+\log(1/(\gamma\delta)))\big)
\]
by $\log R\ge\gamma/3$. A rational $\gamma$ allows the displayed tail criterion to be tested with rational arithmetic. Set $u=\delta/(4d_{\rm tr}^2)$. Reset every prover's shares independently for this time. Applying the lemma one prover at a time, with previous resets pulled back on the opposite side, costs less than $\varepsilon/8$ in score since $1-e^{-u}\le u$. Strictness matters even for a classical test: with a shared fair bit at each site, comparing the parities of $m$ bits after a one-sided reset has score $(1+z^m)/2$.

Split the time for prover $i$ into $t_i\in I_u=[u/3,2u/3]$ at the source and $u-t_i$ privately just before its first move. A prover that never moves need not perform the latter reset. Earlier operations off its private share commute with that reset. For every split the score is the same. Write $\rho_{\boldsymbol t,j}$ for the resulting state of site $j$ after the source resets only. Its one-party marginals $s_{ij}$ are unchanged. Compress local supports once and take a fixed $s_*>0$ lower bounding their least eigenvalues. The event that all parties were replaced gives
\begin{equation}\label{strict:floor}
 \rho_{\boldsymbol t,j}\succeq b_0 I,\qquad b_0=(s_*u/6)^r.
\end{equation}
Use the canonical purification $\psi_j=\operatorname{vec}\sqrt{\rho_{\boldsymbol t,j}}$ with an inaccessible reference $R_j$. Here $\operatorname{vec} H=\sum_{a,b}H_{ab}|a\rangle|b\rangle$, so an operation $E$ on the reference multiplies $H$ on the right by $E^{\mathsf T}$. Call $\psi_j$ the idle vector and put $P_j=|\psi_j\rangle\langle\psi_j|$ on the whole site including $R_j$. We will use the floor in~\eqref{strict:floor} only one site at a time.

\subsection{An entropy estimate for a specified dilation}

The following estimate controls the distance between specified purifications. For faithful states the corresponding estimate follows from the right boundary term in Yang~\cite[Theorem~II.1, (II.2)--(II.5)]{yang}: the second numerator there is $2-2\operatorname{Re} f(1/2+is)$, the squared distance of the two unit purifications after taking the Stinespring inner product and reversing the phase. We give a resolvent proof including singular states. Powers and inverses on a support are extended by zero on its orthogonal complement.

\begin{lemma}\label{strict:phase}
Let $\omega,\tau$ be density matrices with $\operatorname{supp}\omega\subseteq\operatorname{supp}\tau$, and let $J$ be an isometry implementing a channel by discarding its environment. Denote the output states by $\omega',\tau'$. For any rectangular $H$ with $HH^*=\tau$, put $z=1/2+iv$ and $d\beta(v)=\frac{\pi}{2}\operatorname{sech}^2(\pi v)\,dv$. Then
\begin{align}
 &\int_{\mathbb R}\big\|J\omega^z\tau^{-z}H
   -(\omega'^z\tau'^{-z}\otimes I)JH\big\|_2^2\,d\beta(v)\notag\\
 &\hspace{32mm}\le D(\omega\Vert\tau)-D(\omega'\Vert\tau'),\label{strict:drop}
\end{align}
where $D(\omega\Vert\tau)=\operatorname{Tr}\omega(\log\omega-\log\tau)$.
\end{lemma}
\begin{proof}
For a positive semidefinite operator $Z$ in finite dimension let $Y_\lambda(Z)=Z(Z+\lambda I)^{-1}$. For every linear map $\mathcal L$ from matrices to a Hilbert space,
\begin{equation}\label{strict:mellin}
 \int\|\mathcal L(Z^z)\|^2\,d\beta(v)
 =\int_0^\infty\|\mathcal L(Y_\lambda(Z))\|^2\,d\lambda.
\end{equation}
Indeed, integrating on each eigenvalue gives
\[
 Z^z=\frac{\sin(\pi z)}{\pi}\int_0^\infty \lambda^{z-1}Y_\lambda(Z)\,d\lambda
\]
by the beta integral $\int_0^\infty t^{z-1}/(1+t)\,dt=\pi/\sin(\pi z)$. The zero eigenvalue contributes zero. Substituting $\lambda=e^x$ gives the Fourier transform with kernel $e^{ivx}$ of $e^{x/2}Y_{e^x}(Z)$, multiplied by $\cosh(\pi v)/\pi$. Its squared multiplier times $d\beta$ is $dv/(2\pi)$, so Plancherel gives~\eqref{strict:mellin}. The bound $\|Y_\lambda(Z)\|\le\min(1,\|Z\|/\lambda)$ ensures integrability. We may take block sums to handle a difference of two terms.

Write $P,P'$ for the support projections of $\tau,\tau'$. On Hilbert--Schmidt matrices with rows in the dilation space and right support in $P$, and respectively on output matrices with right support in $P'$, define positive operators
\[
 A(X)=J\omega J^* X\tau^{-1},\qquad B(X)=\omega'X\tau'^{-1}.
\]
They are positive because left and right multiplication commute. The map
\[
 V(X\sqrt{\tau'})=(X\otimes I)J\sqrt\tau
\]
is well defined and isometric by the partial trace identity for squared norms. It satisfies $V^*AV\preceq B$: for $X=XP'$ the first quadratic form at $X\sqrt{\tau'}$ is
\[
 \operatorname{Tr}\big[J\omega J^*(X\otimes I)JPJ^*(X^*\otimes I)\big]
 \le\operatorname{Tr}(\omega'XX^*),
\]
which is the second one. Put $y=\sqrt{\tau'}$, $x=Vy=J\sqrt\tau$. Both vectors have norm one and their first moments under $B,A$ respectively are one. Moreover
\[
 \langle x,A\log(A)x\rangle=D(\omega\Vert\tau),\qquad
 \langle y,B\log(B)y\rangle=D(\omega'\Vert\tau').
\]
For example, in eigenbases of $\omega$ and $\tau$ with eigenvalues $o_i,t_j$, the first expression sums $o_i\log(o_i/t_j)$ times the squared overlaps of the eigenvectors, over $o_i,t_j>0$. Support inclusion holds also at the output since $\omega\preceq c\tau$ for some finite $c$.

Let $x_\lambda=(A+\lambda I)^{-1}x$ and $y_\lambda=(B+\lambda I)^{-1}y$. Completing the square yields
\begin{align*}
 \langle x,x_\lambda\rangle-\langle y,y_\lambda\rangle
 &=\|(A+\lambda I)^{1/2}(x_\lambda-Vy_\lambda)\|^2+\langle y_\lambda,(B-V^*AV)y_\lambda\rangle\\
 &\ge\lambda\|x_\lambda-Vy_\lambda\|^2.
\end{align*}
Multiply by $\lambda$ and integrate. In the scalar formula
\[
 t\log t=\int_0^\infty\left(\frac{t}{1+\lambda}-\frac{t}{t+\lambda}\right)d\lambda
\]
the constant and linear terms cancel between the two vector evaluations by equality of zeroth and first moments. Thus the left integral is the entropy difference. On the right $-\lambda(x_\lambda-Vy_\lambda)=Y_\lambda(A)x-VY_\lambda(B)y$. By~\eqref{strict:mellin} the integral is the mean squared norm of
\[
 A^zx-VB^zy=J\omega^z\tau^{-iv}-(\omega'^z\tau'^{-z}\otimes I)J\sqrt\tau.
\]
Right multiplication by $\tau^{-1/2}H$ preserves this norm, since the difference has right support in $P$ and $\tau^{-1/2}HH^*\tau^{-1/2}=P$. This gives~\eqref{strict:drop}.
\end{proof}

\subsection{Private coordinates with few nonidle sites}

An epoch of a prover begins just after one of its moves and ends immediately before its next move, or at the end of the interaction. Its private memory excludes sent wires and any subsequent prompts waiting for delivery. Before its first move the private coordinates are simply its source shares. A new choice of coordinates at a move must persist throughout the ensuing epoch.

\begin{proposition}\label{strict:energy}
One can choose the split and local private coordinates so that the unit history vectors $h$ at every step satisfy
\begin{equation}\label{strict:energybound}
  \sum_{j=1}^m\|(I-P_j)h\|^2\le K_{\rm en},\qquad
  K_{\rm en}=1+\frac{3TL}{s_* b_0 u}.
\end{equation}
Each prover's coordinates consist of its shares of the $m$ sites and a private register of at most $L$ additional qubits. The initial vector is the idle product with the prescribed initial spectators. Verifier steps are unchanged. For consecutive vectors $A,B$ at a prover step there is a contraction $U$ on that prover's private registers and the prescribed incoming and outgoing wires, acting by identity elsewhere, with
\begin{equation}\label{strict:two}
 UA=B,\qquad U^*B=A.
\end{equation}
\end{proposition}
\begin{proof}
\emph{The comparison experiment.}
Fix a prover $i$ and a prefix ending at the start of one of its epochs. Vary $t=t_i$, holding all other split times fixed. Write $R_{\rm all}=\bigotimes_jR_j$ for the inaccessible reference. Let $\omega_t$ be the state of all systems including $R_{\rm all}$ except $i$'s private memory at the end of the prefix. Compare it to the state $\tau_t$ on the same retained registers when $i$ stores its original shares untouched, stores every incoming message and sends one half of a fresh normalized maximally entangled pair on every outgoing wire. All operations elsewhere stay the same. Let $H_t$ be the matrix of this latter pure history, with retained systems as rows. Then $H_t H_t^*=\tau_t$. Its columns are indexed by the idle shares and the stored messages and halves, the latter of total dimension at most $2^L$.

Let $d_{i,\rm sent}$ be the product of dimensions of messages sent by $i$ up to this point. Replay the real prover locally on the stored inputs, including its residual reset, and contract each of its outputs with the corresponding stored half by the normalized Bell bra. For a wire of dimension $d$ this replaces the two tensors by the original wire divided by $d$ in amplitude, since
\[
 (\langle\Phi_d|_{12}\otimes I_3)(|x\rangle_1\otimes|\Phi_d\rangle_{23})=|x\rangle_3/d,
 \qquad |\Phi_d\rangle=d^{-1/2}\sum_j|j,j\rangle.
\]
The identity holds with arbitrary spectators. Contracting the tensor network in this order therefore recovers the original prefix even when later inputs depend on earlier outputs. The successful subnormalized retained state is $d_{i,\rm sent}^{-2}\omega_t$, and ignoring the outcomes leaves $\tau_t$ unchanged. Consequently
\begin{equation}\label{strict:budget}
 \omega_t\preceq d_{i,\rm sent}^2\tau_t,\qquad 0\le d(t):=D(\omega_t\Vert\tau_t)\le 2\log d_{i,\rm sent}.
\end{equation}
The lower bound follows from Lemma~\ref{strict:phase} by discarding everything. For the upper bound use monotonicity of the logarithm, obtained by integrating $(1+\lambda)^{-1}I-(X+\lambda I)^{-1}$ and using order reversal of the inverse, adding a positive scalar regularization before passing to supports. A prover returning the verifier's half of a Bell pair untouched can already cost the factor $d^2$ in this comparison. The entropy budget uses only its logarithm. The Bell contractions serve solely to compare the two states.

\emph{Moving a reset to the reference.}
In this paragraph abbreviate the full product of source states at split $t$ by $\rho_t$ and put $S_t=\sqrt{\rho_t}$. Let $X_\ell$ be product Kraus operators of a time-$h$ reset on $i$'s shares, for $0<h<u/12$, $t\in I_u$. Then $\sum_\ell X_\ell\rho_{t-h}X_\ell^*=\rho_t$. On $R_{\rm all}$ define
\[
 E_\ell^{\mathsf T}=S_t^{-1}X_\ell S_{t-h},\qquad
 J_h=\sum_\ell E_\ell\otimes|\ell\rangle.
\]
The transpose of $\sum_\ell E_\ell^*E_\ell$ is $I$ by the reset relation. The source roots are invertible for these times. Later norm estimates use only the single-site inverses. The identity $S_t E_\ell^{\mathsf T}=X_\ell S_{t-h}$ says that applying $J_h$ to the reference of the $t$ purification is exactly the physical reset dilation on the $t-h$ purification.

Let $N_h$ discard the label of $J_h$, acting identically on all other retained registers. Since the reference is never used, in the real prefix the physical reset just obtained precedes the private residual reset. Its label is discarded and the residual environment, kept unused by $i$, is traced out with that memory. Thus the times compose to $u-t+h$. In the comparison prefix the original share stays idle and is traced out. It follows that
\[
 N_h(\omega_t)=\omega_{t-h},\qquad N_h(\tau_t)=\tau_{t-h}.
\]
More strongly, as vectors with the same storage registers,
\begin{equation}\label{strict:dilation}
 J_h H_t=\sum_\ell |\ell\rangle\otimes (X_\ell)_{\rm idle}\,H_{t-h},
\end{equation}
where $X_\ell$ acts on the private idle shares (right multiplication by its transpose in matrix notation). This last identity uses that in the comparison all subsequent operations leave those shares alone. We do not identify the two real residual environments as vectors.

\emph{One choice for the whole memory.}
For $z=1/2+iv$ put
\[
 G_t(v)=\omega_t^z\tau_t^{-z}H_t.
\]
This is a purification of $\omega_t$, since $\tau_t^{-z}\tau_t\tau_t^{-\bar z}$ is the support projection of $\tau_t$. It can therefore be reached from the actual vector by changing only the private memory coordinates: match the Schmidt vectors on the purifying side for a common eigenbasis on the retained side. Apply Lemma~\ref{strict:phase} with $H=H_t$. The second vector in~\eqref{strict:drop} is exactly the physical reset dilation of $G_{t-h}(v)$ on the private idle shares, because the primed factor acts on retained rows and commutes with the column operators in~\eqref{strict:dilation}. In particular the mean squared distance of $J_hG_t(v)$ to the range of this physical dilation is at most $d(t)-d(t-h)$.

Choose the marginal eigenbasis at share $i,j$ and write $s_{ij,a}$ for the eigenvalues and $B_{jab}=|a\rangle\langle b|$ for matrix units acting there. With $p=1-e^{-h}$ use the one-site Kraus operators $\sqrt{1-p}\,I$ and $\sqrt{p s_{ij,a}}\,B_{jab}$. In a vector in the physical dilation range, the components with exactly one nonidentity label equal the stack
\[
 C_h=\left(\sqrt{p s_{ij,a}/(1-p)}\,B_{jab}\right)_{j,a,b}
\]
applied to its no-jump component. The row $[-C_h,I,0]$ on the no-jump, single-jump and remaining components annihilates this range and has squared norm at most $1+mp/(1-p)$, since $C_h^*C_h=mpI/(1-p)$. Applied to $J_hG_t(v)$ and divided by $\sqrt h$, its $(j,a,b)$ component is
\begin{align*}
 &\sqrt{p s_{ij,a}/h}\,(1-p)^{(m-1)/2}\\[-2pt]
 &\quad\cdot\left[(S_t^{-1}B_{jab}S_{t-h})^{\mathsf T}_{R_{\rm all}}
     -B_{jab}(S_t^{-1}S_{t-h})^{\mathsf T}_{R_{\rm all}}\right]G_t(v).
\end{align*}
For the fixed finite $m$ let $h\downarrow0$. All other site factors cancel in the limit. Writing $S_j=\sqrt{\rho_{\boldsymbol t,j}}$, define the resulting one-site difference
\[
  M_{ijab}=(S_j^{-1} B_{jab} S_j)^{\mathsf T}_{R_j}-B_{jab},
\]
with identity factors understood on the other shares. The limiting component is $\sqrt{s_{ij,a}}\,M_{ijab}G_t(v)$.

Integrate the squared row estimate over $v$ and over $t\in I_u$. The comparison is also defined down to $t=u/4$. By cancellation of the overlapping intervals and~\eqref{strict:budget},
\[
 \int_{I_u}\frac{d(t)-d(t-h)}{h}\,dt\le 2\log d_{i,\rm sent}.
\]
Fatou's lemma, $1+mp/(1-p)\to1$ and $|I_u|=u/3$ now give
\begin{equation}\label{strict:jumps}
 \mathbb E_{t,v}\sum_{j,a,b}s_{ij,a}\|M_{ijab}G_t(v)\|^2\le\frac{6\log d_{i,\rm sent}}{u},
\end{equation}
with $t$ uniform and $v$ of law $\beta$. The finite matrix functions on supports are measurable, for instance by spectral cutoff limits. Neither differentiation through changing ranks nor a limit uniform in $m$ is required. The sum is empty if $m=0$.

\emph{Compatibility and the site gap.}
The cost in~\eqref{strict:jumps} depends only on the joint marginal of the new private memory and $R_{\rm all}$. It stays the same until the next move of $i$, including under coordinate changes on other private memories. Before the first move it is zero by the vectorization identity. Integrate also over the other split times and sum over all epochs, using a separate phase for each epoch but a common split. The sum of the costs has expectation at most $6TL/u$, since $\log d_{i,\rm sent}\le L\log 2$. Hence one choice has sum at most this bound. Fix its private Schmidt maps once per epoch. They commute on distinct memories and are isometries on the occupied supports. At a move restrict the original local isometry to the occupied joint support of the previous private memory and its incoming wires. Its image is in the new private support tensored with the outgoing wires, by taking the output marginal. Conjugate by the two coordinate identifications there and set the map to zero on the orthogonal complement of its domain support. This gives~\eqref{strict:two}. The fixed coordinates intertwine all verifier steps.

It remains to relate the costs to the idle projection. On site $j$ put $C=(S_j)^{\mathsf T}$ on its reference. Then $M_{ijab}C=C(B_{jab}^{\mathsf T}-B_{jab})$, the first matrix unit on the reference and the second on the private share. On a pair of corresponding factors of dimension $d_i$, expansion of the squares gives
\[
 \sum_{a,b}(B_{jab}^{\mathsf T}-B_{jab})^*(B_{jab}^{\mathsf T}-B_{jab})
 =2d_i(I-|\Phi_{d_i}\rangle\langle\Phi_{d_i}|).
\]
Indeed each diagonal sum is $d_i I$ and each cross sum is $d_i|\Phi_{d_i}\rangle\langle\Phi_{d_i}|$. These projections commute across $i$, so their weighted sum on the right dominates twice the projection off the vectorized identity line. Its image by $C$ is the idle line. For any vector $x$, the distance of $Cx$ to that line is at most $\|C\|$ times the original distance. Since $\|C\|\le1$ and $C^*C\succeq b_0 I$, we obtain, also with arbitrary spectator factors,
\[
 \sum_{i,a,b}s_{ij,a}\|M_{ijab}h\|^2\ge 2s_* b_0\|(I-P_j)h\|^2.
\]
At any step the current epoch costs are a subset of the nonnegative costs already bounded. Summing over $j$ proves~\eqref{strict:energybound}.
\end{proof}

\subsection{Low-degree vectors and local matrices}

Group all registers outside the sites and their references as spectators. Their total dimension at any step is bounded by $d=2^{w+(r+1)L}$, allowing also live wires. At each site choose an orthonormal vector basis beginning with $\psi_j$. A vector word specifies nonidle letters on a support of sites, and the degree is the size of this support. For local matrices of prover $i$ use instead a basis orthonormal for $\operatorname{Tr}(s_{ij}X^*Y)$ with first letter $I$. Every other letter is centered and every letter has operator norm at most $s_*^{-1/2}$. Use ordinary spectator coordinates or matrix units. Adjoint words use the adjoints of the letters, which may fail to be orthogonal.

Put
\[
 \eta=\frac{\varepsilon}{1000(T+1)},\qquad p=\frac{\eta^2}{16(K_{\rm en}+1)},\qquad
 k=\left\lceil\frac{K_{\rm en}+1}{\eta^2}\right\rceil.
\]
Project each history vector once onto words of degree at most $k$. Its discarded norm is at most $\eta$ by~\eqref{strict:energybound}, since $\sum_j(I-P_j)$ counts degree. The initial vector stays exact, and the forward error of a verifier step is at most $2\eta$.

For a prover move with vectors $A,B$ and map $U$ in~\eqref{strict:two}, let $E_S$ average the local matrix coordinates on a subset $S$ of sites against the product of their marginals and lift by the identity there. Write $P_S=\prod_{j\in S}P_j$. The average is a contraction on operator norm, as a partial matrix element against the idle vectors. It commutes with adjoints, and on the full space
\[
 (E_SU)P_S=P_S U P_S=P_S(E_SU).
\]
This identity uses no product assumption on $A$ or $B$. Splitting $A$ at $P_S$ and inserting $P_S UA$ gives
\[
 \|(E_SU)A-B\|\le 2\|(I-P_S)A\|+\|(I-P_S)B\|,
\]
and the reversed estimate follows from $U^*B=A$. Select sites independently with probability $p$. By $I-P_S\preceq\sum_{j\in S}(I-P_j)$ either squared tail has expectation at most $pK_{\rm en}$. The average matrix is
\[
 V=\mathcal T_{1-p}U,\qquad \mathcal T_z=\prod_j(E_{\{j\}}+z(\mathrm{id}-E_{\{j\}})).
\]
It is a contraction with both errors at most $3\sqrt{pK_{\rm en}}\le\eta$. Hence on the projected vectors $A_k,B_k$ we have
\begin{equation}\label{strict:smoothed}
 \|VA_k-B_k\|,\ \|V^*B_k-A_k\|\le 3\eta.
\end{equation}
We used contractivity before replacing $V$ by a polynomial of possibly large operator norm.

\begin{lemma}[Absolute sums]\label{strict:sum}
Let $c_1,\ldots,c_h$ be arrays on colored words of degree at most $k$ with at most $q$ possible nonempty letters per site in each array, $q\ge1$, $h\le8$. Then
\[
 \sum_{\substack{w_1,\ldots,w_h\\\text{no site used exactly once}}}
 \prod_{a=1}^h|c_a(w_a)|\le (8192q)^{hk/2}\prod_{a=1}^h\|c_a\|_2,
\]
where the array norms are Euclidean.
\end{lemma}
\begin{proof}
On each support $S$ sum the absolute coefficients of all colorings to obtain $b_a(S)$. Cauchy--Schwarz costs at most $q^{k/2}$ in each array norm. Let $Z_j$ be independent, equal to $2,-1$ with probabilities $1/3,2/3$. Their mean is zero and moments of orders two through eight are at least one. The expectation of the product of the polynomials $\sum_S b_a(S)\prod_{j\in S} Z_j$ thus dominates the sum in the lemma, term by term.

For real $x,y$ we have $\mathbb E(x+yZ)^8\le(x^2+8192y^2)^4$. When $|y|\le |x|$ the linear term is zero and the terms of orders at least two total at most $3^8|x|^6|y|^2$ in absolute value; otherwise $|x+yZ|\le3|y|$. Conditioning on the last variable and using the $L_4$ triangle inequality gives $\|X+YZ_j\|_{L_8}^2\le\|X\|_{L_8}^2+8192\|Y\|_{L_8}^2$ for $X,Y$ depending only on earlier variables. Iteration bounds each squared polynomial norm by $\sum_S8192^{|S|}b_a(S)^2$. H\"older for at most eight factors proves the claim.
\end{proof}

Write $s_{\rm in}$ for the product of the active prover's idle marginals tensored with normalized identity on its input spectator, and $s_{\rm out}$ similarly for the output. We need one matrix approximation in the complex norm
\[
 N(W)=\max\{\|W s_{\rm in}^{1/4}\|_4,\ \|W^*s_{\rm out}^{1/4}\|_4\}.
\]
Let $q$ bound all vector and matrix alphabet sizes and set $B_0=d^5s_*^{-4k}(8192q)^{2k}$. For the reduced input density $\rho_{A_k}$ of the subnormalized vector $A_k$,
\begin{equation}\label{strict:weight}
 \|s_{\rm in}^{-1/4}\rho_{A_k} s_{\rm in}^{-1/4}\|_2^2\le B_0,
 \qquad \|WA_k\|^2\le\sqrt{B_0}\,N(W)^2.
\end{equation}
Indeed the first square is $\operatorname{Tr}(\rho_{A_k} s_{\rm in}^{-1/2}\rho_{A_k} s_{\rm in}^{-1/2})$. Expand four vector words in it. The site factor is
\[
 \operatorname{Tr}(M_{uv}s^{-1/2}M_{xy}s^{-1/2}),\qquad
 M_{uv}=\operatorname{Tr}_{\rm rest}|u\rangle\langle v|,
\]
where $s=s_{ij}$ and only the active share is retained. With no nonidle letters $M_{uv}=M_{xy}=s$ and the factor is one. A single nonidle letter gives zero since the trace reduces to its overlap with $\psi_j$. Otherwise $\|M_{uv}\|_1\le1$ by testing against contractions tensored with identity, so the factor costs at most $s_*^{-1}$. At most $4k$ sites occur. There are at most $d^4$ spectator tuples and the two spectator inverse weights cost at most $d$ together. Each spectator slice of the coefficient array has norm at most one. Lemma~\ref{strict:sum} proves the first bound. For the second, apply trace Cauchy--Schwarz against $s_{\rm in}^{1/4} W^*W s_{\rm in}^{1/4}$. The same argument bounds $\|W^*B_k\|^2$ with the output weight. In particular $\log B_0$ is polynomial, without a factor $m$.

\begin{lemma}[Simultaneous approximation]\label{strict:wedge}
There are absolute $c,C>0$ such that for every contraction $U$, $0<p<1$ and integer $l\ge0$ there is a matrix $W$ of degree at most $l$ with
\[
 N(W-\mathcal T_{1-p}U)\le\exp(-c(l+1)p^C).
\]
\end{lemma}
\begin{proof}
For a single site let $E$ denote its matrix average. The inequality $(EZ)^*(EZ)\preceq E(Z^*Z)$ holds also for rectangular matrices: insert the range projection of the output embedding in the compression against a purification of the marginal. Equivalently take the rectangular corner in the direct sum of the two spectator spaces. On the input algebra $E$ is the orthogonal projection onto the identity factor in the KMS inner product by product structure. Thus
\[
 \|(EZ)s_{\rm in}^{1/4}\|_4^2
 =\|s_{\rm in}^{1/4}(EZ)^*(EZ)s_{\rm in}^{1/4}\|_2
 \le\|Z s_{\rm in}^{1/4}\|_4^2,
\]
using monotonicity of the Hilbert--Schmidt norm in positive order (trace the difference against the sum).

Put $A=(EZ)s_{\rm in}^{1/4}$, $B=((\mathrm{id}-E)Z)s_{\rm in}^{1/4}$ and $f(z)=\|A+zB\|_4^4$. The preceding inequality applied to the interpolated matrix says $f(0)$ is minimal, so the linear terms vanish. Write
\[
 f(x)=f(0)+c_2 x^2+c_3 x^3+e x^4\quad (x\in\mathbb R),\qquad e=\|B\|_4^4.
\]
For $U_0=\operatorname{Tr}(A^*A B^*B)$ and $V_0=\|A^*B\|_2^2$, expansion of the squared Gram matrix gives
\begin{align*}
 f(z)-f(0)={}&2(U_0+V_0)|z|^2+2\operatorname{Re}\big(z^2\operatorname{Tr}((A^*B)^2)\big)\\
 &+4|z|^2\operatorname{Re}\big(z\operatorname{Tr}(A^*B B^*B)\big)+e|z|^4.
\end{align*}
By cyclicity and Cauchy--Schwarz the quadratic trace has modulus at most both $V_0$ and $\|BA^*\|_2^2=U_0$. Thus $c_2\ge U_0+V_0$. The cubic trace has modulus at most $\sqrt{V_0 e}$. On $|z|\le2$ the directional derivatives in any unit direction are bounded by
\[
 16c_2+48\sqrt{c_2e}+32e\le56(c_2+e).
\]
Real convexity gives $36c_3^2\le96c_2e$ from $f''\ge0$, including the degenerate case $e=0$. Hence
\[
 f'(1/2)\ge c_2-\sqrt{3c_2e/2}+e/2\ge(c_2+e)/16.
\]
Integrating from $\max(x,1/2)$ to $1$ and using monotonicity on the positive axis gives $f(1)-f(x)\ge(1-x)(c_2+e)/32$ for $0\le x\le1$. With $\theta=1/4096$, the derivative bound now gives $f(z)\le f(1)$ throughout every disk
\[
 |z-x|\le\theta(1-x),\qquad 0\le x\le1.
\]
The same proof for the adjoint uses $\bar z$ and the output weight. Composing over sites proves $N(\mathcal T_z Z)\le N(Z)$ on this entire union of disks.

Let $\ell$ be a complex linear functional of dual norm one annihilating degree at most $l$. The polynomial $g(z)=\ell(\mathcal T_z U)$ has modulus at most one on the disks since $N(U)\le1$. It vanishes to order at least $l+1$ at zero, as $\mathcal T_z$ multiplies a word of degree $j$ by $z^j$. On $|z|\le\theta/4$ it is therefore bounded by $4^{-l-1}$. Starting at $x=0$, put $R_x=\theta(1-x)$. A bound $b'$ on the concentric disk of radius $R_x/4$ gives $\sqrt{b'}$ on radius $R_x/2$ by the three-circles theorem with outer radius $R_x$. This follows also by comparing $\log|g|$ to the harmonic function affine in the log radius on the annulus. Move the center to $\min(1-p,x+R_x/4)$. Its new inner disk lies in the preceding half-radius disk. After at most $1+\log(1/p)/[-\log(1-\theta/4)]$ steps we reach $1-p$. Taking this many square roots of $4^{-l-1}$ gives the asserted exponential bound for $|g(1-p)|$. The distance to the low-degree subspace equals the supremum over these annihilating functionals by quotient norm duality, with distance zero if it is the whole space. A best approximant exists in finite dimension. The common norm yields one approximant for both directions.
\end{proof}

Choose $l$ large enough for the bound in Lemma~\ref{strict:wedge} to be at most $\eta/B_0$. This requires only polynomial degree since $1/p$ and $\log(B_0/\eta)$ are polynomial. By~\eqref{strict:weight} and~\eqref{strict:smoothed} the same $W$ satisfies
\begin{equation}\label{strict:residual}
 \|WA_k-B_k\|,\ \|W^*B_k-A_k\|\le4\eta.
\end{equation}
Also $N(W)\le2$. By Schatten H\"older, $\|W s_{\rm in}^{1/2}\|_2\le\|W s_{\rm in}^{1/4}\|_4\|s_{\rm in}^{1/4}\|_4\le2$. Parseval in the local matrix bases, undoing the normalized identity on the input spectator, bounds the total squared coefficient mass of $W$ by $4d$.

\subsection{One signed map for the entire interaction}

Pauli folding in Yangjing Dong, Zhenyu Jiang, Minglong Qin, Penghui Yao and Haigang Zhou, \emph{A Dichotomy for $\mathsf{MIP}^*$ in the Presence of Unital Noise}, \href{https://arxiv.org/abs/2609.39318v2}{arXiv:2609.39318v2}, \S4.3, treats low-degree Pauli expansions. Here a site may carry several different alphabets and a nontracial marginal. We preserve a list of scalars rather than require approximate multiplication of folded matrices.

Use one vector at each step and one matrix per prover move as above. The real tests are the following:
\begin{itemize}
\item the squared norms of the vectors and the squared distance of the initial vector from the prescribed start;
\item the squared forward error of each verifier step and both squared errors in~\eqref{strict:residual} of each prover move;
\item the final expectation of $F$ on the last vector, without normalizing it.
\end{itemize}
The exact start uses the idle word. Each test, after expanding the spectator indices, is a sum of products of at most four coefficients or conjugates times products of one-site matrix elements. For example $\langle A_k,W^*WA_k\rangle$ uses two vector words and two matrix words and $\langle B_k,WW^*B_k\rangle$ reverses the order of the matrices. Unused sites contribute one. A site used by just one word contributes zero: a lone vector letter is orthogonal to the idle one, and a lone matrix letter or its adjoint is centered. Let $k'=\max(k,l)$. For a test or its square there are at most eight word positions. All site factors together cost at most $s_*^{-4k'}$ in modulus by the matrix letter bound. The number of spectator summands is polynomial in $d,T+1$ and their scalar multipliers are bounded by a constant, since prescribed gates and effects are contractions.

\begin{lemma}\label{strict:hash}
All the tests can be preserved to additive $\eta^2$ simultaneously on singly exponentially many sites, with singly exponentially bounded total squared coefficient mass. No type need use more sites than originally supplied.
\end{lemma}
\begin{proof}
Regard every spectator slice as a separate array of words. For influence accounting normalize each nonzero array to Euclidean norm one, omitting zero arrays. For such an array $c$ set
\[
 I_c(j)=\sum_{w:\,j\in\operatorname{supp}w}|c(w)|^2,
 \qquad \sum_j I_c(j)\le k'.
\]
Freeze each site with influence greater than $\alpha$ for some array. For $A_0$ arrays at most $A_0 k'/\alpha$ sites are frozen; give them separate unchanged positions. For each type map the remaining sites independently and uniformly to $N_{\rm bin}$ fresh positions of that type. If fewer than $N_{\rm bin}$ remain, simply freeze them too. Give each unfrozen original site an independent fair sign. Use these same choices across all times, provers, vector and matrix letters. Drop a word if its support has an internal collision. Otherwise move its letters to their images and multiply its original coefficient by the product of the signs on its unfrozen support. Sum coefficients with the same resulting word. Take adjoints only after this operation.

Let $X$ be an original test and $Y$ the resulting test. Expand $Y$ or $Y^2$ back over tuples of original words. If an original site occurs just once among the combined words, its contribution vanishes in expectation by its independent sign, conditional even on the map and internal drops. A frozen singleton still vanishes by centering. The original term was zero as well. For all other tuples Lemma~\ref{strict:sum} bounds the sum of absolute coefficient products independently of $m$. Two kinds of change remain.
\begin{enumerate}
\item A collision between distinct used sites has probability at most $(8k')^2/(2N_{\rm bin})$ per tuple. This includes all internal drops. Even after collisions, surviving products in their actual within-site order obey the same bound $s_*^{-4k'}$. With no collision the local factors are unchanged, since sites are mapped within type.
\item Without a collision all signs cancel unless an unfrozen site occurs at least three times. Fix three positions and such a site $j$. Restrict the three arrays to words containing $j$ in Lemma~\ref{strict:sum}. For normalized arrays this introduces the factor $\sqrt{I_1(j)I_2(j)I_3(j)}$. Summing over unfrozen sites costs at most $\sqrt\alpha\sum_j\sqrt{I_1(j)I_2(j)}\le k'\sqrt\alpha$. There are at most $\binom83$ triples, even allowing repeated arrays.
\end{enumerate}
Restore the array norms, each at most $2\sqrt d$, and the spectator sums. There is a common $H\ge1$ with $\log H$ polynomial, bounding $|X|$ and satisfying
\[
 |\mathbb E Y-X|,\quad |\mathbb E Y^2-X^2|\le H(N_{\rm bin}^{-1}+\sqrt\alpha).
\]
Indeed it suffices to multiply $(2\sqrt d)^8(8192q)^{4k'}s_*^{-4k'}$ by a fixed polynomial in $d,T+1,k'+1$ for the preceding counts. The second moment uses the same signs across both factors. Thus $\mathbb E(Y-X)^2\le3H^2(N_{\rm bin}^{-1}+\sqrt\alpha)$. For $J_0$ tests choose $N_{\rm bin}$ and $1/\alpha$ singly exponential so that $N_{\rm bin}^{-1}+\sqrt\alpha\le\eta^4/(12J_0H^2)$. Markov's inequality and a union bound give failure probability at most $1/4$.

The expected total squared coefficient mass does not increase. For a cross term from two distinct words mapping to the same word, different unfrozen supports give mean zero by signs, different frozen restrictions cannot coincide, and different colorings of a common support stay different whenever not dropped. The diagonal terms can only lose mass. With probability at least $3/4$ the total mass is at most four times the original bound. A common choice therefore gives both conclusions. The site count is at most $A_0 k'/\alpha$ plus $N_{\rm bin}$ times the number of types, as required.
\end{proof}

\subsection{Finite witnesses and physical rounding}

\begin{proof}[Proof of Theorem~\ref{strict:upper}]
We specify the checking procedure and prove both directions. Use the parameters above, taking rational lower bounds for fixed positive constants. The checker fixes the interfaces of every step: the private spectator of a prover after its move has the dimension of all incoming messages and stored outgoing halves through that move, and initially is trivial. It does not change while the prover is inactive. A matrix has entries only on that prover's shares, private spectator and the wires of its turn. The reference is part of a vector site, never a matrix input. The verifier and initial spectator state are prescribed.

Guess folded counts by type within the bound of Lemma~\ref{strict:hash} and a dyadic reset probability for each prover in $[u/8,u]$. The only allowed site states are computed from the listed states by these independent replacements. Every such preparation is local and legal. The corresponding canonical purifications may be used for calculations: purifying systems are not made available to the strategy. Guess complex dyadic coefficients in the vector and matrix bases up to degrees $k,l$ respectively, with a box bound twice the square root of the bound on total mass in Lemma~\ref{strict:hash}, rounded up to a power of two. Neither the original strategy nor the random map is guessed.

\emph{Precision and cost.}
The exact split probabilities $1-e^{-t_i}$ lie in $[u/6,2u/3]$, strictly inside the permitted interval. Perform folding at those exact values first. To justify rounding, fix local matrix bases once, by Gram--Schmidt starting with $I$ in the fixed faithful marginal inner products. If local supports require compression, independent columns of the fixed marginals and their nonzero pivots can be fixed in advance. For a vector site of joint physical dimension $d_0$, let $e=\operatorname{vec}(I)/\sqrt{d_0}$. The inner product of $e$ with $\psi=\operatorname{vec}\sqrt\rho$ is real nonnegative. Apply the unitary
\[
  2\frac{|e+\psi\rangle\langle e+\psi|}{\|e+\psi\|^2}-I
\]
to a fixed orthonormal basis starting at $e$. This gives a basis starting at $\psi$ with denominator at least two. Use this convention also before folding. For every allowed probability the one-site state has eigenvalues at least $b_1=(s_*u/8)^r$. Its entries are fixed-degree polynomials in the probabilities. Its square root varies with Hilbert--Schmidt Lipschitz constant at most $1/(2\sqrt{b_1})$ in the density: for roots $A,B$, solve $A(A-B)+(A-B)B=A^2-B^2$ in left and right eigenbases. One can calculate the root to $b$ bits by the binomial series for $(I-(I-\rho))^{1/2}$, whose coefficient moduli are at most one and whose tail after $N$ terms is bounded by $(1-b_1)^N/b_1$. Thus polynomially many terms in $b,1/b_1$ suffice. Fixed-size arithmetic with polynomially many guard bits suffices as well: polynomial products have polynomial length, factors of bounded norm, and input entries can be requested to that precision. No computation requires the Schmidt coordinates, the phases or a many-site inverse.

For $M$ folded sites the number of words per slice is at most $(1+qM)^{k'+1}$. All spectator arrays and their entries together still have singly exponential size. Each scalar test can be evaluated by enumerating at most four words at a time, removing every unused site symbolically and contracting at most $4k'$ active sites. One can expand verifier circuit entries by summing basis paths through the prescribed gates, also in singly exponential time. More explicitly, for $N_0$ scalar summands with at most $t_0$ factors each bounded by $F_0\ge1$, perturbing each factor by at most $\xi\le1$ changes the sum by at most
\[
 N_0t_0(F_0+1)^{t_0-1}\xi.
\]
Here $\log N_0,t_0,\log F_0$ are polynomial, even for arbitrary guesses in the box. The basis estimates above therefore allow polynomially many bits per real and imaginary part and per probability so that rounding an honest folded description changes each test by at most $\eta^2$, and evaluating any guessed description costs at most a further $\eta^2$ per test. For instance use the displayed bound separately for the two tolerances, rounding local factors to dyadics and then using exact arithmetic on products and sums. The bit lengths remain polynomial by the common dyadic denominators and the bound on the number of terms. These estimates are independent of the original $m$.

\emph{Completeness.}
Require the calculated squared norms to be at most $3/2$, the start and verifier squared errors at most $16\eta^2$, and both squared errors for each prover move at most $36\eta^2$. Report the calculated final expectation $v_{\rm cert}$ (its real part). Starting within $\varepsilon/8$ of the supremum, smoothing loses less than $\varepsilon/8$. The truncated vectors have norms at most one, exact start, verifier errors at most $2\eta$ and by~\eqref{strict:residual} prover errors at most $4\eta$ in each direction. Their final effect expectation differs from the smoothed score by at most $2\eta$. Folding, rounding and evaluation add at most $3\eta^2$ to each scalar error. Thus the checks pass and some reported $v_{\rm cert}$ exceeds the supremum minus $\varepsilon/2$.

\emph{Soundness.}
Interpret a passing description in the exact bases at the guessed probabilities. The start and verifier distances are at most $\sqrt{17}\eta$, and both distances at a prover step at most $\sqrt{37}\eta$. The guessed vectors have norm at most $\sqrt2$. One forward equation alone could describe a nonphysical filter: $\sqrt2|0\rangle\langle0|$ on half a Bell pair produces the unit vector $|00\rangle$ but changes the untouched marginal.

At each prover step carry forward the actual private space, including any excess dimensions from earlier steps. Suppose the private spectator has actual dimension $m_0$ containing the guessed input spectator, the guessed output spectator has dimension $m_1$, and the incoming and outgoing wire dimensions are $q_0,q_1$. Choose the next private spectator dimension at least $\max(m_1,\lceil m_0q_0/q_1\rceil)$. The entire local output dimension now dominates the input dimension since the site factors are identical. Fix the new embedding through the next epoch, with no change to inactive embeddings. If $E_0,E_1$ are the local embeddings, identity on sites and message wires, set $W_{\rm emb}=E_1 W E_0^*$. Its forward and backward residuals on the embedded vectors are exactly the two tested ones. This procedure never discards earlier leakage or adds communication.

Take a singular value decomposition of $W_{\rm emb}$, pairing each input direction with an output direction, also on the kernel. Map each to its partner by an isometry $J$. For a singular value $s\ge0$ and corresponding components $x,y$ of the embedded vectors on untouched systems,
\begin{align*}
 \|sx-y\|^2+\|sy-x\|^2
 &=\tfrac12(s-1)^2\|x+y\|^2+\tfrac12(s+1)^2\|x-y\|^2\\
 &\ge\tfrac12\|x-y\|^2.
\end{align*}
An unpaired output component contributes its squared norm both to the forward residual and to the rounded distance squared. Summing shows that $J$ gives forward error at most $\sqrt{148}\eta<14\eta$ on the embedded guessed vector. The same local isometry acts on every remote component.

Run these isometries from the exact legally prepared start. Telescope along actual isometries, never along the guessed matrices. With $T$ prover moves and at most $T+1$ verifier steps the final distance from the embedded guessed vector is at most
\[
 \Delta=14T\eta+\sqrt{17}(T+2)\eta\le 24(T+1)\eta.
\]
The physical score therefore differs from $v_{\rm cert}$ by at most $(1+\sqrt2)\Delta+\eta^2<\varepsilon/4$. This proves the site bound and both certificate guarantees. In particular a gap larger than $2\varepsilon$ allows comparison of $v_{\rm cert}$ to the midpoint of the promised thresholds. Choosing such an inverse-polynomial $\varepsilon$ gives nondeterministic exponential time in the ordinary input length. The bounds used only fixed local data and the supplied lower bound on strictness, as asserted.
\end{proof}
\section{Mixed stabilizer projectors}\label{stab:section}

A third party can know which Bell state two provers share without either prover knowing it.
For example, choose a uniform bit $c$, give the first two provers the state
\[
  2^{-1/2}\bigl(|00\rangle+(-1)^c|11\rangle\bigr),
\]
and give the third $|c\rangle$. Averaging out the third prover loses the phase. Giving the bit
instead to the first prover lets that prover remove the phase. Neither operation describes the
original game. We will bound the number of copies needed in the original game, allowing even
quantum communication through the verifier. The bound will use the fact that a single operator
of the third prover cannot have many large Fourier coefficients.

For comparison, K.~M.~R. Audenaert and M.~B. Plenio give a bipartite normal form for mixed
qubit stabilizer states as EPR pairs and a separable factor
(\href{https://arxiv.org/abs/quant-ph/0505036v2}{\emph{Entanglement on mixed stabiliser states:
Normal Forms and Reduction Procedures}}, arXiv:quant-ph/0505036v2, Theorem~1(iii)).
S.~Bravyi, D.~Fattal and D.~Gottesman study local extraction from pure qubit stabilizer states
(\href{https://arxiv.org/abs/quant-ph/0504208v1}{\emph{GHZ extraction yield for multipartite
stabilizer states}}, arXiv:quant-ph/0504208v1, Results~1 and~2). Here the state can be both mixed
and multipartite. Grouping several provers to apply a bipartite normal form would allow joint
operations that the provers cannot perform.

\subsection{The criterion}

Fix a prime $p$. Each of the $r$ provers receives one $p$-dimensional system per copy. Put
$\omega=\exp(2\pi i/p)$ and use the Pauli operators
\[
  W(a,b)=X^a Z^b,\qquad X|x\rangle=|x+1\rangle,\qquad Z|x\rangle=\omega^x|x\rangle
  \quad (x,a,b\in\mathbb F_p).
\]
Write $W(v)$ also for a tensor product, with one pair of labels per system. The commutator phase
of $W(v),W(v')$ is $\omega^{[v,v']}$, where
$[v,v']=\sum_i(b_i a'_i-a_i b'_i)$. The source $\rho$ is the normalized orthogonal projector
onto a nonzero common eigenspace of commuting Pauli operators. Their labels span an isotropic
subspace $V\le (\mathbb F_p^2)^r$: the displayed alternating form vanishes on $V$. Here
$\dim V$ counts independent generators. The projector has matrix rank $p^{r-\dim V}$, as shown below.

Let $Q$ consist of the parties where the projection of $V$ is the whole local plane. Call them
\emph{quantum parties}, and the other parties \emph{helpers}. This terminology describes the
source only; helpers have arbitrary quantum strategies. Write $q=|Q|$, $S=\pi_Q V$,
$k=\dim S$, and $L_i:S\to\mathbb F_p^2$ for the local projections at $i\in Q$.
Say that $S$ admits a \emph{simultaneous translation} if $q>0$ and there is a hyperplane
$H\le S$ with $\dim L_i H\le 1$ for all $i\in Q$. We will see that in suitable local bases
one generator then shifts all $q$ quantum coordinates by one and all other generators are diagonal.

\begin{theorem}[Stabilizer projectors]\label{stab:main}
Suppose that at least one of the following holds:
\begin{enumerate}
\item $r\le 4$;
\item $k\le 3$ (in particular, $\dim V\le 3$ suffices);
\item $S$ admits a simultaneous translation.
\end{enumerate}
With arbitrary finite powers of $\rho$ as the only shared resource, the proof class is
$\mathrm{RE}$ if and only if some marginal of $\rho$, possibly the entire state, is pure and
not fully product. The test is finite linear algebra.

If every pure marginal is fully product, the value is effectively approximable. For a fixed public
schedule with $L$ qubits of total traffic, counting classical bits as well, put $N_{\rm hist}=4^L$.
For $0<\varepsilon<1$, a strategy within $\varepsilon$ of the supremum exists using at most
\begin{equation}\label{stab:copies}
  1+\left\lceil 128 N_{\rm hist}^3/\varepsilon^2\right\rceil
\end{equation}
copies. For polynomial-time verifiers, polynomial total traffic and an inverse-polynomial gap,
this gives a nondeterministic doubly exponential time upper bound.
\end{theorem}

The copy bound is polynomial for logarithmic total traffic and inverse-polynomial accuracy.
For polynomial traffic the number of copies can be exponential in the input length, and writing
down a matrix on those copies can already take doubly exponential time. We do not infer an
$\mathrm{NEXP}$ upper bound in this regime.

\begin{proof}[Proof of the marginal test and the $\mathrm{RE}$ implication]
Divide each generator by its prescribed eigenvalue. Products now fix the eigenspace pointwise,
so two products with the same label agree: their ratio is scalar and fixes a nonzero vector.
We get a representation $v\mapsto G(v)$ of the additive group of $V$, with $G(v)$ a scalar of
modulus one times $W(v)$. The group average is the orthogonal projector onto the eigenspace.
Only the identity has nonzero trace, so its rank is $p^{r-\dim V}$ and
\begin{equation}\label{stab:expansion}
   \rho=p^{-r}\sum_{v\in V}G(v).
\end{equation}
For a subset $B$ of parties, partial trace keeps exactly the terms supported on $B$. Thus with
$V_B=\{v\in V:v_i=0\text{ for }i\notin B\}$ the marginal has rank $p^{|B|-\dim V_B}$.
Test all $B$ for $\dim V_B=|B|$ and at least one $i\in B$ with $\dim V_{\{i\}}=0$.
This is precisely the desired condition: a pure state is fully product if and only if all its
single-party reductions are pure, by successively factoring off pure reductions.

A pure marginal factors off even from a mixed state: the projection onto its orthogonal
complement has expectation zero and hence annihilates the support by positivity. Ignore the other
parties and apply Theorem~\ref{core:pure}, as in Corollary~\ref{core:herald}. Conversely the
finite-strategy enumeration giving the $\mathrm{RE}$ upper bound applies here, since the source
entries in \eqref{stab:expansion} are computable. In fact the phase multiplying each $W(v)$ is
a root of unity since $G(v)^p=I$ and $W(v)^p$ is a scalar $p$th root of unity.
\end{proof}

We prove the rest of the theorem assuming from now on that no marginal is pure and nonproduct.
The main point is to find a \emph{single} change to the initial state that works throughout an
adaptive interaction.

\subsection{Classical records and quantum labels}

We use two elementary changes of basis. First, every local plane admits determinant-one changes
of coordinates on Pauli labels by conjugation, up to scalar phases. Indeed the discrete Fourier
transform with entries $p^{-1/2}\omega^{xy}$ takes $(a,b)$ to $(-b,a)$, and the permutation
$x\mapsto ux$ takes it to $(ua,u^{-1}b)$ for $u\ne 0$. The diagonal gate with entries
$\omega^{s x(x-1)/2}$ for odd $p$ induces $(a,b)\mapsto(a,b+sa)$, by taking the ratio on
successive basis vectors. For $p=2$ the gate $\operatorname{diag}(1,i)$ induces the nontrivial
such shear. These operations suffice by elimination: use a Fourier interchange if necessary,
scale a nonzero first entry to one, clear the other entry of the first column, then clear the
upper off-diagonal entry by the conjugate shear. In particular each helper's labels can be made
purely $Z$-type, including the case of zero image.

Second, any two representations on a given label subspace of the form used in
\eqref{stab:expansion} differ by a scalar character, since the Pauli multiplication phases cancel
in their ratio. This character has the form $v\mapsto\omega^{[u,v]}$: extend its exponent
linearly to the ambient label space and use nondegeneracy of the alternating form. Conjugation
by the product Pauli $W(u)$ implements it. The same argument works for any number of copies.
In particular, on a subspace where the desired Pauli words multiply without phases we may set
their scalar factors to one, extending the required character to all labels of the stabilizer.

Since the helper labels now commute locally, $S$ is isotropic on the quantum planes. Hence
$k\le q$ by $S\subseteq S^\perp$ and nondegeneracy there. If $q>0$, surjectivity gives $k\ge2$,
so $q\ne1$. If $q=0$ the entire state is diagonal. For every strategy, averaging its score over
the initial basis tuples shows that one fixed tuple does at least as well. Each party can prepare
its part locally before play, so no copies are needed. Suppose henceforth that $q\ge2$.

Put $h=r-q$ and write helper labels as $Z^d$ for $d\in\mathbb F_p^h$. Let $D_{\rm h}$ be the space of
helper labels of the kernel of $V\to S$. Arrange that $G(0,d)=I\otimes Z^d$ for $d\in D_{\rm h}$ by
the character correction above. Choose a linear section of $V\to S$ with helper label $Bv$ for
$v\in S$. Write its adjusted Pauli as $\alpha(v)W(v)\otimes Z^{Bv}$. With $C=D_{\rm h}^\perp$ for the
ordinary dot product, \eqref{stab:expansion} becomes
\begin{equation}\label{stab:conditional}
 \rho=\mathbb E_{c\in C}\left[
   \left(p^{-q}\sum_{v\in S}\alpha(v)\omega^{(Bv)\cdot c} W(v)\right)
        \otimes |c\rangle\langle c|\right].
\end{equation}
Indeed $\sum_{d\in D_{\rm h}}\omega^{d\cdot c}=|D_{\rm h}|\,\mathbf 1_{c\in C}$, and $|D_{\rm h}|p^{-h}=1/|C|$.
For fixed $c$ the words inside the sum form a representation of $S$: restrict the lifted
representation to the helper basis vector $|c\rangle$. Thus by the group-average argument
the inner matrix is a normalized projector of rank $p^{q-k}$. In particular the helper record
is uniform on $C$, and
\[
   \beta:S\longrightarrow C^*,\qquad \beta(v)(c)=(Bv)\cdot c
\]
is independent of the section. Each helper receives only its own coordinate of $c$.

For $m$ copies write $F=\mathbb F_p^m$. Each scalar coordinate of a label or record is now a
vector in $F$; maps such as $L_i$ and $B$ act copy by copy. Products of phases use the dot
product in $F$. For contractions $A_i$ on the individual provers' $m$-copy spaces put
\[
  P(A)=\operatorname{Tr}\left(\rho^{\otimes m}\bigotimes_i A_i\right),\qquad
  f_i(a,b)=\left|p^{-m}\operatorname{Tr}\bigl(W(a,b)A_i\bigr)\right|\quad (i\in Q).
\]
Here $W(a,b)|x\rangle=\omega^{b\cdot x}|x+a\rangle$. The adjoints of these Pauli words form an
orthonormal basis for the normalized trace inner product, by the vanishing trace of every
nonidentity word. Thus
\begin{equation}\label{stab:l2}
  \sum_{a,b\in F}f_i(a,b)^2=p^{-m}\operatorname{Tr}(A_i^*A_i)\le1.
\end{equation}
In \eqref{stab:conditional} group the terms of $P(A)$ by $v\in S^m$. With
$g(c)=\prod_{j\notin Q}\langle c_j|A_j|c_j\rangle$, $|g|\le1$, their absolute values are
\begin{equation}\label{stab:group}
 \left|\mathbb E_{c\in C^m}g(c)\,\omega^{\sum_{l=1}^m\beta(v^l)(c^l)}\right|
       \prod_{i\in Q} f_i(L_i v),
\end{equation}
where superscript $l$ denotes a copy. The average over $C^m$ already accounts for all lifts of $v$.

\subsection{From lists of vectors to physical copies}

We use two ways to group the expansion \eqref{stab:expansion} of a product expectation.
In the first, the index is $v\in S^m$ as in \eqref{stab:group}; fix a basis of $S$ so that this
index is a tuple of $k$ vectors in $F$. In the second, used in the simultaneous translation
form, the index is just the shift $t\in F$ at the first quantum party. For simplicity denote
either index by $z$ and the corresponding grouped summand by $P_z(A)$. The grouping, including
the choice of local bases, will depend on the source but not on the operators.

\begin{lemma}[Common subspace]\label{stab:physical}
Suppose one of these groupings has the following property for every $m$, every tuple of local
contractions and every $0<\eta<1$. There is a list of at most $16\eta^{-2}$ vectors of $F$ such
that for every linear subspace $E_{\rm keep}\le F$ containing the list,
\begin{equation}\label{stab:tail}
   \sum_{z:\,\text{some component of }z\text{ is outside }E_{\rm keep}}|P_z(A)|\le\eta.
\end{equation}
In the shift grouping suppose also that setting the shift to zero leaves only diagonal Pauli
words. Then the copy bound \eqref{stab:copies} holds.
\end{lemma}

\begin{proof}
Purify all operations, keeping private environments locally. Open each communicated wire in a
basis in both the ket and bra of the acceptance probability. There are at most $N_{\rm hist}$ pairs of
wire histories. For a fixed ket history each party acts by a product of blocks of isometries,
with incoming basis vectors inserted and outgoing basis bras applied, including the insertion of
its fixed private ancillas. This is a contraction from the party's resource input to its final
private registers. Composing with the adjoint of the corresponding bra map gives $A_i$. The
verifier contributes a scalar of modulus at most one by the same argument with the terminal
acceptance effect inserted. Thus the score is a linear combination of at most $N_{\rm hist}$ products
$P(A)$ with coefficients of modulus at most one. This basis expansion preserves coherence
of the messages and allows later questions to depend on earlier answers.

Start within $\varepsilon/2$ of the supremum. Use $\eta=\varepsilon/(2N_{\rm hist})$ and span the lists for
\emph{all} history pairs, obtaining a space $E$ of dimension
$d\le16N_{\rm hist}\eta^{-2}$. We first explain how to put $E$ inside a coordinate block by an orthogonal
transformation of the copy index. This orthogonality is important: the same transformation
must act on both entries of each Pauli label.

Pad with two unused copies, embedding $E$ by zeros. In the original space $F$, let $R$ be the
radical of the dot product on $E$, and choose a complement $E_0$ to $R$ in $E$. The restriction
to $E_0$ is nondegenerate, since a vector there orthogonal to $E_0$ is orthogonal to $E$.
In $E_0^\perp$ choose partners dual to a basis of $R$; these exist by extending linear
functionals from $R$ to the nondegenerate space $E_0^\perp$. The radical basis and its partners
have Gram matrix $\left(\begin{smallmatrix}0&I\\ I&*\end{smallmatrix}\right)$, which is
invertible. With $E_0$ they span a nondegenerate extension of $E$ of dimension at most $2d$.

For odd $p$, if the Gram determinant of this extension is nonsquare, adjoin a line of nonsquare
norm in the two fresh coordinates. Any field element $b$ is $x^2+y^2$, since the sets of squares
and of $b$ minus a square each have $(p+1)/2$ elements. The enlarged space and its orthogonal
complement both have square determinant class, since the ambient space does. Each thus has an
orthonormal basis: split off nonzero-norm lines successively (polarization guarantees one in
positive dimension), rescale the diagonal entries to $1$ or a fixed nonsquare $\nu$, and pair
the even number of $\nu$'s. In each pair the vectors $(x,y),(-y,x)$ with $x^2+y^2=\nu^{-1}$
are orthonormal. The zero-dimensional determinant is one.

For $p=2$ give one fresh unit vector to the extension and the other to its complement. On each
side split off unit vectors until the remainder is alternating. A nondegenerate alternating
space splits into hyperbolic pairs by taking two vectors of pairing one and continuing in their
orthogonal complement. With one unit vector $u$ orthogonal to a hyperbolic pair $e,f$, the three
vectors $u+e,u+f,u+e+f$ are orthonormal. Repeat with the remaining pairs. In either characteristic
we obtain an orthogonal $O$ on $\mathbb F_p^{m+2}$ taking $E$ into the first $m_{\rm keep}\le2d+1$ coordinates.

At each party the basis permutation $|x\rangle\mapsto|Ox\rangle$ transforms every shift by
$O$ and every phase label by $O^{-\mathsf T}=O$. Thus the total stabilizer label space
$V^{m+2}$ is preserved. After a product Pauli correction as above, the resulting local unitaries
together send each adjusted word $G(v)$ to $G(Ov)$, with $G$ here taken on all copies. Indeed
the conjugated and relabeled words give two representations on the same label space. In
particular the state $\rho^{\otimes(m+2)}$ is unchanged.

In these coordinates keep the first $m_{\rm keep}$ copies. On the tail do one of the following:
\begin{itemize}
\item For the full quantum index, replace each quantum register by the maximally mixed state,
tracing out its old contents. This kills exactly the words with a nonzero quantum label there;
the remaining tail is a product of maximally mixed quantum systems and the joint classical
helper law.
\item For the shift index, dephase the first quantum register of each tail copy in the
computational basis. This kills exactly the words with a nonzero shift there. By hypothesis
the resulting tail is diagonal.
\end{itemize}
Undo the local unitaries before playing the old strategy. In the original expansion these
operations retain precisely the groups for which every index component lies in the inverse
image of the first $m_{\rm keep}$ coordinates under $O$. For padding, the old operators have identities on
the two fresh copies, so any word with a nonzero label there has zero trace against them, also
after the deletion and inverse transformation. Thus on the old $m$ coordinates the rule is
exactly membership in the subspace $E_{\rm keep}=\{x\in F:O(x,0,0)\text{ is supported on }[m_{\rm keep}]\}$, which
contains $E$. By \eqref{stab:tail} the score loss is at most $N_{\rm hist}\eta$.

This calculation also supplies a strategy with only $m_{\rm keep}$ real copies. Before the inverse
unitaries, the state is a tensor product of those copies and a diagonal mixture of product basis
states on the tail. Fix a single tail tuple attaining at least the average \emph{whole} score.
Each party appends its part locally, applies its inverse unitary and runs its old program.
One tuple serves every history and is fixed before play, so the procedure requires only local operations.
Finally $m_{\rm keep}\le 2d+1\le 128N_{\rm hist}^3/\varepsilon^2+1$.
\end{proof}

\subsection{One simultaneous translation}

Let $H$ be as in the criterion. Each $L_i H$ has dimension exactly one by surjectivity. Rotate
these lines to the $Z$ axis. Choose a generator outside $H$ in $S$; at every quantum party its
$X$ coordinate must be nonzero. Scale it to one and shear away its $Z$ coordinate, without
changing the $Z$ axis. Lift this generator to $V$. Its word now translates all quantum
coordinates by one and acts by a $Z$ word on the helpers. The inverse image of $H$ in $V$ is
diagonal. Give its words scalar one by a character correction. The translation word without a
scalar has order $p$ and commutes with those diagonal words, so we may simultaneously give it
scalar one as well.

Let $M\le\mathbb F_p^q\oplus\mathbb F_p^h$ be the space of basis labels $(x,c)$ annihilated by
the diagonal constraints. It contains $(\mathbf 1,0)$ by commutation with the translation.
Writing $\ell(c)$ for the phase exponent of the helper part of that translation, we obtain
\begin{equation}\label{stab:translation}
  \rho=\mathbb E_{(x,c)\in M}\sum_{t\in\mathbb F_p}
   \omega^{t\ell(c)} |x+t\mathbf 1,c\rangle\langle x,c|.
\end{equation}
Indeed, in \eqref{stab:expansion} multiply the translation powers on the right by the sum of
the diagonal words. That sum is the number of such words times the indicator of $M$, and its
coefficient after dividing by $p^r$ is $1/|M|$. The projection of $M$ to helper records is $C$
by \eqref{stab:conditional}. For $m$ copies take $(x,c)$ uniform in $M^m$, $t\in F$, and replace
$t\ell(c)$ by $t\cdot\ell(c)$. In this form a zero shift leaves only diagonal words, as required
in Lemma~\ref{stab:physical}.

For each $i\in Q$ put
\[
  a_i(t,u)=|\langle u|A_i|u+t\rangle|,\qquad
  b_i(t)^2=\mathbb E_{u\in F}a_i(t,u)^2.
\]
We have $a_i\le1$ and $\sum_t b_i(t)^2\le1$ by the row norms of a contraction. Every $x_i$ is
uniform because of the common translation. Let $e$ be the dimension of the projection of $M$
onto the quantum coordinates, before taking copies.

\paragraph{At least two position variables and $q\ge3$.}
If $e\ge2$, two coordinate functionals on $M$ are independent. Any two proportional quantum
coordinates coincide, since both evaluate to one on $(\mathbf 1,0)$. Adjoin a third distinct
party to an independent pair. Its coordinate either coincides with one of the pair or is
independent of each separately. In the latter case the three variables are pairwise independent
also on $M^m$. Dropping all other factors in absolute value, Cauchy--Schwarz gives
\[
  |P_t(A)|\le \mathbb E\prod_{i=1}^3 a_i(t,x_i)
   \le \bigl(\mathbb E a_1(t,x_1)^2 a_2(t,x_2)^2\bigr)^{1/2} b_3(t)
   = b_1(t)b_2(t)b_3(t),
\]
renumbering the chosen parties. In the coincidence case renumber so $x_1=x_2$ and $x_3$ is
independent. Apply Cauchy--Schwarz to the first two factors and bound the mean of the third by
$b_3(t)$ to get the same conclusion. List the at most $\eta^{-2}$ shifts with $b_1(t)>\eta$.
Outside any space containing them the total is at most $\eta\sum_t b_2(t)b_3(t)\le\eta$.

\paragraph{One position variable.}
If $e=1$, then $M=\{(u\mathbf 1,c):u\in\mathbb F_p,\ c\in C\}$: subtract the common
translation from any lift of $c$. If $\ell$ vanishes on $C$, \eqref{stab:translation} gives the
pure quantum marginal with vector $p^{-1/2}\sum_u|u\mathbf 1\rangle$. This is nonproduct for
$q\ge2$, contrary to our assumption. Otherwise $y=\ell(c)$ is uniform in $F$ on $m$ copies.
Put $g_0(y)=\mathbb E[g(c)\mid\ell(c)=y]$. The common position is independent of $c$, so
\[
  |P_t(A)|\le |\widehat g_0(t)|\, b_1(t)b_2(t),\qquad
  \widehat g_0(t)=\mathbb E_{y\in F}\omega^{t\cdot y}g_0(y).
\]
Here we used Cauchy--Schwarz over the common position for two quantum parties and bounded the
other entries by one. Character orthogonality gives
$\sum_t|\widehat g_0(t)|^2=\mathbb E_y|g_0(y)|^2\le1$. List the at most $\eta^{-2}$ shifts with
$|\widehat g_0(t)|>\eta$ and use $\sum_t b_1(t)b_2(t)\le1$. This proves \eqref{stab:tail},
including for the opening example: its generators are $Z\otimes Z\otimes I$ and
$X\otimes X\otimes Z$. Conditioning on $y$ in this Fourier calculation leaves the players' information unchanged.

\paragraph{Two quantum parties.}
When $q=2$ we have $k=2$ and both $L_i$ are invertible. Consider $\beta$ in
\eqref{stab:conditional} before choosing the diagonal line. If it has rank zero, the conditional
quantum state does not vary with $c$. It is a pure stabilizer state on two systems since $k=2$,
and both one-party marginals are tracial since neither projection has a kernel. This is excluded.
If $\beta$ has rank one, choose $H=\ker\beta$. Its nonzero generator admits a lift with no helper
label: $Bv\in C^\perp=D_{\rm h}$ can be subtracted. In the translation form this gives a nonzero
constraint $d_1x_1+d_2x_2=0$ with $d_1+d_2=0$ and $d_1,d_2\ne0$. Thus $x_1=x_2$ and the
one-position argument applies.

It remains to handle rank two. In a basis $s_1,s_2$ of $S$, the two forms $\beta(s_j)$ send a
uniform record to a uniform pair, since they are independent. Over $m$ copies call that pair
$y\in F^2$ and set $g_1(y)=\mathbb E[g(c)\mid y]$. For $v=a s_1+b s_2$ with $(a,b)\in F^2$,
the first factor in \eqref{stab:group} is $|\widehat g_1(a,b)|$, with the normalized Fourier
transform on $F^2$. Its squared sum is at most one. List both vectors $a,b$ for every pair with
$|\widehat g_1(a,b)|>\eta$, at most $2\eta^{-2}$ vectors in total. In the full quantum grouping
all discarded terms together cost at most
\[
   \eta\sum_{v\in S^m} f_1(L_1 v)f_2(L_2 v)\le\eta
\]
by invertibility and \eqref{stab:l2}. This handles two independent Bell labels without giving
either quantum party a helper's record.

\subsection{Three projected generators}

For $k=2$ any line in $S$ gives a simultaneous translation. Suppose now that $k=3$.
Each $L_i$ has a one-dimensional kernel. If these lines span at most a plane, choose a plane
$H$ containing them; each $L_i H$ is a line and the preceding proof applies. We treat the
remaining case, in which the kernel lines span $S$.

Choose a nonzero alternating volume form $\Omega$ on $S$. For each $i\in Q$ define $u_i$ by
\[
   \Omega(u_i,v,v')=[L_i v,L_i v']\qquad(v,v'\in S).
\]
The map $u\mapsto\Omega(u,\cdot,\cdot)$ is an isomorphism to the alternating two-forms: it is
injective by extending any nonzero vector to a basis, and both dimensions are three. The form on
the right is nonzero by surjectivity and its radical is $\ker L_i$. Hence $u_i$ spans $\ker L_i$.
Isotropy gives $\sum_i u_i=0$. Consequently, \emph{deleting any one party still leaves a
spanning set of kernel vectors}. This remains true in characteristic two and with repeated
kernel lines.

For any three independent kernel vectors take them as a basis of $S$ and write a label on $m$
copies in this basis as $(a,b,c)\in F^3$. The corresponding three factors $f_i(L_i v)$ in
\eqref{stab:group} have the form $f(b,c),g(a,c),h(a,b)$, each of counting $\ell_2$ norm at
most one: the map from each complementary pair of coordinates to the local plane is invertible.
Then
\begin{align*}
 \sum_{a,b,c} f(b,c)g(a,c)h(a,b)
 &\le \sum_{b,c} f(b,c)
      \left(\sum_a g(a,c)^2\right)^{1/2}
      \left(\sum_a h(a,b)^2\right)^{1/2} \\
 &\le \|f\|_2\|g\|_2\|h\|_2\le1,
\end{align*}
by Cauchy--Schwarz first in $a$, then in $(b,c)$. In particular for any party $i$, the sum
of absolute grouped terms with $f_i(L_i v)\le\eta/2$ is at most $\eta/2$: use an independent
triple avoiding $i$, bounding every other factor by one.

Choose two parties $i,j$ with distinct kernel lines. For each of them list the two coordinate
vectors of every local Pauli label where its array exceeds $\eta/2$. By \eqref{stab:l2} this is
at most $16\eta^{-2}$ vectors altogether. The map $v\mapsto(L_i v,L_j v)$ on $S$ has zero
kernel, so it has a fixed linear left inverse. Applied copy by copy, this inverse expresses each
of the three coordinate vectors of $v$ as a linear combination of the four local coordinate
vectors. Thus if both local factors exceed $\eta/2$, every component of the full index lies in
any subspace containing the lists. We need not list pairs of heavy labels. All other terms cost
at most $\eta$ by the two deletion bounds, proving \eqref{stab:tail}.

This exhausts $k\le3$. If $r\le4$ and $k\ge4$, then $4\le k\le q\le r\le4$. All four parties
are quantum and $\dim V=4$, so the whole source is pure, with every one-party reduction tracial
(a weight-one stabilizer would contradict surjectivity and isotropy). This contradicts the
absence of a nonproduct pure marginal. Lemma~\ref{stab:physical} now proves the copy assertion
throughout Theorem~\ref{stab:main}.

\paragraph{Example.}
The four-qubit state of J.~A. Smolin
(\href{https://arxiv.org/abs/quant-ph/0001001v6}{\emph{A four-party unlockable bound-entangled
state}}, arXiv:quant-ph/0001001v6, Eq.~(2)) is the uniform mixture of two pairs in the same Bell
state. The two signs of $X\otimes X$ and $Z\otimes Z$ distinguish the four Bell states, so this
mixture is the normalized joint $+1$ projector for $X^{\otimes4},Z^{\otimes4}$. Each nonzero
label has full support. All proper marginals are tracial and the whole state has rank four.
Thus it is in the effectively approximable branch even though two collaborating parties could
jointly read a Bell label. The argument uses the projector structure of this particular mixture.

\subsection{Effective optimization with bounded copies}

We finish the proof of Theorem~\ref{stab:main} by making the finite search and its cost explicit.
Take $m$ equal to the cap in \eqref{stab:copies} for the allocated copy error; extra copies can
be ignored. Purify each player's operations and restrict private memory after each move to the
span reached from the $p^m$ input basis vectors by all local ket histories up to that move.
If one move has input and output wire dimensions $d_{\rm in},d_{\rm out}$, each old memory vector gives at most
$d_{\rm in}d_{\rm out}$ new ones by inserting an input basis ket and applying an output basis bra. The original
isometry therefore maps the old span tensored with the incoming wire into the new span tensored
with the outgoing wire, also on superpositions and inputs entangled with other parties.
Pad the memory dimension after each prefix to $p^m$ times the product of its incident wire
dimensions. These bounds are at most $p^m2^L$ and permit isometric extension on unused columns,
since the padded new dimension is $d_{\rm in}d_{\rm out}$ times the old one. The choices of memory coordinates are
made for all histories at once.

Let $w$ count the purified verifier qubits, $N\ge1$ bound the number of player and verifier
operations including the final test, and $D_{\rm sim}=2^{O_{p,r}(m+L+w)}$ bound every local matrix
dimension and the total Hilbert space dimension in the direct simulation. For numerical error
$0<\delta<1$ take $u=\delta/(100(N+m+1))$. Guess complex dyadic matrices $\widetilde J$ for the player
isometries and require
\[
  \|\widetilde J^*\widetilde J-I\|_{\mathrm F}\le u,
\]
where the norm is Frobenius. This test on squared norms is exact. A mesh with complex entry
error at most $u/(10D_{\rm sim}^2)$ and entries in the square $[-2,2]+i[-2,2]$ suffices. Rounding an
isometry then gives Frobenius error at most $u/(10D_{\rm sim})$, and expanding the Gram matrix shows
that the test passes. Conversely each passing matrix has singular values in
$[\sqrt{1-u},\sqrt{1+u}]$ and is within operator norm $u$ of an exact isometry by its singular
value decomposition.

Approximate each verifier operation to operator norm $u$ and each source copy to trace norm $u$,
using the stated gate access and the fixed algebraic source. One may use a final computational
basis test after the verifier's purification. To see the error bound directly, each approximate
isometry acting by $Y\mapsto \widetilde J Y\widetilde J^*$ has trace-norm operator bound $(1+u)^2$, also with untouched
registers, and differs from the corresponding exact map by at most $2u+u^2$ in that norm.
Tensoring on an approximate source copy has bound $1+u$ and costs at most $u$ in difference.
Telescoping from the exact evolution therefore costs at most
$(1+u)^{2N+m}-1<\delta$ in acceptance. This applies both to rounded honest choices and to
replacing guessed matrices by genuine isometries. To certify approximate isometry,
the algorithm checks only the Gram residual.

The dyadics need $O(1+\log D_{\rm sim}+\log(1/u))$ bits per entry. Exact additions and products through
the sequence of density-matrix updates have polynomial bit cost per scalar operation in
$N+m+\log D_{\rm sim}+\log(1/\delta)$: denominators are powers of two whose exponents add along the
sequence, and each matrix sum adds at most $O(1+\log D_{\rm sim})$ guard bits. Thus for polynomial-time
verifiers on input length $n$ the nondeterministic simulation takes
\[
   \exp\!\left(O_{p,r}\bigl(m+L+w+\log(1/\delta)\bigr)\right)\operatorname{poly}(n)
\]
time. Taking the copy error and $\delta$ each less than a quarter of the promise gap permits a
midpoint test. For polynomial $L,w$ and inverse-polynomial gap this is at most nondeterministic
doubly exponential time. For arbitrary requested precision, enumerating the finite meshes and
taking the maximum gives an effective approximation with error at most the sum of the two
allocated errors. In particular every language in this branch is decidable, so the class cannot
equal $\mathrm{RE}$. This completes the proof.
\section{Removing the rank restriction}\label{quotient:section}

The preceding argument makes all but a bounded number of copies classical in one step.
At higher rank one step may only remove a generator. Expanding the matrices on the retained
copies at every step would exponentiate the bound repeatedly. Instead we follow individual
values of a quotient label until the remaining subgroup is classical. One span, formed
\emph{after} all the choices, suffices for the physical reduction.

\begin{theorem}[Arbitrary stabilizer rank]\label{quotient:main}
Fix a prime $p$, a finite number $r$ of separated provers, and a normalized projector $\rho$
onto a nonzero joint eigenspace of commuting Pauli operators, with one $p$-dimensional system
per prover. Allow arbitrary finite powers of $\rho$ and no other shared resource. In the
fixed public schedule model with polynomial total quantum traffic and inverse-polynomial gap,
the proof class equals $\mathrm{RE}$ if and only if some marginal of $\rho$, possibly the whole
state, is pure and not fully product.

If every pure marginal is fully product, the value is effectively approximable and
$\mathcal C(\rho)\subseteq\mathsf{N2EXP}$. For $0<\varepsilon<1$ and $L$ qubits of total
traffic, a strategy within $\varepsilon$ of the supremum exists using at most
$\operatorname{poly}_{p,r}(2^L/\varepsilon)$ copies. The degree of the polynomial is
independent of the copy supply and the verifier.
\end{theorem}

The marginal test and the $\mathrm{RE}$ implication in the proof of Theorem~\ref{stab:main}
used no bound on the rank: the rank of the marginal on $I$ is $p^{|I|-\dim V_I}$, and a pure
marginal factors off. Thus Theorem~\ref{core:pure} and Corollary~\ref{core:herald} give the lower
bound, and enumeration of finite strategies gives containment in $\mathrm{RE}$. We prove the
other implication. The smaller bound \eqref{stab:copies} still applies in all the families of
Theorem~\ref{stab:main}; the argument here trades that bound for generality.

\paragraph{Scope of the criterion.}
We restrict the source and allow arbitrary local operations. In contrast, Itay Shalit,
\href{https://arxiv.org/abs/2410.12030v3}{\emph{Clifford Strategies in Interactive Protocols
are Classically Simulatable}}, arXiv:2410.12030v3, Sec.~1.2, allows arbitrary shared qubit states
and restricts the provers' operations in a classical interaction. Nor does computability of the
value say that the source is separable. Guoming Wang and Mingsheng Ying,
\href{https://arxiv.org/abs/quant-ph/0703033v3}{\emph{Multipartite unlockable bound entanglement
in the stabilizer formalism}}, arXiv:quant-ph/0703033v3, Theorem~1, give conditions under which
joint operations by groups of parties unlock entanglement from stabilizer projectors. Our
provers cannot perform those joint operations for free.

The projector hypothesis also matters for two qubits. A mixed two-qubit stabilizer projector
has at most one independent generator, so it is diagonal in a product of local eigenbases.
By contrast, a mixture of the two Bell vectors
$(|00\rangle\pm|11\rangle)/\sqrt{2}$ with unequal positive weights has no nonproduct pure
marginal, yet its two matched computational sectors have a nonzero cross term. It is not a
normalized projector: its two nonzero eigenvalues are unequal. Thus the pure-marginal test
here does not replace the coherent-sector test for general bipartite sources.

\subsection{Passing to smaller stabilizers}

Keep the notation of Section~\ref{stab:section}. For $V'\le V$ write
\[
   \rho_{V'}=p^{-r}\sum_{v\in V'}G(v),
\]
using the \emph{same} signed words as in \eqref{stab:expansion}. This is the normalized
projector for the restricted representation.

\begin{lemma}\label{quotient:subgroups}
If $\rho$ has no nonproduct pure marginal, neither does $\rho_{V'}$.
\end{lemma}

\begin{proof}
If the marginal of $\rho_{V'}$ on $I$ is pure, then $\dim V'_I=|I|$. The isotropic space
$V_I$ contains $V'_I$ and has dimension at most $|I|$. Hence they coincide, and so do the
marginals, including their signs.
\end{proof}

In a reduction step use $V$ for the \emph{current} full label space and $\rho$ for its source.
After each step we can undo any local basis changes to identify the chosen subgroup inside its
parent. By Lemma~\ref{quotient:subgroups} every
pure marginal of the current source remains fully product. As in \eqref{stab:conditional}, the quantum parties $Q$ have surjective maps
$L_i:S\to\mathbb F_p^2$ from $S=\pi_Q V$, and the other parties have a uniform joint classical
record $c\in C$ in suitable local bases. Each helper receives only its own coordinate. That
coordinate may determine the whole record, as for a sole helper; we never assume joint access.
Write $q=|Q|$ and $k=\dim S\le q$. If $q=0$ the source is diagonal and the reduction stops.
Otherwise the conditional quantum density is
\begin{equation}\label{quotient:conditional}
   p^{-q}\sum_{v\in S}\omega^{\beta(v)(c)}\widetilde W(v),
   \qquad \beta:S\longrightarrow C^*.
\end{equation}
Here $\widetilde W(v)=\alpha(v)W(v)$ is the signed representation at $c=0$ in
\eqref{stab:conditional}. In particular $\widetilde W(v+u)=\widetilde W(v)\widetilde W(u)$;
this multiplication rule need not hold for the unsigned words.

\subsection{A quotient with strict dimension inequalities}

For $A\le S$ define
\[
  \Delta(A)=2\dim A-\sum_{i\in Q}\dim L_i A-\dim\beta(A).
\]
We have $\Delta(0)=0$ and
\begin{equation}\label{quotient:negative}
   \Delta(S)=2k-2q-\dim\beta(S)<0.
\end{equation}
Indeed, equality would require $k=q$ and $\beta=0$. Then \eqref{quotient:conditional} is
independent of $c$ and is pure. It is not fully product: a nonzero label supported on one quantum
party would have to be orthogonal to that party's entire plane by isotropy, so every one-party
reduction is tracial. This contradicts our assumption.

Choose $U$ inclusion-maximal among the subspaces maximizing $\Delta$. By
\eqref{quotient:negative} it is proper. Put $Y=S/U$, $d=\dim Y\ge1$, and let
\[
  \overline L_i:Y\longrightarrow\mathbb F_p^2/L_i U,
  \qquad \overline\beta:Y\longrightarrow C^*/\beta(U)
\]
be the induced maps. For each nonzero $A\le Y$, its inverse image $A'$ strictly contains $U$.
Thus $\Delta(A')<\Delta(U)$, since equality would violate inclusion-maximality. Subtraction gives
\begin{equation}\label{quotient:strict}
   2\dim A < \sum_{i\in Q}\dim\overline L_i A +\dim\overline\beta(A).
\end{equation}
Since the difference is an integer and $\dim A\le d$, we may replace $2$ by $\nu=2+1/d$ and
$<$ by $\le$. We will use a counting inequality with this $\nu$ on every power of $Y$.

\begin{lemma}[Finite counting inequality]\label{quotient:hbl}
Let $\phi_j:Y\to Y_j$ be linear maps of finite $\mathbb F_p$-spaces and $\nu>2$. Suppose
$\nu\dim A\le\sum_j\dim\phi_j A$ for every $A\le Y$. Use counting measure in the norms.
For nonnegative arrays $f_j$ on $Y_j^m$ and maps acting copy by copy,
\begin{equation}\label{quotient:counting}
  \sum_{t\in Y^m}\prod_j f_j(\phi_j t)\le\prod_j\|f_j\|_\nu.
\end{equation}
If $\|f_j\|_2\le1$ for every $j$, the sum is at most one. The part on which a specified factor
is at most $\lambda$, $0<\lambda\le1$, is at most $\lambda^{1-2/\nu}$.
\end{lemma}

This is a special case of Michael Christ,
\href{https://arxiv.org/abs/1307.8442v1}{\emph{The Optimal Constants in
H\"older--Brascamp--Lieb Inequalities for Discrete Abelian Groups}}, arXiv:1307.8442v1,
Definitions~1.1--1.3 and Theorem~1.1. For one copy these are finite abelian groups, group
homomorphisms and exponents $1/\nu\in[0,1]$. Every additive subgroup is an $\mathbb F_p$-subspace.
The subgroup ratio $|A|\prod_j|\phi_j A|^{-1/\nu}$ is therefore at most one, with equality at
zero. We include a proof of the needed case.

\begin{proof}
For a random variable $Z$ on $Y$ let $H$ denote Shannon entropy and put
\[
   J(Z)=H(Z)-\nu^{-1}\sum_j H(\phi_j Z).
\]
By continuity on a finite probability simplex, choose a maximizing law, breaking ties by largest
$H(Z)$. Let $Z'$ be an independent copy and put $Z_+=Z+Z'$. Since $(Z,Z')\mapsto(Z_+,Z)$ is
bijective, $2H(Z)=H(Z_+)+H(Z\mid Z_+)$. Applying the same identity in each image gives
\[
   2H(\phi_j Z)=H(\phi_j Z_+)+H(\phi_j Z\mid\phi_j Z_+)
               \ge H(\phi_j Z_+)+H(\phi_j Z\mid Z_+).
\]
Consequently $2J(Z)\le J(Z_+)+\mathbb E_y J(Z\mid Z_+=y)\le2J(Z)$, where the last expectation
uses the conditional laws weighted by $\Pr[Z_+=y]$. Thus $Z_+$ is a maximizer too. The tie break
forces equality in $H(Z_+)\ge H(Z_+\mid Z')=H(Z)$, so $Z_+$ is independent of $Z'$. All translates
of the law of $Z$ by points of its support agree. The law is invariant under the subgroup
generated by support differences and is supported on a single coset of that subgroup. Hence it
is uniform on the coset. For the corresponding subspace $A$ the maximum is
$(\dim A-\nu^{-1}\sum_j\dim\phi_j A)\log p\le0$.

For $m=1$, if the product sum is $M>0$, give $t$ probability $\prod_j f_j(\phi_j t)/M$ and
let $Z$ have this law. Then
\[
  \log M=H(Z)+\sum_j\mathbb E\log f_j(\phi_j Z)
     \le \nu^{-1}\sum_j\left(H(\phi_j Z)+\mathbb E\log f_j(\phi_j Z)^\nu\right)
     \le\sum_j\log\|f_j\|_\nu.
\]
For the last inequality apply Jensen's inequality to the logarithm of $f_j(y)^\nu$ divided by
the probability of $y$ under $\phi_j Z$, on the support of that law. Zero product sums need no
argument. For the induction on $m$, fix the first $m-1$ coordinates of $t$ and sum in the last
one using the one-copy inequality. The resulting factors are slice $\ell_\nu$ norms. Apply the
inductive inequality to them; their $\ell_\nu$ norms are the original full norms. Finally
$\|f_j\|_\nu\le\|f_j\|_2$, and restricting one array to its entries at most $\lambda$ gives
$\nu$th power sum at most $\lambda^{\nu-2}\|f_j\|_2^2$.
\end{proof}

\subsection{Grouping by the quotient label}

The maps in \eqref{quotient:strict} are not in general projections onto complete local Pauli
planes. We next construct arrays for the actual quotient maps, with a common probability law for
all quotient labels. Partition $Q$ into $Q_0,Q_1,Q_2$ according as $\dim L_i U$ is $0,1,2$.
For $i\in Q_1$ rotate $L_i U$ to the phase axis, transporting the signed representation with it.
Identify $\overline L_i$ there with the shift coordinate. For $i\in Q_2$ the quotient map is zero.

Use $m$ copies and write $F=\mathbb F_p^m$ as before. For a tuple of local contractions $A_i$
group the expansion of $P(A)=\operatorname{Tr}(\rho^{\otimes m}\bigotimes_i A_i)$ by
$t\in Y^m$, writing $P_t(A)$ for the resulting summand. Fix a linear section $v:Y\to S$ and
apply it copy by copy. For $u\in S^m$ and $c\in C^m$ write
$\langle\beta(u),c\rangle=\sum_{l=1}^m\beta(u^l)(c^l)$, and use tensor products for the
signed operators. Let $C_1\le C$ be the common annihilator of $\beta(U)$ and choose a complement
$C_0$. Thus $c=c_0+c_1$ with independent uniform $c_0\in C_0^m$ and $c_1\in C_1^m$.
The sum over $u\in U^m$
in the coset $v(t)+U^m$ gives the density
\begin{equation}\label{quotient:conditional-u}
   \sigma(c_0)=p^{-qm}\sum_{u\in U^m}
          \omega^{\langle\beta(u),c_0\rangle}\widetilde W(u).
\end{equation}
This is a normalized projector: the character-twisted words form a representation, their average
is a projector, and only the identity contributes to its trace. The coefficient $p^{-qm}$ is
exactly the one in the original conditional density, independent of the coset size.
In particular $U=0$ gives the maximally mixed density.

For the record $c[j]$ held by helper $j$ put
$g(c)=\prod_{j\notin Q}\langle c[j]|A_j|c[j]\rangle$, and put
$A_Q=\bigotimes_{i\in Q}A_i$. By the signed multiplication law,
\begin{equation}\label{quotient:coset}
 P_t(A)=\mathbb E_{c_0,c_1} g(c_0+c_1)
   \omega^{\langle\beta(v(t)),c_0+c_1\rangle}
   \operatorname{Tr}\bigl(A_Q\widetilde W(v(t))\sigma(c_0)\bigr).
\end{equation}
Average over $c_1$ \emph{before} taking absolute values. Restriction identifies
$C^*/\beta(U)$ with $C_1^*$, since its kernel on $C^*$ is the double annihilator $\beta(U)$.
The lift phase on $c_1$ thus uses just $\overline\beta t$. Define
\[
  f_*(y;c_0)=\left|\mathbb E_{c_1}g(c_0+c_1)\omega^{\langle y,c_1\rangle}\right|
       \qquad (y\in(C_1^*)^m).
\]
For every $c_0$ this array has squared sum at most one by Parseval and $|g|\le1$.
The computation does not require any helper to evaluate $g$.

At $Q_0$ the density \eqref{quotient:conditional-u} factors off independent maximally mixed
registers. Their trace factors have magnitudes
$f_i(\overline L_i t)$ as in \eqref{stab:l2}. At $Q_1$ the density is diagonal in the
computational positions $x=(x_i)_{i\in Q_1}$. Given $c_0$, take the trace of each diagonal block
as its probability, and normalize each block of positive mass to a density on $Q_2$. The lift
translates $x_i$ by $\overline L_i t$, up to phase. Its local factor in the trace has magnitude
\[
   f_i(s;x_i)=|\langle x_i|A_i|x_i+s\rangle|,\qquad s=\overline L_i t.
\]
For each $x_i$ this row has squared sum at most one. The remaining trace on $Q_2$ has modulus
at most one by trace and operator norm duality, even if its conditional density is entangled.
We have proved
\begin{equation}\label{quotient:majorant}
 |P_t(A)|\le \mathbb E_{c_0,x}
   f_*(\overline\beta t;c_0)
   \prod_{i\in Q_0} f_i(\overline L_i t)
   \prod_{i\in Q_1} f_i(\overline L_i t;x_i).
\end{equation}
The joint law in the expectation does not depend on $t$. At each fixed $(c_0,x)$,
Lemma~\ref{quotient:hbl} applies to the product by \eqref{quotient:strict}, with the zero maps
on $Q_2$ omitted. Equivalently give them the value one on their singleton targets. The exponent
for a light factor is
\begin{equation}\label{quotient:exponent}
   \gamma=1-2/\nu=1/(2d+1).
\end{equation}

We also need the \emph{unconditional} law of $x$. Identify the following subspace with its
phase labels on $Q_1$:
\[
  D_1=\{u\in U:L_i u=0\text{ for every }i\in Q\setminus Q_1,\ \beta(u)=0\}.
\]
This identification is injective since the labels in $S$ consist just of the quantum coordinates.
Write $\mathcal X=D_1^\perp\le\mathbb F_p^{Q_1}$ for ordinary dot-product orthogonality. Then $x$
is uniform on a translate of $\mathcal X^m$. Indeed, tracing out $Q_0,Q_2$ and averaging $c_0$
in \eqref{quotient:conditional-u} kills every term except those indexed by $D_1^m$:
$\beta(u)$ already vanishes on $C_1$ for $u\in U$. The surviving purely diagonal words have
scalar phases forming a character. Their sum at $x$, divided by $p^{m|Q_1|}$, is constant
$|D_1|^m/p^{m|Q_1|}$ on the corresponding affine solution set and zero elsewhere. Finally put
\[
   \mathcal T=\{(\overline L_i t)_{i\in Q_1}:t\in Y\}.
\]
Commuting a lift with each word of $D_1$ says exactly that $\mathcal T\subseteq\mathcal X$.
Neither uniformity on this affine set conditional on $c_0$ nor independence of all its coordinates
is asserted.

\subsection{Choosing one direction to remove}

For a linear map $R$ on $Y$ choose a basis of its image. On $m$ copies each value $Rt$
has $\dim R(Y)$ coordinate vectors in $F$. We list only the individual values needed below.

\begin{lemma}\label{quotient:list}
There is a nonzero linear map $R$ depending only on the current source, with the following
property. For every $m$, tuple of contractions and $0<\delta\le1$, there is a list
$\mathcal B\subseteq R(Y)^m$ using at most $P_r(1/\delta)$ coordinate vectors in total, where
\begin{equation}\label{quotient:polynomial}
   P_r(y)=(r+2)y^{4r+2}+4y^2(2ry)^{4r(2r+1)}\qquad(y\ge1),
\end{equation}
such that
\begin{equation}\label{quotient:tail}
   \sum_{t:\,Rt\notin\mathcal B}|P_t(A_1,\ldots,A_r)|\le\delta.
\end{equation}
The same list works after arbitrary local Pauli conjugations of the contractions at the
current quantum parties, keeping the helpers' contractions fixed.
\end{lemma}

\begin{proof}
We distinguish three cases. The choice of maps and of coordinates in each case is made before
examining the strategy.

\paragraph{A party where $U$ has zero image.}
If $Q_0\ne\varnothing$, choose $i\in Q_0$ and $R=\overline L_i$. It is onto the full plane.
With $\lambda=\delta^{2d+1}$, list every two-coordinate label at which $f_i>\lambda$.
This uses at most $2\lambda^{-2}$ vectors. Every discarded term in
\eqref{quotient:tail} has $f_i\le\lambda$. By \eqref{quotient:majorant} and the light-factor
bound at each $(c_0,x)$ the sum costs at most $\lambda^\gamma=\delta$.

\paragraph{An extra independent position.}
Suppose $Q_0=\varnothing$ and $\mathcal T\subsetneq\mathcal X$. In this case the map
$Y\to\mathcal T$ is injective. On its kernel $\mathcal N$ every $\overline L_i$ vanishes, since the maps
on $Q_2$ are already zero. If $\mathcal N\ne0$, \eqref{quotient:strict} would imply
$2\dim \mathcal N<\dim\overline\beta(\mathcal N)\le\dim \mathcal N$. Thus $\dim\mathcal T=d$. Choose a set $J\subset Q_1$
of $d$ coordinates giving a basis of $\mathcal T^*$. In particular their shifts determine
\emph{the entire quotient label} $t$, also on every power.

The coordinate forms in $J$ remain independent on $\mathcal X$. Extend them by one coordinate
$i\in Q_1\setminus J$ independent of them there, possible since the coordinate forms span
$\mathcal X^*$. Projection of the uniform law on a translate of $\mathcal X^m$ onto these
coordinates is uniform by equal fiber sizes. Hence $x_i$ is uniform in $F$ and independent of
$x_J$. Take $R=\overline L_i$, a nonzero shift map since $L_i$ is onto the plane.

Choose
\[
  \lambda=\left(\frac{\delta}{2d}\right)^{2d+1},\qquad
  \mu=\frac{\delta}{2}\lambda^{2d}.
\]
At each fixed $(c_0,x)$ the terms of the majorant having
$f_j(\overline L_j t;x_j)\le\lambda$ for any $j\in J$ cost at most
$d\lambda^\gamma=\delta/2$ in total. Every other term belongs to
\[
  \mathcal H(x_J)=\{t\in Y^m:f_j(\overline L_j t;x_j)>\lambda\text{ for all }j\in J\}.
\]
Each row has at most $\lambda^{-2}$ such shifts and the $J$ shifts determine $t$, so
$|\mathcal H(x_J)|\le\lambda^{-2d}$. Crucially this set uses only $x_J$.

For $s\in F$ put $g_i(s)=\mathbb E_{u\in F} f_i(s;u)$ with $u$ uniform. Jensen's inequality
and the row bound give $\sum_s g_i(s)^2\le1$. List all $s$ with $g_i(s)>\mu$, at most
$\mu^{-2}$ vectors. In the remaining part of \eqref{quotient:majorant} bound every factor other
than $i$ by one. Only now average, conditioning on $x_J$ alone. The cost is at most
\begin{align*}
  \mathbb E_{x_J}\sum_{\substack{t\in\mathcal H(x_J)\\ Rt\notin\mathcal B}}
          \mathbb E\bigl[f_i(Rt;x_i)\mid x_J\bigr]
   &=\mathbb E_{x_J}\sum_{\substack{t\in\mathcal H(x_J)\\ Rt\notin\mathcal B}}g_i(Rt)\\
   &\le\lambda^{-2d}\mu=\delta/2.
\end{align*}
This conditioning order allows $c_0$ to predict $x_i$ once $x_J$ is given.

\paragraph{All positions are shifts.}
Suppose $Q_0=\varnothing$ and $\mathcal T=\mathcal X$. Put $q_1=|Q_1|$. Since
$\dim D_1=q_1-\dim\mathcal T$, its local images have total dimension at most $q_1$, and
$\beta(D_1)=0$, we have
\begin{align*}
   \Delta(D_1)&\ge q_1-2\dim\mathcal T\ge q_1-2d,\\
   \Delta(U)&=2(k-d)-q_1-2(q-q_1)-\dim\beta(U)\\
             &=q_1-2d-2(q-k)-\dim\beta(U)\le q_1-2d.
\end{align*}
But $\Delta(D_1)\le\Delta(U)$ by maximality of the value at $U$. Thus $k=q$ and $\beta(U)=0$.
By \eqref{quotient:negative}, $\beta\ne0$. Now $C_1=C$, $C_0=0$, so the helper Fourier array
$f_*$ does not depend on a conditioning variable. Take $R=\overline\beta\ne0$.
With $\lambda=\delta^{2d+1}$ list each attainable label where
$f_*>\lambda$. There are at most $d\lambda^{-2}$ vectors. The same light-factor estimate as
in the first case gives cost at most $\delta$.

In the middle case the list size is at most
$4\delta^{-2}(2d/\delta)^{4d(2d+1)}$. Together with the two global estimates and $1\le d\le r$
this proves \eqref{quotient:polynomial} and \eqref{quotient:tail}.

In the first case Pauli conjugation changes each Pauli coefficient only by a phase.
In the second case it preserves the averages $g_i(s)$: it translates the row index uniformly
and adds phases to entries. The pivot sets $\mathcal H(x_J)$ can change, but the bound
applies anew to the conjugated contractions, with the very same list of exceptional shifts.
In the third case the list uses only the unchanged helper array. This proves the simultaneous
assertion. The local changes of Pauli basis used above are Clifford operations, so it holds
also in the original local coordinates.
\end{proof}

\paragraph{Why the unconditional law matters.}
For example, take the three commuting generators
$Z_1 Z_2^{-1} Z_4$, $Z_2 Z_3^{-1}$ and $X_1 X_2 X_3$ with eigenvalue one. Party four is the
helper. The projected diagonal plane $U$ has defect zero: its three local images are lines and
$\beta(U)$ has dimension one. Every line in $S$ touches at least two parties, and every other
plane contains both a shift and a nonzero diagonal word supported on at least two parties.
Its local dimensions therefore sum to at least five. The full space has defect $-1$, so $U$
is an inclusion-maximal maximizer. The positions satisfy $x_2=x_3$ and $x_1=x_2-c$ with
$x_2,c$ independent uniform, and the shifts are common translations. For $J=\{2\}$ the extra
coordinate $x_1$ is independent of $x_J$ but is fixed by $x_J$ together with $c$. Averaging the
row at party one while holding both fixed would give the wrong estimate.

\subsection{A tree of individual values}

Write $V_0=V$ for the original signed label space, identifying each subgroup by its labels.
Fix a chain
\[
  V_0\supsetneq V_1\supsetneq\cdots\supsetneq V_b
\]
as follows. At stage $j$ let $Q^{(j)}$ denote the current set of quantum parties, and take
the map of Lemma~\ref{quotient:list} for $V_j$. Set
\[
 \phi_j:V_j\xrightarrow{\pi_{Q^{(j)}}} S \longrightarrow Y
             \xrightarrow{R} R(Y),\qquad V_{j+1}=\ker\phi_j .
\]
The middle arrow is the quotient map for this stage. All three maps are onto their displayed
targets, and $R$ is nonzero. By Lemma~\ref{quotient:subgroups} we may repeat until $V_b$ has
only locally commuting projections, so $b\le\dim V\le r$. Undo any local basis changes when
identifying subgroups. Importantly,
\begin{equation}\label{quotient:helpers}
       \ker(\pi_{Q^{(j)}}|_{V_j})\subseteq V_b .
\end{equation}
Indeed each such word survives the current step, and at every later step its projection to
the then quantum parties is still zero, since the set of those parties can only shrink.

For $F=\mathbb F_p^m$, identify $V_j^m$ with $V_j\otimes F$; all tensor products of label
spaces below are over $\mathbb F_p$. Write $G_m(v)$ for the tensor of the original signed
words. For a subspace $\mathcal V\le V^m$ and a product of local contractions $A$ put
\[
    f(\mathcal V,A)=p^{-rm}\sum_{v\in \mathcal V}\operatorname{Tr}\bigl(A G_m(v)\bigr).
\]
This is an expectation against a normalized stabilizer projector, with the same denominator
for every $\mathcal V$. Use the same summation formula for the contribution of any subset of $\mathcal V$.
In particular the contribution at $y=(\phi_j\otimes I)v$ on $V_j^m$ is a sum of the $P_t(A)$
of the current stage with $Rt=y$. By the triangle inequality the sum of the absolute values
of the unlisted contributions is at most $\delta$ in Lemma~\ref{quotient:list}.

Starting with one product $A$, at a node of depth $j<b$ take that list for the node's product.
For each listed value $y$ take one child, with product $A G_m(v_y)$, where $v_y$ lifts $y$
by a fixed linear section of $\phi_j$ applied copy by copy. The scalar in the Pauli word can
be included in one factor. By the signed multiplication rule the child's full expectation
$f(V_{j+1}^m,A G_m(v_y))$ equals the parent's contribution at $y$. The recursion therefore
passes only the new product of local contractions to the next stage.

For error $0<\xi<1$ bound the numbers of nodes by $N_j$, using
\begin{equation}\label{quotient:recurrence}
 N_0=1,\qquad \delta_j=\frac{\xi}{2(b+1)N_j},\qquad
 N_{j+1}=N_j\left\lceil P_r(1/\delta_j)\right\rceil\quad(0\le j<b).
\end{equation}
Use $\delta_j$ at depth $j$. Both the number of children and the number of listed coordinate
vectors at a node are bounded by $\lceil P_r(1/\delta_j)\rceil$. The sum of terminal
expectations therefore differs from $f(V^m,A)$ by at most $\sum_{j<b} N_j\delta_j\le\xi/2$.
The total number of coordinate vectors is at most $\sum_{j=1}^b N_j$, a polynomial bound in
$1/\xi$ since the depth is fixed.

\paragraph{Restricting the entire tree.}
Let $E\le F$ be any subspace containing all listed coordinate vectors, and put
\[
     \mathcal V_j=V_j\otimes E+V_b\otimes F .
\]
We claim that the same terminal sum approximates $f(\mathcal V_0,A)$ to within $\xi/2$. First,
every listed lift belongs to $V_j\otimes E$, and $\mathcal V_j\cap V_{j+1}^m=\mathcal V_{j+1}$ by splitting
$F$ along any complement of $E$. Thus each listed contribution within $\mathcal V_j$ is exactly the
child's value on $\mathcal V_{j+1}$, with the same product as before.

Second, the discarded contributions still have summed absolute value at most $\delta_j$.
To see this, project $V_j^m$ onto the current quantum parties by $\pi$. By
\eqref{quotient:helpers} its kernel is contained in $\mathcal V_j$, so membership of $v$ in $\mathcal V_j$
is equivalent to $\pi v\in\pi \mathcal V_j$. Average conjugations of the product by Paulis on these
parties alone, with labels uniform in the symplectic annihilator of $\pi \mathcal V_j$. For each
$v\in V_j^m$ this inserts into its trace term the factor
\[
       \mathbb E_{a\in(\pi \mathcal V_j)^\perp}\omega^{[a,\pi v]}
                    ={\bf 1}_{\{\pi v\in\pi \mathcal V_j\}},
\]
by character orthogonality and nondegeneracy of the ambient alternating form. This identity
holds within every fiber, including unlisted ones whose coordinates happen to lie in $E$.
For each conjugation the very same list controls the tail by Lemma~\ref{quotient:list};
take absolute values and use the triangle inequality for the average. We did not conjugate
the helpers, which might change the support of their record law. At the bottom $\mathcal V_b=V_b^m$,
so the terminal values coincide. In conclusion
\begin{equation}\label{quotient:both}
     |f(V^m,A)-f(\mathcal V_0,A)|\le\xi .
\end{equation}

\subsection{One physical restriction for the interaction}

\begin{lemma}\label{quotient:rotate}
For $M$ products of local contractions on $m$ copies, there is a single local change of input
and a supply of at most $1+2M\sum_{j=1}^b N_j$ original copies, supplemented by copies of the
diagonal-in-product-bases source $\rho_{V_b}$, that reproduces all $M$ expectations to within
$\xi$ each.
\end{lemma}
\begin{proof}
Span the lists of all the trees. Pad by two unused copies and extend the span by zeros.
By the orthogonal enlargement in Lemma~\ref{stab:physical} this lies in a subspace
$\widetilde E\le\mathbb F_p^{m+2}$ taken by a common orthogonal map $O$ to the first $m_{\rm keep}$
coordinates, where $m_{\rm keep}\le1+2M\sum_{j=1}^b N_j$. Restrict the padded label space to
\[
     V\otimes\widetilde E+V_b\otimes\mathbb F_p^{m+2}.
\]
With identities on both padding copies, only labels zero there contribute to the trace.
Their restrictions to the old coordinates form exactly $V\otimes E+V_b\otimes F$ for
$E=\{x\in F:(x,0,0)\in\widetilde E\}$, as is seen by choosing a complement of $V_b$ in $V$.
Since $E$ contains every original list, \eqref{quotient:both} applies to each product.

The local permutations $|x\rangle\mapsto|Ox\rangle$ send both shift and phase coordinates
through $O$, since $O^{-\mathsf T}=O$. As in Lemma~\ref{stab:physical}, on the full signed
group the transported representation differs from the original one at matching labels by a
character. One product Pauli corrects it, including in characteristic two, and the very same
correction works on the subgroup. The restricted density becomes
$\rho^{\otimes m_{\rm keep}}\otimes\rho_{V_b}^{\otimes(m+2-m_{\rm keep})}$. Apply the inverse local operations and
ignore the old padding positions to obtain the tested input. One choice works for all histories.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{quotient:main}]
Take any strategy within $\varepsilon/2$ of the supremum. Expand the score as in
Lemma~\ref{stab:physical} into at most $M=4^L$ products, with coefficients of modulus at most
one. Use Lemma~\ref{quotient:rotate} with $\xi=\varepsilon/(2M)$ for this entire collection.
The score drops by at most $\varepsilon/2$. The supplementary copies are diagonal in product
bases. Fix one whole tuple of basis labels scoring at least the average, before any questions,
and prepare its local parts privately. Only the $m_{\rm keep}$ original copies are needed. The argument
also covers $b=0$, when the source itself is diagonal. By \eqref{quotient:recurrence} this is
the claimed polynomial in $2^L/\varepsilon$.

The finite search of Section~\ref{stab:section} uses only the resulting copy cap. With
polynomial traffic and inverse-polynomial gap the cap is at most singly exponential, so the
dense nondeterministic simulation, including verifier workspace, takes at most doubly
exponential time. Enumeration gives effective approximation at any requested positive
accuracy. In particular every language here is decidable, which excludes $\mathsf{RE}$ as
the whole class.
\end{proof}
\section{Three provers with several qudits each}\label{blocks:section}

Splitting a prover into several separated provers would forbid joint operations on its qudits.
It would also suggest the wrong test for a pure resource. An EPR pair tensored with a maximally
mixed qudit at each end need not give a pure marginal on any set of whole provers. We will look
instead for a pure \emph{factor} inside the local blocks. In the absence of such a factor we can
pass to a separable subgroup state in one step, without the recursion of
Section~\ref{quotient:section}.

Fix three separated provers and a prime $p$. Prover $i$ receives $r_i\ge 0$ qudits of dimension
$p$ per copy, with all $r_i$ fixed. The source $\rho$ is the normalized projector onto a nonzero
joint eigenspace of commuting Pauli operators. Each prover can act jointly on its entire share
of all copies. A local Clifford is a unitary on one prover's block taking Pauli words to Pauli
words up to phases. The two factors we test for have vectors
\[
  |\mathrm{EPR}_p\rangle=p^{-1/2}\sum_{x\in\mathbb F_p}|x,x\rangle,
  \qquad
  |\mathrm{GHZ}_p\rangle=p^{-1/2}\sum_{x\in\mathbb F_p}|x,x,x\rangle,
\]
on one qudit at each participating prover. For pure states the tripartite decompositions of
Bravyi, Fattal and Gottesman (see Section~\ref{stab:section}) and Looi and Griffiths~\cite[Sec.~IV]{lg}
give a full tensor decomposition into local states and factors of these types for qubits and,
respectively, prime or squarefree qudit dimension. Here the projector can have arbitrary rank;
we need to control the interaction even when the remaining mixed state is entangled.

\paragraph{Initial classical questions.}
For the copy bound we allow a separate initial round of classical prompts, drawn jointly by the
verifier independently of the source, before receiving any replies. The verifier may retain a
state correlated with the tuple. Designate any one prover in advance. In this section $Q_{\rm menu}\ge1$
bounds the number of distinct initial prompts to that prover on the given input, counting its
\emph{entire} freely supplied classical information, including any public random announcement.
The other two menus can be arbitrary finite sets. The schedule is fixed independently of
the tuple. Let $L_{\rm post}$ count all subsequent traffic in both directions, including answers
and all later questions. Without this exemption take $Q_{\rm menu}=1$ and count all traffic in $L_{\rm post}$.

\begin{theorem}[Three local blocks]\label{blocks:main}
There is a finite linear-algebra test for whether local Cliffords on one copy of $\rho$ give an
$\mathrm{EPR}_p$ factor on some pair or a $\mathrm{GHZ}_p$ factor on the triple, tensored with an
arbitrary remaining state.
\begin{enumerate}
\item If there is such a factor, $\mathcal C(\rho)=\mathsf{RE}$.
\item Otherwise there is a computable integer $u\ge0$ depending only on $\rho$ such that for
every finite strategy of score $v$ on any finite number of copies and every $0<\varepsilon<1$,
a strategy on at most
\begin{equation}\label{blocks:copies}
  B=1+\left\lceil 2uQ_{\rm menu}\,4^{3L_{\rm post}}/\varepsilon^2\right\rceil
\end{equation}
actual copies has score within $\varepsilon$ of $v$. This approximates one acceptance probability,
averaged over prompts. The supremum with at most $B$ copies is within $\varepsilon$ of the
unrestricted value. The value is effectively approximable and
$\mathcal C(\rho)\subseteq\mathsf{N2EXP}$.
\end{enumerate}
With polynomial-length initial classical prompts, polynomial $Q_{\rm menu}$ and $L_{\rm post}=O(\log(n+2))$,
the corresponding classes in the two cases are $\mathsf{RE}$ and $\mathsf{NEXP}$, respectively.
The class statements use the uniform verifiers and inverse-polynomial gaps of the model.
\end{theorem}

\begin{proof}[Proof in the presence of a pure factor]
Use the participating provers and ignore the remaining systems. The nonproduct case of
Theorem~\ref{core:pure} applies: the honest strategy uses just the pure factor and soundness in
Lemma~\ref{core:amplify} holds even for unrestricted finite entanglement. In particular extra
systems cannot spoil soundness, and an unused prover has no communication with the tested pair.
Those games have logarithmic classical questions and constant answers, so even the entire
question menu of any one prover has polynomial size. They satisfy the restricted bounds as well.
Lemma~\ref{core:enumerate} applies in both models by the computable expansion
\eqref{stab:expansion}.
\end{proof}

\subsection{The stabilizers supported on pairs}

Use the notation $W(v),[v,v'],G(v)$ of Section~\ref{stab:section}, with one Pauli plane per
qudit. Write $V$ for the full stabilizer label space and $\pi_i$ for projection onto the block
at prover $i$. For $V'\le V$, $\rho_{V'}$ uses the inherited signed words $G(v)$, $v\in V'$, with
coefficient $1/D_{\rm all}$ as in \eqref{stab:expansion}, where $D_{\rm all}$ is the full Hilbert space dimension.

We recall why we may choose symplectic bases within blocks. A symplectic pair splits off a
nondegenerate plane, so we can continue in its orthogonal complement. An isotropic basis can
likewise be made a list of $Z$ labels: choose a partner for its first vector pairing trivially
with the others, by nondegeneracy, then continue in the complement. To implement a symplectic
basis on $r_i$ qudits, take the corresponding Pauli operators $X'_j,Z'_j$ with phases chosen to
have $p$th power $I$. They have the standard commutation relations. The common $+1$ space of
the $Z'_j$ has dimension one by group averaging. Translating a unit vector there by
$\prod_j (X'_j)^{x_j}$ gives an orthonormal basis indexed by $x$: the eigenvalues of the
$Z'_j$ are $\omega^{x_j}$. In this basis the primed operators are the standard ones. For any
subspace on which we prescribe a compatible signed representation, its ratio to the transported
one is a character. As in Section~\ref{stab:section}, extending the exponent to the ambient
label space and using the nondegenerate pairing implements the correction by a product Pauli.
This argument includes $p=2$; it does not require unsigned words to multiply without phases.

First put a basis of the stabilizers supported at each single prover on individual $Z$ coordinates
there, with signs corrected. Commutation forbids shifts on these coordinates, and subtracting
these basis words clears all remaining phase labels there. Factor off the fixed local vectors
$|0\rangle$, which can always be reinstalled privately. Use $V$ for the remaining space. It has
no nonzero word supported at just one prover, and every one-prover marginal is tracial by
\eqref{stab:expansion}. Set
\[
   K_{ij}=\ker(\pi_k|_V)\quad(\{i,j,k\}=\{1,2,3\}),\qquad
   K=K_{12}+K_{13}+K_{23}.
\]
Both endpoint projections are injective on $K_{ij}$, since otherwise there would be a
single-prover word.

\paragraph{The EPR test.}
Suppose some $\pi_i K$ is not isotropic. By bilinearity there are two words from the displayed
summands with nonzero pairing at $i$. Different pairs meet at just one prover, where their
pairing must vanish by global commutation. Thus the words are on the same pair $ij$, with
opposite nonzero pairings at its ends. Rescale one word and use symplectic bases at the two
ends to obtain $X_i X_j$ and $Z_i Z_j^{-1}$ on one qudit each, correcting signs. These two
constraints have joint rank one on the two qudits and fix $|\mathrm{EPR}_p\rangle$. A rank-one
marginal factors off by positivity, regardless of the rank on the other systems.

\paragraph{The classical coordinates of $K$.}
Otherwise put $\pi_i K$ on the full $Z$ space of $c_i=\dim\pi_i K$ qudits and correct the signs
on $K$ to one. Write $x_i\in\mathbb F_p^{c_i}$ for their positions. Identifying $K$ with its
space of linear forms on the joint positions, let $\mathcal X$ be their common kernel.
The state $\rho_K$ is uniform diagonal on $\mathcal X$ and maximally mixed on the remaining
qudits, by summing the characters of $K$. This calculation leaves $\rho_V$ untouched.
Each projection from $\mathcal X$ onto a local position space is surjective: otherwise
a nonzero local form would annihilate $\mathcal X$ and hence belong to $K$.

Let $E_i\le\mathcal X^*$ be the embedded space of linear forms in $x_i$. A form in $E_i\cap E_j$
is exactly an equality of a form at $i$ with one at $j$ imposed by $K_{ij}$: their difference
annihilates $\mathcal X$, hence belongs to $K$ and is supported on $ij$. Conversely every
word of $K_{ij}$ gives such an equality. In particular the two incident intersections span
$E_i$, since the projections of the incident summands span $\pi_i K$. Choose a basis of
$H=E_1\cap E_2\cap E_3$ and extend it to bases of the three pair intersections, writing
$E'_{ij}$ for the respective complements. At each prover the common basis and the two incident
complement bases form a basis: the two incident intersections meet exactly in $H$.

To see that these relations exhaust the constraints around the triangle, observe that the map from the external direct
sum of the three local dual spaces onto $\mathcal X^*$ has kernel $K$. In the bases just chosen
its kernel is generated by differences between copies of the same basis element, since all
three $K_{ij}$ are generated this way. For each basis element of $H$ this removes two of three
copies, and for each element of an $E'_{ij}$ basis it removes one of two. Thus the list with
each element taken once is a basis of $\mathcal X^*$. After the corresponding invertible local
position changes, uniform positions in $\mathcal X$ have the form
\begin{equation}\label{blocks:keys}
  x_1=(h,e_{12},e_{13}),\qquad x_2=(h,e_{12},e_{23}),\qquad x_3=(h,e_{13},e_{23}),
\end{equation}
where $h$ and the three pair variables are independent uniform vectors. A zero-dimensional
variable has just one value.

\paragraph{The GHZ test.}
Suppose a word of $V$ shifts some coordinate of $h$. Its shifts there are equal at all three
provers by commutation with the two $Z$ differences matching that coordinate. Rescale the
word to shift by one. At each prover its \emph{entire} local label and the selected $Z$ form a
symplectic pair. Send that pair to standard $X,Z$ on one qudit. This removes any other support
of the shifting word while preserving the two matching constraints. After sign correction the
three words are $X_1X_2X_3$, $Z_1Z_2^{-1}$ and $Z_1Z_3^{-1}$. They give a rank-one factor
$|\mathrm{GHZ}_p\rangle$.

These tests miss no factor of the stated kind. Pull its standard stabilizers back through the
local Cliffords. Their labels belong to the original space by Pauli orthogonality in
\eqref{stab:expansion}: a word with label outside it has expectation zero. Clearing the initial
local $Z$ coordinates preserves all local pairings since no word shifts those coordinates.
An EPR factor therefore triggers the first test. For a GHZ factor, if the first test fails,
the two pulled-back matches identify the same local form at all three provers, giving an element
of $H$. It pairs nontrivially at each prover with the pulled-back shifting word, so it is nonzero
and some basis coordinate of $H$ is shifted. This proves the test by finite linear algebra.

\subsection{Removing a common classical register}

Suppose both tests fail. We must remove $h$ before estimating a product of three functions of
the local positions. For a common uniform variable with $d>1$ values, three indicators of the
same atom have product expectation $1/d$, larger than the product $d^{-3/2}$ of their root mean
squares. The pair variables alone will satisfy the desired inequality.

Put $d_H=\dim H$. Every word acts on the common coordinates only by $Z$ powers. Thus $\rho_V$ is
block diagonal there, supported on triples $(h,h,h)$, each of probability $p^{-d_H}$ by a tracial
local marginal. Let $\delta$ delete these coordinates from the labels and set $V'=\delta V$.
Its kernel on $V$ is precisely the $2d_H$-dimensional space of common matching differences:
use those differences to move all powers of a word supported there to one prover, where a
nonzero word is impossible. In the block for $h$ all lifts of a given reduced label agree,
since the signed differences act as identity. They define a signed representation of $V'$;
all deleted local pairings vanish. With $D_{\rm red}$ the remaining dimension, the coefficient after
conditioning is
\[
   p^{d_H}\,p^{2d_H}/(p^{3d_H}D_{\rm red})=1/D_{\rm red}.
\]
Hence the conditional state is a normalized stabilizer projector. Relative to $h=0$ its signs
differ by a character on $V'$. A product Pauli corrects it, and each prover knows $h$ and can
apply its own part. This yields a fixed reduced state $\sigma$ independent of the uniform common
register. Measuring, correcting and discarding the register obtains $\sigma$ deterministically
from one actual copy, without postselection.

Write $\pi'_i$ for the reduced local projections. Then
\[
  \ker(\pi'_i|_{V'})=\delta\bigl(\ker(\pi_i|_V)\bigr).
\]
Indeed a lift of a word missing prover $i$ has there at most common $Z$ powers; move them to
another prover using the differences. The opposite inclusion is immediate. Likewise a new
single-prover word would lift to an old one by moving both missing provers' common powers to
that prover. The reduced pair sum is therefore $\delta K$, consisting just of the pair matches
in \eqref{blocks:keys}. Since $\ker(\delta|_V)\subseteq K$, the quotient is unchanged.

For the rest of the proof use $V,K,\pi_i$ for these reduced spaces and maps, so $\sigma=\rho_V$.
Given a strategy on $m$ original copies, its score is the average over entire $m$-copy common
words of the scores obtained on $\sigma^{\otimes m}$ by reinstalling the word, undoing the
corrections and restoring the local factors. Fix one such word attaining at least the average
\emph{before} questions are drawn. This gives only a one-sided comparison for now.

\subsection{A bound from any one prover}

Put $Y=V/K$ and $u=\dim Y$ in \eqref{blocks:copies}. At every prover the induced map
\[
    Y\longrightarrow \pi_i V/\pi_i K
\]
is injective: if $\pi_i v=\pi_i k$ for $k\in K$, then $v-k\in\ker(\pi_i|_V)\subseteq K$.
The space $\pi_i K$ consists of all $Z$ labels on the incident pair positions and nothing else.
Thus for $t\in Y^m$ the local quotient label is the pair $(s_i(t),\ell_i(t))$ of a shift of those
positions and a full Pauli label on the remaining qudits. This pair determines $t$ at each prover.

For arbitrary local contractions $A_i$ on the $m$-copy blocks, group the product expectation
$P(A)=\operatorname{Tr}((\bigotimes_i A_i)\sigma^{\otimes m})$ by $t\in Y^m$. With $v(t)$ a
lift to $V^m$ and $G$ taken on all copies, the grouped term is
\begin{equation}\label{blocks:group}
   P_t(A)=\operatorname{Tr}\left(\left(\bigotimes_i A_i\right)G(v(t))\rho_K^{\otimes m}\right).
\end{equation}
Indeed $G(v(t)+k)=G(v(t))G(k)$, and the sum over $k\in K^m$ with the original dimension
coefficient is exactly $\rho_K^{\otimes m}$.

Write $x_i$ now for the two incident pair positions across all $m$ copies, and $D_{i,\rm rest}$ for the
dimension of prover $i$'s other qudits across those copies. Define
\[
 \begin{aligned}
  f_i(t;x_i)&=\left|D_{i,\rm rest}^{-1}\operatorname{Tr}\bigl(
    \langle x_i|A_i|x_i+s_i(t)\rangle W(\ell_i(t))\bigr)\right|,\\
  f_{i,\rm rms}(t)^2&=\mathbb E_{x_i} f_i(t;x_i)^2,\qquad f_{i,\rm rms}(t)\ge0.
 \end{aligned}
\]
Here the matrix block acts on the remaining qudits, with $D_{i,\rm rest}=1$ allowed. For fixed $x_i$ set
$M_s=\langle x_i|A_i|x_i+s\rangle$. By injectivity, then Pauli Parseval as in \eqref{stab:l2},
\[
 \begin{aligned}
  \sum_t f_i(t;x_i)^2
  &\le \sum_{s,b}\left|D_{i,\rm rest}^{-1}\operatorname{Tr}(M_s W(b))\right|^2
    =D_{i,\rm rest}^{-1}\sum_s\operatorname{Tr}(M_s M_s^*)\\
  &=D_{i,\rm rest}^{-1}\operatorname{Tr}\langle x_i|A_i A_i^*|x_i\rangle\le1.
 \end{aligned}
\]
In particular $\sum_t f_{i,\rm rms}(t)^2\le1$. The estimate applies to arbitrary joint contractions $A_i$.

In \eqref{blocks:group} the lift shifts the positions and contributes phases of modulus one
and the indicated remaining Paulis. Taking absolute values after grouping, the independent
pair variables of $\rho_K^{\otimes m}$ give
\begin{equation}\label{blocks:triangle}
 \begin{aligned}
  |P_t(A)|&\le \mathbb E_{e_{12},e_{13},e_{23}}
     f_1(t;e_{12},e_{13})f_2(t;e_{12},e_{23})f_3(t;e_{13},e_{23})\\
  &\le f_{1,\rm rms}(t)f_{2,\rm rms}(t)f_{3,\rm rms}(t).
 \end{aligned}
\end{equation}
For the last inequality apply Cauchy--Schwarz in $e_{12}$ to the first two factors. Their
root mean squares now depend separately on $e_{13}$ and $e_{23}$. Apply Cauchy--Schwarz to
their product against the third factor; independence makes the squared norm of that product
$f_{1,\rm rms}(t)^2f_{2,\rm rms}(t)^2$.

Designate prover 1 by relabelling. Its contraction alone specifies the list
$\{t:f_{1,\rm rms}(t)>\eta\}$ of size at most $\eta^{-2}$, and for \emph{every} choice of the other
two contractions,
\begin{equation}\label{blocks:tail}
  \sum_{t:\,f_{1,\rm rms}(t)\le\eta}|P_t(A)|\le\eta\sum_t f_{2,\rm rms}(t)f_{3,\rm rms}(t)\le\eta.
\end{equation}
This estimate applies to every subset of the omitted groups, with absolute values taken after grouping.
If $Y=0$ there is just the zero index and $\sigma=\rho_K$ is separable.

\subsection{One change of input for the entire interaction}

Condition on any initial prompt tuple of positive probability, leaving its probability outside
the calculation and using the normalized conditional verifier state. As in the proof of
Lemma~\ref{stab:physical}, purify the operations and open all subsequent wires in a basis on
both the ket and the bra. There are at most $N_{\rm hist}=4^{L_{\rm post}}$ history pairs. For a ket assignment $\alpha$
the local map $B_i(\alpha)$ from the source input to the final private registers is a product of
isometry blocks, hence a contraction. A bra assignment $\beta$ gives the local contraction
$A_i=B_i(\beta)^*B_i(\alpha)$. The verifier contributes a scalar of modulus at most one by
inserting the final effect between its corresponding maps. Private outcomes are retained inside
the maps; the expansion does not measure a message.

At a fixed prompt to prover 1, its map depends only on its own wire indices and fixed program,
even if later messages convey information about the other prompts. Thus at most $Q_{\rm menu}N_{\rm hist}$ choices
of $A_1$ occur over \emph{all} prompt tuples and histories. Use $\eta=\varepsilon/N_{\rm hist}$ and take
the lists of \eqref{blocks:tail} for all these choices. In a fixed basis of $Y$ each listed
$t\in Y^m$ gives $u$ vectors of $\mathbb F_p^m$. Their joint span has dimension
\[
     d\le uQ_{\rm menu}N_{\rm hist}\eta^{-2}=uQ_{\rm menu}N_{\rm hist}^3/\varepsilon^2.
\]
The menu sizes at the other two provers do not enter this count.

Pad by two ignored copies. The orthogonal enlargement in the proof of
Lemma~\ref{stab:physical} gives an orthogonal $O$ on $\mathbb F_p^{m+2}$ taking this span,
extended by zeros, into the first $m_{\rm keep}\le2d+1$ coordinates. In particular we need not assume
the span is nondegenerate. Retain in the padded density expansion precisely the words whose
$Y$ coordinate vectors are taken by $O$ into those first $m_{\rm keep}$ coordinates. This retains whole
cosets of $K^{m+2}$. Before changing bases, each tested operator is extended by identities on
the padding, so a nonzero full label on a padded copy contributes zero there. A zero label
contributes normalized trace one. Thus on the old copies every listed group survives and every
lost group is in the tail of \eqref{blocks:tail}. The cost per history pair is at most $\eta$,
hence at most $N_{\rm hist}\eta=\varepsilon$ per prompt tuple and also after averaging.

To implement this restriction, apply $|x\rangle\mapsto|Ox\rangle$ on the copy index of each
qudit position at each prover. As in Lemma~\ref{quotient:rotate}, shifts transform by $O$ and
phases by $O^{-\mathsf T}=O$. This preserves $V^{m+2}$ and $K^{m+2}$ and induces $O$ on each
quotient coordinate vector. Correct the signs by a product Pauli on the full label space
$V^{m+2}$, which also corrects them on the retained subgroup. Its transformed label space is
exactly $V^{m_{\rm keep}}\oplus K^{m+2-m_{\rm keep}}$, with no restriction on the $K$ words. The transformed input is
therefore
\[
       \sigma^{\otimes m_{\rm keep}}\otimes\rho_K^{\otimes(m+2-m_{\rm keep})}.
\]
The second factor is a mixture of product states. Fix one entire product component attaining
at least the average score of the whole protocol, including the inverse local transformations.
Each prover can prepare its part privately. Obtain the first factor from $m_{\rm keep}$ actual copies by
the deterministic corrections above, append the fixed parts, undo the transformations, ignore
the two padding positions and run the strategy with the fixed common word. Neither fixed choice
depends on the questions. This yields score at least $v-\varepsilon$ with $m_{\rm keep}\le B$.

\paragraph{Two-sided matching.}
Fixing a term of an average need not preserve the score in both directions. Apply the same
construction to the original strategy with the complementary final effect $I-F$. Thus we have
two strategies with original scores $v_+\ge v-\varepsilon$ and $v_-\le v+\varepsilon$. Pad by
ignoring copies up to the larger count. If neither score is within $\varepsilon$
of $v$, then $v_-<v<v_+$. Before play each prover \emph{independently} chooses its plus program
with probability $\lambda$ and its minus program otherwise. All eight choices of programs are
legal on the same fixed schedule. The resulting score is a polynomial in $\lambda$, a sum of
their scores weighted by $\lambda^j(1-\lambda)^{3-j}$ for $j$ plus choices. Its endpoints are
$v_-$ and $v_+$, so some bias attains $v$; a sufficiently close dyadic bias suffices for error
$\varepsilon$. Taking suprema in the one-sided bound proves the
value assertion without assuming attainment at an unbounded copy count.

\subsection{Cost and the short-traffic class}

\begin{proof}[Completion of the proof of Theorem~\ref{blocks:main}]
Search directly on $B$ copies of the original source. For this search charge the initial prompts
as well: let $P$ be their total bit
length and $w$ the purified verifier workspace. As in the bounded-copy search of
Section~\ref{stab:section}, at every cut the local memory span at prover $i$ has dimension at
most $p^{r_i B}2^{P+L_{\rm post}}$. Indeed one starts with $p^{r_i B}$ basis vectors and multiplies by
at most the product of the incident wire dimensions, including the initial question wire.
This counts all possible local prompts together and bounds even the memory of a strategy
obtained by restricting a much larger one. The dyadic isometry meshes and trace-norm error
bounds there apply with these dimensions. Specifying and evaluating a single mesh choice to
numerical error $\xi$ takes at most
\[
   \exp\!\left(O_{\rho}\bigl(B+P+L_{\rm post}+w+\log(1/\xi)\bigr)\right)\operatorname{poly}(n)
\]
time, with the local block sizes included in the fixed source. Enumeration of the finite mesh
gives effective approximation with error at most $\varepsilon+\xi$; any known menu bound
suffices, including the full alphabet size.

For nondeterministic decision, take $\varepsilon$ and $\xi$ each one eighth of the promise gap,
guess one passing mesh choice and compare its computed score with the midpoint. Rounding a
strategy near the bounded supremum gives completeness, and every passing choice is close in
score to a legal strategy, giving soundness. With polynomial total traffic we can count every
bit in $L_{\rm post}$ and take $Q_{\rm menu}=1$, giving at most singly exponential $B$ and the $\mathsf{N2EXP}$
upper bound. With polynomial-length prompts and a polynomial bound on $Q_{\rm menu}$, logarithmic
subsequent traffic makes $B$ polynomial. The search then gives $\mathsf{NEXP}$.

For the reverse inclusion in the latter model, leave the designated prover idle ($Q_{\rm menu}=1$).
The other two have a separable marginal: after removing the fixed local factors, partial trace
in \eqref{stab:expansion} keeps only their pair subgroup, diagonal in local bases by the failed
EPR test. Restoring local factors and taking any tensor power preserve separability. Use the
classical two-prover game in the proof of Corollary~\ref{core:lower}, with polynomial questions
and constant answers. Its classical completeness is one and its classical soundness is bounded
away from one. Enforce classical answers by dephasing. Conditional on a product component of
the pair marginal, the answers have a product of local response laws, each depending only on
its own question. The component law is independent of the questions, and the silent prover
cannot affect the marginal. Thus classical soundness applies even to collective local operations;
honest provers can ignore the source. This uses two actual respondents besides the designated
prover. We obtain equality for the restricted class; the upper bound for arbitrary polynomial
traffic remains $\mathsf{N2EXP}$.
\end{proof}

The use of three provers is essential to the pair argument. For example the hidden-sign Bell
source of Section~\ref{stab:section} has qubit generators $Z_1Z_2$ and $X_1X_2Z_3$. Only the
first generates the pair sum, and the quotient is visible as a shift at provers 1 and 2 and a
phase at prover 3. Add a fourth independent spectator: both words now lie in the kernel of the
fourth projection, with noncommuting projections at prover 1. They no longer witness an EPR
pair, since the second word acts on three provers and every pair marginal is separable.

\section{A classical game with exponentially long labels}\label{cube:section}

We first separate the classical proof from the problem of implementing its queries on a fixed source.
The proof will describe an accepting computation with doubly exponentially many steps. A query can
read an exponentially long label, but only at an address obtained by a prescribed linear map and a
translation. In particular we must arrange that the choice of a test cannot change the answer at a
fixed table entry.

\begin{definition}[Implicit game]\label{cube:game}
Fix a uniform family and an input $w$ of length $n$. Sample a short edge $e$ using polynomially many
fair coins, and independently sample a uniform hidden seed $x$ in a binary vector space $V$.
There are $\ell=\ell(n)$ slots, with $1\le\ell\le\operatorname{poly}(n)$. In slot $h$ the edge
specifies a table name $\alpha=\alpha(e,h)$ and a translation $s=s(e,h)\in V$. The label read is
\[
     a_h=A_\alpha\bigl(P_\alpha(x+s)\bigr),
\]
where $P_\alpha$ is a binary linear map to a binary address space. Neither injectivity nor
surjectivity is required. A strategy fixes one arbitrary deterministic table $A_\alpha$ for each
name before either draw. Both the map and the table are the same at every occurrence of that name;
the table receives only its address. In particular repeated
queries to the same entry return the same label. Suppressing the common input $w$, put
\[
  \omega=\max_{(A_\alpha)}\Pr_{e,x}\bigl[R(e,x,a_1,\ldots,a_\ell)=1\bigr].
\]
The maximum is over finite tables, and randomizing them independently of the draws cannot improve it.

The edge sampler, slot count and routing from $(w,e,h)$ to the name and a description of the
translation run in polynomial time in $n$. The description may simply specify the edge and slot.
Names have polynomial bit length, so there may be exponentially many tables. Seed, address and
label lengths are at most $2^{\operatorname{poly}(n)}$ bits. Computing the lengths, expanding
matrices and translations from their descriptions, and evaluating the deterministic predicate $R$
may take $2^{\operatorname{poly}(n)}$ time. These bounds and algorithms are fixed for the family.
One may use common length bounds $2^{p(n)}$ for a fixed integer polynomial $p$, ignoring extra
independent seed bits in the maps and predicate, extending shifts and addresses by zeros and
ignoring label suffixes. Unused slots can be filled by ignored calls, adding a dummy table with
zero map and zero shift if necessary, even for a rule with no calls. We take descriptions to have
fixed computable formats, with harmless zero maps and shifts for unused tags and rejection on
malformed instances of the predicate. No invalid edge need be sampled.
\end{definition}

\begin{theorem}[Constant rejection with three slots]\label{cube:hard}
For every language in $\mathsf{N2EXP}$ there is a family as in Definition~\ref{cube:game} with
$\ell=3$ such that on every input
\[
    w\text{ a member}\ \Longrightarrow\ \omega=1,
    \qquad
    w\text{ a nonmember}\ \Longrightarrow\ 1-\omega\ge 10^{-5}/4.
\]
\end{theorem}

\begin{proof}
The key is to test many polynomial identities at once. A single vector will contain all the values
needed at a point. We must also check that certain components depend only on their own address
blocks. For this we move the point along a rational curve with a different pole for each coordinate:
a forbidden dependence leaves a pole that the claimed numerator cannot have.

\paragraph{A universal Boolean relation.}
Fix a nondeterministic machine for the language with time bound $T_{\rm run}=2^{2^{p(n)}}$ for a fixed
polynomial $p$. Use a one-sided, one-tape machine with a marked origin. This costs at most polynomial
overhead in $T_{\rm run}+n+1$: one can scan tracks carrying the tapes and head markers to read the scanned
symbols, choose a transition and update the tracks in a bounded number of sweeps per step. Return
to the origin before entering an absorbing accepting state, and make rejection absorbing as well.
Choose $m$ a sufficiently large fixed integer multiple of $2^{p(n)}+n+1$ so that $2^m$ rows and
$2^m$ positions suffice, with room for the return, a stationary suffix and tape margins, also for
$n=0$. We can and do take $p$ nonnegative and integer valued. A cell address consists of $m$ time
bits and $m$ position bits. A symbol uses constantly many bits and records the tape letter and,
if the head is there, the state and one legal choice of the next transition.

Use four independently varying addresses, with disjoint bit blocks $I_1,\ldots,I_4$ of size $2m$,
so the tuple has $D_{\rm tab}=8m$ bits. The relation takes the four addresses and four proposed symbols.
It imposes the following conditions:
\begin{itemize}
\item Each symbol is valid, and equal addresses have equal symbols. Check the prescribed initial
row wherever queried, including the input, blanks and initial head, leaving only its legal choice
free. Require the accepting head at the origin in the last row.
\item When the first three addresses name the left neighbor, center and right neighbor in one row
and the fourth names the center in the next row, check the local update. At a tape endpoint use a
fixed exterior symbol and omit the alignment requirement on the missing neighbor's address.
Forbid moves off the tape and do not wrap either index. The old marked choice determines the write,
move and state change; any new head must carry a legal next choice.
\end{itemize}
These tests have an AND/NOT circuit of size $S=\operatorname{poly}(m)$ generated in time polynomial
in $m$. Equality, endpoints and successor without overflow use bit comparisons and carries; the
initial letter can be selected by comparing the position with the $n$ input positions. The local
transition rule is fixed and finite.

There are four functions of their respective blocks satisfying the relation on every binary tuple
if and only if $w$ is accepted. Indeed a padded accepting computation supplies them. Conversely,
coincident addresses in different blocks force all four functions to describe one tableau. Every
required window occurs. Starting with the unique initial head, the same old choice controls all
windows affected by that head, so induction forces a legal computation with a unique head in each
row. The final condition forces acceptance. Neither the tableau nor a list of its windows is generated
by the circuit construction.

\paragraph{Field and degree bounds.}
We use the scalar low-error line theorem of Friedl and Sudan in the form of
Harsha, Kumar, Saptharishi and Sudan~\cite[Theorem~1.2]{hkss}. In any positive dimension over a
finite field of size $Q>C d_{\rm line}$ for an absolute $C$, suppose a scalar function and a degree-at-most-$d_{\rm line}$
univariate polynomial on each affine line disagree with probability at most $\beta$ on a uniform
line and a uniform incident point. For $0<\beta<0.01$ the function is within relative distance
$4\beta$ of a polynomial of total degree at most $d_{\rm line}$. This holds also at zero error by finiteness.
We use relative distance under the uniform distribution, counting unequal vectors as a single
disagreement. We will also use the polynomial zero bound: a nonzero polynomial of total degree $r$
vanishes on at most an $r/Q$ fraction of field points. Indeed, in a variable of degree $h$ its
leading coefficient has degree at most $r-h$; induct on the other variables and allow at most $h$
roots when that coefficient is nonzero.

Set $B=2D_{\rm tab}$ and take $\mathbb F=\mathbb F_Q$ with
\[
   Q=2^\kappa,\qquad \kappa=\left\lceil\log_2((D_{\rm tab}+2)^6)\right\rceil+c_0.
\]
Fix the integer $c_0$ large enough that $Q>CB$, $Q\ge10^6$ and $Q\ge100(B+D_{\rm tab}+BD_{\rm tab})$ at every
length. The binary representations of $m,D_{\rm tab},\kappa$ are computable in polynomial time in $n$,
using integer comparisons with powers of two for the ceiling. Represent field elements by $\kappa$
bits in a polynomial basis, using the first monic irreducible polynomial of degree $\kappa$ in a
fixed order. Exhaustive search and trial division take polynomial time in $Q$, which is allowed
in the long computations. Addition and multiplication by any fixed element are binary linear.

\paragraph{A vector certificate on the Boolean cube.}
Write $X=(X_1,\ldots,X_{D_{\rm tab}})$ for field indeterminates. Give each bit of each proposed symbol and
each gate output a separate wire variable. Use local residuals $P$ required to vanish: $u^2-u$
for each symbol bit, $v-ab$ for an AND gate and $v-(1+a)$ for a NOT gate with output $v$, and
the circuit output minus one. Using only local residuals keeps gate inputs as raw coordinates,
constants or wires. Seek one vector polynomial $F(X)$ of degree
at most $B$ in each component (total degree), containing the wire values and, for every residual
$P$, auxiliary components $H_{P,1},\ldots,H_{P,D_{\rm tab}}$. Denote its wire subvector by $U_{\rm wire}$. Require
\begin{equation}\label{cube:identities}
    P(X,U_{\rm wire}(X))=\sum_{j=1}^{D_{\rm tab}} (X_j^2-X_j) H_{P,j}(X)
    \qquad\text{for every }P.
\end{equation}
Also require each proposed symbol bit for block $I$ to be a polynomial in $X_I$ alone. No such
restriction is imposed on the gates or auxiliaries.

This is the Boolean case of the zero-on-a-subcube certificate; compare
Natarajan and Wright~\cite[Section~11.4]{nw}. Here is the degree argument. From an accepting
tableau take the multilinear extension of the Boolean truth function of each wire, using just its
own block for a symbol bit. Such extensions exist by interpolation at $0,1$ in each variable.
Each local residual then vanishes on the Boolean cube and has total degree at most $2D_{\rm tab}$ and
individual degrees at most two. Reduce each monomial one square at a time by $X_j^2\mapsto X_j$.
Each difference is $(X_j^2-X_j)$ times a monomial of degree at most $2D_{\rm tab}-2$. The multilinear
remainder vanishes on the cube and is therefore zero by the same interpolation. Collecting the
differences gives the required auxiliaries. Conversely, evaluating the identities on the cube
forces Boolean symbol bits, all gate values by induction, and output one. With the block
restrictions these are four legitimate functions, so $w$ is accepted.

For arbitrary components of degree at most $B$, the difference in any one identity has degree at
most $\max(2B,B+2)=2B$. Thus if any formal identity fails, testing all of them simultaneously at a
uniform point detects failure with probability at least $1-2B/Q$, independently of the number
of wires or equations.

\paragraph{The three tests.}
Locally write the hidden binary seed as $z=(x,y)$ for independent uniform $x,y\in\mathbb F^{D_{\rm tab}}$,
using $2\kappa D_{\rm tab}$ bits. The short edge consists of two fair branch bits and an independent uniform
$t\in\mathbb F$. Let $W$ be the number of components of $F$. Use the following distinct table names:
\begin{itemize}
\item For each $t\in\mathbb F$ a point table $f_t$ with projection $(x,y)\mapsto x+t y$ and
label in $\mathbb F^W$. The name at $t=0$ is exactly the base table $f_0$ used below.
\item A line table on the identity projection $(x,y)$ giving the coefficients of a vector
polynomial $L_{x,y}(T)$ of degree at most $B$ in one indeterminate $T$.
\item A numerator table on the projection $(x,y)\mapsto x$ giving, for each symbol bit $i$ with
allowed block $I=I(i)$, the coefficients of a polynomial $N_{i,x}(T)$ of degree at most $B|I|$.
\end{itemize}
The last two names and addresses are independent of $t$. The coefficient counts fix the degrees,
allowing leading zeros. All labels use the same padded bit length; every bit pattern in the used
part parses into field symbols.

Choose distinct $a_1,\ldots,a_{D_{\rm tab}}\in\mathbb F$ by using the $\kappa$-bit representations of the
integers $1,\ldots,D_{\rm tab}$. Put $M_I(T)=\prod_{j\in I}(T-a_j)^B$. Each of the following branches has
probability $1/4$:
\begin{enumerate}
\item Read the line label, $f_0(x)$ and $f_t(x+t y)$. Require both whole-vector equalities
\[
    L_{x,y}(0)=f_0(x),\qquad L_{x,y}(t)=f_t(x+t y).
\]
At $t=0$ these are two occurrences of the same point entry. Keep $y=0$ as well.
\item Read $f_0(x)$ and check all of~\eqref{cube:identities} at $x$ with those values.
\item If $t=a_j$ for some $j$, accept. Otherwise set $s(t)_j=1/(t-a_j)$ for every $j$.
Read the numerator label at $x$ and the base label with translation $(s(t),0)$, and require
\begin{equation}\label{cube:poles}
    M_{I(i)}(t)\, f_{0,i}(x+s(t))=N_{i,x}(t)
    \qquad\text{for every symbol bit }i.
\end{equation}
\item Accept.
\end{enumerate}
All other translations are zero. Fill unused slots, including all slots on skipped branches, by
ignored unshifted base calls. The pole check shifts the seed while retaining the base name.
Pole recognition uses the binary indices. Routing needs only the branch, tags and
$\kappa$-bit scalar. In particular $x+t y$ uses a fixed
linear map for the name $f_t$. There are $W=O((S+1)(D_{\rm tab}+1))$ components; the line label uses
$(B+1)W$ field elements and all numerators together use $O(BD_{\rm tab}+1)$, since the machine alphabet is
fixed. Even dense binary matrices, shifts, circuit generation and evaluation of the complete tests
cost only $\operatorname{poly}(D_{\rm tab},Q)=2^{\operatorname{poly}(n)}$ time. A fixed exponential padding
bound thus suffices for these long computations.

\paragraph{Perfect completeness.}
Take every $f_t$ equal to the honest $F$, and supply the coefficients of $F(x+T y)$ on each line.
For a symbol bit polynomial depending only on $I$, substitute $x_j+1/(T-a_j)$ for each $X_j$
in that block and multiply by $M_I(T)$. In a monomial, an exponent $h\le B$ at $j$ contributes
\[
    \bigl(x_j(T-a_j)+1\bigr)^h(T-a_j)^{B-h},
\]
of degree at most $B$. Thus the result is a polynomial of degree at most $B|I|$, determined by
$x$ without $t$. Supply it as the numerator. Every branch now accepts.

\paragraph{Decoding the vector and anchoring the base table.}
Suppose the overall rejection is at most $\eta/4$ for $\eta=10^{-5}$, so each active branch
rejects with conditional probability at most $\eta$. To decode, regard the different tables as
one function $g(t,u)=f_t(u)$ on $\mathbb F^{D_{\rm tab}+1}$. Every affine line with nonconstant first
coordinate has a unique parametrization $(T,x+T y)$, including those with $y=0$. Uniform $x,y$
therefore give a uniform such line, and $t$ gives a uniform incident point. The omitted directions
have fraction $(Q^{D_{\rm tab}}-1)/(Q^{D_{\rm tab}+1}-1)<1/Q$ among all directions; each direction has the same number
of lines. Supply arbitrary degree-at-most-$B$ line answers on the omitted lines.

For each field-linear functional $\lambda$ on $\mathbb F^W$, project both $g$ and the line
answers by $\lambda$. The scalar disagreement is at most $\beta=\eta+1/Q<0.01$. The line
theorem gives a polynomial $H_\lambda$ of total degree at most $B$ within $4\beta$ of $\lambda g$.
These choices are unique and linear in $\lambda$: distinct such polynomials have distance at least
$1-B/Q$, whereas $H_{\lambda+\mu}$ and $H_\lambda+H_\mu$ differ on a fraction at most
$12\beta<1-B/Q$. Scalar multiplication costs at most $8\beta$ by the same argument, and zero
decodes to zero. Taking the coordinate functionals therefore defines a single vector polynomial
$H$ with $H_\lambda=\lambda H$ for every $\lambda$. A uniform functional detects a nonzero vector
with probability $1-1/Q$. Averaging, we obtain
\[
   \Pr_{t,u}[g(t,u)\ne H(t,u)]\le \frac{4\beta}{1-1/Q}=:\Delta.
\]
This avoids a union bound over the label coordinates; compare the simultaneous testing problem
in~\cite[Section~3.6]{nw}.

This estimate alone need not give any information on the slice $t=0$. But $(t,x+t y)$ is uniform,
so $L_{x,y}(t)$ differs from $H(t,x+t y)$ with probability at most $\eta+\Delta$. If the two
line polynomials differ formally, at least one difference component is nonzero and has at most $B$
roots. Hence the fraction of pairs $(x,y)$ with an incorrect line polynomial is at most
$(\eta+\Delta)/(1-B/Q)$. The extra comparison at zero now gives, for $F(X)=H(0,X)$,
\[
   \Pr_x[f_0(x)\ne F(x)]\le \eta+\frac{\eta+\Delta}{1-B/Q}<0.001.
\]
This argument allows the various $f_t$ to differ. Since the equations branch
uses this very $f_0$, a failed formal identity for $F$ would cause rejection at least
$1-2B/Q-0.001>\eta$ in that branch. Thus all identities hold.

\paragraph{Detecting a forbidden variable.}
Suppose some decoded symbol component $F_i$ with allowed block $I$ has positive degree $h$ in
$X_j$ for $j\notin I$. Write
\[
    F_i(X)=\sum_{r=0}^h X_j^r C_r(X_{-j}),\qquad C_h\ne0.
\]
Consider the rational function $M_I(T)F_i(x+s(T))$. Multiply by $(T-a_j)^h$ and evaluate at
$T=a_j$ after cancellation. All terms with $r<h$ vanish and the result is
\[
    M_I(a_j)\, C_h\bigl((x_l+1/(a_j-a_l))_{l\ne j}\bigr).
\]
The first factor is nonzero. The other coordinates are translated by fixed constants, so the
second vanishes for at most a $B/Q$ fraction of $x$. For every other $x$ there is a pole of
order $h$, even if $h$ is divisible by the characteristic. No polynomial $N_{i,x}$ can cancel it.

For each such $x$, multiply the difference in~\eqref{cube:poles}, with $F$ in place of $f_0$,
by $M_{\{1,\ldots,D_{\rm tab}\}\setminus I}(T)$. This gives a nonzero polynomial of degree at most $BD_{\rm tab}$:
the first term has all denominators cleared as in completeness, and the second has degree at most
$B|I|+B(D_{\rm tab}-|I|)$. Thus there are at most $BD_{\rm tab}$ agreeing nonpoles, in addition to the $D_{\rm tab}$ skipped
points. Finally, for each fixed nonpole $t$, $x+s(t)$ is uniform. Replacing the actual base label
by $F$ in this test costs at most $0.001$ in unconditional probability, without conditioning on the
leading coefficient or summing over variables. The rejection in this branch is consequently at least
\[
   1-\frac{B+D_{\rm tab}+BD_{\rm tab}}{Q}-0.001>\eta,
\]
a contradiction. All block restrictions hold. The cube argument now yields an accepting computation,
proving the claimed gap.
\end{proof}
\section{Implementing implicit games with one hidden Bell sign}\label{lift:section}

\begin{theorem}[Three-prover transfer]\label{lift:main}
For every fixed uniform family in Definition~\ref{cube:game} there are a polynomially bounded
loss $K_{\rm lift}(n)$ and a uniform polynomial-time classical verifier with the following properties on
\emph{every} input of length $n$. The verifier sends simultaneous polynomial-bit questions to
three separated provers and receives $O(\log(n+2))$ bits in total, in one round. If $\omega$ is
the classical table value and $\Omega$ the supremum of acceptance using finite powers of
$\rho_3$ of~\eqref{eq:hidden}, then
\[
  \frac{1-\omega}{K_{\rm lift}(n)}\le 1-\Omega\le 1-\omega.
\]
More precisely, for every finite $m$ and every strategy on $m$ copies with rejection
$\varepsilon$, some deterministic tables have rejection at most $K_{\rm lift}(n)\varepsilon$.
Conversely, any tables of rejection $p$ give a strategy of rejection at most $p$ on $N+1$
copies, with $N=2^{\operatorname{poly}(n)}$ up to a polynomial factor as specified below.
\end{theorem}

We have to make the provers use one
hidden uniform seed $x$, with each table $A_\alpha$ seeing only its own address
$P_\alpha(x+s)$. In particular, each translation must preserve every other register
that the table can read. We first identify the \emph{whole} physical translation of each tested
kind, up to small average error. We then recover a common seed and a single table per name.
The second part will also apply when the classical record is duplicated.

\subsection{Short names for long vectors}

Choose a positive integer polynomial $d=d(n)$ large enough that $2^d$ dominates the original
seed and label lengths and the time bounds for the long computations in the implicit game.
Take $q=2^k$ the least power of two at least $(d+2)^2$. Thus $q\ge 8d$, and by increasing
the constant term of $d$ we require also $q>C_{\rm L}d$ for the absolute constant of the
low-error line theorem~\cite[Theorem~1.2]{hkss}. This field is chosen anew, independently of
any field used to define the implicit game. Put
\[
 N=k2^d,\qquad V=\mathbb F_2^N,\qquad U=\mathbb F_q^d\times\mathbb F_q,
 \qquad H=|U|=q^{d+1}.
\]
Pad the uniform seed to $V$ by independent bits, extending every projection to ignore them.
Pad shifts by zeros and labels to $N$ bits, ignoring unused bits in $R$. Use a fixed positive
number $\ell=\ell(n)$ of slots within the polynomial bound, filling unused slots, including
those on automatic-accept edges, with ignored queries to a fixed dummy table of zero projection
and zero shift. These changes do not alter $\omega$. We may include the entire short random
tape in $e$ and the original input in every prompt. Neither gives a table extra arguments.

\begin{lemma}[Trace codes]\label{lift:codes}
Fix a binary basis of $\mathbb F_q$ and its trace-dual basis. For $u=(r,a)$ and $j=(y,b)$
in $U$ define $V_u,W_j\in V$ to be the lists
\[
 (a r^I)_{I\subseteq[d]}\quad\text{in the first basis},\qquad
 (b y^I)_{I\subseteq[d]}\quad\text{in the dual basis},\qquad
 r^I=\prod_{i\in I}r_i.
\]
Writing $\operatorname{Tr}$ for the field trace to $\mathbb F_2$, we have
\[
 V_u\cdot W_j=\operatorname{Tr}\!\left(ab\prod_{i=1}^d(1+r_i y_i)\right).
\]
The binary linear codes
$E_X(Y)(u)=V_u\cdot Y$ and $E_Z(x)(j)=W_j\cdot x$ on $V$ have relative distance at least
$3/8$, and every word in either code has relative weight at most $1/2$.
\end{lemma}
\begin{proof}
Trace duality gives the pairing by expanding the product. The first encoding is the trace of
$a$ times a multilinear polynomial at $r$, with coefficients given by $Y$ in the dual basis;
the second uses the first basis instead. For nonzero input the polynomial is nonzero and vanishes
on at most a $d/q$ fraction of points. At every other point the trace is balanced over the
scalar. This proves both assertions, since $(1-d/q)/2\ge 3/8$. In particular a uniform $V_u$
flips every nontrivial binary character of $V$ with probability at least $3/8$. Its image under
any linear surjection has the same property on the target, by pulling back characters.
\end{proof}

Field arithmetic, basis conversion and the displayed pairing cost polynomial time in $n$:
even exhaustive search for an irreducible polynomial of degree $k$ by trial division takes
$\operatorname{poly}(q)$ time. The verifier will not expand $V_u$ or $W_j$.

We use three distributions of short names $g$ for shifts $s_g\in V$, with separate tags:
\begin{enumerate}
\item a uniform calibration point $u\in U$, with $s_g=V_u$;
\item a random edge $e$ and uniform slot $h\in[\ell]$, with $s_g$ its translation $s(e,h)$;
\item the same draw of edge and slot, and an independent uniform $u\in U$, with
$s_g=D_\alpha V_u$ for $\alpha=\alpha(e,h)$. Here $D_\alpha:V\to\ker P_\alpha$ is a fixed
linear surjection, for example obtained by mapping the first free coordinates to a canonical
kernel basis and the rest to zero.
\end{enumerate}
The last two are called descriptor distributions. Elimination to obtain $D_\alpha$ and evaluation
of any $s_g$ take only singly exponential time, which suffices for the long predicates.
Several names may represent one vector. Comparisons reuse the full name.
In particular, if names are extended by independent random bits, these are part
of the name and are drawn with the same law wherever the corresponding singleton is tested.

\subsection{Classical proofs and physical queries}\label{lift:pcp}

We use the following two forms of Meir's efficient classical verifiers, with binary oracles,
perfect completeness and a constant number of \emph{nonadaptive} bit queries
\cite[Definitions~2.1, 2.3, 2.9--2.11 and Theorems~2.7, 2.16]{meir}.
\begin{itemize}
\item For a statement of length $n_{\rm exp}$ decidable in time $T_{\rm PCP}(n_{\rm exp})=2^{(n_{\rm exp}+2)^c}$, there is a
probabilistically checkable proof (PCP) with rejection at least $\gamma>0$ on every false
statement for every proof. The verifier uses $O(\log T_{\rm PCP})$ coins and time
$\operatorname{poly}(n_{\rm exp},\log T_{\rm PCP})$.
\item For a pair-language with explicit string $w$ of length $n_{\rm exp}$ and implicit binary word $p$
of length $n_{\rm imp}$, the verifier of a proof of proximity (PCPP) gets $(w,n_{\rm imp})$ explicitly and queries
$p$ and a proof. For every $w,p$ and every proof its rejection is at least
$\rho\,\operatorname{dist}(p,\mathcal L(w))$, where $\rho>0$ is constant and distance is
relative Hamming distance to the set of legal words of that length (one for the empty set).
For deterministic decision time $T_{\rm prox}(n_{\rm exp},n_{\rm imp})=(n_{\rm exp}+n_{\rm imp}+2)^c$, it uses $O(\log T_{\rm prox})$ coins and time
$\operatorname{poly}(n_{\rm exp},\log T_{\rm prox})$.
\end{itemize}
Here $c$ can be any sufficiently large fixed integer in each application. Both bounds are
admissible: they can be computed in binary in time polynomial in their logarithms. The symmetric
pair bound makes the order of the arguments in \cite[Notation~2.15]{meir} immaterial.
It is the \emph{explicit} length that occurs outside the logarithm in verifier time:
in the proof from the assignment tester~\cite[Theorem~4.11 and pp.~25--26]{meir}, one
hardwires $w$ in a succinct representation of the decision circuit, of resulting representation
size $O(n_{\rm exp})+\operatorname{polylog} T_{\rm prox}$, and generates and invokes the tester on that representation.
The circuit's $n_{\rm imp}$ input positions remain accessible through the oracle.

Our explicit inputs include the original input, the kind of statement and its short parameters.
For the pair-languages compare the implicit length with its prescribed value in binary before
any expansion, rejecting malformed inputs. At the lengths $H$ and $(\ell+1)H$ used below,
building the $H$-by-$N$ generator, solving binary linear systems and running the long predicate
all cost polynomial time in $n_{\rm exp}+n_{\rm imp}$ by the choice of $d$. Membership needs only \emph{exact}
decoding. We use the smaller rejection ratio if there are several
PCPPs. All oracle indices, including proof indices, have polynomial bit length in $n$ by the
verifier time bounds. One can sample the coins and form the entire list of queries before asking
any question. This gives a local predicate on the queried bits.

\paragraph{Two different conditional laws.}
Fix a strategy on $m$ copies, including any private processing in the local POVMs on the original
inputs. Write $M=\mathbb F_2^m$. By~\eqref{eq:hidden}, conditional on a uniform record $t\in M$
at $C$, the state at $AB$ is the vector
\[
 2^{-m/2}\sum_{z\in M}(-1)^{t\cdot z}|z,z\rangle .
\]
Thus the joint reply of $AB$ is independent of $C$'s reply given $t$ and the questions. If
$C$ is ignored, the marginal at $AB$ is instead the uniform mixture of $|z,z\rangle$ basis
states, so the two replies are independent conditional on $z$ and the questions. We never
condition on $z$ and $t$ simultaneously. Neither is an input to the verifier.

All tags specify local roles and the indicated arguments, with fixed-length padding. In particular
a singleton prompt does not identify the enclosing check. For a tuple check the tuple player
receives the local constraint and its list of addresses. The comparison index stays private.
The verifier checks the predicate on the entire proposed tuple and compares one random component
as follows. Repeated addresses have the same singleton prompt, even within one tuple. A proof
address consists of a proof tag, its public instance and a position, never extra verifier coins.
A test with no queries just checks its predicate. Unused players get a fixed dummy question and
their replies are ignored; on automatic acceptance all questions may be dummy.

\paragraph{Diagonal checks.}
$A$ gives a tuple of constantly many bits and $B$ answers on the selected single address;
$C$ is ignored. For each $z$ form one table by rounding every $B$ reply to its more likely bit
on input $|z\rangle$, with fixed ties. For a violated constraint of arity $a_0\ge1$ on that
table, either $A$ fails the predicate or its tuple differs somewhere from the table. At that
position $B$ disagrees with the tuple with probability at least $1/2$. Uniform comparison thus
detects a violation with probability at least $1/(2a_0)$. This applies also to all proof bits.
In honest play both parties can read their computational strings and compute arbitrary functions
of them for these questions.

\paragraph{Parity checks.}
An $X$-table entry is the bitwise XOR of the replies to its single address at $A$ and $B$.
It may be a string of $O(k)$ bits. Here $C$ supplies the tuple, and the verifier compares one
\emph{whole} component with the corresponding $AB$ XOR. For analysis only, given $t$ draw one
deterministic table by sampling the conditional XOR law independently at each distinct address.
Use this one table for all parity checks. Each comparison has exactly the correct law, since only
one $AB$ address is used and $C$'s tuple is conditionally independent of the draw. A violated
constraint costs at least $1/a_0$ under uniform comparison. This coupling makes no assertion that
the various $AB$ measurements can be performed simultaneously.

Honestly, any binary linear functional $s\cdot t$ can be so read: both parties measure the flip
$|z\rangle\mapsto |z+s\rangle$ and multiply their signs, identifying bit $b$ with $(-1)^b$.
The joint flip has eigenvalue $(-1)^{s\cdot t}$ on the conditional vector. Several such flips
commute, so one word can contain several parities; a public offset can be added by one party.
$C$ can compute all these values directly. We restrict this implementation to affine functions
of $t$.

\subsection{Singletons and contexts}

For each of the three shift distributions, a singleton check sends $X_g$ to $A,B,C$
and compares the XOR of the one-bit answers from $A,B$ with $C$'s correcting bit. The same $A,B$
prompts implement an $X$-table entry, and the same $B,C$ prompts will be used opposite a joint
measurement at $A$. Write $e_g$ for this singleton mismatch probability at fixed $g$.
In a context, $A$ returns signs for a list of cells, and the verifier compares one incidence
of a cell with $B$'s sign multiplied by $C$'s correction. A diagonal cell uses exactly its
$B$ address from the diagonal checks and ignores $C$. Other than the designated shared cells,
auxiliary singleton names consist of the square parameters and cell position;
the same cell has the same $B,C$ prompts in its row and its column. Context parities are imposed
by decoding $A$'s answer into a legal tuple, for instance computing a dependent sign. The prompt
specifies only the context; the verifier keeps the selected incidence private.

For any such singleton cell write $B_g$ for its Hermitian answer contraction, $c_g(t)$ for the
conditional expected correcting sign (one if ignored), and set
\[
 \Gamma_t|z\rangle=(-1)^{t\cdot z}|z\rangle,\qquad
 R_g=\mathbb E_t\, c_g(t)\Gamma_t B_g^{\mathsf T}\Gamma_t.
\]
For an $A$ answer contraction $O$, the comparison correlation is $2^{-m}\operatorname{Tr}(O R_g)$,
by expansion of the conditional vector. Here and below matrix traces are over the indicated
Hilbert space. Use $\|W\|_2^2=2^{-m}\operatorname{Tr}(W^*W)$ also for rectangular maps out of
that space. Mismatch $\beta$ implies $1-\|R_g\|_2^2\le 4\beta$ by Cauchy--Schwarz applied to
$1-2\beta$, since $\|O\|_2\le1$.

\begin{lemma}[A singleton fixes a whole shift]\label{lift:single}
For each $X_g$ there exist $v_g\in M$, $b_g\in\mathbb F_2$ and a Hermitian unitary $U_g$
which sends $|z\rangle$ to a phase times $|z+v_g\rangle$, such that
\[
 \|R_g-U_g\|_2^2\le12e_g.
\]
The actual correcting bit differs from $b_g+v_g\cdot t$ with probability at most $2e_g$,
the sampled $AB$ bit with probability at most $3e_g$, and the conditional majority bit at
$C$ with probability at most $4e_g$.
\end{lemma}
\begin{proof}
On entries of shift $v$ the matrix $R_g$ is $B_g^{\mathsf T}$ multiplied by the Walsh
coefficient $\widehat c_g(v)=\mathbb E_t c_g(t)(-1)^{v\cdot t}$. Choose a coefficient of
largest magnitude, at $v_g$, and let $(-1)^{b_g}$ be its sign (ties fixed). The shift blocks
of the transpose have total squared norm at most one. Hence
$|\widehat c_g(v_g)|^2\ge\|R_g\|_2^2\ge1-4e_g$. The correction error is
$(1-|\widehat c_g(v_g)|)/2\le2e_g$. Comparing with the $AB$ bit costs another $e_g$;
where the majority is wrong, the actual error is at least half.

By Parseval the sum of the other squared coefficients is at most $4e_g$, so the squared mass
of $R_g$ off the chosen shift is at most $4e_g$. On that shift at least $1-8e_g$ remains.
Round its entries to unit phases in conjugate pairs, including an arbitrary conjugate choice
at zeros and real signs for shift zero. Since $(1-r)^2\le1-r^2$ for $0\le r\le1$, this costs
at most $8e_g$ more in squared norm. The shift is an involution, so this gives the asserted
reflection on the entire input.
\end{proof}

\paragraph{The two squares.}
Use the following array of cells:
\[
 \begin{array}{ccc}
  \mathsf A&\mathsf B&\mathsf E\\
  \mathsf C&\mathsf D&\mathsf L\\
  \mathsf G&\mathsf H&\mathsf I
 \end{array}
\]
Contexts are the rows and columns. To require anticommutation of $\mathsf B,\mathsf C$ use
positive parities except for a negative last column. For commutation just use one two-cell
context with no parity. The \emph{derivative square} has a further shared diagonal cell $\mathsf K$.
Include $\mathsf K$ as a fourth sign in row two, imposing \emph{only} $\mathsf C\mathsf D\mathsf L=+1$,
and in column three, imposing $\mathsf E\mathsf L\mathsf I \mathsf K=+1$. All other parities are
positive. This makes twenty incidences, including both appearances of $\mathsf K$.

\begin{lemma}[Transfer of context relations]\label{lift:squares}
Round $R_g$ to $U_g$ at the designated $X$ cells and by spectral sign elsewhere, using fixed
ties and the same reflection in every occurrence. For an incidence with mismatch $\beta$ the
norm error $\eta$ of transferring its sign to this reflection satisfies
\[
 \eta^2\le 16\beta\quad\text{ordinarily},\qquad
 \eta^2\le 8\beta+24e_g\quad\text{at }X_g.
\]
For a sampler of the preceding tests with one designated $X$ cell, suppose the expected sum
of incidence mismatches is at most $\delta$ and $\mathbb E e_g\le\delta$ under its marginal.
Then $\mathbb E\sum\eta^2\le64\delta$. In the ordinary test the mean squared norm of
$\mathsf C\mathsf B-\sigma\mathsf B\mathsf C$ is at most $10^5\delta$, with $\sigma=+1$
for a commuting context and $-1$ for an anticommuting square. In the derivative test the same
bound holds for $\mathsf K-\mathsf C\mathsf B\mathsf C\mathsf B$. Here products are of rounded cells.
\end{lemma}
\begin{proof}
Stack the square roots of $A$'s context POVM elements into an isometry $V'$ and read the
joint output by commuting signs $S_g$ on the outcome register. For a cell rounded to $H_g$ put
$\eta=\|S_g V'-V'H_g\|_2$. Expansion before rounding gives
\[
 \|S_g V'-V'R_g\|_2^2=1+\|R_g\|_2^2-2(1-2\beta)\le4\beta.
\]
Spectral rounding costs at most $1-\|R_g\|_2^2\le4\beta$ in squared norm. When $C$ is ignored,
$R_g$ is the diagonal of $B_g$, so this rounding agrees with the diagonal majority rule.
The squared triangle bound and Lemma~\ref{lift:single} give the two estimates. The $X$ cell
occurs at most twice, hence the sum costs at most $(16+48)\delta$ in expectation.

An outcome-sign product transfers through $V'$ by telescoping, with cost the sum of $\eta$
over its factors, counting repetitions; surrounding factors have operator norm at most one.
Thus equal products within a context give nearby products of the rounded reflections, since
$V'$ is isometric. In the ordinary square, writing $\simeq$ for these replacements, we get
\[
 \mathsf{ACBD}\simeq\mathsf{GH}\simeq\mathsf I
 \simeq-\mathsf{EL}\simeq-\mathsf{ABCD}.
\]
The first step uses columns one and two, the last uses rows one and two. Cancel the outside
reflections. Each of the eighteen incidences is used once. In a commuting context each of the
two incidences is used twice. In the derivative square the chain is
\[
 \mathsf{ACBD}\simeq\mathsf{GH}\simeq\mathsf I
 \simeq\mathsf{EL}\mathsf K\simeq\mathsf{ABCD}\mathsf K.
\]
Cancel $\mathsf A$, move $\mathsf K$ past $\mathsf D$ by row two, then cancel $\mathsf D$. This gives
$\mathsf{CB}\simeq\mathsf{BC}\mathsf K$; multiply on the left by $\mathsf{CB}$ and on the right by $\mathsf K$.
No incidence was used more than three times. Cauchy--Schwarz bounds each squared cost by
$9\cdot20\sum\eta^2$, giving the claim even for a mixture selected by the parameters, without
conditioning an error estimate on a rare choice of sign.
\end{proof}

\paragraph{Honest squares.}
For the negative square let $\mathsf B,\mathsf C$ be an anticommuting flip and phase on the
useful bits and let $\mathsf A,\mathsf D$ be a flip and phase on one spare bit $e'$. For the
derivative square use $\mathsf B=f(z)$ any diagonal sign on the useful bits, $\mathsf C$ the
flip by $s$ there, and
\[
 \mathsf K(z)=f(z)f(z+s),\qquad \mathsf A=\text{flip of }e',\qquad \mathsf D=\mathsf K(z)^{e'}.
\]
Since $\mathsf K(z+s)=\mathsf K(z)$, the commutators of $\mathsf A,\mathsf D$ and of $\mathsf B,\mathsf C$
are both the same central reflection $\mathsf K$ (respectively $-I$ in the negative square). All
other pairs among these four commute. Set
\[
 \mathsf E=\mathsf{AB},\quad \mathsf L=\mathsf{CD},\quad
 \mathsf G=\mathsf{AC},\quad \mathsf H=\mathsf{BD},\quad \mathsf I=\mathsf{GH}.
\]
Exchanging the two exceptional pairs contributes the central reflection twice, so
$\mathsf G,\mathsf H$ commute, as do $\mathsf E,\mathsf L$; exchanging just the middle pair
gives $\mathsf{GH}=\mathsf{EL}$ times that reflection. Thus every context admits the required
joint measurement and parity. All cells are phases times fixed translations. For a target
reflection $O$ of shift $v$, $B$ measures $O^{\mathsf T}$ and $C$ corrects by $(-1)^{v\cdot t}$
when needed: $\Gamma_t O\Gamma_t=(-1)^{v\cdot t}O$ gives unit correlation. No spare bit is used by the
diagonal tables themselves.

\subsection{Calibrating the translations}

\paragraph{Sampling convention.}
There are seventeen samplers: three singleton checks, one point comparison, two line checks,
one axis check, a link and a public scalar check for each descriptor distribution, and the six
checks below for the seed, its orientation, projection, translation, a diagonal product and the
joint predicate. Assign each probability $1/32$, accepting on unused choices. Give each context
incidence probability $1/32$ within its test, again accepting on unused choices. For uniform
choices from non-power-of-two ranges (including components, axes, slots and stages), draw from
the next power of two and accept on excess indices. Each such choice loses at most a factor two.
All stated averages use the uniform choices conditional on valid indices. Unless specified,
random arguments are fresh and independent.

Put $\delta=C_0\varepsilon$, with $C_0$ a constant large enough that each of the following
is at most $\delta$: the average singleton mismatch under each shift distribution, the point
comparison error, the mean violation of each indicated constraint on the rounded diagonal or
sampled parity tables, and the expected \emph{sum} of incidence mismatches for each context
sampler. For example $C_0=2^{18}(a_0+1)$ suffices with $a_0\ge1$ the maximum constant tuple
arity: the outer cost is $32$, the incidence or tuple comparison costs at most $32$ or $4a_0$,
and fewer than five further factors of two suffice including the valid-line choice below.
For tests sampling a slot or stage these bounds hold in the sampling average.

\paragraph{A common multilinear fit.}
Use an $X$-table entry $Y(r)\in\mathbb F_q$ addressed by $r$ alone. At uniform $u=(r,a)$
compare $\operatorname{Tr}(aY(r))$ computed from the $AB$ XOR to $C$'s \emph{same} $X_u$
correction. We next describe three parity constraints. Fixing $t$
and the sampled table gives an ordinary function $Y$ on $\mathbb F_q^d$.

Choose a uniform affine line $\lambda$ by a uniform base point and direction, accepting on zero
direction, then canonically parametrizing the line (normalize its first nonzero direction entry
to one and the corresponding base entry to zero). Every line has the same number of presentations.
For a univariate polynomial of degree at most $d$ its binary coefficient string has length
$k(d+1)$. Write $\mu(z,a)$ for the mask computing by dot product the trace of $a$ times its
evaluation at $z$. The table has one bit $l_\lambda(h)$ per mask $h$. Check
\begin{align*}
 l_\lambda(h)+l_\lambda(h')&=l_\lambda(h+h'),\\
 l_\lambda(h)+l_\lambda(h+\mu(z,a))&=\operatorname{Tr}(aY(\lambda(z)))
\end{align*}
in separate samplers with uniform masks $h,h'$ and field elements $z,a$.
For a fixed line the first test's bias is the sum of cubes of the Walsh coefficients of
$(-1)^{l_\lambda}$, by expanding and averaging over $h,h'$. By Parseval this is at most the
largest coefficient. Thus there is a character differing on at most the additivity failure
fraction. Its frequency is a coefficient string giving a polynomial on the line. Both masks
in the second test are marginally uniform, so replacement gives mean trace disagreement at most
$3\delta$. The chosen polynomial does not depend on $a$; unequal field values are detected with
probability $1/2$. The mean field disagreement is therefore at most $6\delta$.

For each fixed table let $\beta$ be the field disagreement at a uniform line and uniform incident
point. The scalar low-error lines theorem of Friedl and Sudan, as stated and proved in
\cite[Theorem~1.2 and Section~5.3]{hkss}, gives a total-degree at most $d$ polynomial within
$4\beta$ of $Y$ if $0<\beta<0.01$: the dimension is positive, $q>C_{\rm L}d$, and the line
answers have degree at most $d$. For zero error take a limit on the finite domain; otherwise
for $\beta\ge0.01$ use the trivial bound $100\beta$. Mean distance to the fit is at most
$600\delta$.

The axis sampler selects a uniform coordinate, uniform values of all other coordinates and three
uniform field values $a,b,c$ in the chosen coordinate. With those other arguments suppressed,
check
\[
 (b-c)Y(a)+(c-a)Y(b)+(a-b)Y(c)=0.
\]
All three points are marginally uniform. On the fitted polynomial the mean failure is at most
$\delta+1800\delta$. If a fit is not multilinear, some coordinate has a power $h\ge2$ with
nonzero coefficient polynomial in the other variables. In that coordinate the displayed
polynomial has a nonzero coefficient of $a^h b$ and total degree at most $d+1$. Even allowing
repeated field values, its test fails with probability at least $(1-(d+1)/q)/d\ge1/(2d)$
including coordinate selection. Replace nonmultilinear fits, of probability at most
$3602d\delta$, by zero. We obtain
\[
 P_t(r)=\sum_{I\subseteq[d]}c_I r^I,\qquad
 \Pr[Y(r)\ne P_t(r)]\le5000d\delta,
\]
where $P_t$ also depends on the sampled table and $r$ is fresh. Write $Y_t\in V$ for its
coefficient list in the dual basis. The direct point comparison and Lemma~\ref{lift:single}
give
\[
 \Pr_{t,u,\,\mathrm{table}}[b_u+v_u\cdot t\ne V_u\cdot Y_t]\le(3+5000d)\delta.
\]
Honestly use the first $N$ record bits as the coefficient list. Evaluation, line restriction
and all coefficient probes are binary linear in these bits, so the parity implementation above
applies.

\paragraph{Binding an arbitrary described shift.}
For either descriptor distribution draw $g$ and write $s=s_g$ with first-basis field entries
$s_I$. Define the public polynomial
\[
 B_s(r)=\sum_{I\subseteq[d]}s_I\prod_{i\notin I}(1+r_i).
\]
At a Boolean vector of support $S$ it equals $\sum_{I\supseteq S}s_I$. In the Boolean sum of
$P_t B_s$, the term $c_J s_I$ occurs once per $J\subseteq S\subseteq I$, hence an odd number
of times exactly for $J=I$. Consequently
\[
 \operatorname{Tr}\sum_{b\in\{0,1\}^d} P_t(b)B_s(b)
   =\operatorname{Tr}\sum_I c_I s_I=s\cdot Y_t.
\]
No short computation of the expanded $B_s$ is assumed.

Use a sumcheck with fresh uniform $r\in\mathbb F_q^d$. At address $(g,i,r_{<i})$ only, for
$1\le i\le d$, request a parity word $\mathcal S_i$ of three coefficients. Its intended univariate
polynomial is
\[
 \mathcal S_i^*(Z)=\sum_{b\in\{0,1\}^{d-i}}(P_t B_s)(r_{<i},Z,b),
\]
of degree at most two. Write $p_g$ for the $AB$ bit on the original $X_g$ prompts and
$\Sigma(\mathcal S)=\mathcal S(0)+\mathcal S(1)$. Test one uniform link among the following $d+1$ by a parity constraint:
\begin{align*}
 p_g&=\operatorname{Tr} \Sigma(\mathcal S_1),\\
 \mathcal S_i(r_i)&=\Sigma(\mathcal S_{i+1}) &&(1\le i<d),\\
 \mathcal S_d(r_d)&=Y(r)\,c(g,r).
\end{align*}
Here $c(g,r)$ is a separate field word claiming $B_s(r)$. In honest play
all $\mathcal S_i^*$ are binary linear in the useful record bits; $c(g,r)$ is public.

To check the scalar, draw $g,r$ with the same law, guess $h\in\mathbb F_q$ uniformly and
independently, and generate the PCP queries for the public statement $B_{s_g}(r)=h$. This
statement, including the input, $g,r,h$, is decidable in singly exponential time by constructing
$s_g$ and summing the displayed formula. The parity constraint reads $c(g,r)$ and the proof
bits, requiring PCP acceptance if $c(g,r)=h$. The scalar address includes neither $h$ nor the
PCP coins; the proof may depend on $h$ but is fixed before those coins. For each fixed sampled
table a wrong scalar triggers a false claim with probability $1/q$, then incurs rejection at
least $\gamma$. Hence
$\Pr[c(g,r)\ne B_s(r)]\le q\delta/\gamma$. Honest proofs for true guesses are public constants,
independent of $t$; take arbitrary constants for false guesses. This is why no nonlinear
$t$-dependent PCP proof has to be read by parity measurements.

Fix $t$, the sampled table and $g$ with $p_g\ne s\cdot Y_t$. Replace the terminal operands
by $P_t(r),B_s(r)$. If the first link passes, $\mathcal S_1\ne \mathcal S_1^*$. Whenever $\mathcal S_i\ne \mathcal S_i^*$,
its chance of agreeing at $r_i$ is at most $2/q$ given the prefix, since its address excludes
$r_i$ and all later challenges. Absent such a collision, passing the next link propagates the
inequality, and at the last evaluation the ideal terminal link must fail. Thus all ideal links
pass with probability at most $2d/q$ for a wrong bit. Union bounding the actual links and the
two terminal changes gives, separately in both descriptor distributions,
\[
 \Pr[p_g\ne s_g\cdot Y_t]\le
 \frac{(d+1)\delta+5000d\delta+q\delta/\gamma}{1-2d/q}.
\]
The denominator is at least $3/4$, so the field size enters only through a multiplicative loss.

\paragraph{Canceling offsets in every physical direction.}
Set
\[
 \theta=10^6(d+q/\gamma+1/\rho+1)\delta.
\]
Assume $\theta\le10^{-5}$ for now. By Lemma~\ref{lift:single} and the last estimates,
$\Pr[b_g+v_g\cdot t\ne s_g\cdot Y_t]\le\theta$ under each of the three distributions.
For \emph{each fixed} $w\in M$, use a uniform $t$ and the two records $t,t+w$ with independent
conditional table samples. Adding the calibration equations cancels $b_u$. Thus the word
$\mathcal W(w):u\mapsto v_u\cdot w$ has expected distance at most $2\theta$ from
$E_X(Y_t+Y_{t+w})$. Its nearest codeword $E_X(\Lambda w)$ is within $2\theta$ and unique, and $\Lambda$
is linear: for any $w,w'$ the proposed sum and the fit at $w+w'$ differ on at most $6\theta$
of positions, below $3/8$. Set $J=\Lambda^{\mathsf T}:V\to M$. Averaging over uniform $w$ detects
any nonzero binary discrepancy with probability $1/2$, so
\[
 \Pr_u[v_u\ne JV_u]\le4\theta.
\]
For each fixed $w$ the two codewords of $Y_t+Y_{t+w}$ and $\Lambda w$ have mean distance at most
$4\theta$. Thus $\Pr[Y_t+Y_{t+w}\ne \Lambda w]\le4\theta/(3/8)\le11\theta$. Add the descriptor
equations at the two records and use this estimate. Averaging again over $w$ gives
\[
 \Pr_g[v_g\ne Js_g]\le2(2\theta+11\theta)=26\theta
\]
for each descriptor distribution. A hidden flip on a spare coordinate might commute with all
the tested phases, but it too is detected by half the $w$'s. No assumption of linear dependence
of $Y_t$ on $t$ was used in this argument.

\subsection{Recovering the seed and the tables}

\begin{lemma}[After calibration]\label{lift:tail}
There are six further samplers, with polynomial-bit questions and constant-bit replies, using
only the three parties $A,B,C$. Suppose the same singleton prompts are used throughout and
$J:V\to M$ is linear with $\Pr_g[v_g\ne Js_g]\le26\theta$ under each of the three shift
distributions. Suppose the mean singleton errors in those distributions, the expected sums of
incidence errors in each context sampler and the rounded diagonal constraint failure rates in
each diagonal sampler are all at most $\delta$, with $10^5\delta\le\theta$ and
$\delta/\rho\le\theta$. Then some classical tables have rejection at most
$10^5(\ell+1)\theta$. Conversely on $N+1$ copies, using flips on the first $N$ bits for the
$X_g$ tests and the corresponding corrections at $C$, any classical tables pass all six samplers
perfectly except possibly the joint predicate sampler, whose rejection is at most that of the
tables.
\end{lemma}
\begin{proof}
For $\theta>10^{-5}$ the rejection bound is trivial. Otherwise write $\tau=\theta$ if the
calibration-point shift bound is $4\theta$ as above, and $\tau=7\theta$ in general. Thus the
point and descriptor errors are at most $4\tau$ and $26\tau$, respectively, and
$\tau\le7\cdot10^{-5}$.

\paragraph{Seed and orientation.}
Use diagonal bits $Z_j$ indexed by $j\in U$, with rounded block $p_z$. The first sampler is a
diagonal PCPP for membership in $E_Z(V)$, including queries to a separate diagonal proof.
For a nearest seed $x(z)$,
\[
 \mathbb E_z\operatorname{dist}(p_z,E_Z(x(z)))\le\delta/\rho.
\]
The second sampler takes independent uniform $u,j$ and tests the ordinary commutation sign
$(-1)^{V_u\cdot W_j}$ between $\mathsf B=X_u$ and $\mathsf C=Z_j$, computed by
Lemma~\ref{lift:codes}. Conjugating a diagonal sign by $U_u$ just translates it by $v_u$,
since the phases cancel. The squared norm of a difference of diagonal signs is four times their
mismatch probability. By Lemma~\ref{lift:squares}, replacing the shift by $JV_u$ and both
endpoints by the fitted seed code gives
\[
 \Pr_{z,u,j}\big[W_j\cdot(x(z+JV_u)+x(z)+V_u)\ne0\big]
 \le10^5\delta+4\tau+2\delta/\rho\le7\tau.
\]
Indeed for each fixed $u$ the translated $z$ is still uniform, independently of $j$. Detection
by $W_j$ now gives $\Pr_{z,u}[x(z+JV_u)\ne x(z)+V_u]\le19\tau$.

We record the averaging argument that will be used twice. On a binary space let a random
direction $D_{\rm dir}$ flip every nontrivial character with probability at least $3/8$. For any
finite-valued function $f$ and independent uniform $h,h'$ independent of $D_{\rm dir}$,
\[
 \Pr[f(h)\ne f(h')]\le\tfrac43\Pr[f(h)\ne f(h+D_{\rm dir})].
\]
Represent the outputs by distinct standard basis vectors. In the expected squared difference,
independent resampling pays twice the nonconstant Walsh mass, while translation pays each such
squared coefficient times four times its character's flip probability. Squared differences are
twice the corresponding mismatch indicators, proving the inequality.

Apply this to $h\mapsto x(z+Jh)+h$ on $V$ with $D_{\rm dir}=V_u$, averaging over $z$. The independent
pair disagreement is at most $(4/3)19\tau\le26\tau$. If $\ker J$ contained a nonzero vector,
translation by it would pair inputs with distinct outputs, so every atom would have mass at most
$1/2$ and disagreement would be at least $1/2$. Thus $J$ is injective. In each coset $\xi$ of
$J(V)$ choose a representative $z_\xi$ and a most frequent value $a_\xi$ of
$x(z_\xi+Jh)+h$. Set $x^*(z_\xi+Jh)=a_\xi+h$. The pair disagreement is unchanged on changing
representative, and the error to a mode is at most pair disagreement since
$\sum_i p_i^2\le\max_i p_i$ for atom masses $p_i$. We have changed $x$ on at most a
$26\tau$ fraction, so
\[
 x^*(z+Jh)=x^*(z)+h\quad\text{for all }z,h,\qquad
 \mathbb E_z\operatorname{dist}(p_z,E_Z(x^*(z)))\le27\tau.
\]
A uniform $z$ now corresponds bijectively to a uniform $x^*$ and an independent uniform coset
$\xi$. Every $Js$ preserves $\xi$. We keep averaging over the coset for now.

\paragraph{Projection.}
For each table name $\alpha$ introduce diagonal bits $F_{\alpha,i}$ for $i\in U$, with no
edge or slot argument. The third sampler chooses an edge and a uniform slot with name $\alpha$,
an independent uniform coordinate $i$, and a kernel shift $s_g=D_\alpha V_u$ as above. Test
commutation of $F_{\alpha,i}$ and $X_g$ by a two-cell context. Writing $f_{\alpha,i}(z)$ for
the rounded bit, we get as before
\[
 \Pr[f_{\alpha,i}(z)\ne f_{\alpha,i}(z+Js_g)]\le10^5\delta+26\tau\le27\tau.
\]
For each $\alpha,i,\xi$ and projected address take the plurality bit of $f_{\alpha,i}$ on
that fiber of $P_\alpha x^*$ in the coset. Denote it by $a_{\alpha,i,\xi}(P_\alpha x^*)$,
filling unreachable addresses arbitrarily. The fiber is uniform on a translate of
$\ker P_\alpha$ in seed coordinates. The random kernel direction retains the character bound
of Lemma~\ref{lift:codes}; the preceding averaging argument and rounding to a mode therefore
cost at most $36\tau$ in mean bit error. A zero kernel costs nothing. Each table uses one
choice across all occurrences. The same average bound applies to $f_{\alpha,i}(z+Js)$
versus $a_{\alpha,i,\xi}(P_\alpha(x^*+s))$ for the actual slot translation $s=s(e,h)$:
for each fixed edge, slot and coset, $x^*+s$ is still uniform. This uses the original occurrence
weights.

\paragraph{Translation and diagonal product.}
Use new diagonal bits $G_{e,h,i},K_{e,h,i}$ for the edge, slot and coordinate, distinct from
all auxiliary square cells. In both the fourth and fifth samplers draw an edge, a uniform slot
and an independent uniform $i$. Test the derivative square with
$\mathsf B=F_{\alpha,i}$, $\mathsf C=X_g$ for the slot translation $s_g=s(e,h)$, and extra
cell $\mathsf K=K_{e,h,i}$. Separately test the diagonal relation $\mathsf K=F_{\alpha,i}G_{e,h,i}$ in signs.
Lemma~\ref{lift:squares} makes $\mathsf K$ close to $\mathsf{CBCB}$, the product of the original
and translated diagonal signs. Thus the rounded $G$ bit disagrees with
$f_{\alpha,i}(z+Js)$ with probability at most $10^5\delta+\delta+26\tau$. More precisely,
the squared norm bound contributes only $10^5\delta/4$ in mismatch, so this probability is
at most $27\tau$ under the stated hypotheses. Combining with projection, the rounded block
$G_{e,h}(z)$ satisfies
\[
 \mathbb E_{z,e,h}\operatorname{dist}\big(
 G_{e,h}(z),\ a_{\alpha,\xi}(P_\alpha(x^*(z)+s(e,h)))\big)\le63\tau,
\]
where $a_{\alpha,\xi}$ denotes the word of all the plurality bits. The independent uniform
coordinate in the tests is essential for this whole-block estimate.

\paragraph{Joint predicate.}
The sixth sampler draws an edge and runs a diagonal PCPP with that edge and the original input
explicit. Its implicit word consists of $p_z$ followed by all $\ell$ blocks $G_{e,h}(z)$.
The property $\mathcal L_e$ requires $E_Z$ encodings of a seed and $\ell$ padded labels for
which $R$ accepts on this edge. Also allow every word with an all-ones first block, to ensure
nonemptiness. That block is at distance at least $1/2$ from every seed codeword. Membership
is exactly the linear-system and predicate computation described above. A queried input position
is routed by division by $H$ to the original $Z_j$ or $G_{e,h,i}$ address. The separate proof
addresses include $e$; proof bits may be arbitrary functions of $z$ and $e$ in the rounded
table. No seed address includes $e$.

For each fixed $z,e$ the rounded raw word and proof are fixed before the PCPP coins. Its
soundness bounds the mean distance of the \emph{raw} concatenation to $\mathcal L_e$ by
$\delta/\rho$. Only now replace the first block by $E_Z(x^*)$ and the others by the projected
words in the last display. By the Hamming triangle inequality the mean distance is at most
\[
 \delta/\rho+\frac{27+63\ell}{\ell+1}\tau\le64\tau.
\]
This order keeps the original bits at the possibly nonuniform query positions of the PCPP.

For each fixed $\xi$, decode each $a_{\alpha,\xi}$ at each address to a nearest $E_Z$ label
with fixed ties, independently of the edge. If the replaced concatenation is closer than
$3/(16(\ell+1))$ to the property, every block is within strictly less than $3/16$ of its
witness block. This excludes the sentinel, forces the same seed and makes every witnessing
label the unique nearest decoding by the distance $3/8$. Hence a rejection of these tables
costs at least $3/(16(\ell+1))$ in distance. Averaging over $\xi,x^*,e$ gives rejection at
most $400(\ell+1)\tau$. Fix one $\xi$ by averaging over the \emph{whole} game. As
$\tau\le7\theta$, this proves the claimed bound.

\paragraph{Honest implementation.}
Use the first $N$ computational coordinates for the seed $x$, the last as the spare bit.
The diagonal blocks are the encodings of $x$, $A_\alpha(P_\alpha x)$ and
$A_\alpha(P_\alpha(x+s(e,h)))$ for $Z,F,G$, respectively. Take $\mathsf K=FG$ in signs. For diagonal
proofs choose a perfect proof for every valid word, and an arbitrary one on losing seeds and
edges. Both $A$ and $B$ can use the same fixed choices as functions of their matched strings
and the indicated public parameters. The phase commutation sign is the trace pairing, and
projection commutes exactly because the shift is in the kernel. The honest squares above apply
to these signs, even for completely arbitrary table functions. Thus only the last sampler can
lose, and then only on a losing edge and seed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{lift:main}]
The three singleton samplers and all parity checks are perfect on the honest $N+1$ copies by
the specified linear probes and public constants. Together with Lemma~\ref{lift:tail} this
proves the honest direction. For every physical strategy with $\theta\le10^{-5}$ the calibration
supplies the required $J$ and all error hypotheses of that lemma. For larger $\theta$ use
$1\le10^5(\ell+1)\theta$. Thus we may take
\[
 K_{\rm lift}(n)=10^{11} C_0(\ell+1)(d+q/\gamma+1/\rho+1).
\]
The bound holds before taking any supremum, uniformly in $m$. All indices, line descriptions,
masks and challenge prefixes have polynomial bit length. The short verifier performs only
small-field operations, routing, sampling and the stated efficient classical verification.
The longest parity words have three field elements; only constantly many words occur in any
reply tuple. Since $k=O(\log(n+2))$, even padding all replies to their maximum lengths gives
the asserted total. No communication of a long seed, matrix or label is required.
\end{proof}

In particular Theorem~\ref{cube:hard} gives perfect completeness and inverse-polynomial
rejection for $\mathsf{N2EXP}$ on $\rho_3$. The transfer permits dense projections and checks
of many simultaneous identities within a single label, but charges separately for the number
of slots. The value itself can change: requiring the XOR of two identical
one-bit queries to be one gives $\omega=0$, yet the honest encoding of any table still passes
every sampler other than the joint predicate sampler.
\section{Constant rejection with a second holder of the record}\label{dup:section}

The loss in testing an arbitrary translation came from verifying a claim about a long vector
whose entries are linear functions of the secret record. A proof of proximity for that claim
need not itself be linear. With two separated holders of the same record, we can ask them to
supply and check the proof without implementing its bits as parities on a Bell pair.

\begin{theorem}\label{dup:main}
For a family as in Definition~\ref{cube:game} with a bounded number of slots, there is a
uniform polynomial-time one-round classical game on $\rho_4$ with polynomial-length questions
and a constant number of answer bits. If $\Omega_4$ denotes its value, then for some $c>0$
independent of the input,
\[
 c(1-\omega)\le 1-\Omega_4\le 1-\omega .
\]
\end{theorem}
\begin{proof}
Use the same seed padding, code vectors $V_u,W_j\in V=\mathbb F_2^N$ and coordinate set $U$
as in Lemma~\ref{lift:codes}. For each table name $\alpha$, fix a linear map $D_\alpha$ from
$V$ onto $\ker P_\alpha$, for instance by choosing a basis by elimination and projecting onto
the required number of coefficients. The verifier uses only the short name of the direction.

\paragraph{A code on names.}
Make a list of names $g$, each specifying one vector $s_g\in V$. There are three blocks:
\begin{enumerate}
\item a code index $u\in U$, specifying $V_u$;
\item a random tape for the edge sampler and a slot, specifying its translation $s$;
\item a tape and slot as above and an independent $u$, specifying $D_\alpha V_u$ for that slot.
\end{enumerate}
Pad the slot count to a power of two by ignored calls. Use full random tapes of the prescribed
length, even when the sampler stops early. Append independent unused bits to the shorter
indices to obtain three blocks of equal size, each a power of two. A name includes its block
and \emph{all} its index bits, even these extra bits. Every use of a random slot or code index
in the corresponding tests below samples the extra bits afresh and uniformly. In particular,
no later test selects just one convenient representative of each vector. The distribution
within a block is exactly the uniform distribution on that block.

The binary linear code
\[
       \mathcal B(Y)_g=s_g\cdot Y,\qquad Y\in V,
\]
has relative distance at least $1/8$, by the first block alone. Membership of an implicit
word in $\mathcal B(V)$ is decidable by generating the matrix and solving a binary linear
system. This takes polynomial time in the word length and explicit input length: the first
block has at least $N$ positions, and the padding parameter in Lemma~\ref{lift:codes} may be
chosen to dominate the running times of the long computations. Index arithmetic and routing
use only polynomial time in the short input. Names representing equal vectors may remain distinct.

\paragraph{Checking the record.}
Use the proof of proximity of Section~\ref{lift:pcp} for this code. Prover $C$ answers a single
bit query, with separate tags for code and proof positions. Prover $D$ receives the constant
list of queries, supplies the answers, and must pass the predicate and agree with $C$ on one
random occurrence. As before, use fixed positive weights for all samplers, padding bounded
lists and accepting unused comparison choices. The selector is not given to $D$. Separately,
for each of the three blocks compare the parity of the two singleton answers of $A,B$ on a
uniform name $g$ to $C$'s answer on precisely the same code position. For the other tests use
the diagonal constraints and the commutation and derivative tests of Lemma~\ref{lift:tail},
ignoring $D$. The $X$ cells use the corresponding full names, including in the prompt to $C$;
additional cells have the same correcting prompts in every occurrence of their square. There
are no field-symbol replies, line tests or sum checks in the new calibration.

Fix a strategy on $m$ copies with rejection $\varepsilon$. Implicit constants below depend only
on the fixed family and tester. Given the entire classical record
$t\in\mathbb F_2^m$, the systems of $C,D$ are product and independent of the joint system of
$A,B$. Round each reply of $C$ to its conditional majority, including proof replies. If a
rounded predicate fails, then either $D$ fails it or at least one answer of $D$ differs from
the rounded bit. At that position the actual reply of $C$ disagrees with probability at least
$1/2$. The expected failure of the rounded oracle is therefore $O(\varepsilon)$. Applying the
proximity guarantee for each $t$ gives a choice of $Y_t\in V$ such that, with $c_g(t)$ the
rounded code bit,
\[
       \Pr_{g,t}[c_g(t)\ne s_g\cdot Y_t]=O(\varepsilon).
\]
Here and in the next two displays $g$ is uniform on the entire list. The choice of $Y_t$
may depend arbitrarily on $t$.

\paragraph{One map on the full physical space.}
Let $e_g$ be the mismatch probability in the singleton comparison at $g$. By
Lemma~\ref{lift:single}, the actual correction bit differs from $b_g+v_g\cdot t$ with
probability at most $2e_g$, where $v_g\in\mathbb F_2^m$ is the shift used to round the cell.
The majority bit thus differs with probability at most $4e_g$. Put
\[
  \lambda=\Pr_{g,t}[b_g+v_g\cdot t\ne s_g\cdot Y_t]=O(\varepsilon).
\]
For any fixed $w\in\mathbb F_2^m$ add the comparisons at $t$ and $t+w$ to cancel $b_g$.
Averaging over $t$ shows that the word $(v_g\cdot w)_g$ is within $2\lambda$ of a codeword
$\mathcal B(\Lambda w)$. For $6\lambda<1/8$ it is unique, and the sum of the fits for two arguments
must be the fit for their sum, by the same distance bound. Thus $\Lambda$ is linear. With $J=\Lambda^T$,
\[
  \tfrac12\Pr_g[v_g\ne J s_g]
    =\Pr_{g,w}[(v_g+Js_g)\cdot w\ne0]\le2\lambda,
\]
where $w$ is now uniform. This includes every physical direction, even on copies that play no
role in honest play. The error is $O(\varepsilon)$ on each block separately since its weight
is $1/3$.

\paragraph{Decoding and completeness.}
In the remaining tests the reduced state is exactly $\rho_3^{\otimes m}$. The preceding shifts
are obtained from the same singleton observations used in those tests. Each diagonal constraint
has rounded violation $O(\varepsilon)$, and each square sampler has mean sum of incidence
errors $O(\varepsilon)$, since all comparison lists are bounded. Thus one can take
$\delta=O(\varepsilon)$ for these errors and the singleton errors in Lemma~\ref{lift:tail}, and
$\theta=O(\varepsilon)$ large enough to cover all three shift errors and the fixed proximity
and incidence constants of that lemma. For sufficiently small $\varepsilon$ the lemma gives
$1-\omega=O((\ell+1)\varepsilon)$. Its argument produces a common seed independent of the
remaining coset label and shared by all edges. For larger $\varepsilon$ use
$1-\omega\le1$, enlarging the constant. Taking the supremum gives the first inequality.

Conversely use the first $N$ records of $N+1$ copies for $Y_t$, reserving one copy for the
squares. Both helpers compute the same codeword and the same accepting proof from $t$ alone,
using a fixed choice of proof. The singleton parities are obtained by applying the translations
specified by $s_g$ as in the three-prover game. All calibration tests pass. The remaining honest
strategy in Lemma~\ref{lift:tail} loses only if the classical predicate rejects, proving the
other inequality. All random choices can use bounded fair-coin tapes: in particular uniform
selection among the three equal blocks, when needed, can use two bits with the fourth outcome
accepting. No second response round is used.
\end{proof}
\section{The three classes on three qubits}\label{classes:section}

\begin{proof}[Proof of Theorems~\ref{core:three} and~\ref{core:four}]
First apply Theorem~\ref{cube:hard} to a language in $\mathsf{N2EXP}$. The input to
Theorem~\ref{lift:main} is a game with a constant number of slots. In particular, the field in
Section~\ref{cube:section} and the field used for the physical tests are different. A scalar of the
first field has a polynomial-length name; its arithmetic is part of the long predicate.
On the binary coordinates of the seed $(x,y)$, the map for the point table indexed
by $t$ is $(x,y)\mapsto x+ty$. At $t=0$ this is the \emph{same table} used for the equations
and the shifted point of the pole test. The line table has the identity projection, and the table
of numerators projects to $x$. Neither of these tables is indexed by the scalar used to evaluate
the polynomial. The pole test translates $(x,y)$ by $(s(t),0)$ off the poles. Unused slots and
branches that accept automatically have fixed dummy choices. All these maps are binary linear
before translation. A single vector of field elements, with its prescribed padding, counts as one
label regardless of the number of equations checked on it.

Thus $\rho_3$ gives perfect completeness and inverse-polynomial rejection, with the communication
in Theorem~\ref{core:three}. With $\rho_4$, Theorem~\ref{dup:main} gives constant rejection and
constant answer lengths. This uses two separate record holders. In the protocol on $\rho_3$
even the singleton calibration check sends the index
$u\in U$ to all three provers. Each therefore has exponentially many possible questions,
despite their polynomial bit length. The small-menu bound in Section~\ref{blocks:section}
does not apply.

For the upper bounds, $\rho_3$ has stabilizers $Z_A Z_B$ and $X_A X_B Z_C$; for $\rho_4$ add
$Z_C Z_D$. Indeed, each word fixes every displayed summand of~\eqref{eq:hidden} on its support,
and the generators are independent, so the common eigenspace has dimension two. Each source
is its normalized projector. Any marginal retaining at least one record is mixed because its
two flag values are orthogonal and equiprobable. Without a record one has a marginal of the
uniform mixture of $|00\rangle$ and $|11\rangle$. Hence neither source has a nonproduct pure
marginal. Theorem~\ref{stab:main}, applied to the actual separated provers in each case, gives
$\mathsf{N2EXP}$ as an upper bound even with adaptive quantum communication. This proves both
equalities for~\eqref{eq:hidden}.

It remains to classify arbitrary three-qubit stabilizer projectors. A fully separable state has
the value of a product source: for any finite number of copies, fix a product term of the mixture
scoring at least the average. Each party can prepare its local part privately, and conversely the
source can be ignored. Thus Theorem~\ref{core:pure} gives $\mathsf{NEXP}$. If there is a nonproduct
pure marginal, Theorem~\ref{stab:main} gives $\mathsf{RE}$.

Let $h$ be the number of independent generators, so the projector rank is $2^{3-h}$.
For $h=3$ the source is pure. If the labels commute locally at every site, simultaneous
diagonalization at each site gives a mixture of product vectors. This includes $h\le1$.
In the only remaining case, $h=2$ and the two generators anticommute locally somewhere.
They commute globally, so local anticommutation occurs at exactly two sites, say $A,B$.
At $C$ their labels span at most a line. If both vanish there, the $AB$ marginal is pure,
with maximally mixed one-qubit marginals, and is already covered. Otherwise take a basis of
generators whose first label vanishes at $C$ and whose second does not. The two local pairs at
$A,B$ are still symplectic bases over $\mathbb F_2$. Local Clifford operations bring the two
words to $Z_AZ_B$ and $X_AX_BZ_C$ up to signs. Conjugating at $A$ by $X$ or $Z$ corrects the
signs independently. This gives $\rho_3$, whose class we have just determined. In particular it
cannot be fully separable, since the classes are distinct.
\end{proof}
\section{A matched pair with a distributed sign}\label{net:section}

The record in~\eqref{eq:hidden} need not be readable by any individual prover. Even the
receivers of the phase can be more than two separate provers. We give a condition on the
stabilizer labels that suffices for the entire transfer of Section~\ref{lift:section}.

\begin{theorem}[A pair of quantum parties]\label{net:main}
Let $\rho$ be a fixed normalized stabilizer projector with one qubit per prover. Suppose no
marginal, including the whole state, is pure and nonproduct. Suppose there is a stabilizer
label supported on exactly two parties $A,B$, and the projections of the full stabilizer
label space at $A$ and at $B$ are both $\mathbb F_2^2$. Then
\[
                         \mathcal C(\rho)=\mathsf{N2EXP}.
\]
One round of polynomial-length classical questions, $O(\log(n+2))$ answer bits in total,
perfect completeness and inverse-polynomial rejection on no inputs suffice for the lower bound.
More precisely, for every family in Definition~\ref{cube:game} there is a uniform
polynomial-time classical verifier with these message bounds. For the classical table value
$\omega$ and its verifier value $\Omega$ on finite powers of $\rho$,
\[
               (1-\omega)/K_{\rm lift}(n)\le 1-\Omega\le 1-\omega
\]
with the polynomially bounded loss $K_{\rm lift}(n)$ of Theorem~\ref{lift:main}. The honest strategy
uses $N+1$ copies. Every prover remains separate, including in the soundness bound.
\end{theorem}

The plane condition concerns the projection of the \emph{full} space. Given the weight-two
label, a second label anticommuting with it locally at $A$ must do so at $B$ by global
commutation. Thus one plane
already implies the other. A repeated classical bit can give a weight-two label with only
lines at both endpoints. Such a label alone does not meet the hypothesis.

\subsection{A marginal and two conditional laws}

By local Clifford changes of basis take the weight-two word to be $Z_A Z_B$ up to sign.
Among stabilizers flipping $A$ (local label $X$ or $Y$) choose one, $g$, with
inclusion-minimal support $I$. It exists by the plane hypothesis and flips $B$ as well.
Ignore the provers outside $I$ throughout the verifier. Their local operations, with outputs
discarded, cannot affect the tested distribution. By~\eqref{stab:expansion} the marginal has
exactly the subgroup supported in $I$ as its stabilizer group. In this subgroup the words not
flipping $A$ form an index-two subgroup, with the other coset represented by $g$.

At each $i\in I\setminus\{A,B\}$ the nonflipping subgroup's projected space omits the
nonzero label $g_i$: otherwise multiplication by a nonflipping word would remove $i$ without
adding any site or changing the flip at $A$. The space is therefore zero or a line, and in
the latter case its generator anticommutes with $g_i$. At $A,B$ the nonflipping projections
are the $Z$ lines. By separate Clifford operations send $g_i$ to $X$ and each nonzero line
to the $Z$ line. The resulting generators, with signs corrected, are
\[
            X^{\otimes I},\qquad Z(d)=\bigotimes_{i\in I} Z_i^{d_i}\quad(d\in D_{\rm diag}),
       \qquad e_A+e_B\in D_{\rm diag}\le\mathbb F_2^I .
\]
Indeed the signs on $D_{\rm diag}$ form a character, which extends to a dot product on the whole space
and is removed by local flips. A single local $Z$ then corrects the remaining flip sign if
needed. All changes are fixed local unitaries, reversible also for an arbitrary strategy.

Put $\mathcal X=D_{\rm diag}^\perp$. Commutation gives $\mathbf 1\in\mathcal X$, and $y_A=y_B$ for
every $y\in\mathcal X$. The state is
\[
 \rho_I=\frac{1}{|\mathcal X|}\sum_{y\in\mathcal X}
             \bigl(|y\rangle\langle y|+|y\rangle\langle y+\mathbf 1|\bigr),
\]
by summing the diagonal subgroup and its coset. Dimension one for $\mathcal X$ would give
the pure nonproduct vector $(|0\rangle^{\otimes I}+|1\rangle^{\otimes I})/\sqrt 2$.
Choose a nonconstant word $\mathbf 1_{I_{\rm ph}}\in\mathcal X$, complementing it if necessary so that
$A,B\in I_{\rm ph}$, and put $I_{\rm rec}=I\setminus I_{\rm ph}$. Both sets are nonempty. For any fixed $j_0\in I_{\rm rec}$,
\[
 \mathcal X=\langle\mathbf 1_{I_{\rm ph}},\mathbf 1_{I_{\rm rec}}\rangle\oplus R,
 \qquad R=\{y\in\mathcal X:y_A=y_{j_0}=0\}.
\]
Indeed the two displayed generators independently set those two coordinates. In particular
both $A$ and $B$ have offset zero in $R$.

On $m$ copies put $M=\mathbb F_2^m$. Draw independent uniform $r\in R\otimes M$ and $t\in M$,
writing $r_i\in M$ for the string at $i$. For $H=I_{\rm ph},I_{\rm rec}$ set
\[
 |\psi_H(r,t)\rangle=2^{-m/2}\sum_{z\in M}(-1)^{t\cdot z}
                         \bigotimes_{i\in H}|z+r_i\rangle .
\]
Then $\rho_I^{\otimes m}$ is the average of the projectors onto
$|\psi_{I_{\rm ph}}(r,t)\rangle\otimes|\psi_{I_{\rm rec}}(r,t)\rangle$. In the expansion of such a projector,
averaging over $t$ forces the differences of the two $I_{\rm ph}$ indices and the two $I_{\rm rec}$ indices
to be the same $v\in M$. The ket position is uniform on $\mathcal X\otimes M$ by the direct
sum, and the bra position differs by $\mathbf 1\otimes v$, summed over all $v$. This is
exactly the tensor power of the displayed marginal.

Thus, conditional on $(r,t)$ and fixed questions, the replies on opposite sides of $I_{\rm ph}:I_{\rm rec}$
are independent. The records are latent variables and dependence within each side
is allowed. A different law applies when only $A,B$ are used: tracing out $I_{\rm rec}\ne\varnothing$
kills all nonzero common shifts, and the marginal is the uniform mixture of $|z,z\rangle$
for $z\in M$. Here the replies of $A,B$ are independent given $z$ and the questions.
We use these two decompositions separately, conditioning on $(r,t)$ or on $z$.
Each prover still acts locally. Merging $A,B$
would let the prover answering a diagonal tuple see which address the verifier chose for
comparison. We use a joint reply law on a side to analyze the $X$-table comparisons, never
to supply any prover with another's prompt.

\subsection{Questions and comparisons}

Use the padded game, notation and seventeen samplers of Section~\ref{lift:section}.
In particular the decision bound for the public scalar PCP is $2^{(n_{\rm exp}+2)^c}$ on an explicit
statement of length $n_{\rm exp}$, and the diagonal PCPPs use the symmetric decision bound $(n_{\rm exp}+n_{\rm imp}+2)^c$ for
explicit length $n_{\rm exp}$ and padded implicit length $n_{\rm imp}$, for sufficiently large fixed $c$.
The verifier times are polynomial in $n_{\rm exp}$ and the logarithm of the respective time bound,
as in Section~\ref{lift:pcp}. The verifier takes all products of signs, or equivalently
XORs of bits.
\begin{itemize}
\item For an $X$-table entry send the single address to each prover in $I_{\rm ph}$, taking the
bitwise XOR of their words. For a parity constraint give each prover in $I_{\rm rec}$ the tuple
prompt, taking their componentwise XOR as the tuple. Check its predicate and compare one
whole component to the $I_{\rm ph}$ entry. The tuple prompt omits the component choice.
\item In a singleton check on $X_g$, compare the $I_{\rm ph}$ entry with the XOR of the correcting
bits on $X_g$ at $I_{\rm rec}$. In the point comparison use the trace of the $I_{\rm ph}$ field word $Y$
against the scalar in $u$ and the very same $I_{\rm rec}$ correction on $X_u$ as in its singleton
check.
\item For a context give $A$ the context alone, decoding its answer into a legal tuple as
before. For a selected $X_g$ or fresh auxiliary cell, ask $I_{\rm ph}\setminus\{A\}$ for its
singleton signs and $I_{\rm rec}$ for its correcting signs, comparing their total product with $A$'s
cell. For a designated diagonal cell use only $B$'s uncorrected singleton opposite $A$.
In a purely diagonal tuple check likewise use just $A$ for the tuple, without the comparison
index, and $B$ for the selected address alone. All unused answers are ignored.
\end{itemize}
No singleton includes a flag for the enclosing test. In particular $A$'s and $B$'s $X_g$
addresses in the singleton check are their parity-table addresses, and $B$ and the other
respondents opposite a context see the same respective singleton prompts in every use of
that cell. The row and column share a single name for each fresh auxiliary cell, indexed
by the square parameters and position. Even a fresh cell whose honest shift happens to be zero can use a
correction; the designated diagonal cells shared with the diagonal checks never do.

Keep the full names and their laws. Calibration uses a uniform $u\in U$; slot translations
use the sampled edge $e$ and a uniform slot $h$; kernel translations use the same draw and
an independent uniform $u$, with shift $D_{\alpha(e,h)}V_u$. Each occurrence of a distribution
in a singleton, a link or scalar test, or a context uses the corresponding law, including
any padding bits of a name. In particular, repeated vectors or table names retain their
sampling weights. Conversely $F_{\alpha,i}$ has no edge or slot argument, and repeated addresses
in a constraint have the same singleton, even for proof bits. All parties get padded local
prompts and reply slots on a fixed schedule.

Fix a finite strategy, absorbing local processing into the measurements and fixing any
independent shared randomness. For diagonal checks use $B$'s majority bit at each address
on $|z\rangle$, with fixed ties. For parity checks, given $(r,t)$, sample a deterministic
table independently at each distinct address from the conditional distribution of the
\emph{whole} $I_{\rm ph}$ XOR there. Use the same table for all constraints. Only one entry is ever
compared to the $I_{\rm rec}$ tuple, so conditional independence across the cut gives exactly the
required comparison law. A violating table at arity $a_0>0$ costs at least $1/a_0$ in
rejection under uniform comparison: a passing tuple differs somewhere, even if the address
there occurs more than once. The corresponding diagonal bound is $1/(2a_0)$ by majority
and independence given $z$. The same conditional sampling works for comparison with a
single $I_{\rm rec}$ correction. This construction requires no joint measurement of different
addresses. With the sampling weights of Section~\ref{lift:section}, rejection $\varepsilon$
therefore gives the same $\delta=C_0\varepsilon$ bounds on violations, point comparison,
mean singleton errors and expected sums of incidence errors.

\subsection{Rounding the physical translation}

For any corrected cell $g$ write $B_{g,i}$ for the actual Hermitian sign contraction at
$i\in I_{\rm ph}\setminus\{A\}$ and $B_g=B_{g,B}$. Let $c_g(r,t)$ be the conditional expectation
of the \emph{product} of the $I_{\rm rec}$ correcting signs under their joint law.
For fixed $r,t$ the map
\[
 W_{r,t}|z\rangle=(-1)^{t\cdot z}\bigotimes_{i\in I_{\rm ph}\setminus\{A\}}|z+r_i\rangle
\]
is an isometry since $B$ is present. The effective comparison operator at $A$ is
\[
 R_g=\mathbb E_{r,t}\ c_g(r,t)
       \left(W_{r,t}^*\Bigl(\bigotimes_{i\in I_{\rm ph}\setminus\{A\}} B_{g,i}\Bigr)W_{r,t}\right)^{\mathsf T}.
\]
Indeed the conditional $I_{\rm ph}$ vector is $2^{-m/2}\sum_z|z\rangle W_{r,t}|z\rangle$, so an
answer contraction $O$ at $A$ has comparison correlation $2^{-m}\operatorname{Tr}(O R_g)$.
In particular $R_g$ is a Hermitian contraction. For an uncorrected diagonal comparison the
matched marginal instead gives $R_g=\operatorname{diag}(B_g)$.

Suppress $g$ in the Fourier coefficients and put
\[
 \widehat c_r(v)=\mathbb E_t\,c_g(r,t)(-1)^{v\cdot t},\qquad
 a_v^2=\mathbb E_r|\widehat c_r(v)|^2,\qquad \sum_v a_v^2\le1
\]
by Parseval. Since $r_A=r_B=0$, expansion gives
\begin{equation}\label{net:entry}
 (R_g)_{z,z+v}=(B_g^{\mathsf T})_{z,z+v}\,
 \mathbb E_r\left[\widehat c_r(v)
       \prod_{i\in I_{\rm ph}\setminus\{A,B\}}(B_{g,i}^{\mathsf T})_{z+r_i,z+r_i+v}\right].
\end{equation}
The factor outside the average is the transpose of one actual prover's contraction in
$A$'s coordinates. Its presence lets us bound the entries without choosing an origin
separately for each conditional state.

For a tested $X_g$ let $e_g$ be the singleton mismatch probability. With the normalized
squared norm $\|O\|_2^2=2^{-m}\operatorname{Tr}(O^*O)$, Cauchy--Schwarz gives
$\|R_g\|_2^2\ge(1-2e_g)^2\ge1-4e_g$. Put
$d_v=2^{-m}\sum_z|(B_g^{\mathsf T})_{z,z+v}|^2$. The remaining entries inside the product
in~\eqref{net:entry} have modulus at most one. Thus the squared mass of $R_g$ on shift $v$
is at most $d_v a_v^2$, and $\sum_v d_v\le1$. Choose $v_g$ maximizing $a_v^2$, with fixed
ties. Then
\[
 a_{v_g}^2\ge1-4e_g,\qquad
 \sum_{v\ne v_g}d_v a_v^2\le4e_g .
\]
On the chosen shift at least $1-8e_g$ of squared mass remains. Round its entries to unit
phases in conjugate pairs, choosing conjugate phases also at zeros and real signs for a
zero shift. This costs at most $8e_g$ in squared norm by $(1-u)^2\le1-u^2$ for
$0\le u\le1$. Discarding the other shifts gives a Hermitian unitary $U_g$ with
\[
 U_g|z\rangle\in\mathbb C|z+v_g\rangle,\qquad \|R_g-U_g\|_2^2\le12e_g .
\]
This is one translation of all $m$ bits, independent of both records.

Define $(-1)^{b_g(r)}$ to be the sign of $\widehat c_r(v_g)$, choosing $+1$ at zero.
The actual $I_{\rm rec}$ correction bit differs from $b_g(r)+v_g\cdot t$ with probability
\[
 \tfrac12\bigl(1-\mathbb E_r|\widehat c_r(v_g)|\bigr)
       \le\tfrac12(1-a_{v_g}^2)\le2e_g .
\]
The sampled $I_{\rm ph}$ bit differs with probability at most $3e_g$ by the singleton comparison.
Only the offset can depend on $r$; the shift is fixed.

For other cells round $R_g$ by spectral sign, which agrees with the diagonal majority for
uncorrected cells. These operators satisfy Lemma~\ref{lift:squares} with the same bounds:
for incidence error $\beta$ the dilation of $A$'s context gives squared error at most
$4\beta$ before rounding by the trace correlation above. Spectral rounding adds at most
$4\beta$ in squared distance, and $X_g$ rounding at most $12e_g$. The squared triangle
bound gives $16\beta$ or $8\beta+24e_g$, respectively. The remaining products in that
lemma are all on $A$'s space, with the same rounded operator at every occurrence. In
particular the calculation used separate singleton operators for the actual respondents.

\subsection{One calibration and one decoding}

Write $\rho_{\rm prox}$ for the proximity rejection ratio denoted by $\rho$ in
Section~\ref{lift:section}. Put
\[
 \theta=10^6(d+q/\gamma+1/\rho_{\rm prox}+1)\delta .
\]
Conditional on $(r,t)$ the sampled parity table is an ordinary function of its addresses.
The line and axis argument of Section~\ref{lift:section} therefore fits its point word by a
multilinear polynomial with mean error at most $5000d\delta$. Write $Y_{r,t}\in V$ for its
coefficient vector, including the dependence on the table draw. At a calibration point the
trace comparison uses exactly the correction just rounded. For either descriptor distribution
the sumcheck links use the original $I_{\rm ph}$ bit on $X_g$. The coefficients at a stage are fixed
before the next challenge, and the public scalar claim is fixed before the guessed field
value and proof coins. Thus the same link bound on disagreement of this bit with
$s_g\cdot Y_{r,t}$ is
\[
 \frac{(d+1)\delta+5000d\delta+q\delta/\gamma}{1-2d/q} .
\]
These bounds average over records and tables. Including the correction or singleton
discrepancy gives, in each of the three laws,
\[
          \Pr[b_g(r)+v_g\cdot t\ne s_g\cdot Y_{r,t}]\le\theta .
\]

Assume $\theta\le10^{-5}$. For each fixed $w\in M$ use the \emph{same} $r$ with $t$ and
$t+w$, sampling tables independently conditional on these two records. Both marginal laws
are unchanged. Add the two equations at the same name $g$: the offset $b_g(r)$ cancels.
In particular the fixed word $u\mapsto v_u\cdot w$ has mean distance at most $2\theta$
from $E_X(Y_{r,t}+Y_{r,t+w})$. Its nearest codeword $E_X(\Lambda w)$ is within $2\theta$
and unique by Lemma~\ref{lift:codes}. The sum of the fits at $w,w'$ differs from the fit
at $w+w'$ on at most $6\theta<3/8$ of the coordinates, so $\Lambda:M\to V$ is linear.
Put $J=\Lambda^{\mathsf T}$. Averaging over uniform $w$ detects each nonzero discrepancy
with probability $1/2$, giving $\Pr_u[v_u\ne JV_u]\le4\theta$. For each fixed $w$ the two
codewords just compared to the fixed word have mean distance at most $4\theta$, whence
\[
           \Pr[Y_{r,t}+Y_{r,t+w}\ne\Lambda w]\le11\theta .
\]
Adding the descriptor equations for the same two records and averaging over $w$ now gives
$\Pr_g[v_g\ne Js_g]\le2(2+11)\theta=26\theta$ in each descriptor law. The fit was to a
single word independent of $r$. Directions on unused physical coordinates
are included among the $w$'s.

We can now use the decoding proof of Lemma~\ref{lift:tail} with $\tau=\theta$. Indeed its
only physical inputs are the rounded context estimates on $A$, the uncorrected diagonal
law on $A,B$, and these three shift bounds. To spell out the resulting choices, the seed
proximity test and orientation contexts first give a nearest seed $x(z)$ with
\[
    \Pr_{z,u}[x(z+JV_u)\ne x(z)+V_u]\le19\theta .
\]
Conjugation of a diagonal sign by $U_u$ cancels its phases. Character averaging on
$h\mapsto x(z+Jh)+h$ bounds independent-pair disagreement by $26\theta$, excluding a
nonzero kernel of $J$ (which would force disagreement at least $1/2$). Rounding to a mode
on each coset gives $x^*(z+Jh)=x^*(z)+h$ exactly. Uniform $z$ gives a uniform seed and an
independent uniform coset $\xi$ of $J(V)$, preserved under every $Js_g$.

Within $\xi$ take the plurality of each rounded $F_{\alpha,i}$ on each fiber of
$P_\alpha x^*$. Kernel commutation and character averaging cost at most $36\theta$ in mean
bit error under the original slot distribution. The same cost applies after the actual slot
shift, since the seed is still uniform for each fixed edge, slot and coset. The derivative
square and diagonal product then give mean block distance at most $63\theta$ from the
rounded $G_{e,h}$ to the plurality word at $P_\alpha(x^*+s(e,h))$. This uses a uniform
coordinate and averages over occurrences of $\alpha$.

Apply proximity soundness to the raw diagonal word and proof \emph{before} replacing any
queried bit. The fitted seed block costs at most $27\theta$ in mean distance and the label
blocks at most $63\theta$ on average, giving mean distance at most $64\theta$ from the
replaced concatenation to the joint property. Below $3/(16(\ell+1))$ every block lies
within $3/16$ of its witness block, excluding the all-ones sentinel and forcing the same
seed and unique nearest label decodings. Decode each plurality word once per name and
address, with fixed ties. Averaging gives rejection at most $400(\ell+1)\theta$; fix one
coset for the entire game. Neither $r$ nor $t$ is an extra table argument.
For larger $\theta$ the bound $10^5(\ell+1)\theta$ is trivial. This proves the soundness
estimate with the $K_{\rm lift}(n)$ of Theorem~\ref{lift:main}, uniformly in the copy count.

\subsection{Separated honest measurements}

Use $N+1$ actual copies, with the last bit reserved for the squares. On either side $H=I_{\rm ph},I_{\rm rec}$
the tensor product of the bare flips by $v\in M$ has eigenvalue $(-1)^{v\cdot t}$ on
$|\psi_H(r,t)\rangle$, by changing the summation index. Thus for each requested linear
functional of the first $N$ bits of $t$, every prover on that side measures the corresponding
flip, and their XOR supplies the functional. All such flips commute locally, so this also
supplies entire tuple answers on $I_{\rm rec}$. A designated prover on each side inserts any public
constants. Point evaluations, line coefficient probes and the coefficients of each honest
sumcheck polynomial are binary linear in the record bits, since the other multiplier is
public. The scalar and its auxiliary proofs are public constants, with fixed arbitrary proof
bits for false guesses. The provers on $I_{\rm rec}$ can therefore answer using just their local
measurement outcomes and these constants.

On diagonal questions $A,B$ use their matched computational strings, taking the first $N$
bits as $x$. They use the encodings of $x$, $A_\alpha(P_\alpha x)$ and
$A_\alpha(P_\alpha(x+s(e,h)))$ for $Z,F,G$, the product $FG$ for the diagonal derivative
cell in signs, and common fixed proof choices for each word and public instance, perfect on
valid words and arbitrary otherwise. On context
questions $A$ alone uses the commuting measurements of Section~\ref{lift:section}, including
the spare-bit construction. Each corrected cell there is a reflection $O$ equal to a fixed
translation by $v$ with phases. Prover $B$ measures $O^{\mathsf T}$, every other prover in
$I_{\rm ph}\setminus\{A,B\}$ measures the bare flip by $v$, and every prover in $I_{\rm rec}$ measures that
same bare flip for the correction. Then $c_g(r,t)=(-1)^{v\cdot t}$, all additional flip
entries on shift $v$ equal one, and~\eqref{net:entry} gives $R_g=O$ exactly. This includes
the shared $X_g$ cells with $v=(s_g,0)$ and the fresh cells involving the spare bit. For
the designated diagonal signs $B$'s uncorrected measurement suffices. No prover needs the
selected context when answering a singleton, or any other prover's system or outcome.
Only the joint predicate can lose, and only on a losing seed and edge of the given tables.

\begin{proof}[Conclusion of the proof of Theorem~\ref{net:main}]
Taking suprema in the two strategy estimates gives the stated rejection inequalities.
These preserve perfect completeness against an inverse-polynomial rejection bound.
The verifier adds only routing and XOR over a fixed number of parties. The questions
remain polynomial in length, while constantly many words of $O(k)$ bits per party give
$O(\log(n+2))$ answer bits in total even at short input lengths. Theorem~\ref{cube:hard}
supplies three slots, value
one on yes inputs and rejection at least $10^{-5}/4$ on no inputs. Thus rejection on no
inputs is at least $10^{-5}/(4K_{\rm lift}(n))$ in the one-round game.
Theorem~\ref{quotient:main} gives the upper bound on the original source, with
all provers separate, even for adaptive quantum communication of polynomial total length.
\end{proof}

For example, take at least two receivers and a nonempty set of helpers holding independent
uniform bits. Give the receivers the equal superposition of the all-zero and all-one strings
with relative sign given by the parity of the helper bits. The pairwise receiver $Z$ products
and the simultaneous receiver flip times all helper $Z$'s stabilize this mixture and give
its normalized projector by the rank count. A marginal retaining a helper is mixed by its
classical bit, and without helpers the receivers have only the uniform matched diagonal law.
Thus the theorem covers both a split classical record and arbitrarily many receivers, with
their numbers fixed for each source. In contrast, hiding both independent signs of a Bell
pair in separate records gives generators $X_A X_B Z_C$ and $Z_A Z_B Z_D$ with no weight-two
label. One cannot take the unknown displacement to be a fixed zero offset in this argument.
The pair criterion is sufficient; its failure gives no converse classification.
\section{Hidden Bell phases in prime dimension}\label{prime:section}

Fix a prime $p$, put $\zeta=\exp(2\pi i/p)$ and define
\[
 |\psi_t\rangle=p^{-1/2}\sum_{z\in\mathbb F_p}\zeta^{tz}|z,z\rangle,
 \qquad
 \rho_{3,p}=\frac1p\sum_{t\in\mathbb F_p}
 |\psi_t\rangle\langle\psi_t|_{AB}\otimes |t\rangle\langle t|_C .
\]
For $p=2$ this is $\rho_3$. We now allow a quantum question and reply on just one link.
The verifier keeps a reference and tests interference between two positions in a cycle.
This lets us prescribe the order of a product of operators, in particular the direction of a
translation.

\begin{theorem}[One coherent link]\label{prime:main}
For each fixed prime $p$, $\mathcal C(\rho_{3,p})=\mathsf{N2EXP}$. The lower bound uses one
simultaneous round, polynomial-bit classical questions, $O(\log(n+2))$ classical reply bits in
total, and two qubits each way between the verifier and $A$. It has perfect completeness and
inverse-polynomial rejection on nonmembers in the gate model of this paper. The upper bound
allows the full public-schedule interaction.

The same conclusion holds, up to permuting the provers, for a three-site stabilizer projector
whose label space has dimension two, with nonzero local pairings of its two basis vectors at
exactly two sites and a one-dimensional projection at the remaining site.
\end{theorem}

We prove the transfer for Definition~\ref{cube:game} with seed, translations, address spaces
and linear maps over $\mathbb F_p$ instead of $\mathbb F_2$. The input is still a binary string
of length $n$. Labels may be strings of $p$-symbols, with the same singly exponential length
bound. Binary labels can use the symbols $0,1$ with validity checked by the predicate. For
such games we prove the two rejection inequalities of Theorem~\ref{lift:main}, with a polynomial
loss depending on the family and $p$. We keep the given fair-coin edge sampler. We will then
show how the proof of Theorem~\ref{cube:hard} supplies the required games.

\subsection{Testing an ordered product}

On $m$ copies let $M=\mathbb F_p^m$, $\Gamma_t|z\rangle=\zeta^{t\cdot z}|z\rangle$ and
$T_s|z\rangle=|z+s\rangle$. Conditional on uniform $t\in M$ at $C$, the vector on $AB$ is
$p^{-m/2}\sum_z\zeta^{t\cdot z}|z,z\rangle$. Again the two separate conditional laws of
Section~\ref{lift:pcp} hold: given $t$, the $AB$ pair is independent of $C$; ignoring $C$,
$AB$ are a uniform matched classical pair $z,z$. Write $\tau=p^{-m}\operatorname{Tr}$ for
the normalized matrix trace on a physical input, and $\|V\|_2^2=\tau(V^*V)$ even for a
rectangular map with this input. All private environments are local. We may pull back effects
to the original input and retain all discarded systems in isometric implementations.

At a singleton name $g$, $B$ answers $b\in\mathbb F_p$ with effects $M_{g,b}$ and $C$ answers
$c\in\mathbb F_p$ on its corresponding prompt. Define
\[
 B_g=\sum_b\zeta^b M_{g,b},\qquad c_g(t)=\mathbb E[\zeta^{-c}\mid t,g],\qquad
 R_g=\mathbb E_t\,c_g(t)\Gamma_t B_g^{\mathsf T}\Gamma_t^* .
\]
These are contractions: $B_g$ is the compression of a diagonal unitary by the isometry stacking
the square roots of the effects. Transposition in the matched basis preserves singular values.
For a diagonal name ignore $C$ and set $c=0$, so $R_g$ is diagonal with entries
$\mathbb E[\zeta^b\mid z,g]$. An inverse occurrence uses $R_g^*$ by negating $b-c$ in the
verifier's computation while keeping the prompts fixed. For a translation name $X_g$
we also use a classical singleton check: the replies of $A$ and $B$ must sum to $C$'s reply
modulo $p$. In that check and in every occurrence below, $B,C$ receive the very same respective
singleton prompts.

\begin{lemma}[Coherent cycle]\label{prime:cycle}
Let a word $w$ specify $l\ge2$ factors $S_0,\ldots,S_{l-1}$, each $R_g$ or $R_g^*$,
and a target $\zeta^a I$. There is a test using an $l$-dimensional quantum question and reply
at $A$ such that, writing $e_i$ for rejection conditional on edge $i$ of this word,
\[
 1-\|S_i\|_2^2\le4e_i,\qquad
 \|I-\zeta^{-a}S_0\cdots S_{l-1}\|_2^2
 \le 4l\sum_{i=0}^{l-1} e_i+16e_0.
\]
If the effective factors are unitaries satisfying the word, $A$ can pass perfectly.
\end{lemma}
\begin{proof}
Index the cycle from zero, and take $a_i=0$ except $a_{l-1}=a$. On a uniform edge
$i\to j=i+1\pmod l$, send $A$ the fixed classical description $w$ and the message half of
\[
 (|i\rangle_{\rm ref}|i\rangle_{\rm msg}+|j\rangle_{\rm ref}|j\rangle_{\rm msg})/\sqrt2.
\]
Keep the reference private. The description has the same starting vertex and order on every
edge; neither the chosen index nor its orientation is sent separately. Ask $B,C$ only the
singleton for $S_i$, ignoring $C$ if appropriate. Put $u=b-c$ for a direct occurrence and
$u=c-b$ for an inverse. On the reference and returned message project onto
\[
 (|i,i\rangle+\zeta^{u-a_i}|j,j\rangle)/\sqrt2
\]
and accept on success. No result is sent back. For $l=2$ the two orientations have the same
question state.

Let $V_w$ be the single isometry of $A$ on the message and its physical input, with output
the returned message and an arbitrary private environment. Write $V_i=\langle i|V_w|i\rangle$
for its matching input and output block, a contraction from the physical input to the
environment. This description includes strategies that try to measure the edge. The reference
eliminates all blocks with the wrong return label. With $\widetilde S_i=\zeta^{-a_i}S_i$ the exact score is
\[
 4(1-e_i)=\|V_i\|_2^2+\|V_j\|_2^2+2\operatorname{Re}\tau(V_j^*V_i \widetilde S_i).
\]
Indeed the overlap of the ket path $i$ with the bra path $j$ for a $B$ effect $E$ is
\[
 p^{-m}\sum_{x,y}\zeta^{t\cdot(x-y)}
 \langle y|V_j^*V_i|x\rangle\langle y|E|x\rangle
 =\tau(V_j^*V_i \Gamma_t E^{\mathsf T}\Gamma_t^*).
\]
The projection contributes $\zeta^{u-a_i}$ to this cross term. Sum over the effects and
conditional replies and average over $t$; the two diagonal terms use completeness of the POVMs.
Preparation and projection together supply the factor $1/4$.

Both squared block norms are at most one, and the real cross term is at most $\|S_i\|_2\le1$.
Thus each squared norm is at least $1-4e_i$, and the cross term at least $1-2e_i$, giving
the first assertion. Since $\|V_i\widetilde S_i\|_2\le\|V_i\|_2$, expansion gives
$\|V_j-V_i\widetilde S_i\|_2^2\le4e_i$. Multiply each such difference on the \emph{right} by
$\widetilde S_{i+1}\cdots \widetilde S_{l-1}$ and sum, with $V_l=V_0$. For $X=I-\widetilde S_0\cdots \widetilde S_{l-1}$ this gives
$\|V_0 X\|_2\le2\sum_i\sqrt{e_i}$. Since $XX^*\le4I$,
\[
 \|X\|_2^2-\|V_0X\|_2^2
 =\tau((I-V_0^*V_0)XX^*)\le4(1-\|V_0\|_2^2)\le16e_0.
\]
Cauchy--Schwarz gives the claimed bound. Conversely start with $V_0=I$ and take
$V_{i+1}=V_i \widetilde S_i$ for unitary factors satisfying the word. The cycle closes, and applying
$V_i$ controlled by the message label, returning that label unchanged, gives unit score.
\end{proof}

We use only $l=4$. Keeping the reference private forces one ordered product.
For instance, if the edge were disclosed to $A$,
it could choose the relative phase separately on each edge even for a false scalar identity.
All wires have fixed padded lengths on every branch, including dummy quantum registers at $A$
outside the cycle tests. Classical fields are dephased, and unused replies are ignored. No
additional wire at $B$ or $C$ reveals whether the singleton is in a cycle.

\paragraph{Honest orientation.}
For a target diagonal root or a flip $T_s$, $B$ measures the \emph{transpose} of the target,
reporting its eigenvalue exponent. For $T_s$ this is $T_{-s}$; $C$ reports $t\cdot s$ since
$\Gamma_t T_s \Gamma_t^*=\zeta^{t\cdot s}T_s$. The resulting $R_g$ is the target. On the classical
comparison $A$ too measures $T_{-s}$: the joint inverse translation has eigenvalue
$\zeta^{t\cdot s}$ on the conditional vector. The same prescription realizes any collection
of $\mathbb F_p$-linear probes of $t$ as sums, since inverse translations commute. Public
constants use one zero share. In particular $T_s^* Z T_s Z^*$ for $Z(z)=\zeta^{v\cdot z}$
is $\zeta^{v\cdot s}I$.

\paragraph{Rounding.}
Put $\kappa_p=\min_{a\ne0}|1-\zeta^a|^2=4\sin^2(\pi/p)$ and $A_p=8/\kappa_p$.
With singleton comparison error $e_g$, if $A_g$ is the first phase moment of $A$'s classical
reply, $\operatorname{Re}\tau(A_g R_g)\ge1-2e_g$ by averaging the phase of the sum minus
$C$'s answer. Hence $1-\|R_g\|_2^2\le4e_g$. On entries $(z+v,z)$ the multiplier of
$B_g^{\mathsf T}$ is $\alpha_v=\mathbb E_t c_g(t)\zeta^{v\cdot t}$. As in
Lemma~\ref{lift:single}, the squared masses of the transpose on these shifts sum to at most
one. Thus a maximizer $v_g$ has $|\alpha_{v_g}|^2\ge1-4e_g$. By Parseval the other squared
coefficients sum to at most $4e_g$. Discarding other shifts costs at most $4e_g$ in squared
norm, leaving mass at least $1-8e_g$. Rounding each retained entry to a unit phase costs at
most $8e_g$ more by $(1-r)^2\le1-r^2$ for $0\le r\le1$. We have a unitary
$U_g|z\rangle=\lambda_z|z+v_g\rangle$ with $\|R_g-U_g\|_2^2\le12e_g$. Neither Hermiticity
nor $U_g^p=I$ is required.

For two independent draws of $Y=\zeta^{v_g\cdot t-c}$ the mean squared separation is
$2(1-|\mathbb E Y|^2)\le8e_g$. Their disagreement probability is at most $A_p e_g$.
Error to a most likely value is no larger, so for a fixed offset $b_g$ the actual correction
is $v_g\cdot t+b_g$ except with probability at most $A_p e_g$, and the $AB$ sum except with
probability at most $(1+A_p)e_g$.

For every diagonal singleton round to the most likely symbol given $z$, with fixed ties,
using the same choice in all occurrences. If its phase mean is $r_z$, two independent draws
given $z$ differ with probability at most $2(1-|r_z|^2)/\kappa_p$. By Jensen, squared distance
of $r_z$ to the chosen root is at most four times this probability. For a cycle occurrence of
error $e_i$ the mean squared rounding cost is therefore at most $32e_i/\kappa_p$ by
Lemma~\ref{prime:cycle}. The same costs hold for adjoints. Diagonal proof bits outside cycles
need only plurality rounding.

\subsection{The prime-field transfer}

We give the changes to Section~\ref{lift:section}, including the estimates needed to use its
extraction argument. Choose $d$ with the same padding and time requirements, take $q=p^k$ the
least such power at least $(d+2)^2$, and ensure $q>C_{\rm L}d$ and $q\ge8d$. Use
$N=k2^d$, $V=\mathbb F_p^N$, $U=\mathbb F_q^d\times\mathbb F_q$ and $H=|U|$. All inner
field operations are polynomial-time, including construction by trial division. Extend the
seed by uniform $p$-symbols ignored in the predicate and projections. Pad labels to $N$ symbols
by zeros, requiring canonical label padding in a valid joint witness. Addresses not in the
image and unused slots have the conventions of Definition~\ref{cube:game}.

Use the vectors $V_u,W_j$ and codes $E_X,E_Z$ of Lemma~\ref{lift:codes} with trace-dual bases
over $\mathbb F_p$. For $u=(r,a)$, $j=(y,b)$ the pairing is still
$\operatorname{Tr}_{q/p}(ab\prod_i(1+r_i y_i))$. For a nonzero linear form, averaging an
additive character of its evaluation on $V_u$ over $a$ gives zero unless the corresponding
multilinear polynomial vanishes at $r$, and then gives one. Hence the character expectation
is at most $d/q$, whereas the symbol is nonzero with probability at least
$(1-1/p)(1-d/q)\ge3/8$. The same holds for $W_j$ and under any surjection onto a kernel.
In particular both codes have relative symbol distance at least $3/8$.

\paragraph{Samplers and formats.}
Keep the three named shift distributions $s_g=V_u,s(e,h),D_\alpha V_u$ of
Section~\ref{lift:section}, with elimination over $\mathbb F_p$. Use its three singleton
comparisons, point comparison, mask additivity and evaluation, axis test, and a link and a
public scalar test for each descriptor distribution. Use the seed and joint diagonal PCPPs
and the three four-factor words below instead of the squares and diagonal product. Give each
of these sixteen samplers weight $1/32$ and accept unused choices. The local prompt convention
of Section~\ref{lift:pcp} applies throughout. In particular the $X_g$ entry uses the same
$A,B$ pair of prompts as the classical singleton check; the direct point comparison uses the
same $C$ correction. A tuple at $C$ is a different prompt. Diagonal $B$ prompts for
$Z_j,F_{\alpha,i},G_{e,h,i}$ never acquire a context, word, bit index within a symbol or
comparison index. The entire cycle is a distinct classical prompt at $A$.

Parse classical replies in their specified alphabets, mapping unused physical bit patterns
to a fixed legal value in each field, consistently across tests. In additive checks use sums
of the two replies in $\mathbb F_p$ or the additive group of $\mathbb F_q$, componentwise.
Compare each component in full. For the public PCP use $p$-symbol sums with a
fixed binary decoding identical on $0,1$, comparing the entire sum to the tuple entry before
using its decoded bit. Given $t$, sample one such sum independently per distinct address from
its conditional law, as in Section~\ref{lift:pcp}. Given $z$ in the separate diagonal tests,
use the plurality table. Any proposed symbol different from the chosen plurality has probability
at most $1/2$, even in a tie, so the same tuple comparison bounds hold. These are statements
about individual comparisons with one fixed table law, each analyzed separately from the cycles.

To run in bounded time with fair coins, retain the given edge draw and the original independent
PCP and PCPP coins. For the other uniform choices of a sampler, group the independent draws
of prescribed sizes into \emph{one} tuple of cardinality $N_{\rm draw}$, including slots, stages, field
coordinates and masks as applicable. Reduce a uniform $\lceil\log_2 N_{\rm draw}\rceil$-bit integer modulo
$N_{\rm draw}$ and unpack by mixed radices. Each tuple has one or two preimages, hence density between
$1/2$ and $2$ relative to uniform. This bound persists under deterministic processing. The
integers have polynomial bit length. Sample the four cycle edges exactly; for tuple comparisons
use at least $1/(2r)$ mass per position for maximum constant arity $r\ge1$ by the unused-index
convention, checking nullary predicates directly. As before a zero line direction accepts.
Thus for physical rejection $\varepsilon$, $\delta=2^{18}(r+1)\varepsilon$ bounds each ideal
mean singleton or direct comparison error, constraint violation on the sampled or rounded tables,
and expected \emph{sum} of the four conditional edge errors in each word sampler. Indeed the
outer factor is $32$, tuple density and valid direction each cost at most two, and comparisons
cost at most $4r$ or the edge sum a factor four. All subsequent averages use ideal uniform
auxiliary draws, since the density estimate applies to the entire tuple.

\paragraph{Fitting the point table.}
Use the same $Y(r)$ field entry and compare $\operatorname{Tr}_{q/p}(aY(r))$ to $C$'s
$X_u$ correction. On a canonically parametrized uniform line $\lambda$, masks are in
$\mathbb F_p^{k(d+1)}$ and $l_\lambda$ takes values in $\mathbb F_p$. Test additivity on
independent uniform masks and test
\[
 l_\lambda(h+\mu(z,a))-l_\lambda(h)=\operatorname{Tr}_{q/p}(aY(\lambda(z)))
\]
with the uniform mask and field arguments of the binary test. Here $\mu$ is the linear mask
for trace evaluation on the $d+1$ coefficients.

For a fixed line table $l$ with additivity failure $\beta$, define $f(a)$ to be a most frequent
value of $l(x+a)-l(x)$ over $x$. For fixed $a$ the differences at independent $x,y$ agree
unless additivity fails on $(x+a,y-x)$ or $(x,y-x)$, each a uniform independent pair. Thus
the error to $f(a)$ is at most $2\beta$. When $6\beta<1$, for any $a,b$ some path
$x,x+a,x+a+b$ has all three differences equal to their chosen values, proving additivity of
$f$. Hence it is $\mathbb F_p$-linear, and averaging over $a$ gives distance to $l$ at most
$3\beta$. Otherwise any linear function costs at most $6\beta$. A linear mask functional is
exactly a coefficient string. Replacing the two marginally uniform masks therefore gives mean
trace error at most $13\delta$, hence field disagreement at most $26\delta$ since a nonzero
difference survives with probability $1-1/p$.

Apply the scalar theorem~\cite[Theorem~1.2]{hkss} to each fixed sampled table as in
Section~\ref{lift:section}: degree $d$, field size $q>C_{\rm L}d$, uniform incident points,
factor four below $0.01$ (zero by finiteness) and at most $100$ otherwise. Mean distance to a
total-degree fit is at most $2600\delta$. The same three-point axis determinant on that fit
fails with probability at most $7801\delta$. For a nonmultilinear fit the coefficient of a
power $a^h b$, $h\ge2$, on some axis is nonzero, so the failure probability including axis
selection is at least $(1-(d+1)/q)/d\ge1/(2d)$. Replacing bad fits by zero yields a
multilinear $P_t$ with dual coefficient list $Y_t$, still depending on the sampled table,
with mean field error at most $20000d\delta$. Therefore the error of
$b_u+v_u\cdot t=V_u\cdot Y_t$ is at most $(1+A_p+20000d)\delta$.

\paragraph{Arbitrary descriptors and offsets.}
For $s=s_g$ with primal coefficients $s_I$ use instead
\[
 B_s(r)=\sum_{I\subseteq[d]}s_I
       \prod_{i\notin I}(1-r_i)\prod_{i\in I}(2r_i-1).
\]
At Boolean support $S$ the coefficient of $s_I$ is zero unless $S\subseteq I$, then
$(-1)^{|I|-|S|}$. Thus for a monomial $r^J$ of $P_t$ the coefficient after Boolean summation
is $\sum_{J\subseteq S\subseteq I}(-1)^{|I|-|S|}$, one for $J=I$ and zero otherwise.
The trace of the Boolean sum of $P_tB_s$ is $s\cdot Y_t$. The product has individual degree
at most two. Use the same three-coefficient words at $(g,i,r_{<i})$ and the same $d+1$ links
as in Section~\ref{lift:section}, with $\mathcal S(0)+\mathcal S(1)$ for
each Boolean sum. The first trace compares with the actual $AB$ sum at $X_g$; the last link
uses $Y(r)c(g,r)$.

As in Section~\ref{lift:pcp}, the claim $B_s(r)=h$ with public input, descriptor and field
arguments is a deterministic singly exponential computation. Use the PCP of
\cite[Theorem~2.7]{meir} with rejection $\gamma$ when a uniform guess $h$ equals $c(g,r)$.
The scalar address excludes the guess and the coins, the proof address includes the statement
and index only. Hence scalar error is at most $q\delta/\gamma$. A wrong initial sum in a fixed
table can pass all ideal links only if some wrong polynomial collides with its prescribed
partial sum at a fresh challenge, probability at most $2d/q$ by prefix-only addressing.
Union bounding actual links and the terminal replacements, then adding the affine comparison
error, bounds failure of $b_g+v_g\cdot t=s_g\cdot Y_t$ in either descriptor distribution by
\[
 \left(1+A_p+\frac{d+1+20000d+q/\gamma}{1-2d/q}\right)\delta .
\]
The denominator is at least $3/4$. Honest partial sums, line coefficients and point evaluations
are linear in the useful record symbols; proofs for true scalar guesses are public constants.
No arbitrary record-dependent proof is read as a sum of two local replies.

\paragraph{Binary proximity and the three words.}
Let $b_p=\lceil\log_2 p\rceil$. For the diagonal PCPPs encode each raw $p$-symbol by its
$b_p$-bit integer representation. A query to a bit of a symbol requests the entire symbol,
compares it as such and uses the specified bit in the verifier predicate. Proof positions are
binary and have separate addresses. Long membership tests reject malformed encodings.
Use the two properties of Lemma~\ref{lift:tail}: a seed codeword, and a concatenation of a
seed codeword and $\ell$ label codewords satisfying $R$ with the indicated label formats.
For the latter also allow well-formed symbol strings with first block constantly the field
symbol $1$ in its prescribed encoding. A codeword takes this nonzero value on at
most $1/p$ of positions by averaging over the trace scalar. The lengths are $b_p H$ and
$b_p(\ell+1)H$ bits. Exact membership uses linear algebra over $\mathbb F_p$ and the long
predicate, in polynomial time in the combined length after checking lengths first. Thus the
symmetric time bound and explicit-input convention of Section~\ref{lift:pcp} apply to
\cite[Theorem~2.16]{meir}, with constant rejection ratio $\rho$. The expected distance of each
raw word to its property in \emph{symbols} is at most $b_p\delta/\rho$, since every changed
symbol costs at least one bit. This uses the rounded proof for the raw word, before any changes.

Write the following words with singleton names standing for their $R$ operators:
\begin{align*}
 X_u^* Z_j X_u Z_j^*&=\zeta^{W_j\cdot V_u}I,\\
 X_g^* F_{\alpha,i} X_g F_{\alpha,i}^*&=I &&(s_g=D_\alpha V_u),\\
 X_g^* F_{\alpha,i} X_g G_{e,h,i}^*&=I &&(s_g=s(e,h)).
\end{align*}
Use independent uniform $u,j$ in the first and the respective descriptor draws with independent
uniform coordinate $i\in U$ in the others. The slot is $h$ and $\alpha=\alpha(e,h)$.
The first term in the squared product error before rounding costs at most $32\delta$ on average
by Lemma~\ref{prime:cycle}. Telescope the four replacements, using operator norm at most one
on both sides. The two shift replacements cost at most $24\delta$ in sum of mean squares and
the diagonal replacements together at most $32\delta/\kappa_p$. By Cauchy--Schwarz on these
five errors, the mean squared defect is at most $5(32+24+32/\kappa_p)\delta$.
Since $(U_g^* F U_g)(z)=F(z+v_g)$ for a diagonal $F$, the phases of $U_g$ disappear. A
wrong symbol costs at least $\kappa_p$ in squared discrepancy. Thus each rounded symbol equation
fails with probability at most $(280+160/\kappa_p)\delta/\kappa_p$.

\paragraph{One physical map and one seed.}
Take the common error bound
\[
 \theta=\delta\max\left\{
 1+A_p+\frac{d+1+20000d+q/\gamma}{1-2d/q},\quad
 \frac{b_p}{\rho},\quad \frac{280+160/\kappa_p}{\kappa_p}\right\}.
\]
Assume $\theta\le10^{-5}$. For every fixed $w\in M$ subtract the affine equations at $t$ from
those at $t+w$, with uniform $t$ and independent conditional table samples. The offsets cancel.
The word $u\mapsto v_u\cdot w$ has mean distance at most $2\theta$ from
$E_X(Y_{t+w}-Y_t)$. As in the binary proof the unique nearest word $E_X(\Lambda w)$ is additive in
$w$ since $6\theta<3/8$. This implies $\mathbb F_p$-linearity. Put $J=\Lambda^{\mathsf T}$.
A nonzero discrepancy is detected by $1-1/p$ of uniform $w$, giving
$\Pr_u[v_u\ne JV_u]\le4\theta$. For each fixed $w$ the coefficient difference differs from
$\Lambda w$ with probability at most $4\theta/(3/8)\le11\theta$ by code distance. Hence subtracting
the two descriptor equations and averaging over $w$ gives
$\Pr_g[v_g\ne Js_g]\le2(2+11)\theta=26\theta$ in each descriptor law. This is an equality
test in the full shift space, including all spectator coordinates.

Let $x(z)$ be a nearest seed for the raw seed block $p_z$. Replacing the shift and both
endpoint symbols in the first word gives
\[
 \Pr_{z,u,j}[W_j\cdot(x(z+JV_u)-x(z)-V_u)\ne0]\le(1+4+2)\theta.
\]
Both endpoints are uniform independently of $j$. Detection by $W_j$ bounds the probability
of an incorrect seed difference by $19\theta$. For a finite-valued function represented by
its output indicator vector, independent-pair disagreement equals the nonconstant Fourier mass.
Disagreement across a random translate weights each such squared coefficient by
$1-\operatorname{Re}\mathbb E\chi(D_{\rm dir})$ for the direction $D_{\rm dir}$ and corresponding character
$\chi$, by expanding half the squared difference with complex conjugates. For $D_{\rm dir}=V_u$ or
its surjective image the ratio of independent to translated disagreement is thus at most
$1/(1-d/q)\le8/7$.

Apply this to $h\mapsto x(z+Jh)-h$ on $V$, averaging $z$. The independent disagreement is
at most $26\theta$. A nonzero kernel vector would give $p$ distinct outputs along each of its
orbits, forcing every atom to have mass at most $1/p$. Thus $J$ is injective. As in
Lemma~\ref{lift:tail}, on each coset $\xi$ take a representative $z_\xi$ and round
$x(z_\xi+Jh)-h$ to its most frequent value $a_\xi$. Put $x^*(z_\xi+Jh)=a_\xi+h$.
Error to the mode is bounded by independent disagreement, so the change costs at most
$26\theta$ and mean seed code error is at most $27\theta$. We have exact equivariance
$x^*(z+Jh)=x^*(z)+h$; the uniform seed and the uniform coset are independent.

\paragraph{Extraction and loss.}
After substituting $Js_g$, the second word fails with probability at most $27\theta$. Apply
the same character bound on each fiber of $P_\alpha$ at fixed coset, with direction
$D_\alpha V_u$. Rounding each coordinate of $F$ to a plurality on that fiber costs at most
$36\theta$ in mean symbol error, zero on singleton fibers. This defines a word per table name,
address and coset, shared across occurrences. For each fixed edge and slot the translated seed remains
uniform with unchanged coset, so this estimate also holds after the slot translation, with the
same averaging weights. The third word costs at most $27\theta$ after shift replacement.
Thus $G$ is within $63\theta$ in mean relative symbol distance of the projected word evaluated
at the translated address. This estimate averages over a uniform coordinate.

Now substitute the fitted seed and these projected words in the raw joint proximity estimate.
The triangle inequality gives mean symbol distance at most $\theta+63\theta=64\theta$ from
the joint property. Decode each projected word to a nearest codeword with fixed ties and map
malformed decoded labels to a fixed legal label. At distance strictly below $3/(16(\ell+1))$
from the property, the sentinel is excluded and each block is within half the code distance
of the witnessing block. Thus the seed agrees and every decoded label is exactly the valid
witnessing label. The tables reject with probability at most $400(\ell+1)\theta$ averaged
over cosets. Fix one coset after this average. For larger $\theta$ the trivial bound gives,
in all cases, classical rejection at most $10^5(\ell+1)\theta$. This is a polynomial multiple
of $\varepsilon$, uniformly in $m$, and passes to the supremum.

Conversely use $N$ copies, the matched computational seed, the encoded honest projected and
translated blocks and the diagonal proofs of Lemma~\ref{lift:tail}. The ordered words hold
exactly for these phases and translations. Use the controlled operations of
Lemma~\ref{prime:cycle} and the inverse translations for classical probes. Only the joint
sampler on a losing seed and edge can fail. No spare shared pair is needed. This proves the
rejection inequalities. The mask and prefix lengths are polynomial since $k=O(\log(n+2))$;
only constantly many field elements or smaller symbols occur in a reply. The cycle preparations
and projector dilations have fixed dimension and efficiently computable entries for fixed $p$.
If instead approximating these operations, a total operator-norm error below one twentieth of
the promised gap in their unitaries costs less than a tenth of the gap in trace norm by
telescoping, also on entangled inputs and through intervening channels. The thresholds can then
be adjusted; exact perfect completeness here refers to the ideal operations.

\subsection{Composition and scope}

\begin{proof}[Proof of Theorem~\ref{prime:main}]
Use the construction in the proof of Theorem~\ref{cube:hard}, with the same binary tableau,
$D_{\rm tab}$ Boolean variables and degree bound $B=2D_{\rm tab}$. Take a separate outer field of size $Q=p^{\kappa_{\rm out}}$,
with $\kappa_{\rm out}=\lceil\log_p((D_{\rm tab}+2)^6)\rceil+c_0$ for a sufficiently large fixed $c_0$ so that
$Q>C_{\rm L}B$, $Q\ge10^6$ and $Q\ge100(B+D_{\rm tab}+BD_{\rm tab})$. Compute the exponent by integer comparisons
in polynomial time in $n$. Use base-$p$ digits in a polynomial basis for field elements,
with the first irreducible in a fixed enumeration found in the long computation in
$\operatorname{poly}(Q)$ time. The Boolean circuit uses multiplication for AND, $1-x$ for
NOT and differences for equality. In~\eqref{cube:identities}, reducing each square by
$X_j^2-X_j$ and interpolating the multilinear remainder at $0,1$ work over this field as well.
The honest quotients have degree at most $2D_{\rm tab}-2$, and a failed identity has degree at most $2B$.

The hidden seed is the $2\kappa_{\rm out} D_{\rm tab}$ prime-field coordinates of uniform $(x,y)$. Keep the three slots,
using the identity projection for line coefficients, $x$ for numerators and $x+t y$ for the
point name $f_t$. These maps are $\mathbb F_p$-linear for fixed names. Reuse $f_0$ at zero,
for the equations and at the translated address $(x+s(t),y)$ of~\eqref{cube:poles}; neither
coefficient nor numerator table sees $t$. Index the distinct poles by the base-$p$ digits of
$1,\ldots,D_{\rm tab}$ and use the same ignored slots and zero shifts on skipped branches. Here $t$
denotes the outer scalar, unrelated to the physical record. Route by the short indices; labels
are the full lists of field coefficients in prime-field coordinates. All dense maps, labels
and long predicate evaluations still have size or time $\operatorname{poly}(D_{\rm tab},Q)$.

For an ideal uniform scalar the transverse-line argument is unchanged: the horizontal fraction
is less than $1/Q$. With each active branch error at most $\eta=10^{-5}$, scalar fitting over
this field gives distance $4\beta$ for $\beta=\eta+1/Q$ by~\cite[Theorem~1.2]{hkss}.
Since $12\beta<1-B/Q$, these fits are linear in the functional, giving vector distance at
most $4\beta/(1-1/Q)$. The anchor at zero therefore costs at most
$\eta+(\eta+4\beta/(1-1/Q))/(1-B/Q)<0.001$. A failed identity would reject with probability
at least $1-2B/Q-0.001$. For a forbidden variable the highest power still gives a pole of
that order except on at most $B/Q$ of base points, even for powers divisible by $p$.
Clearing all remaining denominators costs degree at most $BD_{\rm tab}$, and each nonpole translation
preserves the uniform point. Thus forbidden dependence would reject with probability at least
$1-(B+D_{\rm tab}+BD_{\rm tab})/Q-0.001$. Both contradict the branch bound. The honest extensions and cleared
numerators give perfection as before. Keep the two branch bits fair and draw the outer scalar
by the single modular sampler above. Its density is at least $1/2$ relative to uniform, so
nonmembers have rejection at least $10^{-5}/8$ for this actual short edge law. The transfer
just proved yields the claimed lower bound.

For the upper bound the stabilizers in the convention of Section~\ref{stab:section} are
$Z_A Z_B^{-1}$ and $X_A X_B Z_C$: the simultaneous flip contributes $\zeta^{-t}$.
The two generators are independent, so their common positive eigenspace has dimension $p$;
the $p$ orthogonal flagged vectors span it. Thus $\rho_{3,p}$ is its normalized projector.
The $AB$ marginal is the uniform matched mixture, and $AC$ and $BC$ are maximally mixed.
Thus every nonempty proper marginal is mixed. Theorem~\ref{stab:main} applies with three provers,
including quantum traffic, and gives the $\mathsf{N2EXP}$ upper bound.

Finally, in the stated two-generator case choose a generator basis with first label zero at
$C$ and second nonzero there. The other two local pairings are opposite by global commutation;
scale the second generator so they are $1,-1$ at $A,B$. The local symplectic changes of
Section~\ref{stab:section} take the ordered pairs to $(Z,X)$ and $(Z^{-1},X)$ respectively
and the second label at $C$ to $Z$. Pauli displacements at $A$ correct both eigenphases since
the two labels there form a basis. This gives exactly the source above.
\end{proof}

With zero label span at the third site instead, the two generators fix a pure entangled pair
and leave a maximally mixed spectator. For odd $p$, three nonzero local pairings can also sum
to zero, for example $1,1,-2$. That case and a classical-question implementation of the
odd-prime word test remain outside this argument.
\section{One question requiring many Pauli coefficients}\label{witness:section}

How much of the input must a strategy use to win a game on $\rho_3$?
Counting the copies needed across all questions could miss a simple strategy
that reads a different small set of Pauli observables on each question.
We give a game in which even one specified binary answer resists such a description.
The key is to test many derivatives of the \emph{same} sign. Their Fourier supports
will force the Fourier mass of that sign to spread over exponentially many blocks
in the number of required copies.

Fix any external common random seed before defining the observables of a strategy.
For a binary reply, compress all private operations, including local randomness and the preparation of
private ancillas, into a POVM on the original $m$ input qubits. Its sign observable
is the effect for zero minus the effect for one. Use the normalized Hilbert--Schmidt
norm $\|W\|_2^2=2^{-m}\operatorname{Tr}(W^*W)$. The phase-free Pauli strings
$\{I,X,Y,Z\}^{\otimes m}$ are orthonormal in this convention; let $\Pi_S$ project
onto the span of a set $S$ of these strings.

\begin{theorem}[Copy and single-question bounds]\label{witness:main}
For every sufficiently large input length $n$, put
\[
 k=\lceil\log_2((n+2)^2)\rceil,\qquad q=2^k,\qquad N=k2^n.
\]
There is a uniform polynomial-time one-round classical game on $\rho_3$ of
\eqref{eq:hidden}, using $O(n\log n)$ random bits and total question bits,
with at most four answer bits per player. There is perfect play on $N+1$ copies.
Every fixed strategy on $m$ copies with rejection probability $\varepsilon\le 10^{-10}$
has $m\ge N$. Moreover, the game fixes a singleton question $F$ for each of $A,B$,
independent of the strategy and all test parameters. For either sign observable
$W=A_F,B_F$ and every $S$,
\[
 \|W\|_2^2\ge 1-32\varepsilon,\qquad
 \|\Pi_S W\|_2\le \sqrt{|S|/2^N}+5100\sqrt{\varepsilon}.
\]
In particular, no linear combination of at most $2^{N-1}$ Pauli strings
approximates $W$ within $1/3$ in this norm.
\end{theorem}

The copies are the only shared resource in a fixed strategy. If a mixture using an
independent common seed has rejection at most $\varepsilon$, fix a seed with rejection
at most $\varepsilon$ and apply the theorem to that component. Averaging observables
over the seed could cancel even perfectly correlated signs by simultaneously reversing
both signs. Questions are simultaneous, as are answers, with no feedback. The rejection
probability is for the whole game.

\subsection{An alternating kernel and the game}

Use the field coordinates of~\ref{lift:codes} with $n$ variables. Write
$U=\mathbb F_q^n\times\mathbb F_q$, $u=(x,a)$, $j=(y,b)$, and let
$\operatorname{tr}$ be the field trace to $\mathbb F_2$. Let $\mathcal C_0$ be the
binary code of words $u\mapsto\operatorname{tr}(aP(x))$ for total degree at most
$n$, and $H$ its subcode for multilinear $P$. A nonzero polynomial vanishes on at
most an $n/q$ fraction of the points, and each nonzero value gives a balanced bit
as $a$ varies, by trace duality. Thus the encoding is injective with relative
distance at least $(1-n/q)/2\ge 3/8$, and $\dim_{\mathbb F_2} H=N$.

Identify $\mathbb F_2^N$ with field coordinates indexed by subsets of $[n]$. Put
\[
 V_u=\left(a\prod_{i\in I}x_i\right)_{I\subseteq[n]},\qquad
 [z,w]=\operatorname{tr}\sum_{I\subseteq[n]} z_I w_{[n]\setminus I}.
\]
This form is alternating since complementary sets occur in distinct pairs, and
nondegenerate by testing one complementary coordinate at a time. Every binary
linear functional on $V_u$ gives a word of $H$ by trace duality, with nonzero
functionals giving nonzero words. Hence $w\mapsto ([V_u,w])_{u\in U}$ is an
isomorphism onto $H$. We use the kernel
\[
 M_j(u)=[V_u,V_j]=\operatorname{tr}\left(ab\prod_{i=1}^n(x_i+y_i)\right).
\]
In particular, for every nonconstant character $\chi$ of $H$,
\begin{equation}\label{witness:gap}
 \Pr_{j\in U}[\chi(M_j)=-1]\ge 3/8:
\end{equation}
its exponent pulls back to a nonzero functional on $V_j$. The $M_j$ need not be
uniform in $H$.

\paragraph{Questions and comparisons.}
Use seven branches of probability $1/8$ each. All unused probability, here and
within tests, accepts. The three singleton types are $X_u,F,K_j$. A comparison
of a sign from $A$ at a variable asks $B$ for its singleton sign. Multiply this
by $C$'s sign on the same singleton, except at $F,K_j$ where $C$ is ignored.
Check equality with the indicated sign from $A$. Questions carry only their
local tags and arguments, padded to fixed lengths. In particular, $X_u$ names
only that point, $K_j$ only that index, and $F$ has no argument. No branch or
comparison selector is appended.

In a context test $A$ receives only the context
and returns all its signs. Decode into legal parities by determining a dependent
sign. Allocate probability $1/32$ to each incidence of a variable in a context,
comparing that position as above. Use the following array for the squares
of~\ref{lift:squares}, writing lower-case letters for cells:
\[
 \begin{array}{ccc}
 p&r&e\\ s&d&l\\ g&h&i
 \end{array}
\]
Each row and each column is a context. Apart from the specified singleton types,
a cell has a fresh singleton name consisting of square type, parameters and cell,
identical in both its contexts. The same rule applies to its correcting prompt at
$C$. In particular, neither singleton respondent is told the chosen context.

\begin{enumerate}
\item Three branches compare $A$'s own singleton with the corrected answer at
$X_u,F,K_j$, respectively, with $u$ or $j$ uniform where applicable.
\item In the kernel branch choose independent uniform $u,j$. For $M_j(u)=0$
use one joint context $X_u,K_j$ without parity. For $M_j(u)=1$ set
$r=X_u$, $s=K_j$ in the array. All parities are positive except the last
column, which is negative. These tests have two and eighteen incidences,
respectively.
\item In the derivative branch take uniform $j$ and set $r=F$, $s=X_j$.
Add the \emph{same} $K_j$ to row two and column three. Row two measures four
signs jointly but imposes only $sdl=+1$; column three imposes $eliK_j=+1$.
All other contexts have positive parity. There are twenty incidences.
\item The last two branches test lines, as detailed below.
\end{enumerate}

\paragraph{Line tests.}
Sample a uniform base and direction in $\mathbb F_q^n$, accepting on zero
direction. Canonicalize the line $\ell$ by scaling the first nonzero direction
coordinate to one and choosing the base with that coordinate zero. Each line has
$q(q-1)$ original descriptions, so conditional on validity we have a uniform
line; a uniform $z\in\mathbb F_q$ then gives a uniform point $\ell(z)$.
Write $R=k(n+1)$ for the binary length of the coefficient vector of a univariate
polynomial of degree at most $n$. Let $\lambda(z,a)\in\mathbb F_2^R$ be the mask
whose dot product with this vector is $\operatorname{tr}(aP(z))$; its entry for
power $b$ and basis element $\theta$ is $\operatorname{tr}(a\theta z^b)$.

An $AB$ line probe at $(\ell,h)$ sends that probe to both players and takes
the XOR of their bits. An $AB$ point probe at $u$ uses exactly their two
$X_u$ singleton prompts and takes the XOR, \emph{without} helper correction.
In each branch $C$ receives only the line and the ordered tuple of masks.
Each of the three listed comparisons has probability $1/4$;
only the corresponding $AB$ probe is sent.
\begin{itemize}
\item For linearity take independent uniform $h,h'\in\mathbb F_2^R$. Ask $C$
for bits at $h,h',h+h'$, decoded with XOR zero. Compare one of the three bits
to its line probe.
\item For evaluation choose independent uniform $z,a\in\mathbb F_q$ and
$h\in\mathbb F_2^R$. Ask $C$ for bits at $h,h+\lambda(z,a)$. Compare the first
or the second to its line probe, or their XOR to the point probe at $(\ell(z),a)$.
\end{itemize}
All descriptions use constantly many field vectors, masks and tags. Since
$q<2(n+2)^2$, even trial division to find an irreducible binary polynomial of
degree $k$ takes polynomial time. The product formula for $M_j(u)$ avoids
expanding $V_u$. This gives the asserted costs by a single algorithm ignoring
the input contents.

\subsection{Perfect play}

Write the computational input on $N+1$ copies as $(z,c)$ with one spare bit $c$.
Choose a quadratic $\mathcal Q$ with polarization $[\cdot,\cdot]$ by taking the strict
upper triangle of the binary matrix of the form. On $A$ use translation by
$(V_u,0)$ for $X_u$ and diagonal signs
\[
 F(z)=(-1)^{\mathcal Q(z)},\qquad K_j(z)=F(z+V_j)F(z)=(-1)^{\mathcal Q(V_j)+[z,V_j]}.
\]
Thus $K_j$ is invariant under translation by $V_j$, and changes by the factor
$(-1)^{M_j(u)}$ under translation by $V_u$. This gives the required commuting
pairs and the two types of square in~\ref{lift:squares}. Explicitly, flip $c$
for $p$ and use $(-1)^c$ for $d$ in a negative square, $K_j(z)^c$ in a derivative
square. Then $pd=\kappa dp$ and $rs=\kappa sr$ with common central sign
$\kappa=-I$ or $K_j$, respectively. The other basic pairs commute. Taking
$e=pr$, $l=sd$, $g=ps$, $h=rd$ gives $gh=hg=\kappa el=\kappa le$; set $i=gh$.
These commuting contexts have all the specified parities, including the extra
joint measurement of $K_j$ in row two.

Every cell is a signed translation with a fixed shift $v$. Player $B$ measures
the transpose of the target, and $C$ returns $(-1)^{t\cdot v}$ from the flag
string $t$ when a correction is requested. Indeed conjugation by the diagonal
phase $\Gamma_t(z')=(-1)^{t\cdot z'}$ multiplies the target by this sign, giving
perfect agreement on the conditional Bell vector. The ignored corrections are
one. Joint measurements at $A$ retain these marginals.

By trace duality $t\cdot(V_u,0)$ is the trace encoding of a multilinear polynomial
with coefficients binary-linear in $t$. Restricting to $\ell$ gives a degree at
most $n$ polynomial whose coefficient vector is $W_\ell t$ for a binary linear
map $W_\ell$. At mask $h$, both $A$ and $B$ measure translation by
$W_\ell^T h$, so their XOR is $h\cdot W_\ell t$. Player $C$ computes the tuple
directly. Evaluation at the mask $\lambda(z,a)$ gives just the required point
parity, proving perfect play.

\subsection{Decoding all physical directions}

Fix a strategy of rejection $\varepsilon\le 10^{-10}$. For a singleton $a'$
write $B_{a'}$ for its sign observable and $c_{a'}(t)$ for the conditional mean
of the correcting sign (one when ignored). Use the effective contraction
\[
 R_{a'}=\mathbb E_t\, c_{a'}(t) \Gamma_t B_{a'}^T \Gamma_t
\]
of~\ref{lift:single}. Indeed, conditional on $t$, the $AB$ vector is
$2^{-m/2}\sum_z(-1)^{t\cdot z}|z,z\rangle$ and $C$ is independent of it.
For an incidence of error $\beta$, let $V$ stack the square roots of $A$'s
context effects and $S_{a'}$ read the decoded sign on the outcome register.
With rectangular norms normalized by the input dimension, the correlation
$2^{-m}\operatorname{Tr}(V^*S_{a'}V R_{a'})=1-2\beta$ gives
\[
 \|S_{a'}V-VR_{a'}\|_2^2\le4\beta,\qquad 1-\|R_{a'}\|_2^2\le4\beta
\]
by expansion and Cauchy--Schwarz, respectively. The same deficit bound holds
for $V^*S_{a'}V$. Denote the singleton comparison errors by $e_u,e_F,e'_j$ in
the order $X_u,F,K_j$. Each mean is at most $8\varepsilon$.

Apply the single-shift estimate of~\ref{lift:single} at $X_u$. There is a
Hermitian unitary $U_u$ with shift $v_u\in\mathbb F_2^m$ and unit phases such
that $\|U_u-R_{X_u}\|_2^2\le12e_u$. The actual helper bit differs from
$b_u+v_u\cdot t$ with probability at most $2e_u$. Both choices are fixed
before conditioning on $t$: $v_u$ maximizes the absolute Walsh coefficient of
$c_{X_u}$ and $b_u$ records its sign. In fact that coefficient has square at
least $1-4e_u$, since each shift block of the transpose is multiplied by the
corresponding coefficient. Parseval leaves squared mass at most $4e_u$ off
the chosen shift, so rounding the remaining entries in conjugate pairs costs
at most $8e_u$ more. At $F,K_j$ averaging over $t$ leaves exactly the diagonal
of $B_{a'}$. Round these diagonals to signs $f,g_j$, with squared errors at
most $4e_F,4e'_j$, respectively. Fix ties once throughout.

\paragraph{A classical table for the line tests.}
Condition on $t$ for this step only. For each distinct $AB$ probe sample one
bit from its conditional parity law, and for each $C$ prompt sample one tuple
from its conditional answer law, independently across table entries. These
artificial tables preserve every line comparison and the singleton $X_u$
comparison: each reads only one $AB$ parity and one independent $C$ answer
given $t$. In particular, the point table $p(u)$ is shared across all lines
and singleton checks. This does not assert a joint measurement for incompatible
questions at either player.

Write $l_\ell(h)$ for the sampled line table. On valid lines the two identities
\begin{align*}
 l_\ell(h)+l_\ell(h')&=l_\ell(h+h'),\\
 l_\ell(h)+l_\ell(h+\lambda(z,a))&=p(\ell(z),a)
\end{align*}
each fail with mean probability at most $64\varepsilon$, including the average
over $t$ and tables. Indeed a failed identity forces a failed comparison at
some position, even with repeated masks. The branch, valid direction and
position probabilities multiply to at least $(1/8)(1/2)(1/4)$.

Fix the tables. For a line with additive failure $\delta_\ell$, set
$\chi_{\rm mask}(h)=(-1)^{l_\ell(h)}$. Walsh orthogonality gives
\[
 1-2\delta_\ell=\sum_w\widehat \chi_{\rm mask}(w)^3\le\max_w\widehat \chi_{\rm mask}(w),
\]
since the squares sum to one. Thus a character agrees except on a fraction
at most $\delta_\ell$; interpret its index as coefficients of $P_\ell$.
Both evaluation masks are marginally uniform. Replacing both by the character
therefore gives, for the table-dependent error
\[
 \beta=\Pr_{\ell,z,a}[p(\ell(z),a)\ne\operatorname{tr}(aP_\ell(z))],
 \qquad \mathbb E\beta\le(1+2)64\varepsilon=192\varepsilon.
\]

For each $x$ minimize $d_x(y)=\Pr_a[p(x,a)\ne\operatorname{tr}(ay)]$ over
field symbols $y$, obtaining $y_*(x)$. For $x=\ell(z)$ and $y=P_\ell(z)$,
\[
 \tfrac12\mathbf 1_{y_*(x)\ne y}\le d_x(y_*(x))+d_x(y)\le 2d_x(y).
\]
Thus the field disagreement is at most $4\beta$ and the bit cost of replacing
$p$ by the encoding of $y_*$ is at most $\beta$. Use the classical low-error
line theorem of Friedl and Sudan in the form of \cite[Theorem~1.2]{hkss}:
for $q$ larger than an absolute constant times the degree and uniform line and
point disagreement at most $0<\delta<0.01$ with degree-bounded line polynomials,
the point function is within $4\delta$ of a polynomial of that total degree
or less. Here both dimension and degree are $n$ and $q/n\to\infty$. For
$0<4\beta<0.01$ this gives field distance at most $16\beta$, costing only
$8\beta$ in trace bits. At zero use arbitrarily small positive tolerances and
finiteness. For $4\beta\ge0.01$ use $1\le400\beta$. Consequently for each
table $\operatorname{dist}(p,\mathcal C_0)\le400\beta$ in relative Hamming
distance, before averaging over the tables.

\paragraph{Canceling the offsets.}
Define $\mathcal W(w)(u)=v_u\cdot w$ and $b_*=(b_u)_u$. Singleton consistency and the
helper estimate give $\mathbb E\operatorname{dist}(p,b_*+\mathcal W(t))\le24\varepsilon$.
Hence $\Delta(t)=\operatorname{dist}(b_*+\mathcal W(t),\mathcal C_0)$ satisfies
$\mathbb E_t\Delta(t)\le(400\cdot192+24)\varepsilon=76824\varepsilon$.
For \emph{each} $w$ add nearest words at $t,t+w$. The same offset cancels, so
\[
 \operatorname{dist}(\mathcal W(w),\mathcal C_0)\le
 \mathbb E_t[\Delta(t)+\Delta(t+w)]\le153648\varepsilon=: \rho.
\]
Since $3\rho<3/8$, there is a unique nearest word $\Lambda_{\rm code}(w)$, and
$\Lambda_{\rm code}(w)+\Lambda_{\rm code}(w')+\Lambda_{\rm code}(w+w')$ has weight at most $3\rho$ and hence vanishes. We have
one linear map $\Lambda_{\rm code}:\mathbb F_2^m\to\mathcal C_0$ on all physical directions.

\subsection{From the square comparisons to the copy bound}

Round every auxiliary $R_{a'}$ once by spectral sign. Its squared rounding cost
is at most $1-\|R_{a'}\|_2^2\le4\beta$ at each incidence. For the special
cells use $U_u,f,g_j$ as above. Write $H_{a'}$ for the chosen reflection and
$\eta=\|S_{a'}V-VH_{a'}\|_2$ for each incidence. Squaring the triangle
inequality gives $\eta^2\le16\beta$ for an auxiliary cell and $8\beta$ plus
$24e_u,8e_F,8e'_j$ respectively for the three special types. In each of the
kernel and derivative branches $\mathbb E\sum\beta\le256\varepsilon$ by the
incidence weights. Each special type occurs at most twice, so in either branch
\[
 \mathbb E\sum\eta^2\le
 \bigl(16\cdot256+2\cdot8(24+8+8)\bigr)\varepsilon=4736\varepsilon.
\]
These averages use the original uniform parameters, without conditioning on the kernel bit.

For clarity, the incidence argument of~\ref{lift:squares} transfers an equality
of signed products within one context at a norm cost of the sum of its $\eta$'s,
counted with multiplicity: telescope each product through its isometry $V$ and
remove $V$ by isometry. Only the resulting input operators, identical for
identical singleton names, are used across contexts. Writing cell letters for
these operators and $\simeq$ for the charged replacements, the negative square
gives
\[
 psrd\simeq gh\simeq i\simeq-el\simeq-prsd.
\]
Cancel $p,d$. Each of eighteen incidences was used once. A commuting context
costs twice each of two errors. Cauchy--Schwarz thus gives
\begin{equation}\label{witness:comm}
 \mathbb E_{u,j}\|U_u g_j-(-1)^{M_j(u)}g_j U_u\|_2^2
 \le18\cdot4736\varepsilon\le90000\varepsilon.
\end{equation}
Here and below we identify diagonal matrices with their functions.

For the derivative square the chain is
\[
 psrd\simeq gh\simeq i\simeq elg_j\simeq prsdg_j.
\]
After canceling $p$, move $g_j$ left past $d$ using row two, at additional cost
twice the errors of $d,K_j$ there. Cancel $d$ on the right to get
$sr\simeq rsg_j$. Left multiplication by $sr$ gives $srsr\simeq g_j$ without
assuming centrality of the rounded $g_j$. Each incidence is used at most three
times. As $s=U_j$, $r=f$, Hermiticity cancels the two phases from $U_j$ and
$srsr$ is the diagonal derivative $d_j(z)=f(z+v_j)f(z)$. Hence
\[
 \mathbb E_j\|g_j-d_j\|_2^2\le9\cdot20\cdot4736\varepsilon\le10^6\varepsilon.
\]
Replacing $g_j$ by $d_j$ in \eqref{witness:comm} adds at most twice their
distance in norm, giving squared mean at most $(2\cdot90000+8\cdot10^6)\varepsilon$.
Right multiplication by $U_u$ turns conjugation into translation by $v_u$.
In the Walsh basis opposite signs have squared difference four, so
\[
 \mathbb E_j\sum_w|\widehat d_j(w)|^2
 \Pr_u[\mathcal W(w)(u)\ne M_j(u)]\le2.1\cdot10^6\varepsilon.
\]
If $\Lambda_{\rm code}(w)\ne M_j$, the probability is at least $3/8-\rho\ge1/8$ by code
distance. For $s\in\mathcal C_0$ let $P_s$ project onto Walsh frequencies
with $\Lambda_{\rm code}(w)=s$, taking zero for an empty fiber. We conclude that
\begin{equation}\label{witness:fiber}
 \mathbb E_j\|d_j-P_{M_j}d_j\|_2^2\le16.8\cdot10^6\varepsilon.
\end{equation}
If $H\cap\operatorname{im}\Lambda_{\rm code}$ were proper in $H$, some nonconstant character of
$H$ would be trivial there. By \eqref{witness:gap} at least $3/8$ of the $j$'s
would have empty target fiber and hence loss one. This contradicts
\eqref{witness:fiber}, whose right side is at most $0.00168$. Thus
$H\subseteq\operatorname{im}\Lambda_{\rm code}$ and $m\ge N$.

\subsection{Spreading the mass of one observable}

The copy argument alone does not prevent each question from using just one
Pauli string. We now use that all $d_j$ are derivatives of one $f$. Put
$r_s=\|P_s f\|_2$, so $\sum_s r_s^2=1$, and $h_j=P_{M_j}d_j$. For a nonempty
fiber $w_0+\ker \Lambda_{\rm code}$, Walsh orthogonality gives
\[
 (P_s g)(z)=\mathbb E_{a\in(\ker \Lambda_{\rm code})^\perp}(-1)^{w_0\cdot a}g(z+a).
\]
Thus $\|h_j\|_\infty\le1$ even allowing empty fibers. Multiplication adds
frequency labels under $\Lambda_{\rm code}$, so $P_s(h_j f)=h_j P_{s+M_j}f$. Translation
preserves every block norm. From $f(\cdot+v_j)=d_j f$ we get
\[
 (r_s-r_{s+M_j})_+\le\|P_s((d_j-h_j)f)\|_2.
\]
Summing squares costs at most $\|d_j-h_j\|_2^2$ since $|f|=1$. The negative
parts have the same squared sum by the involution $s\mapsto s+M_j$. Thus
in counting norm, with $\tau$ denoting translation,
\[
 \mathbb E_j\|r-\tau_{M_j}r\|_{\ell^2}^2\le33.6\cdot10^6\varepsilon.
\]
Let $\bar r$ be the average of $r$ on each coset of $H$ in $\mathcal C_0$.
On each coset the averaged squared difference has Fourier multiplier
$4\Pr_j[\chi(M_j)=-1]$, zero on constants and at least $4\cdot3/8$ otherwise
by \eqref{witness:gap}. Parseval and Cauchy--Schwarz therefore give
\[
 \|r-\bar r\|_{\ell^2}^2\le22.4\cdot10^6\varepsilon,
 \qquad \bar r_s\le |H|^{-1/2}=2^{-N/2}.
\]
Any set of $n_{\rm freq}$ Walsh frequencies meets at most $n_{\rm freq}$ blocks. Restricting
$\bar r+(r-\bar r)$ to those blocks bounds the captured norm by
$\sqrt{n_{\rm freq}/2^N}+5000\sqrt{\varepsilon}$. The diagonal $f$ has only $I,Z$ Pauli
factors, with exactly its Walsh coefficients, so the bound applies to $\Pi_S f$
with $n_{\rm freq}=|S|$.

Finally $R_F=\operatorname{diag}(B_F)$, so orthogonality gives
\[
 \|B_F-f\|_2^2=\|B_F\|_2^2-\|R_F\|_2^2+\|R_F-f\|_2^2\le8e_F.
\]
Compressing the singleton dilation residual by $V^*$ and adding the rounding
error gives $\|A_F-f\|_2\le4\sqrt{e_F}$. Both squared norms are at least
$1-4e_F$ by the singleton correlation and $\|B_F\|_2\ge\|R_F\|_2$.
Since $e_F\le8\varepsilon$, these bounds give the two inequalities of
Theorem~\ref{witness:main}. For $|S|\le2^{N-1}$ the projection norm is at most
$1/\sqrt2+0.051<0.759$, leaving squared error at least
$1-32\cdot10^{-10}-0.759^2>1/9$ even for the best coefficients. This completes
the proof.\hfill$\square$

\paragraph{What is being counted.}
An input Pauli algebra generated by $d$ binary independent labels spans at most
$2^d$ strings up to phase. Thus even an algebra chosen just for $F$ with $d<N$
cannot contain a $1/3$-approximation to the answer observable. This applies to
an input channel whose adjoint has range in that algebra, regardless of subsequent
private computation, and survives Clifford relabeling. A small output register alone permits
a sign observable with arbitrary Pauli support. The lower bounds
are exponential in $n$ for physical copies and doubly exponential in $n$ for
Pauli terms. The perfect strategy nevertheless specifies
$F$ by a simple quadratic form. Neither a complexity-class separation nor a
dimension bound for arbitrary shared states is needed or implied here.
\section{Noise in the sign record and perturbations at fixed spectrum}\label{phase:section}

There are two different ways to disturb the hidden sign in~\eqref{eq:hidden}.
Corrupting the record at $C$ leaves the marginal at $A,B$ unchanged. Biasing
which sign is sent changes that marginal, even if the bias is arbitrarily small.
We first compare a noisy record with no information at all. The comparison is
uniform in the number of copies, which matters even for perfect completeness.

Write $\mathcal C_1(\rho)$ for the variant of $\mathcal C(\rho)$ with completeness
one: on yes inputs the supremum must equal one, whether attained or not. In both
classes we use the public schedule, polynomial total traffic in both directions,
uniform polynomial-time verifier and efficiently specified inverse-polynomial gap
in the input length $n$. All language statements are for fixed sources with entries
approximable to error $2^{-b}$ in time polynomial in $b$. The finite inequalities
and the geometric assertions below need no computability hypothesis.

\subsection{A noisy classical record}

Fix two states $\sigma_0,\sigma_1$ of the provers other than $C$. On each site
draw a uniform bit $t$, supply those provers with $\sigma_t$ and give $C$ the
classical bit $h=t\oplus e$, where $e$ is independent with $\Pr(e=1)=\eta$.
Denote this source by $\tau_\eta$, with independent draws on distinct sites.
At $\eta=1/2$ the source is $\bar\sigma=(\sigma_0+\sigma_1)/2$ together with a
private fair bit at $C$. For a fixed verifier and input let $\omega_\eta$ be the
supremum score on $\tau_\eta$ and write $\omega_{\rm ind}=\omega_{1/2}$.
In the Bell case $\sigma_t=\Phi_t$, where $\Phi_t$ projects onto
$(|00\rangle+(-1)^t|11\rangle)/\sqrt2$, write $\rho_{3,\eta}=\tau_\eta$;
thus $\rho_{3,0}=\rho_3$.

\begin{theorem}[Noise in the record]\label{phase:noise}
Let $0<\eta<1/2$, $p=2\eta$, $r=1-2\eta$ and $\Delta=1-\omega_{\rm ind}$.
For every finite interaction,
\[
 \omega_{\rm ind}\le\omega_\eta,\qquad
 \omega_\eta=1\quad\Longleftrightarrow\quad\omega_{\rm ind}=1.
\]
If $L_C$ qubits cross the interface of $C$ in total and $\Delta>0$, then
\begin{equation}\label{phase:rank}
 1-\omega_\eta\ge (\Delta/2)^{1/p}
      (1+4/\Delta)^{-4^{L_C}(1/p-1)}.
\end{equation}
Suppose $C$ receives only an initial classical question chosen independently of the
source before any interaction and returns one classical answer from an alphabet of
size $b_C$. Then, regardless of the question alphabet,
\begin{equation}\label{phase:answer}
 1-\omega_\eta\ge b_C^{1-1/p}\Delta^{1/p}.
\end{equation}
For interleaved classical messages at $C$ one may replace $b_C$ by the number of
possible transcripts at $C$. One may omit an initial classical question chosen
independently of the source before any interaction, taking the maximum over its
values. A first question sent after interaction with another prover counts toward
the transcript. Other links may be quantum.

For the Bell case,
\[
 \mathcal C_1(\rho_{3,\eta})=\mathsf{NEXP},\qquad
 \mathsf{NEXP}\subseteq\mathcal C(\rho_{3,\eta})\subseteq\mathsf{N2EXP}.
\]
In fact, for total traffic $L$, put $N_{\rm hist}=4^L$ and $\delta=\varepsilon/N_{\rm hist}$.
For $0<\varepsilon<1$ every finite Bell strategy can be replaced, losing at
most $\varepsilon$ in score, by one using at most
\begin{equation}\label{phase:copies}
 N_{\rm hist}\delta^{-2}\frac{\log(1/\delta)}{\log(1/r)}
\end{equation}
actual copies of $\rho_{3,\eta}$.
\end{theorem}

\begin{proof}
Prover $C$ can discard the record and sample private fair bits. This proves
monotonicity in the stated direction. For the converse at value one, fix a
strategy on $m$ sites, fixing any independent common random seed first. Use
$t,h$ now for the strings in $\{0,1\}^m$ and let $f(t,h)$ be the conditional
failure probability. The only source input to the other provers is $\bigotimes_j\sigma_{t_j}$.
For every fixed $h$,
\[
 0\le f(t,h)\le1,\qquad \mathbb E_t f(t,h)\ge\Delta,
\]
since $C$ could prepare that string privately in the independent experiment.

\paragraph{Quantum messages.}
The real matrix $f$ has rank at most $4^{L_C}$. For this calculation alone,
group the verifier with all provers except $C$. Insert basis indices on each
wire across the cut in both the ket and the bra of the failure probability.
For each pair of histories the two sides contract separately, giving a product
of a function of $t$ and a function of $h$: the initial state conditional on
these labels is product across this cut. The schedule gives at most $4^{L_C}$
such products, even with adaptive contents. They may be complex, but real and
complex rank agree for a real matrix.

Take a maximal $\Delta/2$-separated set of columns $f(\cdot,h_i)$ in the sup
norm. In their ambient real column space the disjoint open balls of radius
$\Delta/4$ about them lie in the ball of radius $1+\Delta/4$ about zero.
Volume comparison bounds their number by $N\le(1+4/\Delta)^{4^{L_C}}$.
Assign each $h$ to a center within $\Delta/2$, obtaining cells $S_i$ of uniform
measures $\mu_i$. Put $g_i(t)=\max\{0,f(t,h_i)-\Delta/2\}$. Then
$\mathbb E_t g_i\ge\Delta/2$ and $f(t,h)\ge g_i(t)$ on $h\in S_i$.

For functions $u,v$ taking values in $[0,1]$, reverse hypercontractivity in
the two-function form of Mossel, O'Donnell, Regev, Steif and Sudakov
\cite[Corollary~3.3]{morss} gives
\begin{equation}\label{phase:reverse}
 \mathbb E_{t,h}u(t)v(h)
 \ge (\mathbb E_t u^p)^{1/p}(\mathbb E_h v^p)^{1/p}
 \ge (\mathbb E_t u\,\mathbb E_h v)^{1/p}.
\end{equation}
Indeed the coordinate correlation in sign notation is $r=1-p$, exactly the
allowed bound for equal exponents $p$, and $u^p\ge u$, $v^p\ge v$.
Apply this to $g_i$ and the indicator of $S_i$. Summing and using convexity,
\[
 \mathbb E_{t,h}f(t,h)\ge(\Delta/2)^{1/p}\sum_i\mu_i^{1/p}
 \ge (\Delta/2)^{1/p}N^{1-1/p}.
\]
This proves~\eqref{phase:rank} after taking the infimum over strategies and
$m$. Its right side is positive for fixed $\Delta>0$ and fixed traffic.
Full support of the noise law for each separate $m$ would not suffice here.
At $\eta=0$ even indicators of opposite half cubes have zero joint expectation
and positive marginal means.

\paragraph{Classical messages at $C$.}
When the verifier chooses an initial classical question $q$ independently of the source
before any interaction, condition on $q$. The question may be correlated with the
remaining verifier memory. Its law and the conditional verifier state are the same in
the noisy and independent experiments. In every other case take $q$ constant and count
all messages at $C$. For a single answer $a$ let $v_{q,a}(h)$ be its probability
at $C$ and $u_{q,a}(t)$ the failure probability on the other side when that
answer is supplied. The conditional failure is $\sum_a u_{q,a}(t)v_{q,a}(h)$.
More generally index this sum by the remaining classical transcript $a$ at
$C$. Feed each side the prescribed incoming messages and require that it
produce the prescribed outgoing messages, requiring failure also on the
verifier side. The resulting two probabilities are in $[0,1]$ and multiply
because the initial states conditional on $q,t,h$ are product across the cut.
Summing counts each failing play once. This argument uses classical records;
individual coherent history pairs need not have nonnegative weights.

With at most $M$ terms for each $q$, put
$\Delta_q=\sum_a(\mathbb E_t u_{q,a})(\mathbb E_h v_{q,a})$.
This is the conditional failure of the same strategy under independence. The
unconditional failure therefore satisfies $\mathbb E_q \Delta_q\ge\Delta$.
By~\eqref{phase:reverse} and convexity first
in the transcript sum and then over $q$, the noisy failure is at least
\[
 \mathbb E_q\sum_a\big((\mathbb E_t u_{q,a})(\mathbb E_h v_{q,a})\big)^{1/p}
 \ge M^{1-1/p}\mathbb E_q \Delta_q^{1/p}
 \ge M^{1-1/p}\Delta^{1/p}.
\]
Taking $M=b_C$ proves~\eqref{phase:answer}.

\paragraph{Why the answer length matters.}
For the Bell source consider $k$ parallel CHSH tests. Give $A,B$ independent
uniform strings of question bits $x,y$, respectively. They return strings
$u,v$; without a question $C$ reports a string $z$ of $k$ bits. In each
coordinate require, with indices suppressed,
\[
 u\oplus v=xy\oplus xz.
\]
Under independence the $A,B$ marginal is a mixture of matched computational
bits. Fix the product branch, the report and the other questions. Local
randomized replies cannot beat $3/4$ in this coordinate: for deterministic
replies the four equations have inconsistent parity. Thus the expected
fraction won is at most $3/4$, even for joint local operations across tests.

On $k$ noisy copies let $C$ report $h$, let $A$ measure $Z$ for $x=0$ and
$X$ for $x=1$, and let $B$ measure $(Z+(-1)^y rX)/\sqrt{1+r^2}$, using
Pauli matrices and encoding outcome $(-1)^u$ or $(-1)^v$. On $\Phi_t$ the
$ZZ,XX$ correlations are $1,(-1)^t$ and the mixed correlations vanish.
Since $\mathbb E(-1)^{t+h}=r$, the winning biases for $x=0,1$ are respectively
$1/\sqrt{1+r^2}$ and $r^2/\sqrt{1+r^2}$. The wins are independent with mean
$s_*=1/2+\sqrt{1+r^2}/4$. Accept for a fraction at least a fixed rational
$\theta$ with $3/4<\theta<s_*$. Markov's inequality and Hoeffding's bound give
\[
 \Delta\ge 1-\frac{3}{4\theta}>0,\qquad
 1-\omega_\eta\le \exp\big(-2k(s_*-\theta)^2\big).
\]
Thus even with independent rejection bounded below by a constant, exponential
loss in the answer length $\log_2 b_C=k$ is necessary in general.

\paragraph{Perfect completeness.}
For general $\sigma_t$, equality at value one transfers completeness to the
independent source, and $\omega_{\rm ind}\le\omega_\eta$ transfers soundness.
Thus $\mathcal C_1(\tau_\eta)\subseteq\mathcal C_1(\tau_{1/2})$. The reverse
soundness implication does not follow. In the Bell case the independent source
is fully separable. Fixing a whole product branch at least as good as the
average and preparing it locally gives exactly the unassisted value. Theorem~\ref{core:pure}
for a product input therefore gives the $\mathsf{NEXP}$ upper bound. For the
lower bound ignore $C$ and use the classical two-prover game in the proof of
Corollary~\ref{core:lower}, before applying the strict-cut estimate. It has
perfect completeness and a constant classical gap. The $A,B$ marginal remains
separable for every $\eta$, so fixing a product branch reduces its classical
question and answer strategies to local response distributions, and operations
at the silent prover cannot signal.

For imperfect completeness,~\eqref{phase:answer} still transfers a yes error
at most $\alpha$ to independent error at most $b_C^{1-p}\alpha^p$. The same
verifier works under independence if $1-b_C^{1-p}\alpha^p$ admits an efficiently
specified rational lower bound exceeding the no threshold by an inverse
polynomial. Neither comparison ensures this for general protocols.

\paragraph{Keeping physical copies.}
Allowing $C$ to flip a clean record privately would not give a soundness bound:
a dishonest prover could omit the flip. Instead fix a strategy on $m$ noisy
copies and expand its score on all message wires. For each ket history, inserting
incoming basis kets and outgoing basis bras in the local isometries gives a
contraction. Composing with the adjoint for the bra history gives contractions
$A,B,C$ on the original local inputs. The analogous verifier scalar, including
the final effect, has modulus at most one. There are at most $N_{\rm hist}$ history pairs.

For one such product use strings in $\mathbb F_2^m$ and write
$c(h)=C[h,h]$, $\widehat c(z)=\mathbb E_h(-1)^{z\cdot h}c(h)$, with uniform
marginal expectations and standard basis matrix entries. The Bell vector
conditional on $t$ is $2^{-m/2}\sum_x(-1)^{t\cdot x}|x,x\rangle$.
Pairing $x$ with $x+z$ and using
$\mathbb E[(-1)^{z\cdot t}\mid h]=r^{|z|}(-1)^{z\cdot h}$ for Hamming weight
$|z|$ gives the product expectation
\[
 \sum_z r^{|z|}\widehat c(z)w_z,\qquad
 w_z=\mathbb E_x A[x,x+z]B[x,x+z].
\]
By Cauchy--Schwarz,
\[
 \sum_z|w_z|\le
 \big(2^{-m}\operatorname{Tr} A^*A\big)^{1/2}
 \big(2^{-m}\operatorname{Tr} B^*B\big)^{1/2}\le1.
\]
Mark every $z$ with $r^{|z|}|\widehat c(z)|>\delta$. Parseval gives
$\sum_z|\widehat c(z)|^2=\mathbb E_h|c(h)|^2\le1$, so at most $\delta^{-2}$
shifts are marked, each of weight at most $\log(1/\delta)/\log(1/r)$.
Take the union of their coordinate supports over \emph{all} history pairs.
Its size satisfies~\eqref{phase:copies}.

Dephase $A$'s input in the computational basis outside this union. This removes
exactly the shifts using any discarded coordinate, at cost at most $\delta$
per product and $N_{\rm hist}\delta=\varepsilon$ overall. Each dephased site consists of
a matched fair bit at $A,B$ and an independent fair bit at $C$. Fix one joint
assignment on all such sites with score at least the dephased average and
prepare the prescribed components privately. This single choice fixes the discarded
sites before play for all histories. The remaining sites are unchanged
independent copies of the noisy source.

Start within half the desired error of the supremum and use the other half
for this replacement. For fixed $\eta$ and inverse-polynomial error the cap is
at most singly exponential in $n$; a fixed rational lower bound on $\log(1/r)$
suffices to round it up. The bounded-copy simulation of Section~\ref{stab:section}
uses no stabilizer property after the cap is given. Indeed the reached private
spans from $m$ qubits and all local histories have dimension at most $2^{m+L}$.
Guess the dyadic isometries up to the Gram-matrix tolerance there and simulate
the verifier on the density matrix. The same telescoping error estimate applies
since each fixed source copy can be approximated in trace norm in polynomial
time in the precision. With copy and numerical errors each below a quarter of
the gap the midpoint test takes nondeterministic doubly exponential time.
This proves the ordinary upper bound.
\end{proof}

\subsection{Perturbations on a unitary orbit}

A cut is strict when its centered KMS correlation is less than one, or
equivalently by Lemma~\ref{core:endpoint} when the two sides have no matching
flags. Grouping the parties on each side into one system is only for the cut test;
the protocol keeps all parties separate.

\begin{theorem}[Fixed spectrum]\label{phase:orbit}
Fix finite local dimensions for at least two provers, with product $D_{\rm tot}$, and a
probability vector $\lambda$ of length $D_{\rm tot}$ with at least two positive entries.
On the orbit
\[
 \mathcal O_\lambda=\{W\operatorname{diag}(\lambda)W^*:W\in \mathrm U(D_{\rm tot})\}
\]
there is a relatively open dense set of full measure, for the pushforward of
Haar probability, on which every one-versus-rest cut is strict. Every state in
this set with polynomial-time approximable entries gives $\mathsf{NEXP}$.
If the eigenvalues themselves are approximable to error $2^{-b}$ in time
polynomial in $b$, such efficient examples are dense in the orbit.

In particular, every neighborhood of $\rho_3$ in its own orbit contains
efficiently specified sources giving $\mathsf{NEXP}$ and others giving
$\mathsf{RE}$, while $\rho_3$ gives $\mathsf{N2EXP}$.
\end{theorem}

\begin{proof}
Fix a cut and order its sides by dimension $d\le e$. If $d=1$ there are no
nontrivial matching flags. Otherwise choose two distinct positive-eigenvalue
positions in $\lambda$, allowing equal eigenvalues. Let $R,S$ be the reduced
states on the smaller side of the corresponding two columns of $W$.

Any matching projection $P$ on that side commutes with both $R$ and $S$.
Indeed for the matching projection $P'$ on the other side, each vector in the
support is a sum of vectors in the ranges of $P\otimes P'$ and
$(I-P)\otimes(I-P')$. Tracing out the other side kills the cross terms for
each vector separately. Projections on marginal supports may be extended by
zero. Both sectors have positive probability, so $P$ is nonscalar and
$P-(\operatorname{Tr}P/d)I$ is nonzero. Thus a sufficient condition for
strictness is injectivity of the complex linear map
\[
 X\longmapsto ([X,R],[X,S]),\qquad X\in\mathbb C^{d\times d},\quad
 \operatorname{Tr}X=0,
\]
where $[X,R]=XR-RX$. In a fixed basis of this domain the Hilbert--Schmidt
Gram determinant of the images is real analytic in $W$.

To see that it is not identically zero, represent the two columns as $d$ by
$e$ coefficient matrices. Use the following first $d$ columns, pad with zeros
and normalize each matrix separately. Take the first matrix diagonal with
distinct positive entries $a_i$. Take the second upper bidiagonal with all
first superdiagonal entries one and diagonal
\[
 b_i=1\quad(2\le i\le d),\qquad b_1=-\frac{\sum_{i=2}^d a_i}{a_1}.
\]
The matrices are orthogonal, so the vectors can be completed to a unitary.
The reductions are the matrices times their adjoints. Thus $R$ is diagonal
with simple spectrum and every first superdiagonal entry of $S$ is nonzero.
Commuting with $R$ forces $X$ to be diagonal, and commuting with $S$ then
equates each pair of consecutive entries. The common commutant is scalar.

The unitary group is connected, so the determinant cannot vanish identically
in any open chart. By the real analytic zero-set theorem of Mityagin~\cite{mityagin}
in connected analytic charts, its zero set is Haar null: Haar measure has a
smooth density there and countably many charts suffice. Intersecting the
nonvanishing sets for the finitely many cuts gives an open dense set $G$ of
full Haar measure. The orbit map is an open quotient map: the preimage of the
image of an open set is its union of right translates by the stabilizer of
$\operatorname{diag}(\lambda)$, and the continuous surjection from the compact
group to the Hausdorff orbit is quotient. Hence the image of $G$ is open and
dense, and has full measure since its preimage contains $G$. At repeated
eigenvalues the chosen columns need not be canonical. One good preimage
suffices to rule out matching flags.

For each fixed efficient state in this image the finitely many strict cuts
have a common positive gap, so Theorem~\ref{strict:upper} gives the upper bound.
For the lower bound use only two provers. Their marginal gives at least
$\mathsf{NEXP}$ by Theorem~\ref{core:bipartite}, and the ignored provers cannot
signal to them. This includes one-dimensional local spaces. For density of
efficient examples, approximate unitaries in $G$ by algebraic unitaries still
in $G$, applying Gram--Schmidt to nearby matrices with rational real and
imaginary parts. Fixed algebraic entries and polynomial-time approximable
eigenvalues give polynomial-time approximable orbit entries. The measure
statement itself says nothing about computability of a random state.

Finally $\rho_3$ has spectrum $(1/2,1/2,0,\ldots,0)$, so this gives the nearby
$\mathsf{NEXP}$ examples. For $\mathsf{RE}$ keep the first Bell vector and the
equal orthogonal records, replacing the second Bell vector by
\[
 (|00\rangle-\zeta|11\rangle)/\sqrt2,\qquad
 \zeta=\frac{1+is}{1-is},\qquad s>0\text{ rational}.
\]
The records keep the two global vectors orthogonal, so the spectrum is
unchanged as $s$ tends to zero. The $A,B$ marginal is supported on the matched
positions $00,11$ and its $00,11$ entry is $(1-\bar\zeta)/4\ne0$. These are
coherent matching flags. Ignore $C$ and apply Theorem~\ref{core:bipartite}
for the lower bound and Lemma~\ref{core:enumerate} for the upper bound.
At the center use Theorem~\ref{core:three}.
\end{proof}

Without the spectrum constraint there are simpler perturbations. For rational
$0<\nu<1$, the white-noise mixture $(1-\nu)\rho_3+\nu I/8$ has full support, so no
nontrivial flags can match across any cut. It gives $\mathsf{NEXP}$ by the same
strict-cut and marginal arguments. Instead give signs $0,1$ probabilities
$1/2+u,1/2-u$ with rational $0<|u|<1/2$, keeping their correct records.
The matched marginal now has off-diagonal entry $u$, giving $\mathsf{RE}$ as
above. Both perturbations can be arbitrarily small. Neither is the record
noise of Theorem~\ref{phase:noise}, which leaves the two signs equiprobable
and the matched marginal diagonal.

\section{Nested sign records}\label{sec:nested}

We turn to Theorem~\ref{thm:main}. Two features of the example matter. In the
upper bound, once we have reduced the number of copies of $R$, we can expand
those registers before reducing the number of copies of $\rho_3$. In the lower
bound the outer positions control which translation is applied to the inner
positions. This permits a second, much longer hidden question. We first give
the upper bound, which works for any fixed number of nested records.

\subsection{Successive truncation}

For $r\ge1$ let $\mathcal G_r$ consist of a uniform sign recorded at party
$r+2$ and the state
\[
 2^{-1/2}(|0\rangle^{\otimes(r+1)}+(-1)^s|1\rangle^{\otimes(r+1)})
\]
on parties $1,\dots,r+1$ for that sign $s$. Unused parties have trivial
registers. Let $\exp_0(t)=t$ and $\exp_{j+1}(t)=2^{\exp_j(t)}$.

\begin{proposition}\label{nest:upper}
Fix $r_1>\cdots>r_b\ge1$. On the product of these $b$ independent sources,
$\exp_b(\operatorname{poly}(L+\log(2/\delta)))$ copies suffice to approximate
the value to additive error $0<\delta<1$ for total traffic $L$. The language
class is contained in nondeterministic time
$\exp_{b+1}(\operatorname{poly}(n))$.
\end{proposition}
\begin{proof}
Different finite supplies can be padded to a common count. Start within
$\delta/2$ of the supremum, purify the local operations and expand the wire
histories as in the proof of Lemma~\ref{stab:physical}. There are at most
$4^L$ terms, products of local contractions with coefficients of modulus at
most one. Process the sources in decreasing order of $r$. After retaining
$B$ copies in total from previous steps, expand their density matrices in
product matrix units. This costs a factor at most $2^{O(B)}$, with constants
depending only on the fixed list; the local subblocks are still contractions.
Write $N$ for the resulting bound on the number of terms.

The record holder of the current layer has no share of any later layer.
On $a$ copies write $H\in\mathbb F_2^a$ for the common computational
position of its coherent parties and $s$ for its record. For difference
$u$ of two positions, the record-holder contraction $D$ contributes
\[
 \widehat D(u)=\mathbb E_s(-1)^{s\cdot u}D[s,s],\qquad
 \sum_u|\widehat D(u)|^2\le1.
\]
The sum of the absolute products of all other entries for fixed initial
positions and records, over all position differences including later layers,
is at most one. Indeed parties 1 and 2 both see the entire tuple of positions,
so this follows from Cauchy--Schwarz on two unit-bounded rows or columns;
the other entries have modulus at most one. The normalization outside this
sum is just the uniform average over the initial positions and remaining
records, by expanding each cat state. No positivity of the history
contractions is required.

Set $\eta=\delta/(2bN)$. Span all differences with
$|\widehat D(u)|\ge\eta$ in any of the terms. The dimension is at most
$N/\eta^2$. Deleting differences outside this one span costs at most
$\eta$ per term. To implement this change of input, take any invertible
binary map sending the span to an initial coordinate space, apply it to
each coherent register and apply its inverse transpose to the record.
This preserves the phase pairing. Dephase the remaining positions of this
layer. The discarded tail is now a fully separable mixture of products,
independent of the retained factors. Fix one component scoring at least
the mean for the entire interaction. The inverse basis changes and fixed
ancillas can be supplied locally. We have reduced this layer to at most
$N/\eta^2$ copies at cost at most $\delta/(2b)$ in value. Expanding the
next time is done on this modified strategy, not separately for each history.
Thus a step increases $B$ by at most $2^{O(B+L+\log(2b/\delta))}$.
Starting with $B=0$ gives the claimed bound.

For the time bound take $\delta$ less than one tenth of the promise gap.
With $M$ copies each private input dimension is at most $2^{O(M)}$.
At a move with private dimension $u$, incoming dimension $v$ and outgoing
dimension $w$, the outgoing private environment can be reduced to dimension
$uvw$ by spanning the $w$ slices of each of the $uv$ basis images of the
isometry. This preserves coherent action even on an entangled input. Thus
$2^{O(M+L)}$ bounds the local dimensions throughout. For $T$ moves put
$\zeta=\delta/(100(T+1))$. Guess dyadic complex matrices, accepting only
Gram matrices within Frobenius distance $\zeta$ of the input identity.
A grid with $O(M+L+\log(1/\zeta))$ fractional bits, with a sufficiently
large constant, permits Frobenius error $\zeta/4$ in each true isometry.
Conversely every passing matrix is within operator norm $\zeta$ of an
isometry by its singular values. Telescoping gives state norm error at most
$(1+\zeta)^T-1$. Use the analogous precision budget for the polynomially
many efficient verifier gates. Direct contraction of the resulting circuit
on the rational initial density matrix costs $2^{O(M+\operatorname{poly}(n))}$
bit operations: there are polynomially many layers and each adds at most a
polynomial multiple of the precision and log dimension to the bit lengths.
The resulting acceptance error is less than $\delta$. Compare to the midpoint.
This proves the nondeterministic bound for the supremum model.
\end{proof}

\subsection{Which qubits are essential?}\label{nest:deletion}

Write $D_j=(|0^j\rangle\langle0^j|+|1^j\rangle\langle1^j|)/2$
and $I_2/2$ for a fair bit. Tracing out any coherent qubit of
$\mathcal G_r$ kills its off-diagonal terms and leaves $D_r\otimes I_2/2$;
tracing out the record averages the signs to zero and leaves $D_{r+1}$.
These registers are fully separable and independent of the other layers,
though the bits of $D_j$ are correlated. For a fixed number of copies one can
fix a product component for the whole play, as in Proposition~\ref{nest:upper};
conversely the provers may ignore the registers. Thus any pattern of deletions
has exactly the value of the product of its intact layers, keeping the same
provers. A hole in the list poses no problem for the upper bound.

Every single intact layer has class exactly $\mathsf{N2EXP}$. On its
$r+2$ participants the stabilizers include $Z_1 Z_j$ for $2\le j\le r+1$
and $X_1\cdots X_{r+1}Z_{r+2}$. These $r+1$ independent commuting words
fix both terms, so their common projector normalized to trace one is precisely
$\mathcal G_r$. Its proper marginals are separable by the trace calculation,
and the full state is mixed. The weight-two word $Z_1Z_2$ and the full
local projections at 1 and 2 give the lower bound by Theorem~\ref{net:main};
extra provers may be ignored. Proposition~\ref{nest:upper} gives the upper
bound even with these provers present.

For $\rho_7=\mathcal G_2\otimes\mathcal G_1$, distinguish the two qubits
at each of $A,B,C$ by the subscripts $G$ and $B$ for the GHZ and Bell
layers, respectively. The six-qubit marginals are as follows, up to local
reordering. The fair bits in the third row are independent.
\begin{center}
\begin{tabular}{lll}
\hline
Deleted qubit & Intact state & Separable remainder\\
\hline
$A_G,B_G$ or $C_G$ & $\rho_3$ & $D_2$ on the other two, $I_2/2$ at $D$\\
$D$ & $\rho_3$ & $D_3$ on $A,B,C$\\
$A_B$ or $B_B$ & $R$ & $I_2/2$ on each surviving Bell-layer qubit\\
$C_B$ & $R$ & $D_2$ on $A,B$\\
\hline
\end{tabular}
\end{center}
Only the first four deletions retain a three-party copy of $\rho_3$ plus
separable registers. In the other three, every marginal on three laboratories
is fully separable: at least one participant of $R$ is lost. In contrast,
$\rho_3$ is not fully separable, since conditioning on its record leaves an
entangled Bell pair. Local operations without communication, even on many
copies, cannot produce such a three-party marginal from those separable
marginals. The equality of proof classes here is not local equivalence.

For the first $b$ layers there are $b+2$ laboratories and $b(b+5)/2$
qubits per copy. A single deletion leaves at most height $b$ in the time
bound of Proposition~\ref{nest:upper}, regardless of the layer chosen.
Together with the lower bound of Theorem~\ref{tower:main}, the
nondeterministic time hierarchy therefore makes every qubit essential.
This concerns deleting a labeled
qubit, not deleting a qubit after arbitrary local encoding.
Merely taking a fixed tensor power
of one source never raises its class, since any finite supply can already
be padded to a multiple of that power.

\subsection{A test for products of translations}

We now use just $R$ and $\rho_3$. Allow arbitrary finite counts $a,m$ of these
factors. Write $H\in\mathbb F_2^a$ and $w\in W=\mathbb F_2^m$ for their
respective common positions, $s,t$ for the sign records. The input at $A$
is tracial. In this construction $\tau$ is normalized trace on that input,
and $\|X\|_2^2=\tau(X^*X)$ also for rectangular maps from it.
An average over positions refers to the uniform counting measure, not a
measurement imposed on the strategy.

A name specifies a single classical prompt at each participating helper
among $B,C,D$, each returning one sign. Ignored helpers contribute identity.
We use outer names with all helpers, inner names with $B,C$, and individual
$B$ or $C$ names. The same prompt at a helper always denotes the same binary
measurement and reveals neither the test nor the other names. In particular
we use distinct local tags when a measurement is meant to be independent
of another one. A word lists names and their formal inverses with prescribed
signs. Its desired value is identity. The verifier may give $A$ the word,
but not the selected edge in the following test.

\begin{lemma}[Ordered cycles]\label{lem:cycle}
There is a simultaneous test for a word of length $r\ge2$ using
$O(\log r)$ qubits each way at $A$. Each helper name has a fixed rounding,
independent of the word. For an outer name this is a unitary acting up to
phases by
\[
 (H,w)\longmapsto(H+d',w+v(H)).
\]
An inner name has $d'=0$. Individual $B$ and $C$ names round to diagonal
plurality signs on $(H,w)$ and $H$, respectively. Inverses use the adjoint
of the same rounding. The mean squared distance of the rounded signed
product from identity is $O(r^2)$ times mean rejection. An incorrect
permutation costs two on a moved input and a wrong diagonal sign costs four.

For a word of inner translations the zero-displacement requirement can
also be tested only on inputs with a prescribed value of a calibrated
$C$ bit. The error bound then concerns the mass of active, incorrect inputs,
without division by the activation probability. In addition to the cycle
error, include the calibration and report comparison errors and the mean
unconditional singleton errors in the same incidence laws, with the same
$O(r^2)$ loss. The tests allow perfect play for the intended phase-free
translations and signs satisfying the respective word identities.
\end{lemma}
\begin{proof}
For a name let $B,C,D$ also denote the Hermitian contractions given by the
sign expectations, incorporating private ancillas. Define $R_0$ by pairing
it against a matrix $F$ at $A$: $\tau(FR_0)$ is the expectation of
$F\otimes B\otimes C\otimes D$. It is a Hermitian contraction, since in
a purification across the tracial input it is the transpose of a compression
of the other operators. Expansion gives
\begin{align*}
 R_0[H+d',w+v;H,w]
 &= B[H,w;H+d',w+v]\,\widehat C_{H,d'}(v)\widehat D(d'),\\
 \widehat C_{H,d'}(v)&=\mathbb E_t(-1)^{t\cdot v} C[H,t;H+d',t].
\end{align*}
Write $u=1-\|R_0\|_2^2$. The row budget of $B$ forces the largest
$|\widehat D(d')|^2$ to be at least $1-u$. By Parseval all other differences
together contribute at most $u$ to the squared norm. At this $d'$ the
mean over $H$ of $\max_v |\widehat C_{H,d'}(v)|^2$ is at least $1-2u$.
Using Parseval for each $H$, all the nonmaximizing entries after a fixed
tie choice contribute at most $2u$ more. The remaining positions form a
permutation, even when $v$ depends on $H$. Keep their phases and round
their moduli to one, choosing phase one at zeros. The cost is at most
$3u+4u=7u$ in squared norm since $(1-x)^2\le1-x^2$ on $[0,1]$.
With $D$ ignored only $d'=0$ occurs. For an individual sign, taking the
other helpers to be identity gives the stated diagonal expectations directly;
round by sign, fixing ties. Use the adjoint for inverse occurrences even if
the rounded unitary is not Hermitian, since the unrounded contraction is.

On an edge $i\to j=i+1\pmod r$ send the second register of
$(|i,i\rangle+|j,j\rangle)/\sqrt2$ to $A$. Ask the helpers the edge name.
Project the reference and reply onto the same two-term vector with relative
sign the product of their answers and the prescribed edge sign $b_i$.
Equivalently one can use a basis change and a Hadamard; padded indices do
not reveal the edge. Let $V_i$ be the matching output block of a common
dilation of $A$ on incoming index $i$. We give the calculation including
an optional report bit. Write $W_i$ for the entire report-one block,
including the returned message, and $V_i$ for its subblock returning $i$.
In the ordinary test take the report identically one. With $R_i$ the edge
contraction and $n_i=\|W_i\|_2^2-\|V_i\|_2^2$, failure mass $e_i$ on
report one satisfies
\begin{align*}
 4e_i&=2(\|W_i\|_2^2+\|W_j\|_2^2)-\|V_i\|_2^2-\|V_j\|_2^2
       -2\Re\tau(V_j^*V_i b_i R_i)\\
 &=2(n_i+n_j)+\|V_j-V_i b_iR_i\|_2^2+\|V_i\|_2^2-\|V_iR_i\|_2^2 .
\end{align*}
The first line subtracts the two matching amplitudes and their cross term
from four times the report mass. All terms on the second line are nonnegative.
In the ordinary case $4e_i\ge1-\|R_i\|_2^2$ by $\|V_iR_i\|_2\le\|R_i\|_2$.
For the rounded letter $S_i$ the squared transition error is therefore at
most $8e_i+14u_i$ with $u_i=1-\|R_i\|_2^2$. To pay for $u_i$ independently
of activation, include the unconditional two-edge test of a name and its
adjoint in each law of use.

For the conditional test, secretly choose between the coherent branch just
described (accept on report zero) and comparison of the report to the $C$
bit, ignoring the returned quantum message. Use exactly the same prompt and
reduced message ensemble at $A$, discarding the reference in the comparison.
With $B,D$ ignored, conditional on $H$ the $A,C$ marginal is product: $w,t$
are independent. Thus if the comparison error is $a_0$ and the bit has
plurality error $b_0$, the probability of a wrong report is at most
$2a_0+b_0$; on a correct plurality a wrong report conflicts with probability
at least half. With actual bit error $b_0$ the bound is $a_0+b_0$.
For the input projection $P$ onto the true active set, this bounds the
edge-endpoint mean of $\tau(P(I-W_i^*W_i))$. Replacing $W_i$ by $V_i$ adds
at most the mean nonmatching mass, bounded by the displayed identity.
This argument concerns the input, not the state after reporting.

Each $S_i$ in the conditional case commutes with $P$; ordinarily take $P=I$.
Right-restrict the transitions to $P$ and telescope by unitary right factors.
For the signed product $S_*$ this bounds $\|V_0(I-S_*)P\|_2^2$ by $r^2$
times the mean squared transition error. Start at an index of at most mean
deficit; cyclic products are conjugate by unitaries preserving $P$. Since
$Y=(I-S_*)P$ satisfies $YY^*\le4P$, removing $V_0$ costs at most
$4\tau(P(I-V_0^*V_0))$ in squared norm. This proves both bounds. Uniform
edge sampling up to constant factors suffices, by padding and accepting
unused coins.

For honest translations $B$ performs the corresponding shift, $C$ shifts
$H$ by $d'$ and supplies the phase $(-1)^{t\cdot v(H)}$, and $D$ supplies
$(-1)^{s\cdot d'}$. We use only $v=0$ on honest outer names and $d'=0$
on inner ones, so these are reflections. Honest individual signs are diagonal.
The resulting effective operators are the intended letters. At $A$ use
controlled signed prefix products indexed by the incoming message. On an
active sector the closing edge holds by the word identity, and reporting
the activation preserves that sector since all its letters preserve $H$.
\end{proof}

\paragraph{Classical comparisons and phases.}
With $C,D$ ignored the $A,B$ marginal is product conditional on $(H,w)$.
For either this marginal or the $A,C$ marginal above, ask $A$ for a constant
list of answers satisfying a predicate and the helper for a secret random
entry. Failure of the predicate on the plurality tuple costs at least
$1/(2r)$ rejection for $r$ entries: some proposed entry must disagree with
a plurality. Repeated entries use the same prompt. These checks are
alternatives to the coherent tests. Products of rounded inner translations
add their displacements. Conjugating one by an outer translation evaluates
its displacement at the shifted $H$, because the extra translation on $W$
cancels. For a diagonal sign, however, the extra translation changes its
argument. Conjugation cancels the phases of the lift but not this change of
origin. Controlling this distinction is essential below.

\section{Calibrating the outer coordinates}\label{sec:outer}

The verifier needs a long uniform seed that it can translate without reading it.
We adapt the trace codes, translation calibration and seed orientation of the
one-hidden-Bell-sign construction in Section~\ref{lift:section}. Here we test linear
relations on the outer displacements themselves. For the translations we need,
the verifier can compute the terminal multiplier in the sumcheck directly.
There is a further distinction: calibrating the entire displacement of $H$
still leaves an uncontrolled translation of $w$.

\paragraph{Layout.}
Use a uniform layout of polynomially many arrays of bits or of elements of a
binary field $E$ of size $q=2^k$, with $k$ polynomially bounded in $n$.
Their lengths are at most singly exponential and have polynomial-time
computable binary descriptions. Public arithmetic in $E$ uses a basis and
field operations available in polynomial time. For example, for $k$ a power
of two, double the degree starting from $\mathbb F_2$, adjoining a root of
$Z^2+Z+b$ for a basis element $b$ of absolute trace one. The trace polynomial
is nonzero of degree less than the field size, so such an element exists.
The map $z\mapsto z^2+z$ has kernel of size two and trace-zero image, hence
its image is the entire trace-zero hyperplane. This proves irreducibility.
Multiplication at each doubling uses constantly many multiplications at the
previous level, and traces and inverses use polynomially many operations by
repeated squaring. A last root generates $E$ over $\mathbb F_2$, since every
proper subfield is contained in the preceding field (use $1$ for $k=1$).

Take $d_0=\operatorname{poly}(n)$ index bits, the high bits specifying a slot
and the low bits a common padded array index starting at zero. There are
polynomially many slots, one for each array type and binary component. Use a
\emph{separate} field $F_0$ of size $q_0=2^{k_0}$, the least power of two at
least $(d_0+2)^3$, increasing the minimum $d_0$ so that also $q_0$ exceeds
the constant of the low-error line theorem~\cite[Theorem~1.2]{hkss} times
$d_0$. Trial division to find an
irreducible polynomial and computation of a basis and its trace dual take
polynomial time even by exhaustive field-size bounds. Put
\[
 N_0=k_0 2^{d_0},\qquad \mathcal H=\mathbb F_2^{N_0},\qquad
 \mathcal U=F_0^{d_0}\times F_0,\qquad M_0=|\mathcal U|=q_0^{d_0+1}.
\]
Identify $h\in\mathcal H$ with $2^{d_0}$ first-basis field blocks indexed
by subsets $I\subseteq[d_0]$ via their bit strings. Use the first binary
coordinate of each assigned block for its designated bit. All remaining bits
are independent padding under the uniform law. Take enough low bits for the
longest array and, by further padding, for the fixed singly exponential
running times below to be bounded by a fixed power of $M_0$. These choices
still give $\log M_0=\operatorname{poly}(n)$.

Write $p^I=\prod_{i\in I}p_i$. For $u=(p,\alpha)$ and $j=(y,\beta)$ in
$\mathcal U$, define $V_u$ and $V_j^\vee$ by the blocks $(\alpha p^I)_I$
in the first basis and $(\beta y^I)_I$ in the trace-dual basis, respectively.
The seed code is $\mathcal E_0(h)_j=V_j^\vee\cdot h$. We use the following
short descriptions of increments $s\in\mathcal H$:
\begin{enumerate}
\item the global sampler $V_u$ for uniform $u$;
\item $D_P V_u$ for fresh uniform $u$, where $D_P$ is a binary linear
retraction onto $\ker P$. The projection $P$ can retain designated blocks,
retain combinations such as $A+cB$ or $X+tR$ at each index for public
$c,t\in E$, or combine these on disjoint groups of slots. In particular one
can retain other parameters while taking a line projection of the joint
variable $(X,A)$ with separate directions for $X$ and $A$;
\item addition to a mask of length $s_0$ of
$\Lambda(t)=(1,t,\ldots,t^{s_0-1})$ for public $t\in E$, or of the field
unit at a specified index, with all other increments zero.
\end{enumerate}
The layouts allow polynomially many intervals with short endpoints. On
increments, $D_P$ zeros retained individual bits, leaves free bits alone,
and sets $A=cB$ or $X=tR$ for the indicated combinations. Thus it fixes
its image pointwise. To move \emph{only} the proof coins, for example,
retain in $P$ everything except these coins: $D_P$ keeps just the coin bits,
not the padding. All slot maps and interval endpoints are computed in
polynomial time from the short description. No projection through a
nonlinear address is included.

\begin{lemma}\label{lem:outer}
For this layout there are uniform polynomial-time tests with the following
properties for any finite strategy of sufficiently small inverse-polynomial
rejection $\epsilon$. Errors below are at most $\operatorname{poly}(n)\epsilon$,
independently of $a,m$. They are averages over uniform physical positions and
the specified sampling laws. One may use polynomially many families with
polynomial-time public samplers, charging each use in its own law.
\begin{enumerate}
\item There is a binary linear injection $\iota:\mathcal H\to\mathbb F_2^a$
and a bijection $H\leftrightarrow(\xi,h)$ with $\xi$ the coset of
$\iota\mathcal H$ and $h$ uniform independently of $\xi$. Addition of
$\iota s$ adds $s$ to $h$ exactly. Except with the stated error the rounded
outer name $H_s$ for a sampled description acts, up to phases, by
\[
 (\xi,h,w)\longmapsto(\xi,h+s,w+\tau_s(\xi,h))
\]
for an arbitrary extra displacement in $W$. The global and kernel walks on
the seed have spectral gap at least $g_0=1-d_0/q_0$ on their respective
fibers.
\item An inner name tested invariant by conjugation along the $P$-kernel
walk has rounded displacement equal, up to the stated \emph{whole-vector}
disagreement, to a function of $(\xi,Ph)$. For a B-only sign the analogous
test gives comparison with the translated $w$ argument, not ordinary
invariance.
\item The raw C-only seed word is within the stated mean relative distance
of $\mathcal E_0(h)$. For any prescribed bit of designated seed entries and
short public parameters computed uniformly in time $2^{\operatorname{poly}(n)}$,
a C-only name can be tested to give that bit with the stated plurality
error, and also with that error for the actual singleton outcome.
\end{enumerate}
The tests admit perfect honest extensions with enough outer coordinates,
using zero extra displacements. They use the simultaneous tests of
Lemma~\ref{lem:cycle}, with polynomial classical traffic and at most
$O(\log(n+2))$ coherent qubits each way.
\end{lemma}

\begin{proof}
Use one name per description, reusing it at each occurrence, not identifying
different descriptions merely because their intended increments coincide.
Sample test families with at least inverse-polynomial weight, including
separate laws for uniform $t$ and the anchor $t=0$ wherever both are used.
Include ordinary name--adjoint cycles in the laws of use. Polynomial lists
can be padded to powers of two by accepting unused choices. All upper bounds
on test errors below include the inverse sampling weights. In particular
there is no conditioning on a single rare description.

\paragraph{Code and walk.}
As in Lemma~\ref{lift:codes}, with $\operatorname{Tr}_0$ the absolute trace
on $F_0$, duality gives the short computation
\[
 V_j^\vee\cdot V_u=\operatorname{Tr}_0\!\left(
 \alpha\beta\prod_{i=1}^{d_0}(1+p_i y_i)\right).
\]
Each nontrivial binary character evaluated on either sampler has expectation
between $0$ and $d_0/q_0$: averaging the scalar leaves just the probability
that a nonzero multilinear polynomial vanishes, by nondegeneracy of the
trace pairing. Here and below the polynomial root bound follows by induction
on the number of variables, charging zeros of the leading coefficient and
then the univariate degree. Thus the relative distance of $\mathcal E_0$ is
at least $g_0/2\ge 3/8$, and every word has relative weight at most $1/2$.
Pulling back nontrivial characters gives the same gap for any surjective
linear image of the global sampler.

In particular, on a coset of the image space with uniform independent
$b,b'$ and independent sampled increment $s$, any Hilbert-space-valued $f$
satisfies
\begin{equation}\label{eq:outer-walk}
 \mathbb E\|f(b)-f(b')\|^2\le
 g_0^{-1}\mathbb E\|f(b)-f(b+s)\|^2 .
\end{equation}
Indeed in the Walsh expansion the left side charges twice each nonconstant
squared coefficient, the right side before division charges twice that
coefficient times one minus the corresponding character expectation.
For labels use distinct unit coordinate vectors; then both squared distances
are twice the disagreement indicators.

\paragraph{Recovering a single linear map.}
Write $d_s\in\mathbb F_2^a$ for the outer displacement of a rounded name.
An equation that a sum of such displacements vanish is tested by a cycle of
the corresponding names: a nonzero sum changes $H$ on every input, whatever
the phases and the inner actions. A symbol in $F_0^a$ is represented by
$k_0$ such names for its binary components. Linear relations with public
field coefficients, including traces, expand into binary relations by the
public matrices. Test a uniform output component; failure of an entire
field-vector equation costs at most $k_0$ times the component failure.
There is no sampling of a physical coordinate.

Give symbols $Y(p)\in F_0^a$ and test
$d_{V_u}=\operatorname{Tr}_0(\alpha Y(p))$ at uniform $u$, with trace taken
coordinatewise. Give $d_0+1$ coefficient symbols per affine line in
$F_0^{d_0}$ and compare their degree-$d_0$ evaluation at an independent
uniform line parameter with $Y$ there. Sample a uniform base and direction,
accepting a zero direction as a dummy; otherwise the line is uniform by
equal multiplicities. Normalize the first nonzero direction coordinate to
one and the corresponding base coordinate to zero. The line names use
only this canonical line and the coefficient and component indices.
Finally choose a uniform axis, uniform other arguments and uniform independent
$z_1,z_2,z_3\in F_0$ on that axis. Test
\[
 (z_2-z_3)Y(z_1)+(z_3-z_1)Y(z_2)+(z_1-z_2)Y(z_3)=0,
\]
where only the chosen argument varies.

Let $\delta\le\operatorname{poly}(n)\epsilon$ bound each of these three
whole-equation errors, on genuine lines in the line test. Every binary
functional $\lambda$ on $\mathbb F_2^a$ acts on field vectors by the same
sum of coordinates, commuting with field scalars and trace. The scalar
line error of $\lambda Y$ is at most $\delta$. By the low-error line
theorem~\cite[Theorem~1.2]{hkss}, for $\delta<0.01$ this table agrees off at most
$4\delta$ of the points with a polynomial $P_\lambda$ of total degree at
most $d_0$; zero error follows also by a limit on the finite domain.
The axis failure after replacement is at most $13\delta$. If some variable
has a power $r\ge2$ with nonzero coefficient polynomial in the other
variables, this coefficient occurs on $z_1^r z_2$ in the axis expression.
It is a nonzero polynomial of total degree at most $d_0+1$ including the
other variables. Failure would be at least
$(1-(d_0+1)/q_0)/d_0$, impossible for sufficiently small $\epsilon$.
Thus all fits are multilinear. Since $12\delta<1-d_0/q_0$, the fits add
under addition of functionals, by comparing both sides to the three tables
and using polynomial distance.

Write $P_\lambda(p)=\sum_I c_{\lambda,I}p^I$. There is therefore a single
binary linear map $\iota$ defined by
\[
 \lambda(\iota s)=\operatorname{Tr}_0\sum_I c_{\lambda,I}s_I
 \qquad(s_I\text{ the first-basis blocks of }s).
\]
Indeed the right side is linear in $\lambda$ and in $s$ separately.
For $s=V_u$ it is $\operatorname{Tr}_0(\alpha P_\lambda(p))$.
The trace comparison and fit cost at most $5\delta$ for each $\lambda$.
A uniform $\lambda$ detects a nonzero binary vector with probability $1/2$,
so $\Pr_u[d_{V_u}\ne\iota V_u]\le10\delta$. The functionals are used only
in the analysis.

\paragraph{Other increments.}
For a sampled description of $s$ put
\[
 B_s(p)=\sum_{I\subseteq[d_0]}s_I\prod_{i\notin I}(1+p_i).
\]
At a Boolean point of support $T$ this is $\sum_{I\supseteq T}s_I$.
In the Boolean sum of $P_\lambda B_s$, the pair $c_{\lambda,J}s_I$ occurs
once per $J\subseteq T\subseteq I$, an odd number exactly when $J=I$.
Thus the trace of the sum is $\lambda(\iota s)$.

Draw fresh independent $r_1,\ldots,r_{d_0}\in F_0$ uniformly. Provide
three coefficient symbols for a vector polynomial $Q_i(Z)$ of degree at
most two at each stage $1\le i\le d_0$. Its address contains the description
of $s$, $i$, the prefix $r_{<i}$ and coefficient and component indices,
\emph{not} the next challenge or the link being checked. Writing
$L(Q)=Q(0)+Q(1)$ locally, test one uniform link:
\begin{align*}
 d_s&=\operatorname{Tr}_0 L(Q_1),\\
 Q_i(r_i)&=L(Q_{i+1})\qquad(1\le i<d_0),\\
 Q_{d_0}(r_{d_0})&=Y(r)B_s(r).
\end{align*}
For fixed $s,\lambda$ the true scalar polynomial at stage $i$ is
\[
 Q_i^*(Z)=\sum_{b\in\{0,1\}^{d_0-i}}(P_\lambda B_s)(r_{<i},Z,b),
\]
of degree at most two because both factors are multilinear. If
$\lambda(d_s)\ne\lambda(\iota s)$ and the initial link holds, then
$\lambda Q_1\ne Q_1^*$. Whenever the polynomial is wrong, evaluation at
the next independent challenge preserves the discrepancy except with
probability at most $2/q_0$. A passing next link propagates the discrepancy;
at the end a passing link requires a false fitted endpoint. If $\delta_s$
denotes the mean whole-link error over the sampled descriptions and links,
we obtain
\[
 (1-2d_0/q_0)\Pr_s[\lambda(d_s)\ne\lambda(\iota s)]
 \le (d_0+1)\delta_s+4\delta .
\]
The collision estimate was conditional on a wrong initial claim, whereas
the fit error is paid on the unconditional uniform endpoint. Averaging
$\lambda$ again gives the required whole-displacement estimate with no
additive $d_0/q_0$ error. The verifier samples just one link of this
sumcheck; the prefix restriction comes from the singleton addresses.

\paragraph{Computing the terminal multiplier.}
Here is why $B_s(r)$ is available in polynomial time. Split the low-index
range at every interval endpoint used by the slot maps. Each interval is a
disjoint union of polynomially many binary subcubes: in the binary prefix
tree only the two boundary paths need further subdivision at each depth.
For $D_P V_u$, fix an input and output high slot on such a subcube. The
map between their blocks is a fixed binary linear $T:F_0\to F_0$, obtained
from the retraction matrix. Sum over slot pairs by linearity. The input
monomial has a constant high factor $a_*$ (including $\alpha$), with a
factor $p_i$ on each set low bit. The output weight has a constant high
factor $b_*$ and a factor $1+r_i$ on each unset low bit. To sum their
contribution form in $F_0\otimes_{\mathbb F_2}F_0$ the product of
$a_*\otimes b_*$ and, on each free low bit $i$, the factor
\[
 1\otimes(1+r_i)+p_i\otimes 1 .
\]
On a fixed bit use only its selected summand. Apply the linear map induced
by $(a',b')\mapsto T(a')b'$ \emph{after} multiplication. Expansion gives
exactly the required sum even though $T$ need not be field-linear.

For $\Lambda(t)$ use $E\otimes_{\mathbb F_2}F_0$ instead. With low bit $i$
of place value $2^j$ use $t^{2^j}$ in place of $p_i$, computed by repeated
squaring, and first high factor one. The map $T:E\to F_0$ writes the
appropriate component in the designated first bit. The empty product is
one even for $t=0$. A single coefficient probe is a singleton subcube
with the bits of $1\in E$ at the specified index, in particular at $l-1$
in a mask of length $2l-1$. The two tensor algebras have binary dimensions
$k_0^2$ and $kk_0$; in the product bases their multiplication tables follow
from those of the two fields. All loops here are polynomial in the short
length. This calculation does not require a terminal evaluation oracle for
an arbitrary exponentially long direction.

\paragraph{Orienting the seed.}
Let $p_H(j)$ be the plurality bit of a C-only name at $j$. Test membership
of this raw word in $\mathcal E_0(\mathcal H)$ by the strong PCPP of
Section~\ref{lift:pcp}~\cite[Theorem~2.16]{meir}. We describe also the second use of this
procedure. For a prescribed scalar computation $G_\theta$, with public
parameters $\theta$, give one C-only bit name of plurality $b_H(\theta)$.
Test the raw concatenation
\[
 (p_H,b_H(\theta)^{M_0})\quad\text{against}\quad
 \{(\mathcal E_0(z),G_\theta(z)^{M_0}):z\in\mathcal H\},
\]
where the superscript denotes repetition. Every query to the second half
uses the very same singleton, without the repetition index.

The explicit instance gives the original input, the kind of predicate and
any instruction and public parameters, not the hidden seed. The implicit
length is $M_0$ or $2M_0$. Check lengths and parameter formats before
expanding arrays, rejecting inconsistent encodings. Code membership and
recovery of the unique seed use elimination on the binary code matrix in
polynomial time in $M_0$. Then run the specified bit algorithm and check
all repetitions. The fixed uniform running-time bound over the instruction
list and public tapes, and the padding in the layout, allow the symmetric
admissible decision bound $(2+\text{explicit length}+\text{implicit length})^C$
for a fixed sufficiently large $C$. Thus the PCPP verifier takes polynomial
time in $n$ and makes constantly many nonadaptive bit queries. Use C proof
names indexed only by the explicit instance and proof address, and reuse the
same seed names in all predicates. Ask A for the tuple, check the PCPP
decision and compare a secretly chosen entry with C. By
Lemma~\ref{lem:cycle} the rejection of the PCPP on the plurality words and
proofs is at most a constant times the corresponding physical rejection
on average. Hence the mean relative distance to each tested property is
$\operatorname{poly}(n)\epsilon$. This argument applies to the raw words;
it does not replace answers inside a possibly nonuniform query distribution.

Choose $z(H)$ by nearest seed codeword with fixed ties. For independent
uniform $u,j$ test by a cycle that conjugating the seed sign at $j$ by
$H_{V_u}$ and multiplying by the original sign gives target
$(-1)^{V_j^\vee\cdot V_u}$. The phases cancel and the sign ignores $w$.
Charge wrong outer displacements, then replace both endpoints by the
nearest codewords: for fixed $u$ both $H$ and $H+\iota V_u$ are uniform,
independently of $j$. By code distance,
\[
 \Pr_{H,u}[z(H+\iota V_u)\ne z(H)+V_u]\le\operatorname{poly}(n)\epsilon .
\]
Apply~\eqref{eq:outer-walk} to the labels $z(H+\iota b)+b$ as a function
of $b\in\mathcal H$, averaging $H$. Independent-pair disagreement is
$\operatorname{poly}(n)\epsilon$, since for fixed $b$ the starting physical
point is still uniform. A nonzero kernel element of $\iota$ would pair
inputs with distinct labels, making every atom have mass at most $1/2$ and
disagreement at least $1/2$. This proves injectivity.

For each coset choose a representative $H_\xi$ and a mode $a_\xi$ of
$z(H_\xi+\iota b)+b$. Independent-pair disagreement is unchanged by changing
representative, and bounds error to a mode since $\sum_i p_i^2\le\max_i p_i$
for atom masses $p_i$. Set $h(H_\xi+\iota b)=a_\xi+b$. This changes $z(H)$
on a $\operatorname{poly}(n)\epsilon$ fraction and gives the exact product
coordinates and equivariance claimed in the lemma. It follows that
$\mathbb E_H\operatorname{dist}(p_H,\mathcal E_0(h(H)))\le
\operatorname{poly}(n)\epsilon$.

Now replace the first half of the concatenation in \emph{distance} by this
oriented codeword. If $b_H(\theta)\ne G_\theta(h)$, the resulting pair has
distance at least $g_0/4$ to the property: the same seed pays on the whole
second half, any other seed on at least $g_0/2$ of the first. This proves
the plurality estimate. For conditional mean sign $r_H$ of the scalar name,
the actual outcome differs from plurality with probability
$(1-|r_H|)/2\le(1-r_H^2)/2$. Its average is paid by the ordinary cycle for
that name and its adjoint, since its effective operator is diagonal with
entries $r_H$.

\paragraph{Kernel comparisons.}
For an inner name $X$ test $H_s^* X H_s X^*$ with target one for
$s=D_P V_u$. Charge the exceptional displacement descriptions in full.
On correct descriptions the extra translations cancel in the permutation,
so the rounded displacement $v_X$ satisfies
\[
 \Pr[v_X(\xi,h+s)\ne v_X(\xi,h)]\le\operatorname{poly}(n)\epsilon .
\]
Apply~\eqref{eq:outer-walk} on each fiber of $P$ and round to a mode there,
keeping $\xi$ fixed. This gives the claimed functions, averaging also over
any public indices of the names. The same replacement costs apply at a
translated occurrence: conditional on the public description, an ideal
fixed shift preserves the uniform seed law. A symbol with polynomially
many binary components costs at most their summed errors.

For a sign $f$ supplied by $B$ alone we compare
\[
 f_{\xi,h}(w)\quad\text{with}\quad f_{\xi,h+s}(w+\tau_s(\xi,h)).
\]
If the mean squared error is $e$, the probability arrays
$\pi_{\xi,h}(\lambda)=|\mathbb E_w f_{\xi,h}(w)(-1)^{\lambda\cdot w}|^2$
have mean total variation distance at most $\sqrt{e/g_0}$ from their fiber
means. Indeed Parseval and the reverse triangle inequality bound the mean
squared edge change of $\sqrt\pi$ by $e$, since translations preserve
Fourier magnitudes. Apply~\eqref{eq:outer-walk}, then use
$\operatorname{TV}(\pi,\pi')\le\|\sqrt\pi-\sqrt{\pi'}\|_2$ by
Cauchy--Schwarz and average over the second endpoint. No common origin
for $w$ follows.

Finally, honestly embed the seed in the first $N_0$ outer bits and use pure
outer translations by the indicated vectors. For $Y$ take the vector
multilinear polynomial whose coefficients satisfy the defining trace
pairings of $\iota$ (they exist by trace duality). Use its true line
restrictions and partial sums, the exact code and scalar signs, and fixed
perfect proofs at each position and instance. Projected displacements use
only their allowed arguments. The honest realizations of
Lemma~\ref{lem:cycle} therefore pass exactly. All tests above are alternatives
in one exchange. Their words, addresses and sampling computations have
polynomial size, and only a fixed number of successive polynomial losses
was used, including the smallness conditions for the axis test and
injectivity. This proves the stated resource and error bounds.
\end{proof}

\section{Evaluating displacement polynomials at hidden addresses}\label{sec:address}

A low-degree test at uniform points does not certify the entry at a
prescribed point.  We will need addresses whose distribution can even be a
point mass, computed from strings too long for the verifier to read.  Our
test certifies a separate answer by checking a polynomial identity at a
fresh uniform point.  The coefficients witnessing the identity are themselves
implicit; we recover the required sum from one coefficient of a product.

Let $E$ be a binary extension field of degree $k=\mathrm{poly}(n)$ and size
$q=2^k$, with a polynomial-time basis representation, field operations and
a specified generator $\gamma$ over $\mathbb F_2$.  One may take $k$ a power
of two and repeatedly double by adjoining a root of $T^2+T+b$ for a basis
element $b$ of absolute trace one.  Indeed the trace is a nonzero linear
form (its polynomial has degree less than the field size), and the image of
$T^2+T$ is its kernel by counting.  The last root generates since all proper
subfields are in the preceding field.  Basis arithmetic by this recursion
and finding $b$ by repeated squaring take polynomial time in $k$.

An $E^m$-valued table consists of $k$ inner displacement names: each
binary component is an entire vector in $W=\mathbb F_2^m$.  Its arguments
in the seed $h$ describe the intended dependence of its displacements,
\emph{not} strings in a prompt.  We write $U(H)$ for the rounded vector
at physical outer position $H$, and use argument notation such as $U(X)$
for the table after projection, suppressing the coset $\xi$ when fixed.
A public label, in contrast, can index a family of different prompts.

\begin{theorem}[Hidden address evaluation]\label{thm:address}
Let $1\le l\le d\le 2^{\mathrm{poly}(n)}$ have polynomial-time computable
binary descriptions, and let $q\ge C(d+l+2)^6$ for a sufficiently large
absolute constant $C$.  Consider a uniform polynomial-size list of
instructions $i$, with public parameters $\sigma$ sampled together with
$i$ in polynomial time, and maps
\[
             g_i(e;\sigma)\in E^l
\]
computed uniformly in time $2^{\mathrm{poly}(n)}$.  Here $e$ is a block
of uniform hidden bits of at most singly exponential length, independent
of the public sampler.  Different instructions may read overlapping parts
of one such block.  Block lengths and the layout have uniform short
descriptions as in Lemma~\ref{lem:outer}.

There are uniform polynomial-time tests on the given source in one
simultaneous exchange, with polynomial classical traffic, binary helper
answers and $O(\log(n+2))$ coherent qubits each way at A, with the following
property.  For any finite strategy of rejection $\epsilon$ below a
sufficiently small inverse polynomial, use the orientation
$H\leftrightarrow(\xi,h)$ of Lemma~\ref{lem:outer}.  There is one polynomial
$P_\xi:E^l\to E^m$ of total degree at most $d$ per coset such that the
rounded base and answer displacements satisfy
\begin{align*}
 &\Pr[U(H)\ne P_\xi(X)]
   +\Pr[C_{i,\sigma}(H)\ne P_\xi(g_i(e;\sigma))] \\
 &\hspace{40mm}\le \mathrm{poly}(n)(\epsilon+1/q).
\end{align*}
Here $H$ is uniform, $X\in E^l$ is a fresh uniform block of $h$ independent
of $e$, and the second probability includes the indicated public law.
The errors are whole-vector errors, with no dependence in the bound on the
copy counts.  A further binary displacement can be required to equal the
result of applying the same $\mathbb F_2$-linear functional $E\to\mathbb F_2$
to every coordinate of the answer, with the same form of bound; the row
may be computed from $(i,\sigma,e)$ in uniform singly exponential time.
Every prescribed family of honest polynomials and its evaluations admits
perfect extensions in the ideal tests with sufficient outer coordinates.
\end{theorem}

We first describe the physical operations, then prove two estimates for
implicit coefficients and lines.  They will also specify how the losses
are averaged when a parameter is held fixed for an algebraic argument.

\subsection{Field operations and the laws of the tests}

Include the unconditional singleton checks of Lemma~\ref{lem:cycle} for
the names occurring in the tests.  Field addition is componentwise
binary addition; multiplication by a public field constant is a binary
matrix.  An equation in these operations is tested by requiring zero
binary displacement for a sampled output row, using the corresponding
ordered word.  A wrong row is detected as a wrong translation on the
whole inner space, regardless of phases.  Sampling the row costs at most
a polynomial factor in $k$, not in $m$.

For multiplication of an inner table $Y$ by a hidden scalar $s\in E$,
let $b_{uv}$ be the $(u,v)$ entry of the binary matrix of multiplication
by $s$.  We use this operation only when the bits $b_{uv}$ are prescribed
uniform singly exponential-time functions of the seed and short public
labels.  Certify each by the C scalar test of Lemma~\ref{lem:outer}.
Give an inner name $D_{uv}$ and require
\[
   D_{uv}=Y_v\quad\text{on } b_{uv}=1,\qquad
   D_{uv}=0\quad\text{on } b_{uv}=0.
\]
These are the two report-conditioned checks of Lemma~\ref{lem:cycle},
using the same scalar singleton (complementing the bit for the second
check).  They bound the mass of wrong active equations, not an error
divided by the probability of activation.  Require the output row $u$ to
be $\sum_v D_{uv}$ unconditionally.  A wrong product entails a wrong
row sum or one of the active discrepancies.  Sampling entries and rows
and summing the bounds thus costs only a polynomial in $k$; one row
suffices for the claimed binary functional.  This argument does not
require the scalar and displacement to be independent.

For a hidden mask $A$ and prescribed public increment $z$ write
$\Delta_z f(A)=f(A+z)-f(A)$.  Conjugate the original inner letter by the
outer translation for $z$ to read the shifted displacement.  The extra
inner translation of the outer letter cancels against that of its adjoint
at the permutation level.  Charge the error in the prescribed outer
increment \emph{before} using the ideal shift within $\xi$.  If the
difference is to participate in a conditional equation, bind it to a
separate inner name by an \emph{unconditional} word first.  Only inner
letters occur inside the conditional test, as required for preservation
of the active input sectors.  These checks, including the binding and
scalar tests, are alternatives sampled by the verifier, not successive
rounds of communication.

Here are the projections and shifts needed below.  Use the separate outer
code field of size $q_0=2^{k_0}$ polynomial in the index width $d_0$,
$q_0\ge(d_0+2)^3$, with $k_0 2^{d_0}$ binary seed bits as in
Lemma~\ref{lem:outer}.  Allocate disjoint padded arrays for the independent
variables.  Low index bits suffice for all array lengths, including $d+1$
and $2l-1$; high bits select a polynomial number of array types and binary
components.  Enlarge $d_0=\mathrm{poly}(n)$ so the fixed time bounds of
all scalar computations fit in a fixed power of the outer code length.
Use the entire common input block $e$ when necessary, letting each
program ignore unwanted bits.  No projection onto the fibers of $g_i$
is made.

Each projected table is checked for invariance on the kernel of its listed
seed arguments.  These arguments keep blocks or take per-index linear
combinations $A+cB$ or $X+tR$ for public $c,t\in E$.  A retraction onto
the kernel zeros the fixed blocks, sets $A=cB$ or $X=tR$ respectively,
and leaves free bits unchanged.  This works on both parts of a joint
variable.  The mask shifts are
\[
     \Lambda_s(t)=(1,t,\ldots,t^{s-1})\in E^s
\]
or the field unit in one specified slot.  To see that the descriptors
are short, split the used intervals into polynomially many binary
subcubes.  For a kernel map the sampler factor and the evaluation weight
of Lemma~\ref{lem:outer} factor over the low bits.  Sum their tensor by
multiplying the two-choice sums on free bits, then apply the binary slot
map and field multiplication.  For a power shift the first tensor factor
is in $E$ instead of the outer field, with factor $t^{2^j}$ on a set
index bit $j$, computed by repeated squaring.  The empty product is $1$
even at zero.  A unit shift uses a singleton subcube and the bits of
$1\in E$.  The tensor products over $\mathbb F_2$ have polynomial binary
dimension.  Thus all these descriptors fall under Lemma~\ref{lem:outer}.

We use the following accounting throughout.  Sample every test family,
component, link and singleton incidence with at most polynomial loss,
padding finite lists to powers of two with automatic accepts and words
with identities.  For each occurrence sample the public labels, scalar
checks, projection comparisons and translation calibrations in the law
in which that occurrence is used.  In particular, a random evaluation
and a zero anchor have separate weight.  Helpers see the same singleton
prompt for a given name in every use, without a branch or occurrence tag.
A fixed ideal seed shift preserves the uniform seed for each choice of
public labels.  Hence a projected table can replace the rounded name at
either endpoint of such a shift at its marginal projection cost.  We can
now analyze equations on the projected functions: their summed mean
failure is at most $\mathrm{poly}(n)\epsilon$ by the two preceding lemmas
and the row and entry bounds.  The nesting of these operations has
constant depth.  An instruction of mass $p>0$ can be isolated from an
averaged error at cost $1/p$; we do not assert uniform control over
exponentially many public labels.

\subsection{Linear forms from masked differences}

For parameters held fixed, let $A,B$ be independent uniform masks in
$E^s$.  Use three kinds of projected tables with values in $E^m$ and
require the Pexider equations
\begin{equation}\label{eq:address-pexider}
       f(A)+c g(B)=l_c(A+cB),\qquad c=1,\gamma .
\end{equation}
Use the same $f,g$ for both values of $c$.  There is no presumed equality
of names on different mask slots.  Parameters can include arbitrary
retained hidden blocks and fixed public labels, as well as $\xi$ in the
analysis.  The projection of each table keeps these parameters and only
its indicated mask argument.

Let $\eta$ be the sum of the two conditional failure probabilities.
Suppose $\eta<1/40$.  For every fixed $u$, compare the $c=1$ equations
at $(A+u,B)$ and $(A,B+u)$.  Their right sides agree, so the independent
increments $\Delta_u f(A),\Delta_u g(B)$ agree except with probability
at most $2\eta$.  The agreement probability is at most the largest atom
of the first increment.  Its mode $L(u)$ thus has error at most $2\eta$,
and the second increment differs from $L(u)$ with probability at most
$4\eta$.  For each $u,v$, the three estimates for $f$ at $(A,u)$,
$(A+u,v)$ and $(A,u+v)$ hold simultaneously for some $A$.  Telescoping
gives $L(u+v)=L(u)+L(v)$.  Comparing the $c=\gamma$ equations at
$(A+\gamma u,B)$ and $(A,B+u)$ similarly gives
$\Delta_{\gamma u}f(A)=\gamma\Delta_u g(B)$ except with probability at
most $2\eta$.  Intersecting with the two modal estimates proves
$L(\gamma u)=\gamma L(u)$.  Thus $L$ is $E$-linear, since $\gamma$
generates $E$ over $\mathbb F_2$.

Averaging over uniform $u$ makes $A,A+u$ independent.  The residual
$f(A)-L(A)$ therefore disagrees with an independent copy with probability
at most $2\eta$, and differs from a constant with at most that probability.
In particular we have an affine fit, and for \emph{each} prescribed
increment independent of the mask we have the difference estimate
\[
             \Pr_A[\Delta_u f(A)\ne L(u)]\le 2\eta .
\]
On the remaining parameter fibers take the zero fit and charge their
mass by $40\mathbb E\eta$.  Thus both estimates hold in mean with
constant loss.  No union over increments is needed.  Pairing masks
linearly with any fixed list of vector coefficients gives perfect
solutions to~\eqref{eq:address-pexider}.

\subsection{Anchoring a line test}

We record the anchoring argument of Section~\ref{cube:section} with
separate error parameters.  This lets us use it conditionally and later
with lines supplied over a different field.

\begin{lemma}[Anchored lines]\label{lem:anchor}
Let $K$ be a finite field of size $q'>C_{\rm L}b$ for the absolute
constant of the scalar line theorem~\cite[Theorem~1.2]{hkss}, with
$b/q'\le 1/4$.
Let $G(t,Z)$ take values in a finite-dimensional $K$-vector space, for
$t\in K$, $Z\in K^s$, $s\ge1$.  For each $X,R\in K^s$ let $L_{X,R}(T)$
be a vector polynomial of degree at most $b$.  Write
\begin{align*}
 \alpha&=\Pr[L_{X,R}(t)\ne G(t,X+tR)],\\
 \beta&=\Pr[L_{X,R}(0)\ne G(0,X)],
\end{align*}
with $X,R,t$ independent uniform.  There is a vector polynomial $P$ of
total degree at most $b$ with
$\Pr_X[G(0,X)\ne P(X)]=O(\alpha+\beta+1/q')$.
The same bound holds in mean for fits chosen separately at fixed
external parameters, with the stated uniform conditional sampling.
\end{lemma}

\begin{proof}
The affine lines in $K^{s+1}$ on which the first coordinate varies have
unique parametrizations $(t,X+tR)$; uniform $X,R$ give the uniform law
on them.  The omitted fraction of lines is
$((q')^s-1)/((q')^{s+1}-1)<1/q'$.  Supply arbitrary degree-bounded
answers there.  Put $\delta=\alpha+1/q'$.  If $\delta<1/100$, apply the scalar line
theorem to each $K$-linear functional $\lambda$ on the
output, using the projected line answers.  The scalar fit $P_\lambda$
to $\lambda G$ has total degree at most $b$ and error at most $4\delta$.
The fits for $\lambda+\mu$ and the sum of the two fits disagree on at
most $12\delta<1-b/q'$ of the points, so they are identical by the
polynomial root bound.  The same argument gives homogeneity.  Taking a
dual basis now gives one vector polynomial $\widetilde P$ with all these
projections.  A uniform functional detects any nonzero vector with
probability $1-1/q'$, so
\[
       \Pr_{t,Z}[G(t,Z)\ne\widetilde P(t,Z)]
                   \le a:=4\delta/(1-1/q').
\]
For uniform $t,X,R$, the point $(t,X+tR)$ is uniform.  Consequently the
supplied line differs as a polynomial from the restriction of
$\widetilde P$ for at most a fraction $(\alpha+a)/(1-b/q')$ of pairs
$(X,R)$: a differing coordinate would disagree on at least $1-b/q'$ of
that line.  At the anchor we thus have
\[
 \Pr_X[G(0,X)\ne\widetilde P(0,X)]
               \le \beta+(\alpha+a)/(1-b/q').
\]
Use $P(X)=\widetilde P(0,X)$.  On fibers with $\delta\ge1/100$ use zero
and bound the error by $100\delta$.  Averaging proves the conditional
version.  In particular there is no division by the probability of
sampling $t=0$ and no dimension restriction $s\le b$.
\end{proof}

To test degree $d$ of a projected table $U(X)$ over $E$, take an
independent hidden direction $R$ of the same dimension and two new
independent length-$(d+1)$ masks.  Use~\eqref{eq:address-pexider} with
parameters $X,R$ and any retained external arguments.  Give projected
names $U_t(X+tR)$ for public $t$, using precisely $U$ at zero.  At uniform
public $t$ and separately at zero require
\[
          \Delta_{\Lambda_{d+1}(t)} f(A)=U_t(X+tR).
\]
The mask coefficient names carry no $t$ label, even in the translated
occurrence; only the translation descriptor and the evaluated table need
that label.  Their linear fit gives the single line polynomial
$L_{X,R}(T)=\sum_{j=0}^d T^j L(\mathbf e_j)$, where $\mathbf e_j$ is
the field unit in slot $j$ (indices start at zero).  The two difference
estimates give the hypotheses of Lemma~\ref{lem:anchor} with
$G(t,Z)=U_t(Z)$, paying the mean mask errors in both laws.  This proves
the claimed degree test, also when $X$ stands for a joint variable and
some other hidden arguments are held fixed.  Conversely use $U_t=U$ as
functions of their respective points and pair the masks with the
coefficients of $U(X+TR)$.

\subsection{Checking the value by a polynomial identity}

\begin{proof}[Proof of Theorem~\ref{thm:address}]
Apply the degree test once to the shared $U(X)$ with no instruction or
public parameter label, including on its auxiliary family.  This gives
$P_\xi$ with mean whole-vector error at most
$\mathrm{poly}(n)(\epsilon+1/q)$.  For the remaining construction fix the
instruction and its public parameters, suppressing them in $C(e)$ and
$g(e)$.  All estimates for these fixed labels will be averaged in their
sampled law.  Project $C$ to $e$ alone, in particular not to $(e,X)$.

\paragraph{One table for all quotients.}
Give a single table $Q(e,X,A)$ with $A\in E^l$ a fresh uniform mask.
Test total degree at most $d$ \emph{jointly} in $(X,A)$ conditional on
$e$.  This uses independent direction and coefficient-mask blocks.
Also use the very same $Q$ as $f$ in~\eqref{eq:address-pexider} with
parameters $(e,X)$ and a fresh second mask $B$.  The joint degree fit
and the affine mask fit then have mean disagreement at most
$\mathrm{poly}(n)(\epsilon+1/q)$ by comparison with the common projected
table.  Write $R(X,A)$ for the joint polynomial at fixed $(\xi,e)$ and
$\rho'$ for its disagreement over $X,A$ with the affine fit
$a_X+L_X(A)$.  Discard fibers with $\rho'\ge1/10$, charging at most ten
times its mean, including the public law.

For independent uniform $X,A,B,B'$ consider the two polynomials
\[
 \Delta_B\Delta_{B'}R(X,A),\qquad
 \Delta_{\gamma B}R(X,A)-\gamma\Delta_B R(X,A),
\]
where the differences act on the mask.  Each is zero with probability
at least $1-4\rho'$: the affine fit satisfies both identities and every
substituted mask is marginally uniform at fixed $X$.  Both have total
degree at most $d$ in all displayed variables.  Since $1-4\rho'>d/q$,
any nonzero coordinate would contradict the root bound.  Thus both
vanish identically.  Only now specialize $A=0$.  For every $X$ the map
$A\mapsto R(X,A)-R(X,0)$ is additive and respects multiplication by
$\gamma$, hence is $E$-linear.  It follows that
\begin{equation}\label{eq:address-quotients}
 R(X,A)=R(X,0)+\sum_{j=0}^{l-1} A_j Q_j(X),
                 \qquad \deg Q_j\le d-1 .
\end{equation}
Indeed evaluating the increment at the field units first gives polynomial
coefficients in $X$ of degree at most $d$.  Equality as functions is
polynomial equality since each variable has degree less than $q$ on both
sides (apply univariate uniqueness successively).  Comparing the
monomials containing $A_j$ gives the degree drop by joint total degree.
The offset $R(X,0)$ does not have to be read or certified.

\paragraph{A product with a designated coefficient.}
The difference of $Q$ in direction $\Lambda_l(t)$ now supplies
\[
                  q_X(t)=\sum_{j=0}^{l-1}t^j Q_j(X).
\]
Indeed replace both endpoints by $R$ in~\eqref{eq:address-quotients};
each has the original joint fit cost since the increment is public and
the mask is uniform.  At parameters $(e,X)$ give another Pexider family
with independent masks of length $2l-1$, writing $f'$ for its first table
and $A'$ for its first mask.  Its fitted linear form fixes a polynomial
$p_X(T)$ of degree at most $2l-2$ by the same coefficient convention as
for lines.  This family has \emph{no} evaluation label $t$.  Test at
uniform public $t$ the equation
\begin{align*}
  \Delta_{\Lambda_{2l-1}(t)}f'(A')
       &= s_X(t)\,\Delta_{\Lambda_l(t)}Q(e,X,A),\\
  s_X(t)&=\sum_{j=0}^{l-1}t^{l-1-j}(X_j-g_j(e)).
\end{align*}
The scalar program computes the single field value $s_X(t)$ and its
multiplication bits in singly exponential time from the hidden blocks and
public labels.  The verifier does not compute the coefficient list.
Bind the differences unconditionally to inner names projected to $(e,X)$
with public label $t$, and use the field multiplication test on those
names.  Separately require
\[
           \Delta_{\mathbf e_{l-1}}f'(A')=U(X)-C(e).
\]
This is the field unit in slot $l-1$ of the same length-$(2l-1)$ mask.
Both comparisons use the original coefficient names, not new tables for
the special direction.

After the replacements, the two comparisons give
\begin{align*}
                p_X(t)&=q_X(t)s_X(t),\\
            [T^{l-1}]p_X(T)&=P_\xi(X)-C(e)
\end{align*}
except at summed mean error $\mathrm{poly}(n)(\epsilon+1/q)$.  More
explicitly, in the first comparison we pay the binding, scalar and row
errors, the two joint-fit endpoint errors and the difference error for
$f'$ at the random direction.  In the second we pay its difference error
at the unit, the base fit on uniform $X$, and the projected-answer error
in the original law.  The discarded fibers cost their mass.  All
coefficient fits here are fixed at $(\xi,e,X)$ and the original public
labels before the independent $t$ is sampled.  A false first identity as
polynomials in $T$ fails on at least $1-(2l-2)/q$ of the evaluations by
one differing coordinate.  Dividing its mean error by this constant
therefore pays for all such nonidentities.  In the product the exponent
$j+l-1-j'$ is $l-1$ exactly for $j=j'$.  Hence
\begin{equation}\label{eq:address-identity}
        P_\xi(X)-C(e)=\sum_{j=0}^{l-1}(X_j-g_j(e))Q_j(X)
\end{equation}
with the same form of mean error.  This includes $l=d=1$: the two
univariate polynomials are constant and the selector is the unit in
slot zero.

At fixed $(\xi,e)$ and public labels the discrepancy
in~\eqref{eq:address-identity} is a polynomial in $X$ of total degree at
most $d$.  In particular $C(e)$ is constant in $X$.  Since $X$ is fresh
uniform, the mass of fibers with a nonidentity is bounded by the last
error divided by $1-d/q$.  On every remaining fiber substitute $X=g(e)$
into the \emph{identity}, obtaining $C(e)=P_\xi(g(e))$.  No evaluation of
the noisy $U$ at this possibly rare point has been used.  Restoring the
rounded names costs their marginal projection errors.  The additional
binary output follows by the single-row test and replacement of its
input in this same law.

\paragraph{Completeness and resources.}
Given $P_\xi$, set $C(e)=P_\xi(g(e))$ and change the coordinates of
$g(e)$ to those of $X$ one at a time.  The $j$th polynomial difference
is divisible by $X_j-g_j(e)$, by setting $X_j=g_j(e)$; its quotient has
total degree at most $d-1$.  These quotients yield
\eqref{eq:address-identity} by telescoping.  Take $Q$ to be their linear
pairing with $A$, and take the second pairing with the coefficients of
$q_X(T)s_X(T)$.  Use genuine lines for all degree tests and genuine
products for all auxiliary rows.  These are finite tables fixed before
play.  The honest outer calibration and pure inner translations of
Lemmas~\ref{lem:outer} and~\ref{lem:cycle} realize them: B translates,
C supplies inner record parities or translates the outer register, and D
supplies outer record parities.  A uses the signed prefixes controlled by
the message, copying the control bit on the sectors preserved by inner
words.  The honest tests are exact.  The verifier handles only polynomially
many kinds of short indices, field bits and descriptors, with a single
sampled check per play.  The longest ordered word has polynomial length,
giving the stated coherent traffic.  This proves the theorem.
\end{proof}

\subsection{Sampled masks and Boolean keys}

\begin{corollary}\label{cor:address-masks}
Fix a coset and its polynomial $P=P_\xi$ from Theorem~\ref{thm:address}.
Let $M\le W$ be the binary span of the $k$ component vectors of $P(X')$
over all $X'\in E^l$.  For a fixed nonzero binary functional
$\varphi:E\to\mathbb F_2$, the decoded lookups
$m_u=\varphi(P(u))$ at Boolean keys $u\in\{0,1\}^l$ belong to $M$.
The sampler
\[
 m(X',\alpha)=\operatorname{Tr}_{E/\mathbb F_2}(\alpha P(X'))
\]
with independent uniform hidden $X'\in E^l$, $\alpha\in E$ has character
bias at most $d/q$ on $M$, hence translation gap at least $1-d/q$.
Two disjoint probe blocks can use this same function, sharing the base
with the key instructions.  In an honest realization with $m\ge 2^l$ the
$m_u$ can be distinct coordinate units.
\end{corollary}

\begin{proof}
Both types of outputs are binary combinations of the component vectors.
Extend a nonzero binary linear functional on $M$ to a row $\lambda$ on
$W$, also viewing its binary coefficients in $E$.  Then $\lambda P$ is
a nonzero field polynomial, since some component at some point is
detected.  Nondegeneracy of the trace pairing gives
\[
   \mathbb E_{X',\alpha}(-1)^{\lambda m(X',\alpha)}
       =\Pr_{X'}[\lambda P(X')=0]\le d/q .
\]
Characters diagonalize the translation average on $M$, proving the gap
(the assertion about nontrivial characters is vacuous for $M=0$).
The multiplier is essential to the averaging.  Use the theorem with the
point and multiplier in each hidden probe block and a separate fresh
base point $X$ independent of their union.  The two identity-address
instructions and the key computations then all use the same $P$.
For completeness choose $c\in E$ with $\varphi(c)=1$, and in coordinate
$u$ take the polynomial
\[
              c\prod_{j:u_j=1} X_j\prod_{j:u_j=0}(1-X_j),
\]
zero in extra coordinates.  Its degree is at most $l\le d$ and the
lookups are as stated.
\end{proof}

Membership and common dependence here concern the \emph{decoded}
displacements; the keys need not be injective for a cheating strategy.
Each raw occurrence must first be replaced in its charged law.  For
example, with $P=0$ a single nonzero answer on a rare hidden input can
lie outside $M=0$ while changing the average checks only on that input
or edges incident to it.  The guarantee cannot be transferred to a new
law concentrated there.

\section{Encoding a computation on the inner coordinates}\label{sec:payload}

We now construct the lower bound in Theorem~\ref{thm:main}.  There are two
size constraints.  A direction in the space on which we encode the computation
has too many bits even for an argument of Theorem~\ref{thm:address}.  We will
describe it by a list of monomials at a much shorter point.  Also, testing a
computation at random Boolean addresses could miss a single bad transition.
We will instead check polynomial identities at field points and recover
\emph{all} the Boolean constraints from approximate projections of the answers.

\subsection{Data directions}

Fix a clocked nondeterministic machine with time bound
$T(n)=2^{2^{2^{p(n)}}}$ on inputs of length $n$, for a fixed polynomial $p$.
Take $L=2^\ell$, where $\ell$ is a polynomial sufficiently larger than $p$,
with a minimum value large enough for the constructions below.  Use the field
$E$ of size $q=2^k$ from Theorem~\ref{thm:address}, with $k$ a power of two
of polynomial size in $n$.  Take an extension $F/E$ of degree $j=L/4$ and
put $Q=q^j$.  We specify how large to take $k$ below.

These choices admit uniform arithmetic.  In a binary field $K$ the absolute
trace is nonzero since its defining polynomial is nonzero of degree less than
$|K|$.  Thus a basis element $b$ of trace one can be found by testing the
basis.  The image of $u\mapsto u^2+u$ is the trace-zero hyperplane, by
inclusion and the two-element kernel.  Adjoining a root of $X^2+X+b$ therefore
doubles the field degree.  Iterate from $\mathbb F_2$ to $E$ and then to $F$,
using the resulting tower bases.  A root in the last doubling generating $E$
also generates $E$ over $\mathbb F_2$: all proper subfields lie in the
preceding field since $k$ is a power of two.  Multiplication at each doubling
uses constantly many multiplications at the preceding level.  Hence arithmetic,
including construction by trace tests using repeated squaring, takes time
polynomial in the bit length of the field elements.  Only $E$ arithmetic is
needed on short wires.

For $p'\in E^L$ put
\[
 d=2L,\qquad r(p')=\big((p')^I\big)_{|I|\le d-1},\qquad
 D=\binom{3L-1}{L},\qquad Z=(F^D)^4\times(F^D)^4.
\]
Here $I$ runs in a fixed order through the $L$-tuples of nonnegative integers
of sum at most $d-1$, giving $D$ entries by counting with a slack variable.
The squarefree sublist and the binomial bound give $2^L\le D\le 2^{3L}$.
Thus $\log_2 Q=kL/4$ suffices to make $Q$ larger than any required fixed
power of $D$ by choosing $k$ large enough.  Write $z=(x,y)\in Z$, with four
blocks $x_i,y_i\in F^D$ on each side.  Define $s_{i,p'}(a,b)\in Z$ by placing
\[
 (a r(p'),b r(p'))
\]
in block pair $i$ and zeros elsewhere.  The parameters $p',a,b$ are independent
uniform hidden variables in $E^L,F,F$, respectively.

\paragraph{Representing these directions in $W$.}
We need a single binary linear map $J_0:Z\to W$, not unrelated physical
translations for different parameters.  For each $i$ use a separate instance
of Theorem~\ref{thm:address} with degree $d$ and $L+2j\le d$ variables.
Write $A=(a,b)$ in $2j$ coordinates over $E$ for this paragraph.  With
independent uniform $p',A,B,c$, where $B\in E^{2j}$ and $c\in E$, test
\begin{align*}
 R_i(p',A+B)&=R_i(p',A)+R_i(p',B),\\
 R_i(p',cA)&=c R_i(p',A).
\end{align*}
The notation denotes tests on the lookup outputs, using the \emph{same}
calibrated $E^m$-valued polynomial $R_i$ for all four arguments on each outer
coset.  They use a common base point independent of the target variables.
The argument maps require only componentwise short-field operations in
singly exponential time.  The scalar $c$ can be public short randomness;
the equations use binary sums of displacements and the binary matrix of
multiplication by $c$.  We include the lookup for the actual data shift
at $(p',A)$ in its own law.

On any outer coset with sufficiently small summed equation and replacement
errors, both equations are formal identities.  Indeed, after the replacements
a nonzero coordinate of either difference has total degree at most $2d$
in the independent variables, so fails to vanish with probability at least
$1-2d/q$.  In particular $R_i(p',\cdot)$ is $E$-linear.  Expanding on the
basis of $E^{2j}$ and using uniqueness of polynomial representations of
individual degrees below $q$ gives the formal expansion
\[
 R_i(p',A)=\sum_{\nu=1}^{2j} A_\nu
             \sum_{|I|\le d-1} C_{i,\nu,I}(p')^I,
 \qquad C_{i,\nu,I}\in E^m.
\]
Indeed the linear expression obtained by evaluating at basis vectors agrees
on the entire grid, and in the formal polynomial each factor $A_\nu$ leaves
degree at most $d-1$ in $p'$.  Since $(p')^I\in E$, the $E$-coordinates of
$a(p')^I$ are exactly those of $a$ multiplied by $(p')^I$, and likewise for
$b$.  Coordinatewise absolute trace of the expansion is therefore
$J_i(a r(p'),b r(p'))$ for a binary linear map
$J_i:F^D\times F^D\to W$ on the entire block pair.  Conversely every such
map is realized: each output bit is the trace of an $E$-linear form in the
expanded block coordinates, by nondegeneracy of the trace pairing.  Using
its coefficients in the expansion realizes the form before trace.  This
argument does not require $J_i$ to be $F$-linear.

Sum the maps on their respective blocks to obtain $J_0$.  For the mask
subspace $M\le W$ to be chosen later, write
\[
 V=W/M,\qquad J:Z\longrightarrow V,\quad Jz=J_0z\bmod M,
 \qquad S_{i,p'}=J\circ s_{i,p'}:F^2\longrightarrow V.
\]
No injectivity is assumed.  For fixed hidden variables every such shift is a
translation and preserves the uniform law of the base point.

\paragraph{Gaps on the blocks.}
The law of $s_{i,p'}(a,b)$ has character gap at least
$b_0=1-(d-1)/q$ on its block pair.  Indeed a binary character there is given
by the absolute $F$-trace pairing with two coefficient lists $\lambda,\mu$
over $F$.  Its sign on this draw is
\[
 (-1)^{\operatorname{Tr}_{F/\mathbb F_2}
   (a\sum_I\lambda_I(p')^I+b\sum_I\mu_I(p')^I)}.
\]
Averaging $a,b$ kills the sign unless both sums vanish.  For a nontrivial
character at least one polynomial is nonzero.  The polynomial zero bound on
$E^L$ is still $(d-1)/q$ for coefficients in $F$: induction on the variables
uses only the root bound on the sampling set $E$.  Similarly, for each fixed
$t\in F$ the law of $s_{i,p'}(tc,c)$ with independent uniform $c\in F$ has
the same gap on the copy of $\{(tu,u):u\in F^D\}$ in this block pair.
Pull back the character by $u\mapsto(tu,u)$ and apply the one-list argument
to $u=c r(p')$.  The same proof works for $(c,0)$ and $(0,c)$ on the two
separate summands.  The multiplier must range over $F$: for example $r(p')$
alone lies in $E^D$, which a nontrivial binary character of $F^D$ can
annihilate.

\subsection{The tableau and its polynomial identities}

We adapt the Boolean cube certificate of Section~\ref{cube:section},
enforcing four block projections directly.  Use a one-tape machine on a
one-sided tape with a permanent origin mark.  The usual simulation can
store the tapes and marked
head positions on separate tracks and sweep the used interval to read and
update them at each step, with polynomial overhead in $T(n)+n+2$.  Before
entering the accepting state, return to the origin.  Give both halting states
absorbing steps, with rejection for a branch that runs out of legal moves.
Take $u=\lfloor D/2\rfloor$.  As $D\ge 2^L$, we can and do choose $\ell$ so
$2^u-1$ exceeds the time and tape bounds including these overheads at every
length: $\log_2 T(n)=2^{2^{p(n)}}$ whereas $2^L=2^{2^\ell}$.  This leaves
room to pad a halting computation to time $2^u-1$.

A Boolean address of $D$ bits specifies a time and tape position of $u$ bits
each.  Ignore any spare bit, including in equality tests.  A symbol uses a
constant number of bits for the tape letter, mark, and either absence of a
head or its state and a legal transition choice for that state and letter.
Consider a relation on four addresses and four symbols.  It imposes the
following tests on the given tuple:
\begin{enumerate}
\item Each symbol is valid, with the origin marked exactly at position zero.
Equal addresses have equal symbols.  At time zero require the initial tape
with the specified input and blanks elsewhere, and precisely the initial
head at the origin, allowing its legal choice.  At the final time require
an accepting head at the origin whenever that cell is addressed.
\item When the first three addresses are the left neighbor, center and right
neighbor at one nonfinal time and the fourth is the same center at the next
time, check the new center against this old window.  At a boundary use a
fixed exterior symbol in place of the missing neighbor and omit the condition
on its address.  Forbid moves off the tape, with no wraparound.  The old
center is rewritten only by a head there; the incoming or stationary head,
if any, and its state are determined by the recorded old transitions.  Forbid
conflicting arrivals and allow any legal new choice at a new head.
\end{enumerate}
This is an AND/NOT circuit of size $\operatorname{poly}(D)$ generated in that
time.  Address comparisons and nonwrapping successors use bit comparisons and
carries; the initial letter is selected by comparison with the $n$ input
positions.  The alphabet and window rules are fixed finite tables.  The
circuit checks implications on four addresses, not an enumeration of the
windows.

Four functions giving symbols of their respective addresses satisfy this
relation on every tuple if and only if the input is accepted.  In one direction
use a padded accepting tableau.  In the other, coincidences between different
blocks identify a single tableau, regardless of any spare bit.  Every window
occurs among the tuples.  Starting with the unique initial head, its recorded
choice controls all affected windows at once, giving a legal successor with
one head.  Induction and the final origin test give an accepting computation.

Now use $4D$ field indeterminates $X$, in four blocks.  Introduce wire values
$U$ for the symbol bits and every gate output.  The residuals $P(X,U)$ are
$u'^2-u'$ for each symbol bit $u'$, $v'-ab$ and $v'-(1+a)$ for AND and NOT
outputs $v'$ with their respective inputs, and the output wire minus one.
Gate inputs may be constants, coordinates or wires.  We keep the wires rather
than composing all the gates into one polynomial.  A \emph{point vector}
consists of $U$ and auxiliary values $H_{P,\nu}$ for every residual and
$1\le\nu\le4D$.  With $4D$ variables, the analogue of
\eqref{cube:identities} for a polynomial point vector is
\begin{equation}\label{eq:payload-identities}
 P(X,U(X))=\sum_{\nu=1}^{4D}(X_\nu^2-X_\nu)H_{P,\nu}(X)
 \qquad\text{for every }P.
\end{equation}
Set $B_*=8D$.  For acceptance there is such a vector of total degree at most
$B_*$ in each component, with each symbol depending only on its own block.
Indeed, extend every Boolean wire multilinearly by interpolation on the cube,
using just its block for each symbol.  The residuals have degree at most
$8D$ and vanish on the cube.  In each monomial replace one square at a time
by the corresponding variable; the difference is a multiple of
$X_\nu^2-X_\nu$ with quotient of degree at most $8D-2$.  The multilinear
remainder vanishes on the cube, hence is zero by interpolation.  Collecting
the quotients gives~\eqref{eq:payload-identities}.  Conversely, with the
symbol restrictions, evaluation on the cube forces Boolean symbols, correct
gate outputs in circuit order, and output one.  This recovers the four
functions just proved sufficient.

\subsection{Main payloads and recovery from approximate projections}

A main payload $A$ contains a seed $z=(x,y)\in Z$, a point vector $A_t$ for
\emph{every} $t\in F$, coefficients of a vector polynomial $L_A(T)$ of
degree at most $B_*$, and four separate symbol copies $B_i$ over $F$.
Local validity requires $A_t=L_A(t)$ simultaneously for all $t$,
\eqref{eq:payload-identities} at $x$ using the entries of $A_0$, and equality
of the symbol entries of $A_0$ to the corresponding copies.  The intended
$A_t$ is the value of the polynomial point vector at $x+ty$.  The next
lemma specifies how much of that intention has to be enforced.

\begin{lemma}\label{lem:extract}
Let $A(x,y)$ be any table of main payloads on $Z$.  Suppose there are a
point-vector table $g(t,u')$ on $F\times F^{4D}$ and symbol tables $b_i$
on $F^D$.  For independent uniform $x,y,t$ let $\zeta$ be the sum of the
following probabilities, with the entries read from $A(x,y)$:
\begin{align*}
 &\Pr[\text{local validity fails}]+\Pr[\text{stored seed}\ne(x,y)],\\
 &\Pr[A_t\ne g(t,x+ty)]+\Pr[A_0\ne g(0,x)],\\
 &\sum_{i=1}^4\Pr[B_i\ne b_i(x_i)].
\end{align*}
If $\zeta$ is sufficiently small and $Q$ a sufficiently large multiple of
$B_*$, there is a polynomial point vector $F_0(x)$ of total degree at most
$B_*$ with $\Pr[A_0\ne F_0(x)]=O(\zeta+1/Q)$.  It satisfies all the formal
identities~\eqref{eq:payload-identities} and the exact symbol block
restrictions.  In particular the input is accepted.
\end{lemma}

\begin{proof}
For each $x,y$ use the line answer $L_A(T)$ fixed before choosing $t$.
Write $\alpha$ for its disagreement with $g(t,x+ty)$ at uniform $t$, averaged
over $x,y$, and $\beta$ for its disagreement with $g(0,x)$ at zero.  Both
are at most $\zeta$ by local validity and the two projection bounds.
In $F^{1+4D}$ every line with nonconstant first coordinate is uniquely
parametrized by $(T,x+Ty)$.  These are uniform among such lines, and the
fraction of omitted lines is the fraction of omitted directions,
$(Q^{4D}-1)/(Q^{1+4D}-1)<1/Q$.  Give the omitted lines arbitrary constant
answers and put $\delta=\alpha+1/Q$.

For every $F$-linear functional $\lambda$ of the point vector, apply
the line theorem~\cite[Theorem~1.2]{hkss} to $\lambda g$ with the corresponding scalar line
answers.  The hypotheses $Q>C B_*$ and $\delta<0.01$ hold by the size and
error choices.  There is a degree-at-most-$B_*$ scalar fit $P_\lambda$
at distance at most $4\delta$.  The fits respect addition: the difference
$P_{\lambda+\mu}-P_\lambda-P_\mu$ vanishes except on at most $12\delta$
of the points, and $12\delta<1-B_*/Q$.  The zero bound forces the difference
to vanish identically.  The same argument with two errors gives homogeneity.
Thus the coordinate fits form one vector polynomial $G$ with
$\lambda G=P_\lambda$ for every $\lambda$.  A uniform functional detects
each nonzero vector with probability $1-1/Q$, so
\[
 \Pr_{t,u'}[G(t,u')\ne g(t,u')]\le \frac{4\delta}{1-1/Q}.
\]
Here $(t,x+ty)$ is uniform, but this bound alone need not control $t=0$.
If $L_A(T)$ and $G(T,x+Ty)$ are distinct polynomials, some component differs
on at least a $1-B_*/Q$ fraction of arguments.  Consequently
\[
 \Pr_{x,y}[L_A(T)\not\equiv G(T,x+Ty)]
 \le \frac{\alpha+4\delta/(1-1/Q)}{1-B_*/Q}.
\]
At zero, $F_0(x)=G(0,x)$ therefore disagrees with $g(0,x)$ with probability
at most this bound plus $\beta$.  Using the separate zero projection again
gives the asserted whole-vector bound for $A_0$.

Except for this error, seed error and local invalidity, $F_0(x)$ satisfies
all the identities at $x$.  A single false formal identity would have a
nonzero difference of degree at most $\max(2B_*,B_*+2)=2B_*$, vanishing on
at most $2B_*/Q$ of the points, a contradiction.  Likewise each symbol of
$F_0(x)$ agrees with $b_i(x_i)$ except with probability $O(\zeta+1/Q)$.
Keep $x_i$ and draw the other blocks independently twice.  The difference
of any symbol component at these two points is a polynomial in the shared
and duplicated variables of degree at most $B_*$.  It vanishes with
probability $1-O(\zeta+1/Q)>B_*/Q$, so is identically zero.  Setting the
second set of other blocks to zero proves formal dependence only on $x_i$.
All constants here are independent of the vector length.  Evaluation on the
Boolean cube now gives acceptance as above.
\end{proof}

\subsection{Plane predicates}

At each $v\in V$ we will use one main payload $A(v)$ and, for each $i,p'$,
a plane $U_{i,p'}(v)$ indexed by $F^2$.  Each entry of a plane is an
\emph{unpadded main payload}, not a code block or another plane.  In this
description we suppress any further dependence of the tables on the outer
seed.  We specify predicates on the supplied payloads; in their binary
versions below each supplied block must also be an exact encoding of its
prescribed type.  Put $U=U_{i,p'}$ temporarily, and use subscripts $t$ and
$B_j(\cdot)$ to select point vectors and symbol copies of main payloads.

\paragraph{Unshifted predicate.}
On $A(v),U(v)$ require local validity of $A(v)$ and $U(v)[0,0]=A(v)$.
Require simultaneously, for all $t,c\in F$,
\begin{align*}
 (U(v)[tc,c])_t &= A_t(v),\\
 B_j(U(v)[0,c]) &= B_j(A(v)) &&(1\le j\le 4),\\
 B_j(U(v)[c,0]) &= B_j(A(v)) &&(j\ne i).
\end{align*}
In particular the first condition includes the entire zero-slope test.

\paragraph{Shifted predicate.}
Let $s=s_{i,p'}(a,b)$ and $v'=v+Js=v+S_{i,p'}(a,b)$.  On
$A(v),U(v),A(v'),U(v')$ require that the seed in $A(v')$ be the seed in
$A(v)$ plus $s$, and require equality of the full arrays under reindexing:
\[
 U(v')[c,d']=U(v)[c+a,d'+b]\qquad(c,d'\in F).
\]
The virtual verifier gets $i,p'$ explicitly, and also $a,b$ for this second
predicate.  Neither predicate receives $v$ or $J$; the choice of the supplied
blocks implements the endpoints.  The shifted predicate does not sample a
single entry of the arrays.

For an accepting computation, on the abstract coordinates $z$ use the
polynomial point vector constructed above, its genuine lines
$T\mapsto F_0(x+Ty)$, and its symbol values at $x$ as the copies.  Take
$U_{i,p'}(z)[c,d']=A(z+s_{i,p'}(c,d'))$.  Additivity gives the shifted
condition.  In characteristic two the shift $(tc,c)$ leaves $x+ty$ unchanged,
and the indicated pure shifts leave $x_j$ unchanged, proving all unshifted
conditions.  These tables can be placed on each coset of $JZ$ when $J$ is
injective, as it will be in the honest construction.

\subsection{Binary blocks, proof positions and size bounds}

We give the size choices in order, treating $k$ as a parameter for now.
All payload lengths and the work for the simultaneous checks are bounded by
fixed polynomials in $D,Q,kL,n$: there are polynomially many wires and
auxiliaries in $D$, $Q$ point vectors per main payload, and $Q^2$ main
payloads per plane.  The list of plane indices has size $4q^L=4Q^4$.
All enumerations here are effective, for example by generating the
multi-indices recursively with a remaining degree bound.  None requires
enumerating the Boolean tableau.

\paragraph{One code for both payloads.}
Choose a positive integer $d_c=\operatorname{poly}(L,k,n)$ large enough that
$2^{d_c}$ bounds the larger payload length and $D,Q,kL,n$.  This is possible
by the logarithmic bounds above.  Let $K_c$ have size $q_c=2^{k_c}\ge8d_c$,
polynomial in $d_c$; for example take $k_c$ the least power of two at least
$\lceil\log_2(8d_c)\rceil$.  Use fixed binary field representations and
ordering, and pad each payload once with zeros to $k_c2^{d_c}$ bits.  Regard
the result as coefficients $Y_I\in K_c$ indexed by subsets of
$\{1,\ldots,d_c\}$.  In the notation of Lemma~\ref{lift:codes}, expressed
in field coefficients, the binary code is
\[
 \operatorname{Enc}(Y)(r,a)=\operatorname{Tr}_{K_c/\mathbb F_2}
 \left(a\sum_I Y_I\prod_{\nu\in I} r_\nu\right),
 \qquad (r,a)\in K_c^{d_c}\times K_c.
\]
Its block length is $H_c=q_c^{d_c+1}$.  For a nonzero difference of inputs,
the polynomial is nonzero except on at most $d_c/q_c$ of the points $r$.
At every nonzero evaluation the trace bit is balanced over $a$.  Hence
relative distance is at least $(1-d_c/q_c)/2\ge3/8$, and every codeword has
relative weight at most $1/2$.  The binary predicates require exact
codewords with canonical payloads and zero padding.  For analysis, decode
each raw block separately to a nearest codeword, fixing ties once and using
a fixed default payload for an invalid parse.  This rule for a given block
type is independent of the predicate and of every other block.

\paragraph{Proximity and an extra membership test.}
For each of the two predicates allow as an alternative any string whose
first main block is all ones.  This sentinel ensures nonemptiness on the
prescribed instances.  Separately test membership of the first main block
in the canonical main code, with its own proof, under the same first-endpoint
law.  Apply the proximity theorem~\cite[Theorem~2.16]{meir} to each language, as in
Section~\ref{lift:pcp}.  For fixed raw data and proofs before the random
tapes, small mean rejection implies small mean
failure of the original predicates on the separately decoded payloads, as
follows.

With $r=2$ or $4$ equal blocks, relative distance less than $3/(16r)$ to a
legal concatenation puts every block within strictly less than $3/16$ of
its witness.  If the witness is ordinary, distance $3/8$ forces the fixed
nearest decodings to be exactly its payloads.  If the first raw block is
within less than $3/16$ of main code membership, its distance from all ones
is at least $1/2-3/16>3/16$, excluding the sentinel.  Otherwise the separate
membership test pays distance at least $3/16$.  Thus decoded failure is
bounded in expectation by a constant times the sum of the two rejection
probabilities, by the strong proximity guarantee for every proof.  This
inference requires fresh coins for the \emph{raw} words and proofs.  It
makes no claim that changing a small fraction of bits preserves the answers
to the verifier's queries.

\paragraph{Uniformity and keys.}
Include in the explicit instance the original input, size parameters,
predicate type and the indicated field parameters, with the implicit length
supplied in binary.  We can include $L,k$ in unary here.  Check the format
and prescribed lengths before expanding any array.  In particular $D$ can
be computed by binomial arithmetic in $\operatorname{poly}(L)$ time and
$\log_2 H_c=(d_c+1)k_c$ is polynomial in $L,k,n$.  Check dimensions against
the explicit parameters rather than iterating to a purported binary array
size; reject malformed lengths.  At the prescribed lengths, generating the
binary generator matrix and solving linear systems suffice for exact
membership and recovery in $\operatorname{poly}(H_c)$ time.  Circuit generation,
field operations and every simultaneous check fit that bound as well.
No nearest decoding is executed.  Thus for explicit and implicit lengths
$a_0,b_0'$ a symmetric admissible decision bound is $(2+a_0+b_0')^C$ for a
fixed sufficiently large integer $C$, including the format checks.

By that theorem, the virtual verifier uses constantly many nonadaptive
binary queries with perfect completeness.  Its time, tape length, and the
bit lengths of all its query indices are bounded by fixed polynomials in
$L,k,n$, since the time bound is polynomial in the explicit length and the
logarithm of the decision bound.  Reserve a full worst-case tape per test,
ignoring unused bits.  Given the instance and tape, the list of queries and
the acceptance function on their constantly many answer bits are computable
within the same polynomial scale.

At a base point the raw binary oracle has one main block, one plane block
for each $i,p'$, and proof bits.  The data keys specify main or plane, the
plane index when applicable, and a bit position.  A proof key specifies
predicate type, the full explicit instance including length, and proof
position.  Proofs are always read at the \emph{first} endpoint.  A second
endpoint uses the very same data keys there.  No tape, query slot or
read-location tag is appended to a shared position.  Thus in the honest
case one can choose a perfect proof for each instance and base point before
the coins, while repeated accesses to a position have just one key.

Fix a padded binary key length $L_m=\operatorname{poly}(L,k,n)$ bounding all
these tagged strings with unambiguous lengths.  There are at most $2^{L_m}$
positions per base point, including padding.  The predicates and their
verifiers were fixed \emph{before} this choice: they never inspect the mask
that will implement these keys.  Use fixed polynomial upper bounds, rounded
up to powers of two if desired.  Since
$\log_2 L_m=O(\ell+\log k+\log(n+2))$, a power of two $k$ polynomial in $n$
can now ensure $q$ exceeds any required constant times $(L_m+2L+2)^6$ and
all preceding field thresholds at every length.  The exponents in the
bounds are independent of this choice of $k$.  Finally allocate the outer
seed for the resulting singly exponential arrays, tapes and auxiliary
computations.  Their padded sizes have polynomial-time computable short
binary descriptions.  Neither a long circuit nor a long query string has
to be generated by the physical verifier.

\section{A common proof at two translated positions}\label{sec:packing}

We implement the predicates of Section~\ref{sec:payload}. We cannot simply
apply proximity soundness to the replies: the random tape of the proximity
verifier is part of the hidden question, and changing this tape can translate
the inner coordinates. We first recover one complete binary oracle at each
inner position, then remove the dependence of a \emph{pair} of such oracles
on the tape.

\subsection{Implementation on the physical registers}

Allocate independent blocks of the outer seed $h$ for $p',a,b$ of
Section~\ref{sec:payload}, the random tapes of its proximity verifiers,
two probes $(X',\alpha),(Y',\beta)$ uniform in $E^{L_m}\times E$, and
fresh auxiliary coordinates for Theorem~\ref{thm:address}. In this section
$a,b$ are field elements, not copy counts. Use one degree-$L_m$ mask
polynomial $P$ on $E^{L_m}$. Its output has one field coordinate per inner
physical bit. We use the following decoded directions in $W$:
\[
 m(X',\alpha)=\operatorname{Tr}_{E/\mathbb F_2}(\alpha P(X')),
 \qquad m(Y',\beta)=\operatorname{Tr}_{E/\mathbb F_2}(\beta P(Y')),
 \qquad m_u=\lambda(P(u)).
\]
Here $u$ is any binary key, interpreted as a Boolean point, and $\lambda$
is a fixed binary linear functional on $E$ taking $1$ to $1$, applied
coordinatewise. All three kinds of query use the same tested polynomial.
By Corollary~\ref{cor:address-masks}, the probes have character gap at least
$1-L_m/q$ on a subspace $M\le W$ containing every decoded $m_u$. We use
$V=W/M$, $v=w+M$, and the maps $J_0,J$ of Section~\ref{sec:payload}.

Use one $B$-only sign $f_H(w)$, with no information in its prompt about the
key or test. For each of the following outer walks, test the word
$H_s^* f H_s f$: the global walk, and the walks resampling only the second
probe, only $(a,b)$, and only the tape of each proximity verifier. Here a
walk on a block means the small-bias walk of Lemma~\ref{lem:outer} on that
fiber, not provision of a fresh long string by the physical verifier. These
comparisons follow the actual extra translation on $W$. Put
$D_u f(w)=f(w+u)f(w)$. Test
\begin{equation}\label{nest:mixed}
 D_{m(X',\alpha)}D_{m(Y',\beta)}f_H(w)=1.
\end{equation}
Indeed for an inner translation $X$ of displacement $u$ the word
$X^* f X f$ is this first derivative. Conjugate it by the other translation
and multiply by the original derivative. This uses adjoints, not a claim
that the two lifts commute.

For each proximity query slot, compute its key by Theorem~\ref{thm:address}
from the explicit instance and tape in the seed. The key computation, not
the raw answer, takes singly exponential time. Give a $B$-only sign for the
answer and equate it by a cycle with the derivative for $m_u$. For a shifted
predicate include both endpoints: conjugate the derivative by the translation
of displacement $J_0s_{i,p'}(a,b)$ for the second one. Every proof query
is read at the first endpoint. In these equations the physical letters are
the tested names for the indicated displacements, not gates given the
coefficients of $P$ or $J_0$. Use a fixed dummy key for unused slots. The
truth table of the decision on this doubled constant list of bits, including
its routing choices, has constant length. Each truth bit is a prescribed
singly exponential-time bit of the hidden seed. Test it with a $C$-only
sign by Lemma~\ref{lem:outer} and match it to a $B$-only sign by two separate
edges of a cycle. Finally use the classical $A,B$ tuple comparison on the
truth bits and the slot answers, with the predicate that the indicated
truth-table entry accepts. These are separate tests with identical singleton
prompts wherever a name recurs. No choice of physical query by the verifier
depends on reading a hidden bit.

Sample among all the tests, including the calibrations, at inverse-polynomial
or greater weight per test type and short component. A finite number of
nested polynomial sampling losses is polynomial. For a strategy with
rejection $\epsilon$, first pay for all wrong outer increments and the
replacements of displacements by their decoded values in their actual laws.
In particular the replacement is not an assertion that every raw lookup lies
in $M$. Choose one outer coset $\xi$ with the sum of these errors and all
remaining comparison, predicate and calibration errors at most their total
mean. We can use an upper bound
$\eta=\operatorname{poly}(n)(\epsilon+1/q)$ on that sum. All estimates below
are for sufficiently small $\eta$; in particular the identities defining
$J_0$ hold exactly. Write $f_h$ on this coset, with $h,w$ uniform and
independent. Every tested outer walk now gives
\begin{equation}\label{nest:transport}
 \Pr_{h,s,w}\big[f_{h+s}(w+\tau_s(h))\ne f_h(w)\big]\le\eta.
\end{equation}
The translations $\tau_s(h)$ need not arise from any common choice of
origins. The mixed test and raw predicate tests above have error at most
$\eta$ after the replacements, increasing the fixed polynomial if necessary.
The number of actual reads per predicate is bounded, and for fixed $h$ every
translated $w$ used in these comparisons is uniform.

\subsection{Removing dependence on a sampled direction}

We give the spectral argument used several times below. On the global walk
or a fiber with gap $g$, consider unit vectors $F_h$ in the Hilbert space of
vector-valued functions of uniform $w$. Suppose their mean squared change
under transport by the extra translations is at most $e$. Let an elementary
binary group act unitarily on this space, commuting with all argument
translations. The action must be fixed on the fiber. It may translate the
argument by a homomorphic image of the group element and apply an inverse
permutation to labels. Write $\Pi_\chi$ for its orthogonal character
projections and $r_h(\chi)=\|\Pi_\chi F_h\|$. The vector $r_h$ is a unit
vector. By orthogonality and the reverse triangle inequality its mean squared
change across the walk is at most $e$, because the extra translations preserve
all the projected norms. Poincar\'e gives
\[
 \mathbb E\|r_h-r_{h'}\|^2\le e/g
\]
for independent uniform $h,h'$ on the same fiber, averaged over fibers.
The probability distributions $r_h^2,r_{h'}^2$ have total variation distance
at most $\|r_h-r_{h'}\|$ by Cauchy--Schwarz. The squared discrepancy of
$F_h$ under a group element is four times the mass of characters negative
there. Thus we can replace an element selected by $h$ by one selected by
an independent $h'$ on the same fiber at mean additive cost
$O(\sqrt{e/g})$: first replace the spectral distribution by that for $h'$,
then exchange $h$ and $h'$. Once the element is independent, a sampler of
character gap $b_0$ on a subgroup bounds the discrepancy for a uniform
subgroup element by $1/b_0$ times its own discrepancy. Indeed each
nontrivial restricted character is negative with probability at least
$b_0/2$ instead of $1/2$. Squared discrepancies of signs and of standard
basis vectors representing labels are respectively four and two times
mismatch probabilities. The argument also works on a quotient of $W$.

\paragraph{From two probes to a whole oracle.}
Use this comparison first on the second-probe fiber with
$F_h=D_{m(X',\alpha)}f_h$. Its transport mismatch is at most $2\eta$ by
\eqref{nest:transport}, since the first probe stays fixed. In
\eqref{nest:mixed} free the second probe, then replace it by a uniform
$u\in M$ by its gap. Interchange the derivatives. For each fixed external
$u$, use the global comparison on $D_u f_h$ to free the first probe and
again use the gap. Both comparisons charge the original transport error.
The mixed failure for two independent uniform increments in $M$ is now
$O(\sqrt\eta)$.

On any $M$-coset identify $f_h$ with a sign $f$ on $M$. For uniform
independent base and increments the mean mixed sign is
$\sum_\chi\widehat f(\chi)^4$ by Walsh orthogonality. This is at most
$\max_\chi|\widehat f(\chi)|^2$. The closest signed character has error
$(1-\max_\chi|\widehat f(\chi)|)/2$, at most the mixed failure. Replace
$f_h$ on each coset by such a character, incurring $O(\sqrt\eta)$ mean
error, and let $T_h(v)\in M^*$ be its binary frequency. Distinct frequencies
disagree on half the coset regardless of signs and origins. Consequently
on every tested walk
\[
 \Pr\big[T_{h+s}(v+\overline{\tau_s(h)})\ne T_h(v)\big]
 \le \theta=O(\sqrt\eta),
\]
where the bar denotes passage to $V$. This controls the \emph{entire}
functional at once, including when $M=0$. Each requested bit is now
$T_h(v)(m_u)$ or $T_h(v+Js)(m_u)$: the two evaluations in a derivative
cost at most twice the mean replacement error, even for a key depending on
$h$. Colliding keys still define a single raw oracle at each base point.

\subsection{Fresh coins for a pair of words}

On a tape fiber the offset $Js$ is fixed, since $i,p',a,b$ stay fixed.
The two frequencies
\[
             (T_h(v),\ T_h(v+Js))
\]
are transported by the same extra translation of $v$, with mismatch at
most $2\theta$ in mean. If $\mu_h$ is their joint law for uniform $v$,
this coupling bounds the mean edge total variation. Since
$\|\sqrt\mu-\sqrt\nu\|^2\le2\operatorname{TV}(\mu,\nu)$, Poincar\'e
and Cauchy--Schwarz give mean total variation $O(\sqrt{\theta/g})$ to
the fiber-mean law. Replacing the pair law by this mean in the rejection
event is equivalent to retaining the original pair and sampling a fresh
independent tape. The same argument uses a single frequency for unshifted
and membership tests. Separate marginals would not work: for a fair bit
$c$ the bit $v_1+c v_2$ is uniform both before and after adding $(0,1)$,
but the difference reveals $c$.

The raw data and proofs are now fixed before the proximity coins. Apply the
distance argument of Section~\ref{sec:payload} \emph{before} changing any
queried bits to nearest codewords. It bounds the mean failure of the
predicates on the decoded complete payloads in the original laws by
$O(\eta^{1/4})$. In particular, the shifted condition is equality of the
entire decoded planes. What follows uses the original transport of $T$,
not transport of independently repaired entries.

\subsection{Orientation and projection}

Write $z_h(v)$ for the seed in the decoded main payload. With labels
represented by standard basis vectors, use the global spectral comparison
for the action indexed by $s\in Z$ translating the argument by $Js$ and
subtracting $s$ from the label. This is a representation even if $J$ has a
kernel. The seed is a fixed function of $T$, so its transported mismatch is
at most $\theta$. Free $p',a,b$ for each fixed $i$ in the tested seed
identity. Mixing the four block samplers has gap at least
$(1-(d-1)/q)/4$ on $Z$, since each nontrivial character sees at least one
block. Hence
\[
 \Pr_{h,v,s\in Z}[z_h(v+Js)\ne z_h(v)+s]=O(\eta^{1/4}),
\]
where $s$ is now uniform independent of $h,v$. A nonzero $k'\in\ker J$
would make at most one of $s,s+k'$ successful at each base point. Thus $J$
is injective. For each $h$ and each coset of $JZ$ with representative $v_0$,
replace $z_h(v_0+Ju)+u$ by its mode over $u\in Z$. The cost is bounded by
independent-pair disagreement, exactly the uniform shift error in mean.
This gives an exact coordinate $z_h^*(v+Js)=z_h^*(v)+s$, uniform in each
coset. We use it only to index the payloads for extraction, retaining the
stored seeds when testing validity.

Fix $i$ and use the $(a,b)$ fiber, so $p'$ stays fixed. Put
$S=S_{i,p'}$ and let $U$ be the decoded plane for $i,p'$. Its standard
basis label is transported at cost at most $\theta$ on this fiber. Apply
the spectral comparison for the action of $F^2$ by translation of the
argument by $S(k')$ and the inverse reindexing of the array by $k'$.
This frees $k'=(a,b)$ in the shifted condition. For fixed $h$ let $\delta_h$
be its failure for independent uniform $k',v$; its mean is $O(\eta^{1/4})$.
For \emph{any} increment $l'$ chosen from $h$ and external parameters,
compare the condition for $k'$ at $v$ with that for $k'+l'$ at $v+S(l')$.
They have the same terminal point and cost at most $2\delta_h$ in total.
Thus equivariance at $l'$ holds at this cost, and the zero-entry comparison
at the translated uniform point gives
\[
                  U(v)[l']=A(v+S(l'))
\]
except for this error and the zero-entry error. There is no division by
the probability of a rare increment.

The unshifted predicate covers all $(tc,c)$ simultaneously. Choose fresh
uniform $t,c\in F$, and separately take $t=0$ with $c$ uniform. The preceding
argument implies small mismatch of $A_t(v)$ and $A_t(v+Js_{i,p'}(tc,c))$.
For the copies $B_j$ take $(0,c)$ for every $i$ and $(c,0)$ for $i\ne j$.
Only now, with the $p'$-indexed plane eliminated, apply the global spectral
comparison to the original main label component $A_t$ or $B_j$, keeping
$t,c$ external. This makes $p'$ independent. The block gap calculation of
Section~\ref{sec:payload} gives gap at least $(1-(d-1)/q)/4$ on the image
under $J$ of the kernel of $(x,y)\mapsto x+ty$, and at least
$(1-(d-1)/q)/7$ for the seven summands of the kernel of $(x,y)\mapsto x_j$.
Thus both uniform kernel errors are small. Taking a plurality on each
fiber for fixed $h$ and fixed coset of $JZ$ costs at most independent-pair
disagreement. The resulting point tables depend only on $x+ty$ for each
$t$, with the same rule at zero, and each symbol table depends only on
its $x_j$. All these errors remain $O(\eta^{1/4})$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
Fix one $h$ and one coset of $JZ$ by averaging the sum of local validity,
stored-seed, random-slope, zero-slope and four symbol errors. Index this
coset by $z_h^*=(x,y)$, which is uniform. We now have precisely the tables
of Lemma~\ref{lem:extract}, with $\zeta=O(\eta^{1/4})$. For sufficiently
small fixed inverse-polynomial physical rejection and sufficiently large
minimum field sizes, the lemma implies acceptance by the machine. All
losses before the constant number of spectral comparisons were polynomial
in the short input length, with the field-size error absorbed by the choice
of $k$. The argument applies to every finite strategy, independently of
its copy counts.

Conversely on a yes instance use the true tableau polynomials and line
restrictions, actual translated planes and perfect proofs for every explicit
instance at every data point. Embed $Z$ and the binary mask space on
disjoint sets of inner coordinates. Use the standard inclusion for $J_0$
and the unit-vector extension in Corollary~\ref{cor:address-masks}. If
$\mathcal O(z)$ is the complete raw oracle of data and proof bits, take
\[
 f_h(w)=(-1)^{\langle w_{\rm mask},\mathcal O(w_{\rm data})\rangle}.
\]
This sign is independent of $h$, has the required derivatives and passes
the mixed test. Honest outer translations have zero extra translation.
All lookup witnesses and controls are the honest ones of the preceding
sections. The required coordinate spaces are finite and can be padded to
a common copy count. Tests are alternatives in one simultaneous round;
only the ordered cycle uses coherent communication, on two registers of
logarithmic size of which one travels to $A$ and back. A Hadamard and
basis permutations suffice for the two-index preparations and projections.
Together with Proposition~\ref{nest:upper} and the deletion argument this
proves the theorem.
\end{proof}

\begin{remark}[Two estimates for fresh coins]\label{nest:two-estimates}
Here we compare the joint laws of the two complete words in total
variation. With $g$ the tape gap and $\theta$ the one-site transport
error, the common translation gives mean squared distance of the square
roots at most $4\theta/g$ after resampling. Passing to total variation
costs a square root. Together with $\theta=O(\sqrt\eta)$ from the
two probes, this gives the fourth root above. The construction in
Sections~\ref{tower:refresh}--\ref{tower:closure} instead compares the
rejection event directly by~\eqref{tower:event}, and applies the same
squared estimate to the probes. It pays a constant factor on the old
rejection and keeps the error linear. Both arguments average over the
uniform position with the relative displacement fixed. Neither asserts
conditional independence at a fixed physical position.
\end{remark}

\section{Deleting an intermediate layer}\label{nest:iterate}

The upper bound in Proposition~\ref{nest:upper} counts intact layers, even
when their indices are no longer consecutive. We show first that the same
is true of the lower bound for two intact layers. The extra parties cannot
just be traced out: doing that would destroy the very coherence we need.

\begin{corollary}\label{nest:two}
For any fixed $r>j\ge1$ the class of $\mathcal G_r\otimes\mathcal G_j$
is exactly $\mathsf{N3EXP}$. In particular, from the product of the first
three layers, deleting any one qubit leaves exactly $\mathsf{N3EXP}$, even
when the deleted qubit belongs to the middle layer.
\end{corollary}
\begin{proof}
Use parties $1,2$ as $A,B$ and $j+2,r+2$ as $C,D$. Write $H,w$ for
the outer and inner positions and $s,t$ for their records. The registers
of $C$ are $(H,t)$ and that of $D$ is $s$. The additional laboratories
fall into two sets:
\[
 I=\{3,\ldots,j+1\}\quad\hbox{hold }(H,w),\qquad
 I'=\{j+3,\ldots,r+1\}\quad\hbox{hold }H .
\]
Either set may be empty. Give each extra participant one fixed singleton
prompt for each translation name it implements, common to all uses of
that name. Include its answer in the edge parity. In honest play every
holder of $H$ applies the prescribed outer shift. Every holder of $w$
has $H$ available as a control and can apply the prescribed inner shift
$v(H)$. The record holders supply exactly the same phases as before.
For an individual sign prompt ignore all extra participants.

\paragraph{Ordered cycles (Lemma~\ref{lem:cycle}).}
Let $E_\nu$ be the Hermitian contraction of extra participant $\nu$ on a
given letter, taking $E_\nu=I_{\rm op}$ when ignored. The pairing with
the operator at $A$ is still a compression across a tracial input.
Expand each cat in the computational basis. At every coherent share the
ket and bra impose the same two positions; at each record they impose
the same record on both sides. Thus with the hats of Lemma~\ref{lem:cycle},
\begin{align*}
 R_0[H+d',w+v;H,w]
 &=B[H,w;H+d',w+v]\,\widehat C_{H,d'}(v)\,\widehat D(d')\\
 &\quad{}\cdot\prod_{\nu\in I} E_\nu[H,w;H+d',w+v]
             \prod_{\nu\in I'} E_\nu[H;H+d'] .
\end{align*}
Both products lie outside the record averages. Every factor has modulus
at most one, even if the two registers at a laboratory are measured
jointly. Put $u=1-\|R_0\|_2^2$. The row budget of $B$ still gives
$\max_{d'}|\widehat D(d')|^2\ge1-u$. Parseval loses at most $u$ off
the chosen maximizer. At that difference the mean over $H$ of
$\max_v|\widehat C_{H,d'}(v)|^2$ is at least $1-2u$, so the second
Parseval step loses at most $2u$. The remaining graph is a permutation;
rounding its moduli costs at most $4u$. This gives the same $7u$ squared
error and the same fixed adjoint for inverse occurrences. With $D$
ignored the first difference is zero. The edge projection and the
telescope at $A$ use only this contraction and its rounding.

For individual signs the ignored helpers insert identities. Conditional
on $(H,w)$ the $A,B$ marginal is product: averaging both omitted records
kills the off-diagonal terms. For $A,C$, tracing $B$ kills them, and
conditional on $H$ the variables $w,t$ are independent. Hence the
classical tuple and report comparisons are unchanged. In particular
the conditional cycle still charges the mass of active errors on the
input sector, with the same unconditional singleton comparisons.

\paragraph{Calibration and addresses.}
Lemma~\ref{lem:outer} uses sums of the constant outer increments,
the $C$ comparisons just checked, and conjugation of an inner increment
by an outer letter. If the latter acts by
$(H,w)\mapsto(H+d',w+\tau(H))$, applying it, the inner letter and its
inverse lift in sequence leaves net inner increment $v(H+d')$.
Thus the kernel comparisons and the outer chart use the same walks.
In Theorem~\ref{thm:address} each translated difference is first bound
unconditionally to an inner name. The controlled sums then fix $H$ at
every intermediate step. Their tests and the polynomial fits therefore
have the same incidence laws and losses. The data directions and tableau
of Section~\ref{sec:payload} depend only on those fitted displacements
and the scalar seed.

\paragraph{Extraction (Section~\ref{sec:packing}).}
For a diagonal $B$ sign the conjugation retains the translated argument
$w+\tau(H)$ in~\eqref{nest:transport}. On a checking-tape fiber the
relative displacement is fixed. Both endpoints acquire the same
translation, so the coupling of their two complete oracle words and
the replacement by fresh coins have the original error bounds. The
orientation, plane comparisons and final choice of a coset now give
Lemma~\ref{lem:extract} with the same parameters. This proves the lower
bound; the additional number of one-bit answers is fixed. Apply
Proposition~\ref{nest:upper} for the reverse inclusion and
Section~\ref{nest:deletion} for the deletion assertion. A second proof
below specializes Theorem~\ref{tower:main} to two layers.
\end{proof}

\section{Checking many binary linear equations at once}\label{tower:checker}

In Section~\ref{sec:packing} the letters read at the two positions were
bits. At an intermediate layer a letter can also be a displacement in a
binary vector space $V$. We can add such letters and test a sum for zero,
but we cannot ask for their coordinates. In particular, applying a binary
proof of proximity separately to each coordinate would not give the test
we need. Here we give a classical oracle construction using just these
vector operations and scalar controls. The dimension of $V$ does not
enter the construction.

Let $n$ be the short input length and $N\ge n+2$ a size bound, at most a
fixed-height exponential tower in a polynomial in $n$. Call a length or
time \emph{intermediate} if it is polynomial in $n$ and $\log N$. Fix a
bounded number of blocks of at most $N$ letters each. A block contains
either bits or elements of $V$. We also allow a bounded number of
individual $V$ letters without block encoding. The blocks and individual
letters may come from either of two sites. An instance $\iota$ of intermediate
length specifies a predicate of the following form:
\begin{enumerate}
\item A deterministic algorithm checks the scalar blocks, and from these
blocks and $\iota$ generates a binary matrix $A$, all in time polynomial in
$N$. The number of rows has a prescribed polynomial upper bound; pad by
zero rows.
\item With $x$ the concatenation of the vector blocks and individual
letters, require $Ax=0$ in $V$ in every row.
\end{enumerate}
The algorithms are fixed and uniform. Block formats and bounds are known
from the parameters, independently of the contents. We can use extra
blocks of unknowns, for example for the wires of a linear circuit.
Both a copy equation and $y=cx$ for a computed scalar bit $c$ are of
this form. In particular a designated individual letter can be required
to equal a specified output of the circuit.

\begin{lemma}[A checker with vector letters]\label{tower:checker-lemma}
There are block encodings, fixed decoders and a randomized checker for
these predicates with the following properties.
\begin{enumerate}
\item The checker uses intermediate time, randomness and address length.
It makes $\operatorname{poly}(n)$ nonadaptive queries for bits and $V$
letters, including proof queries. It uses constant-arity scalar predicates
and tests that specified sums of $\operatorname{poly}(n)$ vector letters
vanish. A sum test may be conditional on one scalar bit or its complement.
The lists of potential queries and sums, the routing to the two sites and
the truth tables of the scalar predicates are computable from the
parameters, $\iota$ and the tape, without oracle answers.
\item A block has the same encoding and decoder in every predicate using
it. Individual letters are read literally. Proofs can all be placed at
the first site, with separate keys for different explicit instances.
Every legal assignment has encodings admitting proofs with perfect
acceptance.
\item For arbitrary raw blocks, individual letters and proofs fixed
before the tape, the indicator of failure of the predicate on the decoded
assignment is at most $\operatorname{poly}(n)$ times the rejection
probability. This holds also in mean over any joint law of the instance
and these objects, with a fresh tape. All costs and losses are independent
of $\dim V$.
\end{enumerate}
\end{lemma}

\begin{proof}
We describe the tests on decoded values first, explaining how to charge
each use of a decoder. In the analysis, a sum of failure probabilities of
polynomially many short tests can be paid by sampling the tests at
inverse-polynomial weights. Lists of bounded length and the number of
successive reductions below may depend on the fixed tower height. All
bounds are in the actual sampling laws, including the choices of any
parameters used as proof indices.

For a finite binary field $\mathbb K$ write $V_{\mathbb K}=\mathbb K\otimes_{\mathbb F_2}V$. In a
fixed binary basis of $\mathbb K$ an element of $V_{\mathbb K}$ is a list of
$\log_2|\mathbb K|$ letters of $V$. Elements $v\in V$ embed as $1\otimes v$.
Multiplication by a known field element is a binary matrix on the list.
A nonzero polynomial with values in $V_{\mathbb K}$ obeys the usual root bound,
by applying a $\mathbb K$-linear functional nonzero on one coefficient. Such
functionals are used in the proof only. We use degrees over $\mathbb F_2$
that are powers of two, building the fields by successive quadratic
extensions as in Section~\ref{sec:address}. This gives any required
minimum bit length with at most a factor of two increase, and arithmetic
in polynomial time in that length.

\paragraph{Scalar controls.}
We will need bits computed in polynomial time in $N$ from the decoded
scalar blocks, $\iota$ and an intermediate string of challenges. We explain
how to use such a bit without computing it in intermediate time or using
it to choose a query. Give all scalar blocks a common padded length and a
binary code of relative distance at least $3/8$ and relative weight at
most $1/2$. For example, use the bits as the coefficients of a polynomial
over a binary field of size at least $8N$ and polynomial in $N$. At each
field point list all binary inner products with the value. A nonzero
polynomial is nonzero at a fraction at least $7/8$ of the points, and
there exactly half the inner products are one. This linear code has the
stated parameters, polynomial length and polynomial-time exact membership
and recovery. Use a fixed nearest-codeword decoder, with fixed ties, for
analysis only. Include a dummy scalar block if necessary.

Supply the requested bit at one address indexed by its computation and
challenges. Test the raw scalar blocks together with one more block of
the same length repeating this one address. Require exact codewords,
scalar legality and the correct repeated bit. Use the nonadaptive binary
proof of proximity of Section~\ref{lift:pcp},
\cite[Theorem~2.16]{meir}, with the specified computation and challenges
in the explicit instance. Its own coins are fresh and are not in the
address of the bit or the name of the proof. Include a test for scalar
legality even if no bit is needed. Check formats and implicit lengths in
binary before expansion; the common code length is at least $N$, so the
decision times fit the symmetric polynomial bound of that section.
The query generation time, including the lengths of proof addresses, is
intermediate.

As in Section~\ref{sec:packing}, we can allow an all-ones first block as
an alternative and test membership of that block separately. With $R$
equal blocks in the main test, distance less than $3/(16R)$ from a legal
word places each block within $3/16$ of its witness. This forces the
nearest decodings and the repeated bit. A first block within $3/16$ of
code membership cannot be within $3/16$ of all ones, by the weight bound;
otherwise the separate membership test pays a constant distance. Thus
scalar illegality or a wrong control costs constant rejection in the
corresponding test. Apply this argument to raw queries before decoding. Conditional on
the preceding challenges it applies to each requested bit, so we may
charge their sum and henceforth use the correct bits on legal scalars.
Here and below an instance-dependent proof for a fixed pair of sites may
depend on both sites' contents, but not on the subsequent test coins.

\paragraph{Linear probes of short lists.}
For a list $v=(v_i)_{i<k}$ of intermediate length, use a table
$H:\mathbb F_2^k\to V$ intended to give $\sum_i u_i v_i$ on $u$. Test
$H(a)+H(b')=H(a+b')$ for independent uniform $a,b'$. Let its failure
probability be $e$. For every fixed $u$, the two increments
$H(a+u)+H(a)$ and $H(b'+u)+H(b')$ agree except with probability at most
$2e$, by the tests on $(a+u,b')$ and $(a,b'+u)$. The increments are
independent, so their common distribution has a mode $\Lambda(u)$ of mass at
least $1-2e$. For $e<1/20$, telescope at $a,a+u,a+u+u'$: the three good
increment events intersect, whence $\Lambda(u)+\Lambda(u')=\Lambda(u+u')$. The map $\Lambda$ is
therefore the pairing with a unique decoded list. Use this decoder and
a fixed default above the threshold. In particular, even for a prescribed
probe $u$, we can read the decoded pairing by the sum of the two raw
letters at $a,a+u$ with a fresh uniform pad $a$, at error at most $20e$.
This includes the large-error case.

Whenever a table with random index $j$ is used, include its additivity
test with $j$ drawn in that occurrence's marginal law. The preceding
bound holds conditionally on $j$ and the requested probe, since the pad
is fresh. It costs at most $20\mathbb E_j e_j$ per read, with no
uniformity requirement on the probe or on $j$. We may also read probes
of a known binary-linear image of a list by applying the transpose to
the probe. For an image of several lists, sum their respective probes.
Only maps computable from the explicit parameters and challenges are
used in this way; in particular a hidden scalar is not used to choose a
probe. A literal letter has the one-entry list interpretation with no
additivity test.

\paragraph{Reducing the width of a short system.}
Consider a binary-linear system of intermediate width $k$ and intermediate
row count on a bounded number of such decoded lists, with matrix entries
computable by the long scalar algorithm. Write its unknowns as
$v_0,\ldots,v_{k-1}$. If $k$ and the row count are polynomial in $n$,
use the unit probes, and obtain each needed coefficient bit by the scalar
test. For a term $cv_i$ supply a letter $w$ and test $w+v_i=0$ on $c=1$
and $w=0$ on $c=0$. Test the sum of the $w$'s in each row unconditionally.
The same $w$ is used throughout, with its address specifying the system,
row and column. The pad for reading $v_i$ is not part of this address.
Thus a wrong row forces a violation after the charged replacements.
Products and sums here require only polynomially many short tests.

Otherwise fold the rows with a uniform binary vector $\lambda$, giving
the equation $\sum_{i<k} c_i v_i=0$. If any row fails, the folded equation
fails with probability at least $1/2$: pair vectors $\lambda$ differing at
a failed row. For this $\lambda$ give two additional lists of $k$ vector
coefficients each by the preceding tables. Call their polynomials $H_0,H_1$,
of degree at most $k-1$. The lists are indexed by the system and
$\lambda$ alone. Choose a field $\mathbb K$ with
$|\mathbb K|>16(k+1)$ and $e_{\mathbb K}=\log_2|\mathbb K|=O(\log(k+2))$. At a fresh uniform
$t\in \mathbb K$ require
\begin{equation}\label{tower:short-product}
 \left(\sum_{i<k} t^i v_i\right)
 \left(\sum_{i<k} c_i t^{k-i}\right)
       = H_0(t)+t^{k+1}H_1(t).
\end{equation}
The coefficient of $T^k$ on the left before evaluation is the folded
sum, and on the right it is zero. If the sum is nonzero, every choice
of the lists fails at a fraction at least $1-2k/|\mathbb K|$ of the $t$'s. If it
is zero, the portions strictly below and above degree $k$ give perfect
lists, with zero padding.

Equation~\eqref{tower:short-product} is itself a binary-linear system with
$e_{\mathbb K}$ rows on $3e_{\mathbb K}$ letters: the three vector evaluations of the input
polynomial, $H_0$ and $H_1$. These evaluations are known binary-linear
images depending on $t$ but not on the $c_i$. The factor involving the
$c_i$ goes into the new matrix, not into a query index. Its multiplication
matrix is computable by the long scalar algorithm from the preceding
system and the challenges. Recursively test this smaller system. At each
reduction use new list keys containing the preceding history and the new
fold, but not the ensuing evaluation point. A probe of a current unknown
can be pulled back through all the known linear maps to the original
lists and the additional lists along this branch. All transpose
computations take intermediate time. The long scalar algorithms still
take polynomial time in $N$, since they need only generate matrices,
combine rows and perform field arithmetic for a fixed number of steps.

Indeed, the first reduction puts both dimensions at $O(\log(k+2))$;
starting with intermediate bounds, a fixed number of reductions suffices
to make both polynomial in $n$. One may pad the systems to prescribed
widths and row counts, and choose this number from the fixed tower bound.
Each step passes a failure to its child with probability at least
$(1-2k/|\mathbb K|)/2$, conditional on the earlier history, for arbitrary decoded
auxiliary lists. The final polynomially many reads use the additivity
charges just proved, including those for each additional list in the law
of the fold that names it. This proves the asserted loss for short
systems. In particular the argument never tests a random row of a system
with more than polynomially many rows at cost proportional to their
number.

\paragraph{Encoding a long list.}
We next represent each long vector block by coefficients of a univariate
polynomial, using only short lists at individual addresses. We need an
exact upper bound on the degree, since a single omitted coefficient will
certify the entire system. Let
\[
 l=\lceil\log_2(N+1)\rceil,\qquad B=2^l,\qquad d=2l,\qquad
 m_{\rm ax}=2l+1,\qquad M=dB+1 .
\]
For the rest of the proof choose one field $\mathbb K$, common to all blocks,
with size $q$ larger than a sufficiently large absolute constant times
$(M+J+2)^2$, where $J$ bounds the number of rows of the long system.
We can take $\log_2 q=O(\log N)$ and meet the scalar line-test bound for
all degrees up to $d$. Use the vector of positive integer weights
\[
 r=\big((2^i)_{0\le i<l},\ (B-2^i)_{0\le i<l},\ B\big),
 \qquad y(t)=(t^{r_j})_{1\le j\le m_{\rm ax}}.
\]
The weights $r\cdot I$ for nonnegative multi-indices $I$ of total size
at most $d$ cover exactly $0,\ldots,M-1$. To see this, write the desired
weight as $jB+c$, $0\le c<B$. For $j\le d-l$ use $j$ copies of $B$ and
the binary expansion of $c$. Otherwise $c=0$ is immediate, and for
$c>0$ start with $j+1\le d$ copies of $B$. Replace a copy by $B-2^i$ for
each bit in the expansion of $B-c$; there are at most $l\le j+1$ such
bits. The upper bound follows since no weight exceeds $B$.

Consequently the restrictions
\[
                     P(T)=\mathcal R(y(T)),\qquad \deg\mathcal R\le d
\]
of $m_{\rm ax}$-variate $V_{\mathbb K}$-valued polynomials are precisely all univariate
polynomials of degree at most $M-1$. For existence, choose one monomial
of the prescribed weight for each coefficient. Store the values of $\mathcal R$
at points of $\mathbb K^{m_{\rm ax}}$, each by the short-list table for its binary expansion.
The raw point address consists of the block name and the point. For an honest block put the vector entries, embedded in $V_{\mathbb K}$,
in the initial coefficients of $P$ and zero elsewhere. To decode, first
decode the point lists, then take a nearest polynomial of total degree
at most $d$ in whole-value distance, using fixed ties. Restrict it as
above. Apply a fixed binary functional $\pi:\mathbb K\to\mathbb F_2$ with
$\pi(1)=1$ to the field factor of each designated coefficient. This is
the decoded block. The decoder does not have to be efficient.

\paragraph{Testing the polynomial and reading a specified value.}
For uniform independent $x',u_0\in \mathbb K^{m_{\rm ax}}$ give the coefficient list of a
line polynomial of degree at most $d$, indexed by $x',u_0$ and the table
name. At a fresh uniform $u\in \mathbb K$ compare its value at $u$ with the
point table at $x'+u u_0$. This is a short binary-linear system. Here and
in the next tests a tuple of intermediate length can be tested as one
vector value by putting all its binary coefficients in one short list.
The line lists and point lists use the additivity checks above, with the
latter sampled at the actual uniform endpoint.

For clarity, let $\delta$ be disagreement on the decoded lists.
Conditional on $u_0\ne0$ the line is uniform, and disagreement is at most
$\delta'=\delta/(1-q^{-m_{\rm ax}})$. For each line one can use a best
parameterization's supplied answer, rewritten in a common parameter,
without increasing the mean error. For $\delta'<1/100$, the scalar
line theorem~\cite[Theorem~1.2]{hkss} gives, for every $\mathbb K$-linear
functional on the output, a degree-$d$ fit within $4\delta'$ of the
projected point table. As in Lemma~\ref{lem:anchor},
$12\delta'<1-d/q$ forces linearity of the fits in the functional, by
comparing their sums and scalar multiples. They give one vector
polynomial. Averaging a uniform functional detects a vector difference
with probability $1-1/q$, so the nearest polynomial has whole-value
error at most $4\delta'/(1-1/q)$. For larger $\delta'$ charge one at
constant loss. This proof works also for degree $d-1$ and for tables
indexed by external parameters, by conditioning and averaging.

The points $y(t)$ need not be anywhere near uniform in $\mathbb K^{m_{\rm ax}}$. To read
$P(t)$, supply a short list for the claimed value $C$ and, for this
request, one table for a tuple of $m_{\rm ax}$ polynomials $R_i$ of degree at
most $d-1$. Use the preceding degree test on the tuple. At a fresh
uniform $x'\in \mathbb K^{m_{\rm ax}}$ check the short system
\begin{equation}\label{tower:curve-identity}
 \mathcal R(x')-C=\sum_{i=1}^{m_{\rm ax}} (x'_i-y_i(t))R_i(x').
\end{equation}
Here $\mathcal R$ and the tuple stand for their point tables. The claim and tuple
name include the request but not $x'$; the tuple's point address includes
$x'$. In particular the same claim is used when testing an equation
involving the requested value. Apply the short-system bound and replace
both point tables by their fits at the uniform $x'$. The tuple estimate
is conditional on this request, and the intrinsic block estimate uses
its original uniform point law. If the decoded claim differs from $P(t)$,
the resulting identity is false, by substitution at $y(t)$, hence fails
on at least $1-d/q$ of the $x'$'s. Conversely telescope the difference
$\mathcal R(x')-\mathcal R(y(t))$ by changing one variable at a time; dividing each term by
$x'_i-y_i(t)$ gives the required honest tuple. This proves the claimed
error bound for a request in its sampled law, even for a fixed argument.
We have not substituted a fit for a raw table at a rare point.

\paragraph{One missing coefficient.}
Index the vector blocks by $p$. View an individual letter $v$ as an
additional block with $P_p(T)=1\otimes v$ constant, read directly as a
known binary-linear image of $v$. Number rows by $0\le j<J$ and use
columns $0\le i<M$ in each block, padding the unused columns of $A$ by
zeros. For independent uniform $s,t\in \mathbb K$ put
\[
 c_{p,i}(s)=\sum_{j=0}^{J-1}s^j A_{j,p,i},\qquad
 C_p(s,T)=\sum_{i=0}^{M-1} c_{p,i}(s) T^{M-i}.
\]
For this instance and $s$ supply two more polynomial blocks $L_s,H_s$ of
degree at most $M-1$, encoded by the same restriction construction. Their
point tables do not have $t$ in their names. Use their entire fitted
polynomials over $V_{\mathbb K}$, without the final binary projection. At $t$ test
\begin{equation}\label{tower:long-product}
          \sum_p P_p(t) C_p(s,t)=L_s(t)+t^{M+1}H_s(t).
\end{equation}
Bind each evaluation by~\eqref{tower:curve-identity}, except the literal
letters. The remaining equation has intermediate binary width; the
multiplication matrices for $C_p(s,t)$ can be computed from the scalar
blocks, $\iota,s,t$ in polynomial time in $N$. Thus the short-system test
applies, without addressing an oracle by a value depending on the hidden
scalar blocks.

The coefficient of $T^M$ on the right before evaluation is zero. On the
left it is the polynomial in $s$ whose coefficient at $s^j$ is row $j$
applied to the unprojected block coefficients. If the binary predicate
fails on the decoded letters, some such row is nonzero over $V_{\mathbb K}$,
since applying $\pi$ would otherwise give zero in $V$. The polynomial in
$s$ is therefore nonzero except on at most a fraction $J/q$ of $s$.
For every remaining $s$, whatever the two fitted auxiliary polynomials,
\eqref{tower:long-product} fails on at least $1-2M/q$ of $t$. Both gaps
are bounded below by constants. For a legal assignment, embed the honest
coefficients using $1\otimes v$. Then the coefficient at $T^M$ vanishes
for every $s$, and the two portions of the product supply $L_s,H_s$.
The degree on the left is at most $2M-1$, so both portions fit. In
particular a literal output is bound to the same decoded vectors as the
other equations.

\paragraph{Accounting and routing.}
All the tests above can be generated without oracle answers. One may draw
the challenges for the outer equation and generate the checks of its
claims, tables and short systems with additional independent tapes.
Every auxiliary table is named at the point in this description where
it is supplied: for instance a short product list can depend on its
fold, a quotient tuple on its requested argument, and $L_s,H_s$ on $s$.
None is named by the subsequent challenge testing it. Intrinsic block
addresses never contain this proof history. Each use of an additivity
bound has a companion additivity test on that same table index before
averaging, and each uniform point replacement is paid in the conditional
law of the table's index. Soundness thus follows by summing the charged
errors from the inner checks outwards, dividing only by the constant
probabilities above and paying polynomially many short incidences. This
argument is for fixed raw words and proofs. Averaging it permits any
initial distribution of the two sites and the explicit instance.

There are only a fixed number of nested reductions and polynomially many
short slots. A key contains intermediate-length indices, field tuples,
linear probes or proof positions and a fixed number of history strings.
The time to generate all of them is intermediate. The number of possible
keys need not be polynomial in $N$. We use no enumeration of the keys
and no claim of proximity for the entire auxiliary proof.

In particular, if the instance and tape themselves have to be hidden,
query both possible sites for a routed letter and use fixed dummy keys
for unused slots. The routing bits and the truth table of each
constant-arity scalar test are intermediate-time functions of the
instance and tape. For a vector sum one can use a fixed list of slots:
select between two potential operands by requiring an auxiliary letter
to equal the first on one value of a routing bit and the second on the
other. To omit an operand use zero as the second choice. Such auxiliary
letters, if used, have their own first-site keys for the operation and
its arguments. These equalities are short conditional sum tests and can
all be imposed before using the selected letters. Equivalently one can
use a separate gated copy for each potential operand and add the copies.
The scalar tests use their constant-size truth tables, never the truth
table of a long sum. This describes the promised fixed potential tests
and completes the proof.
\end{proof}

\begin{lemma}[One literal per output check]\label{tower:literal}
Let a system of Lemma~\ref{tower:checker-lemma} specify a vector block
of outputs $(y_\sigma)_\sigma$. An instance of intermediate length
selects one column $\sigma$. To compare it to a supplied vector letter
$u_\sigma$, one additional literal suffices. For an arbitrary joint law
of the instance, words, literals and proofs fixed before the checking
coins, the probability that the decoded system fails or
$y_\sigma\ne u_\sigma$ is at most $p_b(n)$ times the new rejection.
Here and below $p_b$ denotes a polynomial depending on the fixed depth
and templates. It is independent of the number of columns, subject to
the prescribed size bound, of every copy count and of $\dim V$.
\end{lemma}
\begin{proof}
Keep the original vector blocks and append one column for the literal.
Pad every old row by a zero and append the row with ones in the selected
column and the new column. Over the binary field this row tests equality
of the two whole letters. Computing the row from the instance fits the
same matrix-generation bound. Apply Lemma~\ref{tower:checker-lemma} to
this augmented system with the original block decoders and the identity
decoder on the literal. A single failure of the selected equality makes
the system false. Average its soundness inequality over the given law.
Honest assignments extend by the selected letter and the new proof.

Use the same intrinsic keys for the encoded blocks in every comparison.
The literal has the fixed key of its output instance. Only the auxiliary
proofs are indexed by the full predicate instance, including the shift
descriptor in a two-site comparison. Hidden routing is implemented by
testing the potential slots at both sites, as in the preceding proof.
The literal is bound to its displayed name by an unconditional word.
For several uses, sum the errors over short occurrences in their own
sampling laws. The lemma controls the sampled output; to enforce a
simultaneous condition on a long list we put all its rows into the
original system.
\end{proof}

\section{Nested sign records at arbitrary depth}\label{tower:physical}

\paragraph{Notation for the induction.}
We use $b$ for the number of layers, $i$ for the current layer and
$m_i$ for its physical copy count. Thus the two counts $a,m$ of
Section~\ref{sec:nested} become $m_1,m_2$. Record holders are $C_i$
(the earlier $D,C$ in that order for two layers). The indexed
parameters $L_i,D_i,K_i$ are the monomial length, number of data
coordinates and field bit length, respectively; $|F_i|=2^{K_i}$
plays the role of $Q$ in Section~\ref{sec:payload}. The letter space
$U=W_{i+1}$ carries the next displacement and $T_p(v)$ denotes the
linear part of a repaired oracle. The machine clock is external to
these parameters.

We prove the matching lower bound for Proposition~\ref{nest:upper}.
The new difficulty already occurs at the third layer. The middle positions
must carry not only classical answers but the instructions for translating
the innermost position. These instructions have one bit per copy, and a dishonest strategy may use arbitrarily many copies.
We will test linear equations on all these bits at once. We also have to
justify using fresh randomness repeatedly: a change of a single early
coordinate may shift every subsequent coordinate.

\begin{theorem}[Nested sign records]\label{tower:main}
For every fixed $b\ge1$ and $r_1>\dots>r_b\ge1$,
\[
 \mathcal C\left(\bigotimes_{i=1}^b\mathcal G_{r_i}\right)
 =\bigcup_{p\ \mathrm{polynomial}}\mathrm{NTIME}\bigl(\exp_{b+1}(p(n))\bigr).
\]
One simultaneous round with polynomial classical traffic, $O(\log(n+2))$
qubits each way on one link, perfect completeness and inverse-polynomial
rejection on no inputs suffices. After tracing out any set of displayed
qubits the same formula holds with $b$ replaced by the number of intact
layers, including zero, keeping the original laboratories.
\end{theorem}

The proof builds a sequence of hidden seeds. At level $i$ we will have
an oriented seed, meaning a string whose response to each prescribed
translation is addition of the corresponding known increment. We will
also have access to binary strings and, unless this is the last level,
strings of translation instructions for level $i+1$. From these strings
we certify evaluations of a polynomial specifying the moves and reading
directions for level $i+1$. All levels are present in the same game.
We analyze the levels in order after the single exchange.

\subsection{Reading one coordinate of a triangular permutation}

Write $A,B$ for parties 1 and 2 and $C_i$ for party $r_i+2$. With $m_i$
copies of layer $i$, let $W_i=\mathbb F_2^{m_i}$, write $w_i$ for the common
computational position and $t_i$ for the independent record. Put
$p_i=(w_1,\ldots,w_i)$, with $p_0$ empty. The registers of $C_i$ are
$p_{i-1},t_i$; the extra coherent participants have just a prefix of the
positions. The verifier receives none of these computational basis labels.

The ordered-cycle test of Lemma~\ref{lem:cycle} works for this list.
Indeed, writing $w=p_b$, its effective contraction has entries
\begin{align*}
 R_0[w+d,w]&=B[w,w+d]\,E(w,d)\prod_{i=1}^b c_i(p_{i-1},d_{<i};d_i),\\
 c_i(p,d_{<i};u)&=\mathbb E_{t_i}(-1)^{t_i\cdot u}
 C_i[p,t_i;p+d_{<i},t_i],
\end{align*}
where $E(w,d)$ is a product of extra matrix entries of modulus at most one.
For fixed first two arguments the squares of the moduli of $c_i$ sum to
at most one over $u$. Put $e=1-\|R_0\|_2^2$. Choose $d_i(p_{i-1})$
successively to maximize $|c_i|^2$ along the already chosen prefix, with
fixed ties. If mass $a$ in squared norm has been excluded, the remaining
mass is $1-e-a$, at most the mean next maximum by the row budget of $B$.
By Parseval the further mass lost off that maximum is at most $e+a$.
Starting at zero, the total lost is $O_b(e)$. The remaining positions
form a permutation because each increment depends only on earlier
coordinates. Rounding the entries to phases costs at most $e$ plus the
lost mass on that permutation. The proof of Lemma~\ref{lem:cycle} uses
only this bound, the contraction property and the stated marginal
comparisons. Thus its losses change by at most a factor depending on $b$.

A level-$i$ name uses $B$, the $C_j$ for $j\ge i$ and the extra holders
of $w_i$. Omission of earlier flags forces all earlier differences to zero.
In the rounding choose zero there even for a zero section. The name displays
an increment in $W_i$ depending on $p_{i-1}$. Later increments can be
arbitrary functions of the preceding positions. An individual sign on $p_i$
uses only $C_{i+1}$ if $i<b$, and only $B$ at $i=b$. The mean is diagonal
and rounds to a plurality. The marginal with $A$ is product conditional on
$p_i$: for $C_{i+1}$ the omitted $B$ kills the coherences and the flag is
independent; for $B$ the omitted flags kill the coherences. These are exactly
the hypotheses for the classical tuple comparison and the report comparison.
To equate signs of different prefix lengths use separate edges of a cycle.

In particular a function of $p_i$ with values in $U=W_{i+1}$ can be named
by a level-$(i+1)$ translation. We can test sums of such functions at
translated arguments. Conjugating by an earlier lift evaluates at the
transformed prefix: the lift's own $U$ increment cancels because the
conjugated name fixes that prefix. Terms further in can be ignored when
reading the displayed equation. For a sign the same calculation gives
the translated diagonal sign. No two lifts are presumed to commute.

\paragraph{Isolating a read before conditioning.}
For each composite read, first require by an \emph{unconditional} word that
it agree with a new isolated name: an individual prefix sign for a bit,
a level-$(i+1)$ translation for a $U$ entry. Agreement of the latter as
operators implies agreement of the displayed increments except on the
charged error. A conditional sum now uses only the isolated translation
names, including isolated intermediate results, and compares the report
to an isolated prefix sign. Thus each letter commutes with the active
prefix projection, even though intermediate translations used to read a
bit need not. Include the unconditional singleton tests in all occurrence
laws. Lemma~\ref{lem:cycle} bounds the mass of incorrect active equations
without division by the activation probability. Both values of a bit can
be tested by separate branches. This implements binary linear operations
switched by a scalar bit. It does not give multiplication of two $U$ entries.

In honest play every participant holding $w_i$ can translate it by the
prescribed increment, as it holds every earlier position. The holder of
$t_i$ supplies the corresponding parity sign using the same controls.
Every other register is unchanged. These are reflections, and all unwanted
later increments vanish. Diagonal signs, isolated letters and the controlled
products at $A$ therefore implement the tested identities exactly. Extra
laboratories never have to send information to another helper.

\section{Resampling a prefix of positions}\label{tower:refresh}

A move of the first position can translate the second, and can translate
the third by an amount depending on the second. Thus even the two ends of
an edge in the second position need not experience the same translation
of the third. We will not compare the origins of the third position at
those two ends. We first take an invariant of translation in the third
position, obtaining an observable of the first two. We then apply the same
argument one level further out. We give the estimates for the whole prefix,
since a separate small error for each possible answer or direction would
not suffice.

\subsection{Coordinates and the induction hypotheses}

At level $i$ write $p=p_{i-1}$ for the preceding positions, $W=W_i$ and
$w=w_i$, so $p_i=(p,w)$. All physical positions are independent uniform
binary vectors. We use the permutations of positions of the rounded names.
An earlier walk means a sampled move at a level less than $i$. On this
prefix it acts by
\begin{equation}\label{tower:triangle}
 (p,w)\longmapsto (\widetilde p,w+\tau(p)),
\end{equation}
where both maps may depend on the sampled name. In particular, $\tau(p)$
is independent of $w$ for fixed $p$ and name. A move at level $i$ fixes
$p$ and translates $w$. Neither description restricts the translations
further in. The walks use the actual permutations; we charge an error
whenever we use a prescribed increment in place of the actual one.

Here are the coordinates to be obtained at a level. The data space $Z_i$
is a prescribed direct sum of binary blocks, often written as arrays over
$F_i$. We use a subspace $M\le W$, a binary linear map $J_0:Z_i\to W$,
and the induced map $J:Z_i\to W/M$. Write $v=w+M$. At a completed level
$J$ is injective and the seed $z_i$ satisfies
\begin{equation}\label{tower:chart}
 z_i(p,v+Js)=z_i(p,v)+s\qquad(s\in Z_i).
\end{equation}
Define the context
\[
 \kappa_i=(p,c),\qquad c=v+JZ_i\in (W/M)/JZ_i.
\]
Conditional on $\kappa_i$, the seed is uniform and determines $v$;
conditional also on the seed, $w$ is uniform on its $M$-coset. We call
this last freedom the mask coordinate. Origins in different contexts
may be chosen independently. At the first level take
$M=0$ and the coordinates of Lemma~\ref{lem:outer}, with $\kappa_1$ the
outer coset. The initial context $\kappa_0$ is trivial.

For $i\ge2$ put $h=z_{i-1}$. The following are the inputs to the step
from $i-1$ to $i$. We defer the sizes, the construction of the data
samplers and the production of the same inputs for the next step. In
particular, a computation on $h$ below is a prescribed uniform algorithm
within the preceding level's time and block bounds, not an extra
computation granted to the physical verifier.
\begin{enumerate}
\item The preceding levels have their coordinates. Under the required
walks earlier than its own level, each seed is unchanged except for a
charged mean disagreement. The maps $J_0$ and the polynomial $P$ below
are functions of $\kappa_{i-1}$, not of the seed or mask coordinate
within that context. On each required earlier walk the maps at the two
ends are identical except for a charged probability. For $P$ this means
identity of the whole polynomial. An accurately implemented move at
level $i-1$ within the data and mask spaces preserves $\kappa_{i-1}$
itself. For still earlier moves, transport of the maps is a separate
hypothesis.
\item Let $E=F_{i-1}$ and $q=|E|$. In a binary basis of $W$, $P$ is a
polynomial on $E^r$ with one $E$-valued component per binary coordinate
of $W$, of total degree at most $d$, with $1-d/q$ bounded below by a
positive constant. For the required list of arguments $y_*$ and binary
linear functionals $\ell:E\to\mathbb F_2$, both computable from designated
blocks of $h$ and short public parameters, translations by
$\ell(P(y_*))$ are certified, applying $\ell$ coordinatewise. Define $M$ to
be the span of all the binary components of all values of $P$.
In particular, for two independent blocks $x=(X,\alpha)$ and
$y=(Y,\beta)$ uniform in $E^r\times E$ we have the two probes
\[
 m_x=\operatorname{Tr}_{E/\mathbb F_2}(\alpha P(X)),\qquad
 m_y=\operatorname{Tr}_{E/\mathbb F_2}(\beta P(Y)).
\]
The same $P$ is used at the probes and at every read. Prescribed bits
computable at the preceding level from such blocks and public parameters
can also be certified as prefix signs. All these assertions concern the
actual laws of use. The first
step uses Theorem~\ref{thm:address} and Lemma~\ref{lem:outer}.
\item We have certified translations by $J_0s$ for the specified data
samplers. Their selectors use designated blocks of $h$. For independent
uniform selector blocks they have character gap on the required data
subgroups, including the individual blocks of $Z_i$. A law on a binary
group has gap $b_0$ if each nontrivial character has expectation at most
$1-b_0$. A mixture on summands with gaps at least $b_0$ has gap at least
$b_0$ times the smallest summand weight on their sum. We do not assume
injectivity of $J$ at the beginning of the step.
\end{enumerate}
The mask probes have gap at least $1-d/q$ on $M$: extend a nontrivial
character of $M$ to a binary row on $W$. The row applied to $P$ is a
nonzero polynomial over $E$. Averaging the trace multiplier kills the
character unless the polynomial vanishes, an event of probability at
most $d/q$. This is the argument of Corollary~\ref{cor:address-masks}.

We use $\Delta$ for an upper bound on the sum of the charged errors at the
step in question. These include the earlier calibration, transport and
incorrect-increment probabilities, and the costs of the relevant physical
comparisons after paying their sampling weights. We give bounds in terms
of the input errors, so that derived errors can be charged at subsequent
steps. All estimates average over the original positions, walks and
specified public parameters. An endpoint of an actual walk is uniform by
the permutation property. At fixed $p$ an arbitrary translation of $w$ also
preserves uniformity. These two facts will pay for substitutions. Constants
in $O(\Delta)$ below allow fixed depth, fixed lists and gaps bounded below
by constants; we indicate where inverse gaps, polynomially many tests
or the checker loss enter. No constant depends on a physical dimension or
a label alphabet.

\subsection{A conditional comparison for Hilbert space observables}

To resample a set of seed blocks at a completed level, take two independent
points in the same context with the complementary seed blocks fixed.
This resamples the mask coordinate as well. Average over the common
context and fixed blocks in their original law. We use walks on the
selected data blocks and on the mask, together with the earlier walks
needed to resample their selectors. For instance, to move just a proof
tape we use a whole block allocated to that tape, ignoring unused bits.
If a parameter must remain fixed, give it separate blocks. Use samplers
whose random selectors are in free blocks one level earlier, separate
from the parameters held there. Repeat this choice back to the independent
short samplers of Lemma~\ref{lem:outer}. On the walks still further out,
the intervening seeds, hence their fixed parameters, are preserved up to
their transport errors. All auxiliary selector blocks are themselves
ordinary blocks of their level, included in its global walk. In particular
we do not first fix the random bits used to implement a walk.

\begin{lemma}[Prefix resampling]\label{tower:resampling}
Let $A(p_i)$ take values of norm at most one in a Hilbert space. For the
resampling $p_i,p_i'$ just described,
\[
 \mathbb E\|A(p_i)-A(p_i')\|^2
 \le C_i\left(\Delta+
   \sum_{e}\mathbb E\|A(p_i)-A(e p_i)\|^2\right).
\]
The sum is over the indicated walk families, with $e$ sampled in each
family. Here $\Delta$ need only include the coordinate, map and increment
errors used for these families. The constants are obtained by a fixed
number of sums, constant factors and divisions by the sampler gaps per
level. The same assertion holds for resampling along a data subgroup
with the stated sampler, keeping the coset of that subgroup fixed.
\end{lemma}

\begin{proof}
At the first level apply the character gap on the indicated fiber, paying
at most four times the incorrect-increment probability in squared error.
Indeed a character nontrivial on the subgroup changes sign under a
uniform subgroup increment with probability $1/2$, and under the sampler
with probability at least half its gap. Expand the observable in the
orthogonal character spaces.

For the induction step we give a comparison that we will also use for
other actions. Write $p,p'$ for the independent resampling at level $i-1$
which frees a selector in $h$. In particular $\kappa_{i-1}$ is fixed.
Suppose $B_p$ is a vector of norm at most one in the space of
Hilbert-space-valued functions of uniform $w$. Suppose an elementary
binary group acts unitarily on this space, with projections $\Pi_{p,\chi}$
onto its character spaces. The action may depend on the maps and on
parameters fixed in the resampling. We require that the translations
in~\eqref{tower:triangle} intertwine the actions on the older comparisons,
except on edges of charged probability. For example one may translate the
argument by $J_0s$ and simultaneously apply an inverse permutation to the
label of a basis vector. The same example works for functions of $v$,
viewed as functions of $w$. All labels can be embedded in one common
alphabet.

Put $r_p(\chi)=\|\Pi_{p,\chi}B_p\|$. On a good edge the squared change of
$r_p$ is at most the mean squared change of $B_p(w)$ compared with
$B_{\widetilde p}(w+\tau(p))$, by the reverse triangle inequality in each
orthogonal summand. Bad edges cost at most four times their probability.
By the induction hypothesis on the ordinary observable $r_p$, let $\mathcal E$ be
the resulting bound on $\mathbb E\|r_p-r_{p'}\|^2$. For any set $I(p)$ of
characters selected using the original position,
\begin{equation}\label{tower:event}
 \mathbb E\|1_{I(p')}r_p\|^2
 =\mathbb E\|1_{I(p)}r_{p'}\|^2
 \le 2\mathbb E\|1_{I(p)}r_p\|^2+2\mathcal E .
\end{equation}
The equality exchanges the two points in the fiber. For a selected group
element take the characters negative on that element. The squared action
discrepancy is four times the selected mass. Thus the discrepancy for the
fresh selector is at most twice the original discrepancy plus $8\mathcal E$.
With a fresh selector, comparison to a uniform group increment costs the
reciprocal of the gap as at the first level. This argument works also
averaged over independent external parameters.

Apply this calculation with $B_p(w)=A(p,w)$ and the translation action of
$W$. In this case the projections are ordinary Walsh projections and all
translations preserve their norms. Use~\eqref{tower:event} for each
current sampler, taking the selected element to be its prescribed shift.
The squared discrepancy before resampling is bounded by the actual walk
charge plus four times its wrong-shift probability. The mask and data maps
are fixed within the resampling pair, so the new selectors give precisely
the prescribed independent laws for these maps. For a desired subgroup
$Z_\circ\le Z_i$ the fresh mask and data comparisons control a uniform shift on
$M+J_0Z_\circ$: a character nontrivial there is nontrivial on at least one
of the generating subgroups. Equivalently one may sum their individual
bounds divided by the corresponding gaps. By~\eqref{tower:chart} this
uniform shift gives exactly the desired resampling at fixed $p$ and
spectator coset. This proves the induction.
\end{proof}

The use of~\eqref{tower:event} at level $i$ needs only
Lemma~\ref{tower:resampling} at level $i-1$, not yet a seed at level $i$.
This is important in constructing that seed. For example, in three levels
a discrepancy under a translation of the third position can first be
expressed using spectral norms in that position. These norms are an
observable of the first two positions. The proof of the lemma then takes
spectral norms in the second position. The first move's translation of
the third position may depend arbitrarily on the second: it has already
disappeared before the second spectral decomposition.

\subsection{One scalar and one vector oracle}

At a nonfinal level take $U=W_{i+1}$; at the last level omit the vector
part, or take $U=0$. Use one prefix sign, written additively, and one
level-$(i+1)$ name with displayed displacement in $U$. Together these
define a function
\[
 G_p(w)\in\mathbb F_2\oplus U.
\]
The names do not specify a query, predicate, or key. Compare each with
its conjugate under all earlier walks needed below, including those for
the global comparison, the second probe, the proof tapes and the data
selectors with their prescribed fixed parameters. Let
$D_u G_p(w)=G_p(w+u)+G_p(w)$. Impose
\begin{equation}\label{tower:mixed}
 D_{m_x}D_{m_y}G_p(w)=0.
\end{equation}
These are tests on displayed vectors and on signs separately. For a
vector derivative conjugate the next-level name by the translation at
level $i$ and multiply by the adjoint of the original name. The extra
translation of $U$ cancels in the displayed displacement because the
next-level name fixes $p,w$. Repeat for the second derivative. For a
sign the same word compares diagonal values. No commutation of the
rounded lifts is assumed. In particular earlier comparisons are with
$G_{\widetilde p}(w+\tau(p))$, not with $G_{\widetilde p}(w)$.

\begin{lemma}[Packing]\label{tower:pack}
With mean error $O(\Delta)$, $G_p$ can be replaced on each $M$-coset by
an affine map on that coset. Let
$T_p(v):M\to\mathbb F_2\oplus U$ be its linear part. On each of the
tested earlier walks, except for $O(\Delta)$ mean disagreement, the two
linear parts are identical at the transported positions. The estimate
is for the entire linear map.
\end{lemma}
\begin{proof}
Represent a value by its standard basis vector. First use
\eqref{tower:event} on the second-probe fiber for the function
$D_{m_x}G_p$. The first probe is fixed on this fiber and is unchanged
on its comparisons except for the map and parameter errors. The
transport mismatch of this derivative is at most twice that of $G$
plus those errors, by uniformity of each translated argument. Squared
error of the indicator vectors is twice mismatch. Thus we may free the
second probe in~\eqref{tower:mixed}, then use its gap to replace it by
uniform $u\in M$. Interchange the two differences. Use the global
comparison for $D_uG_p$ with this external $u$, and then the first
probe's gap. When $M$ varies with the context, generate $u$ using common
independent fair bits in a deterministically chosen basis of $M$; this
gives identical $u$ on matched edges. Both applications charge the
original comparisons of $G$. We obtain $O(\Delta)$ failure for two
independent uniform increments of $M$.

On a single coset let $\delta$ be this last failure. Identify its domain
with $M$ by any origin. For each $u$ let $\Lambda(u)$ be a mode of $D_uG$ over
the base point. The mean error to these modes is at most $\delta$, since
two independent base points disagree with at least the error to a mode.
Telescoping three differences shows that $\Lambda$ fails additivity on uniform
independent inputs with probability $\delta_{\rm add}\le3\delta$. For each fixed $x$
compare $\Lambda(x+y)+\Lambda(y)$ at independent $y,y'$. Additivity at
$(x+y,x+y')$ and $(y,y')$ shows that these two answers disagree with
probability at most $2\delta_{\rm add}$. Their mode $T(x)$ therefore has error at most
$2\delta_{\rm add}$ for every $x$. If $6\delta_{\rm add}<1$, three such good differences intersect
for any prescribed pair of increments and their sum, proving that $T$
is additive. Also $\Lambda(x)\ne T(x)$ for at most $2\delta_{\rm add}$ of the $x$, since a
disagreement with the mode implies conditional additivity failure at
least $1/2$.
Consequently $G(w)+T(w)$ differs from a constant with probability at
most $\delta+2\delta_{\rm add}$, again by independent-pair disagreement. If $6\delta_{\rm add}\ge1$
charge the whole coset by $18\delta$.

When the mask space agrees at two ends of an earlier edge, that edge
translates whole cosets. Two affine maps with different linear parts
disagree on at least half a coset after any such translation. Thus the
probability of differing linear parts is at most twice the sum of the
original comparison error and the two endpoint repair errors, plus the
mismatched-map probability. This also covers $M=0$.
\end{proof}

Choose a fixed binary functional $\lambda$ on $E$ with $\lambda(1)=1$.
Use a common padded space of Boolean keys $u\in\{0,1\}^r$, with disjoint
tags for the raw data and proofs. The decoded raw oracle is the pair of
strings with joint entry
\begin{equation}\label{tower:raw}
 \mathcal O_p(v)[u]=T_p(v)\big(\lambda(P(u))\big).
\end{equation}
Here ``raw'' means before the decoders of Section~\ref{tower:checker}.
A physical read is the derivative at the certified direction for this
key. It gives~\eqref{tower:raw} except for its own direction error and
the two affine replacement errors. This also holds after conjugating the
entire derivative by a data translation to read at $v+Js$: all the
arguments of $G$ are marginally uniform in $w$ for each fixed $p$ after
the direction replacements. The key may depend on $h$; it is not chosen
from the answers at $w$. Collisions cause no problem. By the whole-map
comparison of Lemma~\ref{tower:pack} and stability of $P$, the entire raw
oracle transports.

Conversely, in honest play use a separate mask bit for each Boolean key.
Take $P$ to be the multilinear extension of the unit vectors on the
Boolean cube, with degree allowance $d\ge r$. Take the mask and the data
embedding on disjoint coordinates. For any desired pair of raw strings
at the data point, map each mask unit to the corresponding pair of
entries and extend linearly. Apply this map to the mask coordinate of
$w$ to define $G$. With no earlier nuisance shifts this gives the required
comparisons and derivatives exactly. This construction uses one mask
coordinate per key for the full $U$ letter.

\subsection{Refreshing a joint tape}

\begin{lemma}[Joint resampling]\label{tower:joint}
Consider a list of sites $v+d_j(p)$, including the base site, and labels
at those sites that transport on the earlier comparisons used to resample
a tape in $h$. Suppose each offset is unchanged modulo $M$ along those
comparisons except for charged errors. The labels can include the entire
raw oracle. For any rejection event on the tuple of labels, a fixed
instance and the tape, its probability with a fresh independent uniform
tape is at most twice its original probability plus $O(\Delta)$. The
additive error charges the sum of the transport and offset errors over
sites only. The instance is held fixed in the
resampling.
\end{lemma}
\begin{proof}
Let $\mu_p$ be the law of the tuple for uniform $w$. On a matched edge
use the same translation in~\eqref{tower:triangle} for every site. The
failure of this coupling is bounded by the sum of the label errors at
the sites and the mismatched-frame and offset probabilities, in mean.
Indeed, for fixed $p$ and edge each translated site separately has the
uniform marginal. For two probability vectors,
\[
 \|\sqrt\mu-\sqrt\nu\|_2^2\le\sum_a|\mu(a)-\nu(a)|
 \le 2\Pr[\text{a given coupling disagrees}].
\]
Apply Lemma~\ref{tower:resampling} at level $i-1$ to $\sqrt{\mu_p}$.
Use~\eqref{tower:event} with this vector in place of $r_p$, and with
$I(p)$ the set of tuples rejected by the instance and actual tape. Its
left side is exactly the probability with the original tuple and the
fresh tape. Independent extra randomness can be averaged afterwards.
\end{proof}

In particular $d_j(p)=Js_j$ is allowed when the descriptor for $s_j$
is held fixed while refreshing the checker coins. One cannot at this
point refresh the descriptor itself. Even for a fixed parity label an
offset switching between even and odd parity would reveal a tape bit.
Nor would comparing the individual laws suffice: for a fair bit $a$ the
label $v_1+a v_2$ is uniform at each of $v$ and $v+(0,1)$, but their sum
is $a$. The lemma bounds joint rejection after averaging over positions.

\subsection{Implementing the checker}

\begin{proposition}[Predicates on the packed words]\label{tower:predicate}
At the base site and a prescribed translated site, or at the base alone,
we can test the predicates of Lemma~\ref{tower:checker-lemma} with vector
alphabet $U$. Their explicit instances and shift descriptors use
designated blocks of $h$ and short public parameters. The internal tape
uses separate blocks of $h$; its length and all address and query
computations must fit the preceding level. The mean failure of the
predicate on the fixed decoded payloads, including all rows of its
vector system, is at most $\operatorname{poly}(n)\Delta$. This holds
also for scalar predicates alone. The tests have perfect extensions for
honest payloads satisfying the prescribed relations.
\end{proposition}
\begin{proof}
Use the same intrinsic raw blocks for every occurrence of a payload.
Proof keys specify the predicate, full explicit instance and proof
position. They do not acquire an extra tag for the tape on which a
position was queried. Any partial challenge history used by the checker
to specify a proof block ends before the challenge testing that block. Put the proofs at the first site. All of them,
including proofs involving the second site's payload, are entries of
one raw oracle there. In honest play the descriptor and first data point
determine the second data point, so the proofs can be assigned before
the tape is drawn.

Use the fixed schedule of Lemma~\ref{tower:checker-lemma}. Its queries
are nonadaptive. For each potential read compute the padded Boolean key
by the preceding level's address procedure from the instance, tape and
short slot index. Ask for both endpoints whenever the choice could be
hidden, using dummy keys for unused slots. For a scalar read equate the
corresponding derivative, translated if appropriate, to a separate prefix
sign by an unconditional diagonal word. For a vector read equate the
entire translated derivative to a separate level-$(i+1)$ name by an
unconditional word. Include the ordinary singleton tests in these same
laws. In particular, no intermediate mask translation in a read is
required to preserve the sector on which a later sum is active.

Routing flags and the constant truth tables for the scalar gates that
depend only on the instance and tape are preceding-level bit computations.
Match these bits to prefix signs by separate edges and check the scalar
gates by the tuple comparison. Bits that depend on the unknown scalar
payloads are instead the checker's own raw reads and checked witnesses;
they are not computed from $h$ alone. A vector sum controlled by a bit
uses only the isolated vector names and the isolated control sign. A
hidden choice of an operand can equally be made by gating each potential
operand to itself or zero with complementary tests and then adding.
Use fresh intermediate names where necessary. Thus the conditioned words
contain only letters fixing the control prefix. The verifier never
branches on an unavailable bit, and never asks a helper for a joint
measurement of the two kinds of answers.

After the singleton, word and tuple estimates, substitute the calibrated
directions and~\eqref{tower:raw} in the actual incidence laws. There are
only polynomially many short slots, so the sum of these costs and the
inverse sampling weights is polynomial in $n$ times the input error.
This controls rejection of the raw checker with its original tape. Apply
Lemma~\ref{tower:joint} to the list of \emph{entire} raw oracles at the
sites, keeping the instance and offset fixed. The input strings and all
proofs are now fixed before the fresh internal tape. Only at this point
apply Lemma~\ref{tower:checker-lemma}, including its scalar legality checks
and its decoding of the vector strings. In particular no raw bit at a
possibly nonsmooth query position was replaced by a nearby codeword bit.
The fixed decoders make the payloads functions of the transported raw
oracle, so they too transport as whole labels. In honest play use the
checker's perfect proofs, the mask construction following
\eqref{tower:raw}, and the honest isolated names and controlled sums.
\end{proof}

We record two output conventions. To certify a scalar bit computed in the
current level's decision budget on a legal scalar payload, include it in
the scalar relation, using the repeated-bit test of
Section~\ref{tower:checker}: the repeated block reads the same single
raw scalar key at every position. Index that key by the explicit bit
instance alone. Equivalently one uses the scalar
code blocks and this repeated block in the proximity test of
Section~\ref{lift:pcp}. The code distance fixes the same nearest payload
in each test, and a wrong repeated bit costs constant relative distance
in a bounded list of equal blocks. A separate membership check excludes
the all-ones alternative as in Section~\ref{tower:checker}. This gives
an isolated prefix sign for the bit. Likewise one may include an isolated
$U$ entry in the linear predicate, equal for example to a prescribed
binary linear combination of the decoded vector data with coefficients
computed from the scalar payloads. Its decoder is the entry itself.
The unconditional read comparison then gives a level-$(i+1)$ translation
with this displayed displacement. Both conclusions are averaged over the
specified bit or output instances. They do not charge for the number of
possible instances.

\subsection{Orienting the current data coordinates}

\begin{lemma}[Orientation and transport of the seed]\label{tower:orientation}
Using the data samplers above, one can enforce~\eqref{tower:chart} after
a mean substitution error $O(\operatorname{poly}(n)\Delta)$, charging
also the inverse data gap. The corrected seed is transported under each
required earlier walk up to the same order of mean error. On matched
maps, outside a set of transported context pairs of this order of mass,
the seed charts agree everywhere under the translation of the walk.
\end{lemma}
\begin{proof}
Store a seed in a common scalar payload and let $z^0_p(v)$ be its fixed
decoding. By Proposition~\ref{tower:predicate} impose
\[
 z^0_p(v+Js)=z^0_p(v)+s
\]
for the data generators, with the descriptor of $s$ in the explicit
instance. Computing the abstract $s$ from that descriptor is part of the
current decision budget. The relation does not take $v$ or $J$ as input.
First refresh only the checker tape, as in that proposition.

Represent the decoded seed by a standard basis vector. On these
vector-valued functions use the action of $Z_i$ translating the argument
by $Js$ and subtracting $s$ from the label. This is a group action even
if $J$ has a kernel. The projections intertwine under the earlier
translations on matched maps. The original whole-label transport bound
therefore allows~\eqref{tower:event} globally to free the generator
selectors, using the preceding prefix lemma. The data gap then gives the
same comparison, up to the stated losses, for a uniform independent
$s\in Z_i$.

On any context of the preceding level with a nonzero $a\in\ker J$, at
most one of $s,s+a$ can satisfy the comparison at a given base point.
Such contexts have mass at most twice the uniform-shift failure. To have
coordinates everywhere, add unused independent binary coordinates of
dimension $\dim Z_i$ to $W$ in the analysis, extending all actual moves
by the identity on them. On deficient contexts replace $J_0$ by the
standard embedding there, charging the whole exceptional mass. This is
just padding by ignored supplies. It changes no physical score; the
changes of the prescribed shifts and of their edge comparisons cost at
most the bad mass at each endpoint. The repair is deterministic in the
maps, so equality of maps is preserved on matched edges.

For each $p$ and each coset of $JZ_i$ choose a representative $v_0$.
Replace $z^0_p(v_0+Ju)+u$ by its mode over uniform $u\in Z_i$. The mean
change is at most the independent-pair disagreement, exactly the
uniform-shift error on that coset. This gives~\eqref{tower:chart}.
On an earlier edge the two endpoint changes and the original transport
error pay for the corrected seed's disagreement. On matched maps the
translation sends a whole spectator coset to a whole spectator coset.
By~\eqref{tower:chart} the difference of the two corrected seeds is
constant on such a coset, proving the last assertion.
\end{proof}

The corrected seed may now replace the decoded seed in predicates at the
cost of one marginal error per site. Conditional on $\kappa_i$ its blocks
are independent uniform. Lemma~\ref{tower:resampling} is now available at
level $i$ itself. The construction of the oracle, the refreshing of the
checker tape and the orientation used that lemma only at the preceding
level. In particular none required fixing an older position before
accounting for its role in selecting the current directions.

\section{Passing a coordinate system to the next layer}\label{tower:closure}

We now prove the induction used in Theorem~\ref{tower:main}. The
resource has $b$ layers. The induction index $i$ counts the positions
already calibrated, starting with the longest cat. The tests for all
levels are specified before the provers play.

\subsection{The interface}
Fix the finite list of requests needed at each stage, working backwards
as in the size calculation below. A request includes its sampling law.
In particular, comparing two endpoints, testing at zero and testing at
a uniform slope are distinct uses. A public parameter is averaged within
its law. A short family index can be sampled with inverse-polynomial
probability even when the set of possible parameters is much larger.
Write $\epsilon$ for rejection of the physical verifier.

\begin{definition}[Calibrated through level $i$]\label{tower:calibrated}
A calibration of error $\Delta_i$ consists of the following data for the
first $i$ positions, on their original joint uniform law with the
padding allowed in Lemma~\ref{tower:orientation}.
\begin{enumerate}
\item At each position $j\le i$ there are the spaces, injection modulo
the mask, context $\kappa_j$ and exact seed chart of
\eqref{tower:chart}. Correct current moves preserve their context.
Each requested move has a prescribed increment and an actual rounded
permutation as in~\eqref{tower:triangle}. Include the probability of
a wrong displayed increment. For earlier walks include disagreement of
the transported seed, of the defining maps and of the mask space. The
seed comparison on matched context pairs concerns the whole chart.
\item For each requested resampling, including restricted selectors,
Lemma~\ref{tower:resampling} holds with the accumulated error $\Delta_i$
and the constants obtained from the indicated gaps. This is a bound
for every observable of norm at most one; the budget counts the underlying
map and shift errors once per walk family.
\item A requested Boolean function of designated seed blocks and public
parameters, computable within that level's decision budget, has an
isolated prefix sign. Include disagreement with its prescribed value.
At a nonterminal level each requested polynomial name has one fit
$P_{\kappa_j}$ over $F_j$ of the specified degree, with coefficients
in $F_j\otimes_{\mathbb F_2}W_{j+1}$. For every instruction requesting
a binary functional $\ell$ at a point $g(e)$ computed from designated
blocks $e$ and the public parameter, a level-$(j+1)$ name displays
\[
                    (\ell\otimes 1)P_{\kappa_j}(g(e)).
\]
Include the mean disagreement of this whole output, the uniform
base-point fit error and the probability that the entire fit changes
on an earlier walk. Each polynomial name has the same fit across all
its instructions.
\end{enumerate}
The sum of these errors, including the raw transport and decoded predicate
errors used to obtain them, is at most $\Delta_i$. Sum over the short
list of uses and average within each law. A wrong tuple, map or vector
counts as one error. At the terminal level replace the outgoing
polynomial requests by the local validity, stored-seed, two slope and
symbol errors required by Lemma~\ref{lem:extract}.
\end{definition}

\begin{proposition}[Calibration step]\label{tower:step}
For the layouts below, fix $b\ge2$ and arbitrary $r_1>\cdots>r_b\ge1$.
There is a polynomial $p_b(n)\ge1$ such that, setting $\Delta_0=0$,
the first level admits a calibration and each calibration through
$i-1$ extends through $i$ for $2\le i\le b$, with
\begin{equation}\label{tower:budget}
 \Delta_i\le p_b(n)\bigl(\Delta_{i-1}+\epsilon+|F_i|^{-1}\bigr)
 \qquad(1\le i\le b).
\end{equation}
The tests use the original incidence laws and have perfect honest
extensions. The estimate holds below the calibration thresholds specified
by the tests, for an inverse-polynomial choice of physical rejection.
The polynomial is independent of the copy counts and of the dimension
of the vector alphabet. At $i=b$ the conclusion supplies the hypotheses
of Lemma~\ref{lem:extract} after averaging over the final context.
\end{proposition}

\paragraph{Initialization.}
Take $F_1=E$ and $M=0$. Lemma~\ref{lem:outer} gives the injection,
the uniform seed on each outer coset, the global and restricted
walks, and the Boolean computations. The first case of
Lemma~\ref{tower:resampling} gives item 2. Theorem~\ref{thm:address}
gives one polynomial per name on each outer coset and all the requested
values with error $\operatorname{poly}(n)(\epsilon+|F_1|^{-1})$.
There are only polynomially many binary components of an $F_1$ element.
A computed binary functional can thus switch each summand by an isolated
control and use one sum. The coset is preserved by every correct outer
move and there are no earlier walks. This proves~\eqref{tower:budget}
at $i=1$. With more registers present, the sign of the first position
is read at $C_2$, and the sign of the first two at $C_3$ when present,
otherwise at $B$. Section~\ref{tower:physical} shows why later
displacements drop out of these comparisons.

\paragraph{What is passed on.}
In the two-layer construction, Section~\ref{sec:nested} supplies the
physical comparisons, Sections~\ref{sec:outer} and~\ref{sec:address}
supply this initialization, and Sections~\ref{sec:payload}
and~\ref{sec:packing} implement the terminal requests, with the
fourth-root estimate of Remark~\ref{nest:two-estimates}. The following
step also implements those requests at $i=2$ directly. For $b>2$ it
must produce an outgoing polynomial fit there instead. It uses only
Definition~\ref{tower:calibrated} for the preceding positions, together
with the physical comparisons of Section~\ref{tower:physical}.

\subsection{Directions after the first stage}
Assume the calibration through $i-1$. Write $E'=F_{i-1}$, $F=F_i$,
$j=[F:E']=L_i/4$, $d_0=2L_i$ and
$D=\binom{3L_i-1}{L_i}$. The current seed is a direct sum of a bounded
number of $F^D$ blocks, including unused padding. At the terminal stage use
the eight blocks of Section~\ref{sec:payload}. Put
$r(p')=((p')^I)_{|I|\le d_0-1}$ for $p'\in (E')^{L_i}$. For a move on one
block use $\alpha r(p')$ with $\alpha\in F$; for a paired move use the same $p'$ and
independent multipliers $\alpha,\beta\in F$. These parameters occupy separate
blocks of $z_{i-1}$, taking initial substrings as necessary. Whenever
resampling is required, reserve whole blocks for the fixed and the refreshed
parameters separately.

To obtain one common map for a block, request a single preceding polynomial
$R(p',A)$ of degree at most $d_0$, where $A$ is the $E'$-coordinate list
of $\alpha$. Test additivity in $A$ and homogeneity at a uniform $c\in E'$
as in Section~\ref{sec:payload}. A long $E'$-valued equality is tested by
taking its absolute trace after multiplication by a fresh uniform element
of $E'$. This detects a nonzero vector with probability at least $1/2$ by
any nonzero coordinate. The coefficient $c$ can be included in the trace
functional. All four arguments and the independent multiplier are among
the preceding instructions. After their replacements the same polynomial
is fixed before these draws. By the degree-$2d_0$ root bound both identities
are formal except on a charged set of contexts. On the others the expansion
in Section~\ref{sec:payload} gives a binary linear map on $F^D$ whose value
at $\alpha r(p')$ equals $\operatorname{Tr}R(p',A)$. Use sums of the same block
maps for every paired move. Every honest map is attainable by trace duality.
The common map is called $J_0$. Bad contexts can be repaired canonically at
their full cost. With an additional polynomial for the mask keys and its two
independent probes we have exactly the frame of Section~\ref{tower:refresh}.
Its transport follows from that of the preceding polynomials: equal
fits give identical directions for every argument and identical spans,
even at unsampled keys. The same deterministic repair is used at both
ends of a matching edge.

The character gap is at least $1-(d_0-1)/|E'|$ on one block, on a pair
and on the kernel of $(x,y)\mapsto x+ty$ with generator
$(tc r(p'),c r(p'))$ for fixed $t\in F$ and uniform $c\in F$. Indeed
averaging the multipliers kills a nontrivial character unless a nonzero
polynomial with coefficients in $F$ vanishes on the $E'$ grid. The root
bound applies over this subset. For a direct sum we can mix the generators
of the summands, losing at most their number in the gap.

\paragraph{The current chart and its checking tape.}
These directions and the preceding restricted walks meet all the inputs
of Section~\ref{tower:refresh}. Apply Lemma~\ref{tower:pack} with two
independent mask probes. Proposition~\ref{tower:predicate} checks the
stored seed and its generator equations. Lemma~\ref{tower:orientation}
then gives the exact chart, its transport, and the required increment
bounds after repair. Applying Lemma~\ref{tower:resampling} to this chart
gives item 2 at $i$. Only now use the new seed as an independent source
of blocks conditional on $\kappa_i$. The repeated-bit test in
Proposition~\ref{tower:predicate} supplies the scalar part of item 3.

For example, to generate directions for layer three, the large scalar
computation on $z_2$ is a predicate on the second payload. Its checker
tape and its explicit instance occupy separate blocks of $z_1$. Queries
are computed from those blocks by the first-level address and scalar
tests. A matrix coefficient depending on the unknown payload is itself
a checked bit. In general the level-$i$ checker has its coins and key
computations on $z_{i-1}$; certifying those computations goes outwards
one level at a time. The physical verifier samples only the short
test and its incidence.

For a two-site predicate write $\mathcal O_p$ for the complete packed
oracle, proofs included. The law used in Lemma~\ref{tower:joint} is
\[
 \operatorname{Law}_{v}
   \bigl(\mathcal O_p(v),\mathcal O_p(v+Js)\bigr)
\]
at fixed instance and relative shift, before decoding. At depth three
an outer move may change both the middle position and the translation
of the innermost position. At a fixed middle position the latter is
still one common translation of the two sites. Taking the square roots
of the probabilities of this pair gives an observable of the earlier
prefix. Lemma~\ref{tower:resampling} removes the remaining translations
in reverse order. Each predicate below uses one site or this pair;
the number of sites does not grow with depth.

\subsection{Projections and evaluations}
\paragraph{Which entries must be common.}
For $2\le i<b$ consider a polynomial name of degree $d\ge2$ in at most
$D$ variables over $F$. Reserve the same pair of whole blocks
$X,Y\in F^D$ for all polynomial names at this level, disjoint from
every instruction argument $e$. Pad targets by
zero coordinates, restricting the fitted polynomial to that slice at the
end. In the raw vector strings use all the binary components of field-valued
entries, each component in $U=W_{i+1}$. Include the following data in a
single main payload, with disjoint blocks for different names and
instructions:
\begin{itemize}
\item A line with coefficients and all values $A_t$, $t\in F$, of degree
at most $d$. Require $A_t$ to project to $X+tY$ alone. This line is shared
across all instructions for this name.
\item For each instruction a target $C$ projecting to $e$ alone and a
line of degree at most $d-1$ with all values $(Q_{j,t})_{j=1}^D$, projecting
as a tuple to $(e,X+tY)$. Require
\[
              A_0-C=\sum_{j=1}^D (X_j-g_j(e))Q_{j,0}.
\]
Include a column equal to the specified binary functional of $C$.
\end{itemize}
At a fixed data site the scalar payload specifies $X,Y,e$. The scalar
algorithm computes the matrix of multiplication by $X_j-g_j(e)$ in the
binary basis. The unknowns in that matrix equation are full $U$ letters.
The line coefficients, all slope values, all quotient components and
all output columns are subarrays of one bounded list of encoded blocks.
The checker enforces the line equations for all slopes and the displayed
identity in one homogeneous system after fixing the scalar seed.
The missing-coefficient test of Lemma~\ref{tower:checker-lemma} therefore
detects the failure of even one row with the stated loss.

Include the short public parameter in the instruction identifier
$\sigma$. There are at most $2^{\operatorname{poly}(n)}$ such identifiers,
which fit in the decision budget at $i\ge2$ after padding. Concatenate
their subarrays in the same order in all tests, using zeros for absent
slots. The base line has no instruction index. A sampled request uses
Lemma~\ref{tower:literal} on its output column, and the unconditional
comparison in Proposition~\ref{tower:predicate} binds the resulting
letter to the level-$(i+1)$ name. The explicit key identifies the
requested output; $e,X,Y$ describe dependence of the answer on the
position. They are never added as tags to a raw key. Neither the
checking tape nor the verifying slot is part of a shared payload key.
Thus the proof of a particular equality cannot supply a private version
of a shared line. The asserted output error is averaged over $\sigma$
in the requested law.

\paragraph{Removing the unused blocks.}
Suppose a subtuple must depend only on the seed blocks in a set $I$.
Put all the equality rows for this subtuple into a two-site predicate
for each omitted block. Its offset is a generator on that block.
Refresh the checker tape with the generator descriptor held fixed.
The decoded comparison now has mean error bounded by
Proposition~\ref{tower:predicate}. Represent the subtuple by a standard
basis vector. To free the generator, apply~\eqref{tower:event} with
the translations of the current position and the earlier comparison
for this selector. The subtuple is a fixed function of the transported
oracle, so that comparison uses the original whole-oracle error. After
division by the generator gap we may use a uniform increment on the
omitted block. Summing over the bounded list of omitted blocks gives
the independent-pair disagreement conditional on the retained blocks
and context: replace the blocks one at a time, with a uniform marginal
at every step. The mode on each such fiber has error at most this
disagreement. In particular the target becomes a function of $e$ alone
within its context. Use the same argument for the inactive blocks of
the line and quotient arrays.

\paragraph{Moving projections.}
For the projection $(X,Y)\mapsto X+tY$ one must use an entry indexed
by the same slope that specifies the kernel. A comparison averaged over
independently chosen entries would miss this diagonal. Put
$S(\alpha,\beta)=J(\alpha r(p'),\beta r(p'))$ on the chosen pair of blocks.
Use a plane of copies of the main payload, indexed by $p'$ and with entries
indexed by $F^2$. Compare its zero entry with the main payload. Require
its $t$ components at $[tc,c]$ to equal the original $t$ components for
\emph{all} $t,c$, and its whole array at $v+S(\alpha,\beta)$ to equal its
reindexing at $v$ by addition of $(\alpha,\beta)$. These are also binary
linear equations.
The plane index and the multipliers stay fixed during the joint checker
refresh. Proofs at the first endpoint can depend on these parameters, the
unshifted plane itself only on $p'$ as an index into the raw oracle.

Apply the spectral comparison of Section~\ref{tower:refresh} with $p'$
fixed to the standard basis vector of the whole plane, using simultaneous
translation and inverse reindexing. This frees the two multipliers.
Here is the two-increment argument of Section~\ref{sec:packing} in
this setting. Write $\mathcal P_v$ for the plane, $B_v$ for the main
payload, and $R_u f(x)=f(x+u)$. Suppose the comparison
$\mathcal P_{v+S u}=R_u\mathcal P_v$ fails with probability $\delta$
for independent uniform $v,u$ at a fixed descriptor. For a prescribed
index $l$ compare
\[
 \mathcal P_{v+S u}=R_u\mathcal P_v,\qquad
 \mathcal P_{v+S l+S(u-l)}=R_{u-l}\mathcal P_{v+S l}.
\]
The two left sides agree, and each pair of inputs has the checked law.
Thus $\mathcal P_{v+S l}=R_l\mathcal P_v$ fails with probability at most
$2\delta$. The same bound holds after averaging over descriptors.
Evaluating this equality at zero costs one additional zero-entry
comparison to obtain $B_{v+S l}=\mathcal P_v(l)$.

Take $l=(tc,c)$ with external uniform $t,c$, and separately with
$t=0$ and uniform $c$. The checked rows at $l$ now compare the original
$t$ component of $B$ at the two sites. This component has no descriptor
index. We can therefore release $p'$ by applying~\eqref{tower:event}
to the original transported component, with $t,c$ fixed and the
descriptor block free. Now average over uniform $c$ at fixed $t$. The
resulting increment $(tc\,r(p'),c\,r(p'))$ has independent uniform
parameters $p',c$. The kernel gap requires this average: at $c=0$ the
increment always vanishes. By that gap the mean disagreement
controls that for uniform $(tY',Y')$, $Y'\in F^D$. This is the
independent-pair test on the fiber of $X+tY$. For the quotient tuple
retain $e$ as well. Taking modes on these fibers gives the projection
in each of the two slope laws. The two comparisons use the same
zero-slope fiber; choose the same mode there. Each comparison is on
a whole subtuple, with no summation over $t$ or its coordinates.

\paragraph{From lines to the requested value.}

Within each context, apply Lemma~\ref{lem:anchor} to the shared bundle,
and within each context and $e$ to the whole quotient tuple. Where unused
blocks occur, for each $X,Y$ choose a line minimizing the sum of random-
and zero-slope errors; it costs no more than their average. The lemma
already applies to an arbitrary vector alphabet over the field and to
fits conditional on external parameters. The result is one fit $P(X)$
and quotient polynomials in
$X$ with the required degree bounds. The latter may depend on $e$. Write the
projected target as $C(e)$ and the quotient fits as $Q_j^e$. Each
replacement at slope zero pays its fit error in the original law.
For fixed context, instruction and $e$ the polynomial
\[
 P(X)-C(e)-\sum_{j=1}^D(X_j-g_j(e))Q_j^e(X)
\]
has degree at most $d$. If it is nonzero, it fails the identity at a
uniform $X$ with probability at least $1-d/|F|$. This divide-by-distance
bound applies in mean because $X$ was reserved independently of $e$.
On the remaining instances substitute $X=g(e)$ in the polynomial
identity to obtain $C(e)=P(g(e))$. This substitution evaluates the
fit; the test never queries a noisy table at that prescribed argument.
Applying the requested binary functional and the literal comparison
gives item 3. Honest quotients come from telescoping the difference
one variable at a time.

\paragraph{Why the next frame transports.}
A preceding walk translates $w_i$ by a constant conditional on the preceding
positions. On matching frames it bijects the spectator cosets. The two
exact seed charts on such a pair differ by a constant; by the seed transport
estimate they agree everywhere except on a charged fraction of coset pairs.
The raw base at zero is a fixed part of the transported oracle. Thus across
this walk the fitted bases disagree in mean by at most the transport error
and the two endpoint fit errors, plus the exceptional mass. On a matching
coset pair $X$ is the same uniform point at both ends. Distinct polynomials
would disagree there with probability at least $1-d/|F|$. This bounds the
probability that the \emph{entire} fitted polynomials differ, and hence
also the probability for their restrictions. Current shifts preserve the
context outright except for charged direction errors. This proves the
transport hypothesis used to obtain $J_0$ and the mask space at the next
stage. No spectator or ancestor was fixed before this comparison.

\paragraph{The terminal transition.}
At $i=b$ use the scalar payload and predicate of
Section~\ref{sec:payload}. For each of its four address pairs apply
the moving comparison above with the corresponding pair generator,
holding the other pairs fixed. A common slope $t$ is used for the
four pairs. Their kernel is the direct sum of the four separate kernels;
replace one pair at a time and sum the four errors. For each symbol
copy use the omitted-block comparison on all blocks except its own
address. The validity rows, stored seed, two projected slope laws and
four symbol restrictions are precisely the inputs to
Lemma~\ref{lem:extract}. No outgoing polynomial or literal is needed
at this level.

\subsection{Sizes and termination}
Fix $b\ge2$. At the last stage take $L_b$ a power of two of height $b-1$
in a sufficiently large polynomial in $n$, so $2^{L_b}$ exceeds the
logarithm of the machine time by the padding required for the tableau.
For $i=b,\ldots,3$ take $L_{i-1}$ the next power of two above a sufficiently
large constant times $\log_2 L_i$, with fixed minima. Take $K_1$ a
sufficiently large polynomial-size power of two, and
$K_i=K_{i-1} L_i/4$, $|F_i|=2^{K_i}$. The field construction in
Section~\ref{sec:payload} applies at each scale in time polynomial in the
bit length. In particular $K_{i-1}$ can dominate any required fixed
multiple of $\log_2 L_i$.
For $b=2$ the downward recursion is empty: take
$L_2=2^{\ell(n)}$ as in Section~\ref{sec:payload}, $F_1=E$ and
$K_2=K_1L_2/4$. Choose $K_1$ polynomial in $n$ large enough for
Theorem~\ref{thm:address} on the resulting singly exponential requests.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\hline
Quantity & First position & Position $2\le i\le b$\\
\hline
Length parameter & outer layout & $L_i$, as above\\
Field bits & $K_1=\operatorname{poly}(n)$ & $K_i=K_{i-1}L_i/4$\\
Field size & $2^{K_1}$ & $2^{K_i}$\\
Entries per data block & at most singly exponential & $D_i=\binom{3L_i-1}{L_i}$\\
Generator description & short public sampler & $L_i$ elements of $F_{i-1}$ and multipliers\\
Decision budget & $2^{\operatorname{poly}(n)}$ & $N_i^{O_b(1)}$\\
Key and tape bits & $\operatorname{poly}(n)$ & $\operatorname{poly}_b(n,L_i,K_{i-1})$\\
Where queries are computed & physical verifier & position $i-1$\\
\hline
\end{tabular}
\end{center}
Here $N_i$ bounds the padded payload and the explicit work described
next. The first-position column concerns the classical proof checks
used to certify computations at position one.

Here is the order of the size choices. At stage $i$ put
$D_i=\binom{3L_i-1}{L_i}$. The computation on whole payloads is polynomial
in $n,D_i,|F_i|,|F_{i-1}|^{L_i}$ and the sizes of incoming instructions.
This includes all slope lists, planes, explicit linear systems and the
calculation of their scalar entries. Given the fixed stage-$i$ predicates,
Lemma~\ref{tower:checker-lemma} uses keys, coins and key computation time
polynomial in $n,L_i,K_{i-1}$, including the binary representation of
lengths and the explicit instance. Use exactly this bound also for the
Boolean key width and degree of the mask polynomial of stage $i-1$.
No predicate asks for a description of its own mask. Incoming requests at
stage $i-1$ thus have sizes polynomial in $n,L_i,K_{i-1}$. Choose exponents
of these polynomial bounds starting at $b$ and proceeding outwards. Since
$2^{L_{i-1}}\le D_{i-1}\le 2^{3L_{i-1}}$, the fixed padding constants can
make these requests fit $D_{i-1}$ variables with degrees far below
$|F_{i-1}|$. Here $K_{i-1}$ is a product of earlier lengths and a short
polynomial, so its logarithm is lower order than $L_{i-1}$. At stage one
we use the singly exponential arrays with short descriptions directly.
Larger length parameters are given by the fixed recursion, and only
expanded within the virtual time bounds paying for them.

Each testing template uses a bounded list of independent blocks. Short
public indices, including indices of gates in the polynomial-size part of
the checker, can reuse one layout. To refresh only a group of blocks use
single-block generators; allocate fresh selector blocks for these in the
immediately preceding seed. Earlier walks for those selectors use fresh
blocks one stage further out. This specification terminates at public
samplers, since each new selector is strictly earlier than its use. It
also covers masked reads and the auxiliary probe blocks. The number of
families and composition depth are bounded in terms of $b$ apart from
polynomially many short public indices. The resulting physical words have
polynomial length, with an inverse-polynomial lower bound on the weight
of each required family and short incidence. The preceding level checks the algorithms for query descriptions and
scalar gates. Only a polynomial-length ordered word uses the coherent
link. The index into that word has $O_b(\log(n+2))$ qubits. A single
word is sampled even when all $b$ levels are present.

\begin{proof}[Error bound and conclusion of Proposition~\ref{tower:step}]
At stage one Lemma~\ref{lem:outer} loses a polynomial factor and
Theorem~\ref{thm:address} adds its $1/|F_1|$ anchoring term. At later
stages put $e_i=\Delta_{i-1}+\epsilon$. First multiply by the inverse
family and incidence weights and the quadratic word-length factor of
Lemma~\ref{lem:cycle}. Conditional words charge wrong active mass
directly. Each use of~\eqref{tower:event} costs twice the old mass
plus twice a squared change. For a character comparison this becomes
twice the old action discrepancy plus eight times the preceding
variance. To pass to the uniform increment divide by the corresponding
gap: the outer restricted gap, the mask gap $1-d/|F_{i-1}|$ for a
mask polynomial of degree $d$, or the data or kernel gap
$1-(2L_i-1)/|F_{i-1}|$, allowing for the summand weights.
The two mask probes and the affine repair therefore cost a polynomial
multiple of $e_i$. Endpoints of each prescribed translation have uniform
marginals, so both endpoint repairs are paid in their original laws.

For a checker, the squared change of the square root of the joint law
is bounded by twice the coupling error. Lemma~\ref{tower:joint} thus
costs twice the old rejection plus a polynomial multiple of $e_i$.
Now multiply by the checker loss of Lemma~\ref{tower:checker-lemma},
or of Lemma~\ref{tower:literal} for a sampled output. The orientation
and moving projection use the preceding gaps again. Anchoring adds
$O(1/|F_i|)$; a false identity or different transported fit costs the
reciprocal distance factor $(1-d/|F_i|)^{-1}$ at the current degree.
All sums are over boundedly many families or polynomially many short
occurrences. Neither the checker coins nor a particular public parameter
are fixed by conditioning on success. This proves~\eqref{tower:budget}
with a common polynomial, including all previous charges in $\Delta_i$.
In particular
\[
 \Delta_b\le (2p_b(n))^b
       \left(\epsilon+\sum_{i=1}^b |F_i|^{-1}\right).
\]
The exponent of $\epsilon$ is one at every fixed depth. The fourth
root of Remark~\ref{nest:two-estimates} is never an input here.
Since $|F_i|\ge2^{K_1}$, the chosen padding and a sufficiently small
inverse-polynomial $\epsilon$ meet all thresholds. For honest play
the exact charts, affine oracles, polynomial identities and true
proofs realize every comparison, as detailed below.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{tower:main}]
For $b\ge2$ apply Proposition~\ref{tower:step}. Choose one final context
by averaging local invalidity, the stored-seed error and the projection
errors in both slope laws and on all four symbol copies. Its seed is
uniform. Lemma~\ref{lem:extract} now gives an accepting tableau for the
machine. All counts were finite and arbitrary, so the gap holds for the
supremum. For completeness choose disjoint data and mask coordinates,
unit directions at Boolean keys, the true seed charts, polynomials and
line restrictions, translated planes and the perfect checker proofs at
each level. These choices require only finite supplies: a physical entry
is a vector of bits computed by the next translation. The honest shifts in
Section~\ref{tower:physical} implement them simultaneously in the sense
that the same prompt always receives the same measurement. The verifier
chooses just one test. This gives the claimed communication and completeness.

Proposition~\ref{nest:upper} and Section~\ref{nest:deletion} give the upper
bound and the reduction to the surviving list. For zero intact layers use
the classical two-prover lower bound and the finite-strategy simulation
with no source registers. For one intact layer use
Section~\ref{nest:deletion}. This proves the assertion also after
interior deletions.
\end{proof}

\paragraph{Overlap of the two proofs of Corollary~\ref{nest:two}.}
Taking $b=2$ and $(r_1,r_2)=(r,j)$ in Theorem~\ref{tower:main} gives
the corollary without invoking it. Both proofs use the upper bound and
cycle test of Section~\ref{sec:nested}, the initial calibration and
address evaluation of Sections~\ref{sec:outer}--\ref{sec:address},
the directions, tableau and extraction lemma of Section~\ref{sec:payload},
and the sentinel and two-increment arguments used in
Section~\ref{sec:packing}. They differ in how they pack the oracle and
control fresh coins and projection errors. The second derivation replaces
the total-variation estimate by the squared-event comparison.

\section{Scope of the Lean verification}\label{sec:formal-scope}

A full Lean formalization of the results in this paper is in progress.
We will update this section as more proofs are verified.

The files below are relative to \texttt{fixed-state-provers/} in the
repository linked in the abstract. Lean checks finite mathematical
statements. The language classifications, including
Theorems~\ref{thm:main} and~\ref{tower:main} and
Corollary~\ref{nest:two}, are proved in the text.

\paragraph{Three-qubit transfer (Theorem~\ref{lift:main}).}
The finite measurement construction from a classical table is
\texttt{Layout.complete} in \texttt{PhysicalCompleteness.lean}.
The reverse direction is \texttt{Protocol.sound} in
\texttt{PhysicalSoundness.lean}: for each finite play it extracts
a deterministic table with rejection bounded by an explicit factor
times physical rejection. The factor is independent of the copy count.
The record \texttt{Protocol.Public} there lists the premises: the
scalar line theorem~\cite{hkss}, field-size bounds, the two classical
proof verifiers and two proximity verifiers from~\cite{meir}, and the
agreement of the supplied descriptions with the shift and kernel maps.
The existence and uniform running-time claims for the imported classical
verifiers are used as mathematical inputs. The proof in this paper
combines the transfer with Theorem~\ref{cube:hard}.

\paragraph{Nested sources.}
For Proposition~\ref{nest:upper}, \texttt{NestValue.lean} proves
\texttt{Verifier.copy\_bound} for the finite public schedule.
For the deletion reduction in Section~\ref{nest:deletion},
\texttt{Verifier.iid\_value} in \texttt{NestIID.lean} identifies the
supremum for a common finite supply after tracing out a fixed mask
with the value for the intact sublist. The bit-operation estimate is
a separate argument in the paper.
For Lemma~\ref{tower:checker-lemma}, \texttt{LowerTowerCheckSample.lean}
proves \texttt{sampled\_complete} and \texttt{sampled\_mean} for the
encoded matrix check with point and line answers. The latter uses the
scalar line theorem. These results stop short of the recursive
short-list verifier and its running time.

The following files in the same directory contain estimates for the
inductive step. File names in the table omit the prefix
\texttt{LowerTower} and the extension \texttt{.lean}.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\hline
Statement & File stem after prefix & Lean result\\
\hline
Lemma~\ref{tower:resampling} & \texttt{RefreshMix} & \texttt{prefix\_mask\_data}\\
Lemma~\ref{tower:pack} & \texttt{PackProbes} & \texttt{packing\_from\_probes}\\
Lemma~\ref{tower:joint} & \texttt{RefreshChart} & \texttt{joint\_chart}\\
Lemma~\ref{tower:orientation} & \texttt{RefreshTwistApplications} & \texttt{seed\_refresh}\\
Proposition~\ref{tower:step} & \texttt{RefreshTwistApplications} & \texttt{plane\_projection}\\
 & \texttt{Frame} & \texttt{Frame.transport}\\
\hline
\end{tabular}
\end{center}
These estimates take the specified sampler, chart or transport
hypotheses as inputs. Their assembly into a uniform game and the
induction of Proposition~\ref{tower:step} remain paper proofs.

\end{document}